\documentclass[11pt,letterpaper,reqno,oneside]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[width=6.3in,height=9.05in,headsep=16pt,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{linkblue}{RGB}{20,65,110}
\definecolor{flow}{RGB}{21,83,105}
\definecolor{loss}{RGB}{151,61,32}
\definecolor{drive}{RGB}{101,58,139}
\definecolor{valvegold}{RGB}{241,185,65}
\tikzset{
  valve mark/.style={draw=valvegold!46!black,fill=valvegold,line width=.7pt},
  inlet mark/.style={draw=valvegold!46!black,line width=.95pt,
                     preaction={draw=valvegold,line width=4.6pt}}}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
            bookmarksnumbered=true,bookmarksdepth=3,pdfdisplaydoctitle=true,
            pdftitle={Onsager’s conjecture at the critical exponent. I. The Besov case},
            pdfsubject={Incompressible Euler equations, Onsager's conjecture, weak solutions}]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{announcement}[theorem]{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Id}{Id}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathbb D}
\newcommand{\X}{\mathcal X}
\newcommand{\e}{\mathbf{e}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf{1}}
\newcommand{\restr}{\mathbin{\lfloor}}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\defect}{\mathcal D}
\newcommand{\wh}[1]{\widehat{#1}}

\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{8}{6}
\title{Onsager's conjecture at the critical exponent. I. The Besov case}

\begin{document}

\author{Alexey Cheskidov}
\address{Institute for Theoretical Sciences, Westlake University, China.}
\email[Alexey Cheskidov]{cheskidov@westlake.edu.cn}

\begin{abstract}
We construct bounded weak solutions of the unforced incompressible
Euler equations on $\T^3$ that dissipate kinetic energy. The velocity
is smooth in time with values in the Onsager-critical space
$B^{1/3}_{3,\infty}(\T^3)$.
The dissipation is concentrated on a \emph{stationary pseudo-shock},
an oscillatory analogue of a Burgers shock.
\end{abstract}

\maketitle
{\linespread{1.16}\selectfont\tableofcontents}
\clearpage

\section{Introduction}

We consider the incompressible Euler equations
\begin{equation}\label{eq:euler}
    \partial_t u+\diver(u\otimes u)+\nabla p=0, \qquad \diver u=0
\end{equation}
on the three-dimensional torus $\T^3$ with unit volume. Here $u$ is the
velocity of a fluid of unit density and $p$ is the pressure. We write
$\mathbf{x}=(x,y,z)$ for a point of $\T^3$. The coordinate vectors are $\mathbf{e}_1=(1,0,0)$,
$\mathbf{e}_2=(0,1,0)$ and $\mathbf{e}_3=(0,0,1)$. By a weak solution on a
time interval we mean a pair $(u,p)$, with $u$ locally square
integrable and $p$ locally integrable, satisfying \eqref{eq:euler}
in distributions in the interior of the interval.

Consider a smooth solution and take the scalar product of the first equation with
$u$. Writing $e=|u|^2/2$ for the kinetic energy per unit volume, we obtain
\[
    \partial_t e+\diver((e+p)u)=0.
\]
In particular the total kinetic energy $E(t)=\int_{\T^3}e(t)\dd\mathbf{x}$ is
constant. For a weak solution with $u\in L^3_{\rm loc}$ and
$p\in L^{3/2}_{\rm loc}$ in space and time, H\"older's inequality
yields $(e+p)u\in L^1_{\rm loc}$. We can therefore define the distribution
\begin{equation}\label{eq:defect}
    \defect[u]=-\partial_t e-\diver((e+p)u).
\end{equation}
With this convention a nonnegative $\defect[u]$ means that the solution
satisfies the local energy inequality. We refer to $\defect[u]$ as the
energy dissipation, following Duchon and Robert \cite{DR00}.

\subsection{Main results}
At spatial scale $\ell$ the energy flux involves three velocity increments
and one derivative. The limiting case for conservation is therefore
the one in which the cube of the $L^3$ norm of an increment is of order
$\ell$. For a displacement $h\in\R^3$ let
$\delta_h f(\mathbf{x})=f(\mathbf{x}+h)-f(\mathbf{x})$.
For $0<\alpha<1$ and $1\leq q<\infty$ we use the Besov norm
\begin{equation}\label{eq:besov}
    \norm{f}_{B^\alpha_{q,\infty}} =\norm{f}_{L^q}+\sup_{0<|h|\leq 1}|h|^{-\alpha}\norm{\delta_h f}_{L^q}.
\end{equation}

Our first result prescribes the location and intensity of the
dissipation. We denote by $\mathcal H^2\restr\Sigma$ the area
measure on a rectangle $\Sigma$.

\begin{theorem}[Dissipation on one rectangle]\label{thm:rectangle}
Let $T>0$ and let $I\subset\T$ be an open interval with $0<|I|<1$.
Denote by $\Sigma=\T\times\{0\}\times I$ the corresponding rectangle.
For every sufficiently small $a_*>0$ there is a weak solution of
\eqref{eq:euler} on $[0,T]$ with the following properties.
\begin{enumerate}
\item The velocity has zero spatial mean at every time and
\[
    u\in C^\infty([0,T];L^\infty\cap B^{1/q}_{q,\infty}), \qquad \forall\,q\in(2,\infty).
\]
\item The pressure is independent of time and
\[
    p\in L^\infty\cap B^{1/q}_{q,\infty}, \qquad \forall\,q\in(1,\infty).
\]
\item The energy dissipation and the kinetic energy are
\begin{equation}\label{eq:rectangle}
    \defect[u]=a_*\dd t\,(\mathcal H^2\restr\Sigma), \qquad E(t)=E(0)-a_*|I|t.
\end{equation}
\end{enumerate}
\end{theorem}

One way to understand the construction is to ask whether the mechanism of anomalous
dissipation at a Burgers shock has an incompressible analogue. The main obstruction is that a piecewise smooth incompressible Euler flow necessarily conserves energy
across a jump, as we see in \eqref{eq:jumpwork}. At $\Sigma$ we
construct a \emph{stationary pseudo-shock}, an oscillatory analogue
of a Burgers shock (see Figure~\ref{fig:burgers}). The incoming velocity has
a constant trace. On the outgoing side, vortex pairs
accumulate at $\Sigma$, replacing the classical trace by oscillations
at arbitrarily small scales. The weak normal fluxes of mass and
momentum agree, while the energy flux drops by $a_*$.

\goodbreak
In convex integration we use the quadratic correlations of velocity
fluctuations to correct the Reynolds stress
(Section~\ref{sec:convex-integration}). We exploit the same principle
at $\Sigma$. The flux $u_1u_2$ of tangential momentum weights the
tangential velocity $u_1$ by the normal velocity $u_2$. In fact, on
horizontal sections arbitrarily close to $\Sigma$ the mean tangential
velocity can point to the left while the fluid carries momentum to
the right, $\av{u_1}<0<\av{u_1u_2}$, where the brackets denote the
average in $x$ (see Figure~\ref{fig:gapdrift} in
Section~\ref{sec:stripmoments}). This freedom allows us to match the
momentum flux across $\Sigma$ while the energy flux $(e+p)u_2$ drops.

For every pair of moment orders above two, the limiting
intermittency dimension of this flow in the sense of \cite{ChS23}
is two at every time (see Section~\ref{sec:sheet}).

Taking $q=3$ in Theorem~\ref{thm:rectangle}, we obtain a dissipative
solution in the full Onsager-critical~space,
\[
    u\in C^\infty([0,T];B^{1/3}_{3,\infty}), \qquad E'(t)=-a_*|I|<0.
\]
In particular, $u\in L^3(0,T;B^{1/3}_{3,\infty})$, with the supremum
over displacements taken before \mbox{integration in time},
\begin{equation}\label{eq:true-besov}
    \int_0^T\sup_{0<|h|\leq1} \frac{1}{|h|}\int_{\T^3}|\delta_hu(t)|^3\dd\mathbf{x}\dd t<\infty .
\end{equation}

For $q>3$ we obtain only $1/q$ derivatives. Indeed, by
Proposition~\ref{prop:lower}, at every time
\[
    \ell^{-1/3}\norm{u(t,\cdot+\ell\e_2)-u(t,\cdot)}_q\gtrsim_q\ell^{1/q-1/3}\to\infty\quad\text{as }\ell\to0.
\]
The restriction to $q=3$ at the critical exponent $1/3$ is tied to
the concentration of the dissipation on $\Sigma$, as we explain in
Section~\ref{sec:surface-dissipation}. At the end of
Section~\ref{sec:convex-integration} we announce a solution in
$C^{1/3}_{x,t}$ with constant positive dissipation per unit volume
(Theorem~\ref{thm:announcement}).

In \eqref{eq:rectangle} the initial energy is determined by the
construction. We can in fact prescribe both endpoint energies and
remove the smallness condition on the loss. The idea is to increase
the incoming speed parallel to the rectangle. On the other side
the speed can be small. We denote its scale by $v$ and the width
of the rectangle by $\ell$. We normalize the pressure to vanish
in the traveling shears. In Theorem~\ref{thm:energy} and
its proof the constants in $\sim$ are independent of $\ell,v$.

\begin{theorem}[Prescribed kinetic energy]\label{thm:energy}
Let $T>0$, $E_0>E_1>0$ and $D_*=(E_0-E_1)/T$. Let $I\subset\T$ be an
open arc containing $[z_0,z_0+\ell_0]$, where $0<\ell_0<1$. There is
$v_*>0$ such that for $0<\ell\leq\ell_0$ and $0<v<v_*$ we can find a
weak solution $(u,p)$ of \eqref{eq:euler} with properties \textup{(1)}
and \textup{(2)} of Theorem~\ref{thm:rectangle} satisfying the following conditions.
\begin{enumerate}
\item Both fields vanish outside $\T^2\times K$ for some compact
interval $K\subset I$ independent of $\ell,v$.
\item With $\Sigma_\ell=\T\times\{0\}\times(z_0,z_0+\ell)$, the
energy dissipation and kinetic energy are
\begin{equation}\label{eq:energy}
    \defect[u]=\frac{D_*}{\ell}\dd t\,(\mathcal H^2\restr\Sigma_\ell),
    \qquad E(t)=E_0-D_*t,\quad 0\leq t\leq T .
\end{equation}
\item The pressure satisfies
\[
    \norm p_\infty\sim v^2,\qquad \norm p_{B^{1/r}_{r,\infty}}\sim_r v^2\ell^{1/r},
            \quad 1<r<\infty.
\]
\end{enumerate}
\end{theorem}

Thus we can make the pressure arbitrarily small while keeping
both the energy profile and the rectangle of dissipation fixed.

In both theorems the vortices are stationary. The time dependence
comes from a shear traveling along a channel (Figure~\ref{fig:energyprofile}).
Even when the shear is smooth, its extension by zero can have a
time-dependent jump at the sides. To keep all the singularities
fixed throughout the evolution, we bend the flow along the two
sides of the channel (Figure~\ref{fig:bend}).

\goodbreak
\begin{samepage}
\begin{theorem}[Smooth changes of velocity]\label{thm:smooth}
The weak solution $(u,p)$ in Theorem~\ref{thm:rectangle} can be chosen
so that, for some $a,\varphi\in C^\infty(\T)$ and $v>0$, we have,
pointwise on $[0,T]\times\T^3$,
\begin{equation}\label{eq:change}
    u(t,\mathbf{x})-u(0,\mathbf{x})=a(z)\big(\varphi(y-vt)-\varphi(y)\big)\mathbf{e}_1 .
\end{equation}

For every $T,E_0,E_1$ as in Theorem~\ref{thm:energy}, there is a sequence
$(u_n,p_n)$ of weak solutions with properties \textup{(1)} and \textup{(2)}
of Theorem~\ref{thm:rectangle} and $E(t)=E_0-D_*t$. For each $n$ we have
$\defect[u_n]=\dd t\,\mu_n$, where $\mu_n$ is a finite positive
combination of area measures on rectangles. The difference
$u_n(t)-u_n(0)$ is, pointwise on $[0,T]\times\T^3$, a finite sum
of terms of the form \eqref{eq:change}, allowing either sign of $v$.
Moreover
\begin{enumerate}
\item $\sup_n\norm{\partial_t^k u_n}_{L^\infty([0,T]\times\T^3)}<\infty$
for every integer $k\geq0$.
\item $\norm{p_n}_{L^\infty}+\norm{p_n}_{B^{1/r}_{r,\infty}}\to0$
for every $1<r<\infty$.
\end{enumerate}
\end{theorem}
\end{samepage}

In particular, the change in velocity is a smooth shear.

We can measure the rate of energy loss at a single small
separation $r$. For a direction $\omega\in\mathbb S^2$ let
$w=\delta_{r\omega}u(t)$. Kolmogorov's $4/5$ law \cite{Kol41}
relates the third moment of the longitudinal increment $w\cdot\omega$
to the dissipation rate. We denote by $\av{\cdot}_{\mathbf{x},\omega}$
the average over $\T^3\times\mathbb S^2$ with respect to normalized
volume and surface measure.

\begin{proposition}[The exact $4/3$ and $4/5$ laws]\label{prop:signedlaws}
For each solution constructed in Theorem~\ref{thm:smooth} let
$D=-E'(t)$ be its constant rate of energy loss. There exists
$0<r_0<1/2$, depending on the solution, with the following properties.
\begin{enumerate}
\item At every time $t\in[0,T]$ and every separation $0<r<r_0$ we have
\begin{equation}\label{eq:signedlaws}
    \av{(w\cdot\omega)|w|^2}_{\mathbf{x},\omega}=-\tfrac43 Dr,\qquad
    \av{(w\cdot\omega)^3}_{\mathbf{x},\omega}=-\tfrac45 Dr .
\end{equation}
\item For any finite family of displacements $Y^1,\ldots,Y^m$
with $|Y^j|<r_0$, the joint distribution of
$(\delta_{Y^j}u(t))_{j=1}^m$ with respect to normalized volume on $\T^3$
is independent of time.
\end{enumerate}
\end{proposition}

Although the kinetic energy decreases, the second-order structure
function is independent of time at small separations (see
Figure~\ref{fig:exchangeincrements}),
\[
    \partial_t\norm{\delta_Yu(t)}_2^2=0,\qquad |Y|<r_0.
\]
Thus the time derivative in the K\'arm\'an--Howarth--Monin (KHM)
relation~\cite{KH38,Mon59}, the first identity in
\eqref{eq:twopoint}, vanishes.
In Section~\ref{sec:signed} we exploit this cancellation and
incompressibility to obtain both laws in \eqref{eq:signedlaws}
without assuming isotropy.
For local laws as $r\to0$ see Duchon and Robert \cite{DR00},
Eyink \cite{Ey03} and Novack \cite[Theorem~1.1]{Nov24}.
In \eqref{eq:locallaws} we recover the spatial dissipation
measure at every time.

For the sequence
in Theorem~\ref{thm:smooth}, the distance from $u_n(t)$ to the family
of shears in $B^{1/3}_{3,\infty}$ decays like $n^{-1/6}$, while the
velocity norm grows like $n^{1/3}$ (Proposition~\ref{prop:nearshear}).

In the families of Theorems~\ref{thm:energy} and~\ref{thm:smooth},
the decay of the critical pressure norm is exactly offset by the
growth of the critical velocity norm. Indeed, by \eqref{eq:crossproduct}
and the proof of Proposition~\ref{prop:nearshear}, we have uniformly in time
\[
    \norm{u(t)}_{B^{1/3}_{3,\infty}}\norm{p}_{B^{2/3}_{3/2,\infty}}\sim D_* .
\]

In both parts of Theorem~\ref{thm:smooth} we can choose the profiles
so that the change in velocity belongs to every Gevrey class of
order greater than one (see \eqref{eq:analyticbound}). Under the hypotheses
of Proposition~\ref{prop:time} on $u(t)-u(s)$, analyticity in time
with values in $L^2$ forces energy conservation.

It is natural to ask whether the dissipative solutions constructed
here arise as strong $C_tL^2_x$ limits of Leray--Hopf solutions of
the unforced Navier--Stokes equations.

\begingroup
\newsavebox{\MDpair}
\definecolor{pulleyInk}{RGB}{26,53,64}
\definecolor{pulleySteel}{RGB}{157,188,193}
\definecolor{pulleyRed}{RGB}{221,74,46}
\definecolor{pulleyGold}{RGB}{246,175,71}
\definecolor{pulleyBrown}{RGB}{91,40,31}
\tikzset{
  pulley drawing/.style={x=1pt,y=1pt,line cap=round,line join=round,
     draw=pulleyInk,font=\small,inner sep=1.5pt},
  pulley current/.style={flow,line width=1.15pt,-{Stealth[length=7pt,width=5pt]}},
  pulley turn/.style={loss,line width=1.1pt,-{Stealth[length=5.6pt,width=4.3pt]}},
  pulley turn mark/.style={loss,line width=.75pt,-{Stealth[length=3.5pt,width=3pt]}},
  pulley imp/.style={draw=pulleyBrown,fill=pulleyRed,line width=.86pt}
}
\def\PulleyWheel#1#2#3{%
  \begin{scope}[shift={(#1,0)},scale=#2]
    \draw[fill=pulleySteel,line width=.75pt] (0,0) circle (1);
    \ifdim#2pt>6pt
      \draw[white,line width=.45pt] (42:.945) arc (42:176:.945);
      \draw[fill=white,draw=flow!88!black,line width=.5pt] (0,0) circle (.82);
      \foreach \a in {0,60,...,300}{
        \begin{scope}[rotate=\a+#3]
          \path[fill=flow!78!black] (.18,-.098) -- (.83,-.057)
           -- (.83,.057) -- (.18,.098) -- cycle;
          \path[fill=pulleySteel] (.18,-.057) -- (.83,-.036)
           -- (.83,.035) -- (.18,.068) -- cycle;
        \end{scope}
      }
    \else
      \draw[fill=white,line width=.4pt] (0,0) circle (.68);
    \fi
    \draw[fill=pulleySteel,line width=.63pt] (0,0) circle (.28);
    \fill[pulleyInk] (0,0) circle (.118);
  \end{scope}}
\def\PulleyBelt#1#2#3#4#5{%
  \pgfmathsetmacro{\tangent}{acos((.28*#2-#4)/(#3-#1))}%
  \draw[draw=pulleyInk,line width=#5pt,
        preaction={draw=white,line width=1.74*#5pt}]
     (#1,0) ++(\tangent:{.28*#2})
      -- ([shift={(#3,0)}]\tangent:#4)
       arc (\tangent:-\tangent:#4)
      -- ([shift={(#1,0)}]-\tangent:{.28*#2})
       arc (-\tangent:\tangent-360:{.28*#2}) -- cycle;}
\def\PulleyHandle#1#2{%
  \draw[white,line width=6.1pt] (0,0)--(#1,#2);
  \draw[pulleyBrown,line width=4.7pt] (0,0)--(#1,#2);
  \draw[pulleyGold,line width=3.05pt] (0,0)--(#1,#2);
  \draw[draw=pulleyBrown,fill=pulleyGold,line width=.8pt] (0,0) circle (3.65);
  \fill[pulleyBrown] (0,0) circle (1.55);
  \begin{scope}[shift={(#1,#2)}]
    \draw[pulley imp] (0,-3.5) -- (9,-3.5)
      arc (-90:90:2.35 and 3.5) -- (0,3.5) arc (90:270:2.35 and 3.5) -- cycle;
    \draw[white!60!pulleyGold,line width=.85pt] (0,1.75)--(8,1.75);
    \draw[draw=pulleyBrown,fill=pulleyRed!85!black,line width=.7pt]
      (9,0) ellipse (2.35 and 3.5);
  \end{scope}}
\def\PulleyImp{%
  \begin{scope}[shift={(414,0)},scale around={.88:(-26,11.5)}]
    \def\ImpDrop##1##2##3##4{%
      \begin{scope}[shift={(##1,##2)},rotate=##3,scale=##4]
        \draw[draw=flow,fill=cyan!40!white,line width=.62pt]
          (0,4) .. controls (-.6,1.5) and (-2.3,-.5) .. (-2.3,-2)
          .. controls (-2.3,-5.4) and (2.5,-5.3) .. (2.5,-2)
          .. controls (2.5,-.25) and (.6,1.6) .. (0,4);
        \draw[white,line width=.84pt] (-1.2,-1.6) .. controls +(-.2,-.55) and +(-.4,.3) .. (-.72,-2.9);
      \end{scope}}
    \draw[draw=pulleyBrown,fill=pulleyGold!65!pulleyBrown,line width=.8pt]
      (-1,-20)--(-4.8,-35.3)--(-1.6,-35.3)--(2.8,-20)--cycle
      (12,-20)--(16,-35.3)--(19.3,-35.3)--(15.4,-20)--cycle;
    \draw[draw=pulleyBrown,fill=pulleyGold!81!pulleyBrown,line width=.67pt]
      (-1.4,-29.6)--(15.3,-29.6)--(14.9,-27.3)--(-1.05,-27.3)--cycle;
    \draw[draw=pulleyBrown,fill=pulleyGold,line width=.86pt,rounded corners=1.1pt]
      (-7.1,-20.6) rectangle (20.1,-15.5);
    \draw[white!72!pulleyGold,line width=.7pt] (-5.5,-16.8)--(18.8,-16.8);
    \draw[pulleyBrown,line width=2.7pt] (11,-11)
      .. controls (28,-10) and (18,-31) .. (30,-30);
    \draw[pulleyRed,line width=1.3pt] (11,-11)
      .. controls (28,-10) and (18,-31) .. (30,-30);
    \draw[pulley imp] (27,-33.9)--(35,-28.6)--(26.2,-26.8)--(29,-29.9)--cycle;
    \draw[pulley imp,fill=pulleyRed!72!pulleyBrown]
      (-6,-8.6) .. controls (-10,-9) and (-22,-8) .. (-22,-14)
      .. controls (-22,-17.4) and (-24,-19.1) .. (-26.8,-21.6)
      -- (-22.7,-25.3) .. controls (-18.9,-23.2) and (-16.6,-20) .. (-16.1,-16.6)
      .. controls (-10.3,-17.8) and (-6.8,-16.6) .. (-2.4,-14.3) -- cycle;
    \begin{scope}[shift={(-24,-23.3)},rotate=-39,scale=.87]
      \path[draw=pulleyBrown,fill=pulleyBrown,line width=.8pt]
        (-3.2,1.4) .. controls (-6.5,1.4) and (-8.4,.5) .. (-9.4,-3.1)
        -- (-6.6,-3.1)--(-4.3,-1.1)--(-5,-3.1)--(3.1,-3.1)--(3.1,1.4)--cycle;
    \end{scope}
    \draw[pulley imp] (-8,7) .. controls (-8,0) and (-11,-3) .. (-9,-11)
      .. controls (-6.5,-20) and (12,-21) .. (15,-11) .. controls (18,1) and (8.4,6) .. (6,9) -- cycle;
    \fill[pulleyGold!49!white] (-5,1) .. controls (-10,-4) and (-9,-15) .. (.2,-15)
      .. controls (11,-15) and (4,1) .. (-5,1);
    \draw[pulley imp] (4.8,-10.8)
      .. controls (.4,-10.7) and (-7,-9.6) .. (-12,-11)
      .. controls (-16.9,-12.3) and (-15.2,-17) .. (-14.3,-20.7)
      -- (-13.3,-28.3)--(-7.8,-28.3)
      .. controls (-7.1,-25) and (-7.6,-21.7) .. (-8.6,-17.9)
      .. controls (-3.8,-18.4) and (3.8,-18.4) .. (7,-16.8)
      .. controls (9,-15.8) and (9,-14.6) .. (9.5,-13.3);
    \begin{scope}[shift={(-10.4,-28.7)},rotate=-9]
      \path[draw=pulleyBrown,fill=pulleyBrown,line width=.8pt]
        (-3.2,1.5) .. controls (-6.6,1.4) and (-8.6,.3) .. (-9.6,-3.3)
        -- (-6.8,-3.3)--(-4.6,-1.2)--(-5.2,-3.3)--(3.4,-3.3)--(3.1,1.5)--cycle;
    \end{scope}
    \draw[pulley imp,yscale=.875] (9,2) .. controls (14,0) and (15,-6) .. (15,-11.5)
      .. controls (14.3,-14) and (13.6,-17.3) .. (15.7,-17.2) .. controls (15.5,-19.1) and (18,-19) .. (18.4,-17.5)
      .. controls (21.8,-17.6) and (20.7,-13.7) .. (20.2,-11) .. controls (20,-4.3) and (19.5,6.3) .. (9.6,6.65);
    \draw[draw=pulleyBrown,line width=.66pt,yscale=.875] (15.7,-17.2)--(16,-15.2) (18.4,-17.5)--(18.6,-15.5);
    \draw[pulley imp] (-6,2) .. controls (-14,-5) and (-19,-3.5) .. (-23.35,9.2)
      -- (-28.1,8) .. controls (-23,-10) and (-15,-11.8) .. (-6,-4.8);
    \draw[pulley imp] (-28.8,7.2) .. controls (-31.4,9.4) and (-30.6,14.6) .. (-29,15.4)
      .. controls (-27.7,16.3) and (-26.5,15.6) .. (-26.4,15)
      .. controls (-24.9,15.9) and (-23.7,14.6) .. (-23.7,13.6)
      .. controls (-21.4,13.8) and (-21.6,11.3) .. (-23.1,9.6)
      .. controls (-22.7,6.6) and (-26.2,5.7) .. (-28.8,7.2);
    \draw[draw=pulleyBrown,line width=.7pt]
      (-26.4,15) .. controls +(-.45,-.3) and +(.2,1.1) .. (-27.1,12.9) (-23.7,13.6) -- (-24.3,12.1);
    \begin{scope}[shift={(-1.7,17.8)},rotate=-11,scale=1.075]
      \foreach \s in {-1,1}{ \begin{scope}[xscale=\s]
          \draw[pulley imp,fill=pulleyGold!48!white] (6,11) .. controls (10,15) and (14,16) .. (14.4,23)
            .. controls (18,19) and (18,10) .. (13,6) -- cycle;
          \draw[pulley imp] (12,2) .. controls (16,2) and (19,3) .. (21,5)
            .. controls (21,-1) and (19,-4) .. (13,-5) -- cycle;
          \fill[pulleyBrown!80!pulleyRed] (14,-3) .. controls (17,-3) and (19,0) .. (19,1) -- (14,0) -- cycle;
        \end{scope} }
      \draw[pulley imp,line width=1pt] (-15.6,-1) .. controls (-16.6,8) and (-10,14) .. (-4,14)
        .. controls (-5,15) and (-5,16) .. (-4,17.7) .. controls (-2,15) and (2,16.7) .. (4,14)
        .. controls (13,13) and (17,6) .. (15.8,-2) .. controls (15,-10) and (8,-14) .. (-1,-14)
        .. controls (-10,-14) and (-15,-9) .. (-15.6,-1);
      \foreach \s in {-1,1}{ \begin{scope}[xscale=\s]
          \draw[pulleyBrown,line width=1.3pt] (2,7.7) .. controls (3.7,5.3) and (6.6,5.1) .. (9,5.4);
          \draw[draw=pulleyBrown,fill=white,line width=.76pt]
            (1.8,2.4) .. controls (1.3,-3.6) and (9,-4.1) .. (9.4,1.5) -- cycle;
          \fill[pulleyBrown] (4.15,1.8) .. controls (3.9,-2) and (7.7,-2) .. (7.3,1.7) -- cycle;
          \draw[pulleyBrown,line width=1.14pt] (1.55,2.5)--(9.8,1.6);
          \draw[pulleyBrown!88!pulleyRed,line width=.68pt] (4,-3.3)
            .. controls (5.4,-4.2) and (8,-3.8) .. (9,-2.8);
        \end{scope} }
      \draw[fill=pulleyBrown,draw=pulleyBrown,line width=.8pt] (-6.9,-7.4)
        .. controls (-6.1,-4.2) and (-1,-4.4) .. (3.5,-5.6) .. controls (6.3,-6.5) and (7,-9.1) .. (5.9,-10)
        .. controls (4.6,-11.8) and (-8.1,-11.7) .. (-6.9,-7.4);
      \fill[white] (-5.6,-6.9)--(-2.8,-5.8)--(-3.4,-8.55)--cycle;
      \draw[fill=red!46!white,draw=pulleyBrown,line width=.82pt] (-1.7,-9.8)
        .. controls (.4,-7.2) and (4.4,-7.9) .. (4.9,-9.8) .. controls (5.3,-12.3) and (7.9,-12.8) .. (7.1,-15.8)
        .. controls (6,-19.7) and (-.5,-18) .. (-.3,-13.8) .. controls (-.3,-11.6) and (-1.2,-10.2) .. (-1.7,-9.8);
      \draw[pulleyBrown!74!pulleyRed,line width=.67pt] (1.8,-10.1)
        .. controls (2.4,-11.4) and (2.1,-12.8) .. (3.3,-14);
      \ImpDrop{11.7}{6.2}{10}{.93}
      \ImpDrop{-12}{-.5}{-8}{.75}
    \end{scope}
    \ImpDrop{26}{33}{49}{1}
    \ImpDrop{29}{25}{77}{.66}
    \ImpDrop{-25}{31}{-51}{.8}
    \ImpDrop{-25.2}{-9.6}{-7}{.65}
  \end{scope}}

\begin{lrbox}{\MDpair}
\begin{tikzpicture}[x=1pt,y=1pt,line cap=round,line join=round,
    font=\small,inner sep=1.5pt,
    md path/.style={-{Stealth[length=4.7pt,width=3.9pt]},line width=1pt}]
  \path[use as bounding box] (0,-18) rectangle (450,126);
  \draw[pulleySteel!65,line width=.5pt] (225,6)--(225,113);

  \definecolor{mdsteel}{RGB}{45,73,82}
  \definecolor{mdcool}{RGB}{17,103,143}
  \definecolor{mdwarm}{RGB}{182,63,28}
  \definecolor{mdmetal}{RGB}{165,187,190}
  \definecolor{mdbrass}{RGB}{236,170,56}
  \draw[mdsteel,fill=mdmetal,rounded corners=3pt,line width=.78pt]
    (2,0) rectangle (210,65.52);
  \fill[mdcool!5,rounded corners=1pt] (5.2,3.12) rectangle (107,62.4);
  \fill[mdwarm!5,rounded corners=1pt] (105,3.12) rectangle (206.8,62.4);
  \draw[mdsteel!77,line width=.55pt,rounded corners=1pt]
    (5.2,3.12) rectangle (206.8,62.4);
  \draw[white!76!mdmetal,line width=.6pt] (8,64.4)--(99,64.4) (162,64.4)--(204,64.4);
  \foreach \xx in {5.6,206.4}{
     \foreach \yy in {3.6,61.92}{
       \draw[mdsteel,line width=.42pt,fill=mdmetal!30] (\xx,\yy) circle (1.38);
       \draw[mdsteel,line width=.44pt] (\xx-.7,\yy-.7)--(\xx+.7,\yy+.7);
     }}
  \node[text=mdcool] at (38,74.4) {cooler};
  \node[text=mdwarm] at (181,74.4) {warmer};
  \begin{scope}[shift={(106,0)},scale=.78,shift={(-225,0)}]
    \draw[mdsteel,fill=mdmetal,line width=.8pt]
      (221,4)--(221,26)--(229,26)--(229,4)--cycle
      (221,58)--(221,82)--(229,82)--(229,58)--cycle;
    \draw[mdsteel,fill=mdmetal!55] (218,23) rectangle (232,26);
    \draw[mdsteel,fill=mdmetal!55] (218,58) rectangle (232,61);
    \draw[mdsteel,fill=mdbrass,line width=.78pt]
      (222.8,57.7) rectangle (227.2,91.4);
    \draw[white!72!mdbrass,line width=.8pt] (224.1,59.5)--(224.1,89.9);
    \draw[mdsteel,fill=mdmetal!62,line width=.85pt,rounded corners=.8pt]
      (217,81.8) rectangle (233,87);
    \draw[mdsteel,line width=3.9pt] (225,90)--(225,119);
    \draw[mdbrass,line width=2.45pt] (225,90)--(225,119);
    \draw[mdsteel,fill=mdbrass!90!white,rounded corners=2pt,line width=.83pt]
      (213,116.7) rectangle (237,121.3);
    \draw[white!67!mdbrass,line width=.67pt] (215,120)--(231,120);
    \draw[mdsteel!83,thin,{Stealth[length=3.8pt]}-{Stealth[length=3.8pt]}]
      (214,93.2)--(214,111);
    \def\MDatom#1#2#3#4#5{%
      \begin{scope}[shift={(#1,#2)},rotate=#3]
        \draw[#5!50,line width=.69pt] (-#4,0)--(-4,0);
        \draw[#5!39,line width=.53pt] (-#4*.69,1.8)--(-4,1.8);
        \draw[#5!90!black,fill=#5!64,line width=.58pt] (0,0) circle (3.12);
        \fill[white] (-.9,1.03) circle (.92);
      \end{scope}}
    \foreach \xx/\yy/\aa/\ll in
      {111/17/38/11,119/66/-31/12,130/40/125/11,148/15/209/9,
       161/67/18/11,184/23/-17/12,205/68/154/11}{
       \MDatom{\xx}{\yy}{\aa}{\ll}{mdcool}}
    \foreach \xx/\yy/\aa/\ll in
      {247/14/-154/17,258/69/17/16,293/16/-23/18,300/61/144/17,
       316/33/31/15,338/64/30/17,342/15/-41/15}{
       \MDatom{\xx}{\yy}{\aa}{\ll}{mdwarm}}
    \draw[mdwarm,md path] (178,50)--(277,50);
    \draw[mdwarm!83!black,fill=mdwarm,line width=.8pt] (178,50) circle (4.25);
    \fill[white] (176.8,51.5) circle (1.2);
    \node[anchor=east,text=mdwarm] at (170,49.6) {fast};
    \draw[mdcool,md path] (243,34)--(205,34);
    \draw[mdcool!80!black,fill=mdcool,line width=.8pt] (243,34) circle (4.25);
    \fill[white] (241.8,35.5) circle (1.2);
    \node[anchor=west,text=mdcool] at (251,34) {slow};
    \definecolor{impRed}{RGB}{221,74,46}
    \definecolor{impGold}{RGB}{246,175,71}
    \definecolor{impBrown}{RGB}{91,40,31}
    \colorlet{impBody}{impRed}
    \colorlet{impLine}{impBrown}
    \tikzset{imp/.style={draw=impLine,fill=impBody,line width=.82pt},
      imp pose/.style={x=1pt,y=1pt,line cap=round,line join=round}}
    \def\ImpHead{%
      \foreach \sign in {-1,1}{
        \begin{scope}[xscale=\sign]
          \draw[imp,fill=impGold!48!white] (6,11)
            .. controls (10,15) and (14,16) .. (14.4,23)
            .. controls (18,19) and (18,10) .. (13,6) -- cycle;
          \draw[imp] (12,2) .. controls (16,2) and (19,3) .. (21,5)
            .. controls (21,-1) and (19,-4) .. (13,-5) -- cycle;
          \fill[impLine!70!impBody] (14,-3)
            .. controls (17,-3) and (19,0) .. (19,1) -- (14,0) -- cycle;
        \end{scope}
      }
      \draw[imp,line width=.96pt]
        (-15.6,-1) .. controls (-16.6,8) and (-10,14) .. (-4,14)
        .. controls (-5,15) and (-5,16) .. (-4,17.7)
        .. controls (-2,15) and (2,16.7) .. (4,14)
        .. controls (13,13) and (17,6) .. (15.8,-2)
        .. controls (15,-10) and (8,-14) .. (-1,-14)
        .. controls (-10,-14) and (-15,-9) .. (-15.6,-1);}
    \begin{scope}[shift={(260,112)},imp pose]
      \draw[impLine,line width=2.45pt] (9,-9)
        .. controls (20,-21) and (36,-13) .. (32.7,-1.2);
      \draw[impRed,line width=1.08pt] (9,-9)
        .. controls (20,-21) and (36,-13) .. (32.7,-1.2);
      \draw[imp] (28,-3.3)--(30.3,8.6)--(38.3,-.9)--(32.9,.2)--cycle;
      \draw[imp,fill=impRed!82!impBrown] (-7,-11)
        .. controls (-14,-14) and (-13,-21) .. (-14,-25)
        -- (-7,-25) .. controls (-6.5,-21) and (-4,-17) .. (1,-14) --cycle;
      \draw[imp] (3,-13)
        .. controls (3,-18) and (7,-21) .. (9,-25)
        --(16.5,-25) .. controls (13,-20) and (14,-15) .. (11,-10) --cycle;
      \foreach \x in {-10.5,13}{
        \begin{scope}[shift={(\x,-24)}]
          \draw[imp,fill=impLine] (-3.5,1.4)
            .. controls (-6.3,1) and (-10,-.55) .. (-10,-4)
            --(-7,-4)--(-4.8,-2.1)--(-5.55,-4)--(4,-4)--(3.3,1.4)--cycle;
        \end{scope}
      }
      \draw[imp,fill=impRed!84!impBrown] (-5,6)
        ..controls(-11,1) and (-16,-5)..(-24.4,5.9)--(-29.2,2.4)
        ..controls(-22,-11) and (-10,-9)..(-4,-1);
      \draw[imp] (-6.7,10)..controls(-11.5,4) and (-14,-4)..(-10,-10)
        ..controls(-4,-18) and (11,-17)..(13,-9)
        ..controls(15,-2) and (11,7)..(6.2,11)--cycle;
      \fill[impGold!54!white] (-3,4)..controls(-11.3,2) and (-12.5,-11.8)..(-2.6,-13)
        ..controls(6.4,-14.3) and (7.2,2.8)..(-3,4);
      \def\MDGrip{%
        \draw[imp] (2.55,-3.4)
          .. controls (.8,-5.4) and (-2.1,-4.6) .. (-2.15,-3.1)
          .. controls (-5,-3.2) and (-5.2,-.3) .. (-4.1,.1)
          .. controls (-5.5,3) and (-2,4) .. (-1.1,3.2)
          .. controls (.6,5.7) and (4.2,4.65) .. (3.75,1.8)
          .. controls (5.2,-.4) and (4,-2.7) .. (2.55,-3.4);
        \draw[impLine,line width=.56pt] (-2.15,-3.1)--(-2.1,-1.15)
          (-4.1,.1)--(-3.9,1.3) (-1.1,3.2)--(-.85,1.65)
          (3.75,1.8)..controls (.85,2) and (.2,.75)..(.5,-.5);}
      \begin{scope}[shift={(-27,7)},rotate=5]\MDGrip\end{scope}
      \draw[imp] (7,6.6)..controls(18,6.7) and (24,-6.7)..(12.1,-9.6)
        --(11.2,-4.8)..controls(16.3,-2.9) and (12,1.8)..(7,1.5);
      \begin{scope}[shift={(10,-6.7)},rotate=-53,scale=.86]\MDGrip\end{scope}
      \draw[impLine,fill=mdsteel,rounded corners=.7pt,line width=.75pt]
        (-3.5,2.6)--(-10,5.8)--(-10.2,-1.9)--(-3.8,.5)
        --(2.7,-2.1)--(2.4,5.5)--cycle;
      \draw[impLine,fill=mdbrass,line width=.52pt] (-3.7,1.9) circle (1.65);
      \begin{scope}[shift={(-4,20.4)},rotate=12,scale=1.05]
        \ImpHead
        \draw[imp,fill=white] (4.2,1.5) ellipse (4.45 and 5.3);
        \fill[impLine] (2.4,.15) ellipse (2.25 and 3.15);
        \fill[white] (1.54,1.3) circle (.88);
        \draw[impLine,line width=1.22pt] (.6,7)
          ..controls(3.5,10.82) and (8.5,10.2)..(10.1,7.25);
        \draw[impLine,line width=1.07pt] (-12,8.2)
          ..controls(-9.7,10.02) and (-6.6,10.1)..(-4.8,9.08);
        \fill[red!42!white] (10.1,-2.6) ellipse (2.66 and 1.47);
        \draw[imp,fill=impLine] (-7.6,-5.4)
          ..controls(-2,-6.8) and (3,-5.7)..(7.27,-3.96)
          ..controls(3.4,-11.6) and (-3.1,-12.1)..(-7.6,-5.4);
        \fill[white] (1.9,-5.91)--(5.22,-5.14)--(3.28,-7.6)--cycle;
        \fill[red!48!white] (-3.68,-8.57)..controls(-1.9,-7.81) and (.98,-7.64)..(2,-8.36)
          ..controls(.3,-9.87) and (-1.83,-9.76)..(-3.68,-8.57);
        \draw[impLine,line width=2.65pt] (-7,1.99) circle (6.29);
        \draw[mdbrass,fill=mdcool!7,line width=1.16pt] (-7,1.99) circle (6.29);
        \fill[impLine] (-9.2,.3) ellipse (2.68 and 3.45);
        \fill[white] (-10,1.7) circle (.98);
        \draw[white,line width=1.5pt] (-7.4,6.3)..controls(-5.5,6.36) and (-4.9,5.4)..(-4.15,4);
        \draw[impBrown,line width=.9pt] (-13,.2)
          ..controls(-21,-7) and (-14.3,-19.7)..(-6.9,-13.05);
        \draw[mdbrass,line width=.67pt,densely dotted] (-13,.2)
          ..controls(-21,-7) and (-14.3,-19.7)..(-6.9,-13.05);
      \end{scope}
    \end{scope}
  \end{scope}

  \begin{scope}[pulley drawing,shift={(5,61)}]
    \fill[mdcool!5,rounded corners=3pt] (230,-25) rectangle (336,41);
    \draw[mdcool!61,dash pattern=on 2pt off 2.5pt,line width=.7pt]
      (336,42.8)--(336,-30.5);
    \node[text=mdcool] at (283,32) {visible pulleys, $k\le K$};
    \node[text=loss] at (400,50.5) {$\ell=0,\quad k=\infty$};
    \PulleyWheel{253}{18.2}{4}
    \PulleyWheel{295}{12.4}{28}
    \PulleyWheel{324}{8.4}{55}
    \PulleyWheel{345}{5.4}{33}
    \PulleyWheel{357.2}{3.1}{6}
    \PulleyBelt{253}{18.2}{295}{12.4}{.97}
    \PulleyBelt{295}{12.4}{324}{8.4}{.82}
    \PulleyBelt{324}{8.4}{345}{5.4}{.72}
    \PulleyBelt{345}{5.4}{357.2}{3.1}{.62}
    \foreach \x/\r/\start in {253/21.4/148,295/16/122,324/12/121}{
      \begin{scope}[shift={(\x,0)}]
        \draw[pulley turn mark] (\start:\r) arc (\start:48:\r);
      \end{scope}}
    \foreach \x in {362.3,364.4,366.5} \fill[pulleyInk] (\x,0) circle (.58);
    \begin{scope}[shift={(3,0)}]
      \PulleyWheel{376}{10.5}{26}
      \begin{scope}[shift={(376,0)}]
        \PulleyHandle{6.4}{11.5}
        \draw[pulley turn] (161:16) arc (161:82:16);
      \end{scope}
      \PulleyImp
    \end{scope}
    \draw[pulley current] (379,-49)--(249,-49)
      node[midway,above=1.7pt] {inverse energy cascade};
  \end{scope}
  \node[font=\small\scshape] at (106,-12.5) {Maxwell's demon};
  \node[font=\small\scshape] at (344,-12.5) {The devil at infinity};
\end{tikzpicture}%
\end{lrbox}

\setlength{\parindent}{1em}
\subsection{Devil use disclosure}\label{sec:devil-use-disclosure}
\leavevmode
\fontfamily{bch}\fontsize{10}{13}\selectfont
In what follows, a little devil appears strictly for historical reasons. He bears some resemblance to Maxwell's demon.
In a letter to Peter Guthrie Tait dated December 11, 1867, Maxwell~\cite{Max67}
equipped a ``finite being'' with ``a slide without mass.''
His demon lets a fast molecule pass from the cooler gas to the warmer
one and a slow molecule of the same mass return. Our devil is equipped with a handle attached to the ``infinite''~pulley.

\par\medskip\noindent
\begin{minipage}{\linewidth}
  \centering
  \resizebox{.9\linewidth}{!}{\usebox{\MDpair}}\par
  \medskip
  \begin{minipage}{.95\linewidth}
    \itshape
    We have made the devil visible for the reader's convenience. Maxwell's
    demon was assumed to do no work. Our devil's repeated requests for the same arrangement have
   been unsuccessful.
    Maxwell's demon has occupied generations of physicists trying to
    explain why he cannot exist. Our devil has the advantage
    of being a weak solution.
  \end{minipage}
\end{minipage}\par

\par\medskip\noindent
\textsc{Maxwell's demon and the second law of thermodynamics.}\enspace
The fast molecule carries more energy than the slow one brings
back. Energy is conserved, yet it flows from cold to hot without
apparent work. The entropy of the gas decreases. The second law
of thermodynamics appears to break down~\cite{PHS15}.

\par\medskip\noindent
\textsc{The devil at infinity and the energy balance.}\enspace
Our devil sits at zero length scale $\ell=0$, invisible
to an observer of arbitrarily fine but finite resolution. The belts
transmit the energy supplied by the devil to the visible pulleys,
producing an \emph{inverse energy cascade from infinite wavenumber}
$k=\infty$. The observer detects the energy input but cannot resolve
the scale at which it enters. No handle can be found at positive scale.

Reversing time produces a \emph{forward energy cascade}. Energy
escapes to infinite wavenumber, modeling viscous dissipation at
arbitrarily small scales in the limit of vanishing viscosity.
Thus, while both cascades are compatible with Euler's equations,
only the latter is compatible with the local energy inequality in
this example.

\par\medskip\noindent
\textsc{What escapes detection?}\enspace
Maxwell's demon sees what the observer cannot see. Our devil works
where the observer cannot see him. In a fluid, an oscillation $w$ with zero mean can contribute to the momentum flux,
\[
   \langle w\rangle=0,\qquad  \langle w\otimes w\rangle=R\ne 0.
\]
Maxwell's demon selects existing fluctuations. In convex integration
we construct them to carry a prescribed stress~$R$.

\par\medskip\noindent
\textsc{The arrow of time.}\enspace
Maxwell's demon challenges the thermodynamic arrow of time. In
Onsager's problem we face the complementary question. How can an
arrow of time emerge from \mbox{reversible equations?}

Our weak solution of the Euler equations dissipates energy without
viscosity. Across the inlet $\Sigma$ the mass and momentum fluxes match
while the mechanical energy flux drops. Reverse time,
and our devil goes to work, producing another solution.
Only the first one satisfies the local energy inequality, which here plays
the role of the second law~\cite{Ey24}.

\medskip\noindent
Incidentally, our devil has a rather precise address. In physical
space we can locate him on $\Sigma$. It is only in scale that he
lives at infinity.
\par
\endgroup

\subsection{The critical exponent}
Onsager \cite{Ons49} predicted that a velocity field with H\"older
exponent greater than $1/3$ conserves energy and that rougher ideal flows
can dissipate energy.

\begingroup
\definecolor{pulleyInk}{RGB}{26,53,64}
\definecolor{pulleySteel}{RGB}{157,188,193}
\definecolor{pulleyRed}{RGB}{221,74,46}
\definecolor{pulleyGold}{RGB}{246,175,71}
\definecolor{pulleyBrown}{RGB}{91,40,31}
\tikzset{
  pulley drawing/.style={x=1pt,y=1pt,line cap=round,line join=round,
     draw=pulleyInk,font=\small,inner sep=1.5pt},
  pulley current/.style={flow,line width=1.15pt,-{Stealth[length=7pt,width=5pt]}},
  pulley turn/.style={loss,line width=1.1pt,-{Stealth[length=5.6pt,width=4.3pt]}},
  pulley turn mark/.style={loss,line width=.75pt,-{Stealth[length=3.5pt,width=3pt]}},
  pulley imp/.style={draw=pulleyBrown,fill=pulleyRed,line width=.86pt}
}
\def\PulleyWheel#1#2#3{%
  \begin{scope}[shift={(#1,0)},scale=#2]
    \draw[fill=pulleySteel,line width=.75pt] (0,0) circle (1);
    \ifdim#2pt>6pt
      \draw[white,line width=.45pt] (42:.945) arc (42:176:.945);
      \draw[fill=white,draw=flow!88!black,line width=.5pt] (0,0) circle (.82);
      \foreach \a in {0,60,...,300}{
        \begin{scope}[rotate=\a+#3]
          \path[fill=flow!78!black] (.18,-.098) -- (.83,-.057)
           -- (.83,.057) -- (.18,.098) -- cycle;
          \path[fill=pulleySteel] (.18,-.057) -- (.83,-.036)
           -- (.83,.035) -- (.18,.068) -- cycle;
        \end{scope}
      }
    \else
      \draw[fill=white,line width=.4pt] (0,0) circle (.68);
    \fi
    \draw[fill=pulleySteel,line width=.63pt] (0,0) circle (.28);
    \fill[pulleyInk] (0,0) circle (.118);
  \end{scope}}
\def\PulleyBelt#1#2#3#4#5{%
  \pgfmathsetmacro{\tangent}{acos((.28*#2-#4)/(#3-#1))}%
  \draw[draw=pulleyInk,line width=#5pt,
        preaction={draw=white,line width=1.74*#5pt}]
     (#1,0) ++(\tangent:{.28*#2})
      -- ([shift={(#3,0)}]\tangent:#4)
       arc (\tangent:-\tangent:#4)
      -- ([shift={(#1,0)}]-\tangent:{.28*#2})
       arc (-\tangent:\tangent-360:{.28*#2}) -- cycle;}
\def\PulleyChain{%
  \PulleyWheel{50}{29}{4}
  \PulleyWheel{132}{21}{28}
  \PulleyWheel{196}{15}{55}
  \PulleyWheel{245}{10.8}{33}
  \PulleyWheel{282}{7.6}{3}
  \PulleyWheel{309}{5.4}{24}
  \PulleyWheel{329}{3.8}{0}
  \PulleyWheel{343}{2.65}{0}
  \PulleyBelt{50}{29}{132}{21}{1.18}
  \PulleyBelt{132}{21}{196}{15}{1.07}
  \PulleyBelt{196}{15}{245}{10.8}{.96}
  \PulleyBelt{245}{10.8}{282}{7.6}{.88}
  \PulleyBelt{282}{7.6}{309}{5.4}{.77}
  \PulleyBelt{309}{5.4}{329}{3.8}{.70}
  \PulleyBelt{329}{3.8}{343}{2.65}{.62}
}
\def\PulleyHandle#1#2{%
  \draw[white,line width=6.1pt] (0,0)--(#1,#2);
  \draw[pulleyBrown,line width=4.7pt] (0,0)--(#1,#2);
  \draw[pulleyGold,line width=3.05pt] (0,0)--(#1,#2);
  \draw[draw=pulleyBrown,fill=pulleyGold,line width=.8pt] (0,0) circle (3.65);
  \fill[pulleyBrown] (0,0) circle (1.55);
  \begin{scope}[shift={(#1,#2)}]
    \draw[pulley imp] (0,-3.5) -- (9,-3.5)
      arc (-90:90:2.35 and 3.5) -- (0,3.5) arc (90:270:2.35 and 3.5) -- cycle;
    \draw[white!60!pulleyGold,line width=.85pt] (0,1.75)--(8,1.75);
    \draw[draw=pulleyBrown,fill=pulleyRed!85!black,line width=.7pt]
      (9,0) ellipse (2.35 and 3.5);
  \end{scope}}
\def\PulleyHeat#1#2#3{%
  \begin{scope}[shift={(#1,#2)},scale=#3]
    \foreach \s in {-1,1}{
      \draw[pulley turn mark] (\s*3,0) .. controls +(3,5) and +(-3,-5) .. ++(0,14);
    }
  \end{scope}}
\def\PulleyDrive{%
  \PulleyChain
  \begin{scope}[shift={(50,0)},xscale=-1]
    \PulleyHandle{30}{20}
    \draw[pulley turn] (-76:36) arc (-76:16:36);
  \end{scope}}
\def\PulleyDevil#1{%
    \definecolor{impRed}{RGB}{221,74,46}
    \definecolor{impGold}{RGB}{246,175,71}
    \definecolor{impBrown}{RGB}{91,40,31}
    \colorlet{impBody}{impRed}
    \colorlet{impLine}{impBrown}
    \tikzset{imp/.style={draw=impLine,fill=impBody,line width=.82pt},
      imp pose/.style={x=1pt,y=1pt,line cap=round,line join=round}}
    \def\ImpHead{%
      \foreach \sign in {-1,1}{
        \begin{scope}[xscale=\sign]
          \draw[imp,fill=impGold!48!white] (6,11)
            .. controls (10,15) and (14,16) .. (14.4,23)
            .. controls (18,19) and (18,10) .. (13,6) -- cycle;
          \draw[imp] (12,2) .. controls (16,2) and (19,3) .. (21,5)
            .. controls (21,-1) and (19,-4) .. (13,-5) -- cycle;
          \fill[impLine!70!impBody] (14,-3)
            .. controls (17,-3) and (19,0) .. (19,1) -- (14,0) -- cycle;
        \end{scope}
      }
      \draw[imp,line width=.96pt]
        (-15.6,-1) .. controls (-16.6,8) and (-10,14) .. (-4,14)
        .. controls (-5,15) and (-5,16) .. (-4,17.7)
        .. controls (-2,15) and (2,16.7) .. (4,14)
        .. controls (13,13) and (17,6) .. (15.8,-2)
        .. controls (15,-10) and (8,-14) .. (-1,-14)
        .. controls (-10,-14) and (-15,-9) .. (-15.6,-1);}
    \begin{scope}[shift={(415,-.5)},imp pose,scale=.84]
      \draw[impLine,line width=2.45pt] (9,-9)
        .. controls (20,-21) and (36,-13) .. (32.7,-1.2);
      \draw[impRed,line width=1.08pt] (9,-9)
        .. controls (20,-21) and (36,-13) .. (32.7,-1.2);
      \draw[imp] (28,-3.3)--(30.3,8.6)--(38.3,-.9)--(32.9,.2)--cycle;
      \draw[imp,fill=impRed!82!impBrown] (-7,-11)
        .. controls (-14,-14) and (-13,-21) .. (-14,-25)
        -- (-7,-25) .. controls (-6.5,-21) and (-4,-17) .. (1,-14) --cycle;
      \draw[imp] (3,-13)
        .. controls (3,-18) and (7,-21) .. (9,-25)
        --(16.5,-25) .. controls (13,-20) and (14,-15) .. (11,-10) --cycle;
      \foreach \x in {-10.5,13}{
        \begin{scope}[shift={(\x,-24)}]
          \draw[imp,fill=impLine] (-3.5,1.4)
            .. controls (-6.3,1) and (-10,-.55) .. (-10,-4)
            --(-7,-4)--(-4.8,-2.1)--(-5.55,-4)--(4,-4)--(3.3,1.4)--cycle;
        \end{scope}
      }
      \draw[imp,fill=impRed!82!impBrown] (-4,8)
        .. controls (-12,4.6) and (-19,2.5) .. (-25,11.6)
        -- (-31,6.5) .. controls (-23,-5) and (-9,-5) .. (-4,2);
      \draw[imp] (-7,11) .. controls (-10,6) and (-14,-4) .. (-10.5,-10)
        .. controls (-7,-18.5) and (9,-19) .. (13.2,-11)
        .. controls (17.6,-3.6) and (10,7.5) .. (5.1,11) --cycle;
      \fill[impGold!46!white] (-3,4)
        .. controls (-10,3.5) and (-13,-10.6) .. (-4.1,-13)
        .. controls (6,-15) and (7.7,.5) .. (-3,4);
      #1
      \def\ToastGrip{%
        \draw[imp] (2.55,-3.4)
          .. controls (.8,-5.4) and (-2.1,-4.6) .. (-2.15,-3.1)
          .. controls (-5,-3.2) and (-5.2,-.3) .. (-4.1,.1)
          .. controls (-5.5,3) and (-2,4) .. (-1.1,3.2)
          .. controls (.6,5.7) and (4.2,4.65) .. (3.75,1.8)
          .. controls (5.2,-.4) and (4,-2.7) .. (2.55,-3.4);
        \draw[impLine,line width=.56pt] (-2.15,-3.1)--(-2.1,-1.15)
          (-4.1,.1)--(-3.9,1.3) (-1.1,3.2)--(-.85,1.65)
          (3.75,1.8)..controls (.85,2) and (.2,.75)..(.5,-.5);}
      \begin{scope}[shift={(-28,9.71)},rotate=-17.8]\ToastGrip\end{scope}
      \draw[imp] (7,5)
        .. controls (3,-1) and (-6,-1.8) .. (-13,7.5)
        --(-17,2.9) .. controls (-7,-8.8) and (6,-8) .. (11,.4);
      \begin{scope}[shift={(-16.6,6.05)},rotate=-17.8]\ToastGrip\end{scope}
      \begin{scope}[shift={(-2,22)},rotate=5,scale=1.08]
        \ImpHead
        \draw[impLine,line width=1.14pt] (-11,8.1)
          .. controls (-10,10.5) and (-7,11.5) .. (-4.7,10.7)
          (1.6,10.2) .. controls (4.2,11.1) and (7.4,10.2) .. (8.4,8.25);
        \foreach \x in {-7.3,3.5}{
          \begin{scope}[shift={(\x,2.45)}]
            \draw[imp,fill=white] (0,0) ellipse (4.65 and 5.05);
            \fill[impLine] (-1.43,.08) ellipse (2.74 and 3.52);
            \fill[white] (-2.55,1.57) circle (1.04) (-.45,-1.2) circle (.56);
          \end{scope}
        }
        \fill[red!41!white] (10.5,-2.35) ellipse (2.65 and 1.4);
        \draw[imp,fill=impLine] (-10,-3.5)
          .. controls (-4.4,-5.2) and (1.5,-5.4) .. (7,-3.12)
          .. controls (3.8,-12.6) and (-5.5,-14.5) .. (-10,-3.5);
        \fill[white] (1.2,-5.1)--(5,-4.45)--(2.9,-7.35)--cycle;
        \draw[imp,fill=red!43!white,line width=.6pt] (-1.5,-8.95)
          .. controls (-5,-11.3) and (-11,-9.5) .. (-11.5,-5.25)
          .. controls (-11.6,-3.1) and (-8.55,-3) .. (-7.6,-4.9)
          .. controls (-6.2,-7) and (-2.5,-6.95) .. (-1.5,-8.95);
        \draw[impLine,line width=.55pt] (-9.5,-5.7)..controls (-9,-7) and (-8,-7.55)..(-6.75,-7.75);
      \end{scope}
    \end{scope}}
\def\PulleyForward{%
  \begin{tikzpicture}[pulley drawing]
    \path[use as bounding box] (0,-43) rectangle (450,52);
    \PulleyDrive
    \node[loss] at (16,33) {work};
    \PulleyHeat{50}{32}{1.15}
    \PulleyHeat{132}{24}{1.04}
    \PulleyHeat{196}{18}{.95}
    \PulleyHeat{245}{13.8}{.89}
    \PulleyHeat{282}{10.6}{.79}
    \PulleyHeat{309}{8.4}{.65}
    \node[loss] at (199,44) {heat from friction};
    \foreach \x in {355,365,375} \fill[pulleyInk] (\x,0) circle (1.25);
    \node[text=pulleyInk,scale=2.2] at (376,-23) {$\infty$};
    \PulleyHeat{329}{6.4}{.68}
    \PulleyDevil{%
      \draw[impLine,line width=1.82pt] (-116,38)--(-6,2.64);
      \draw[impGold!65!impBrown,line width=.72pt] (-116,38)--(-6,2.64);
      \begin{scope}[shift={(-103,33.82)},rotate=-17.82]
        \draw[imp,fill=impGold!10!white] (-8,-7.1)
          .. controls (-3.25,-7.45) and (3.2,-7.45) .. (8,-7.1)
          arc(-90:90:3.5 and 7.1)
          .. controls (2,7.5) and (-3,7.5) .. (-8,7.1)
          arc(90:270:3.5 and 7.1);
        \fill[impGold!78] (-7,-6.6) .. controls (-4,-6.81) and (4,-6.82) .. (8,-6.6)
          .. controls (10,-6.45) and (11,-3.4) .. (10.75,.7)
          .. controls (8,-3) and (7,-.2) .. (5,-2.3)
          .. controls (2,-4) and (-2,-.6) .. (-7,-3)--cycle;
        \draw[imp,fill=impGold!28!white,line width=.58pt] (-8,0) ellipse (3.5 and 7.1);
        \draw[impBrown!77!impGold,line width=1pt] (-3.1,-5.2)--(-.4,-5.5) (4,-4.8)--(5,-4.65);
        \draw[impLine,line width=1.75pt] (-8,0)--(-14,.2);
      \end{scope}}
    \draw[pulley current] (85,-36)--(355,-36)
      node[midway,above=1.1pt] {forward energy cascade};
  \end{tikzpicture}}
\def\PulleyImp{%
  \begin{scope}[shift={(414,0)},scale around={.88:(-26,11.5)}]
    \def\ImpDrop##1##2##3##4{%
      \begin{scope}[shift={(##1,##2)},rotate=##3,scale=##4]
        \draw[draw=flow,fill=cyan!40!white,line width=.62pt]
          (0,4) .. controls (-.6,1.5) and (-2.3,-.5) .. (-2.3,-2)
          .. controls (-2.3,-5.4) and (2.5,-5.3) .. (2.5,-2)
          .. controls (2.5,-.25) and (.6,1.6) .. (0,4);
        \draw[white,line width=.84pt] (-1.2,-1.6) .. controls +(-.2,-.55) and +(-.4,.3) .. (-.72,-2.9);
      \end{scope}}
    \draw[pulleyBrown,line width=2.55pt] (11,-13) .. controls (15.7,-23) and (24,-27) .. (30,-25);
    \draw[pulleyRed,line width=1.25pt] (11,-13) .. controls (15.7,-23) and (24,-27) .. (30,-25);
    \draw[pulley imp] (25.8,-21) .. controls (29,-22.4) and (32,-23.3) .. (35,-23.3)
      .. controls (31.9,-25.3) and (30.2,-27.9) .. (29,-29.1) -- (28.9,-25) -- cycle;
    \draw[pulley imp,fill=pulleyRed!81!pulleyBrown] (-6,-9) .. controls (-10,-11) and (-15,-13) .. (-14,-17)
      .. controls (-13.2,-20.3) and (-9,-21.6) .. (-9,-25.4)
      -- (-3,-25.8) -- (-5.7,-17.5) -- (2,-16) -- cycle;
    \draw[pulley imp] (4,-13) .. controls (2,-19) and (7,-20.5) .. (8.5,-25)
      -- (15,-25) .. controls (14,-22) and (9,-18.4) .. (13,-10) -- cycle;
    \foreach \x in {-9,9}{
      \begin{scope}[shift={(\x,-25)}]
        \path[draw=pulleyBrown,fill=pulleyBrown,line width=.8pt]
          (0,1) .. controls (-2,.8) and (-5,.5) .. (-6,-2.8)
          -- (-3.4,-2.8) -- (-1.2,-1) -- (-1.7,-2.8) -- (6.5,-2.8) -- (6,1) -- cycle;
      \end{scope} }
    \draw[pulley imp] (-8,7) .. controls (-8,0) and (-11,-3) .. (-9,-11)
      .. controls (-6.5,-20) and (12,-21) .. (15,-11) .. controls (18,1) and (8.4,6) .. (6,9) -- cycle;
    \fill[pulleyGold!49!white] (-5,1) .. controls (-10,-4) and (-9,-15) .. (.2,-15)
      .. controls (11,-15) and (4,1) .. (-5,1);
    \draw[pulley imp,yscale=.875] (9,2) .. controls (14,0) and (15,-6) .. (15,-11.5)
      .. controls (14.3,-14) and (13.6,-17.3) .. (15.7,-17.2) .. controls (15.5,-19.1) and (18,-19) .. (18.4,-17.5)
      .. controls (21.8,-17.6) and (20.7,-13.7) .. (20.2,-11) .. controls (20,-4.3) and (19.5,6.3) .. (9.6,6.65);
    \draw[draw=pulleyBrown,line width=.66pt,yscale=.875] (15.7,-17.2)--(16,-15.2) (18.4,-17.5)--(18.6,-15.5);
    \draw[pulley imp] (-6,2) .. controls (-14,-5) and (-19,-3.5) .. (-23.35,9.2)
      -- (-28.1,8) .. controls (-23,-10) and (-15,-11.8) .. (-6,-4.8);
    \draw[pulley imp] (-28.8,7.2) .. controls (-31.4,9.4) and (-30.6,14.6) .. (-29,15.4)
      .. controls (-27.7,16.3) and (-26.5,15.6) .. (-26.4,15)
      .. controls (-24.9,15.9) and (-23.7,14.6) .. (-23.7,13.6)
      .. controls (-21.4,13.8) and (-21.6,11.3) .. (-23.1,9.6)
      .. controls (-22.7,6.6) and (-26.2,5.7) .. (-28.8,7.2);
    \draw[draw=pulleyBrown,line width=.7pt]
      (-26.4,15) .. controls +(-.45,-.3) and +(.2,1.1) .. (-27.1,12.9) (-23.7,13.6) -- (-24.3,12.1);
    \begin{scope}[shift={(-1.7,17.8)},rotate=-11,scale=1.075]
      \foreach \s in {-1,1}{ \begin{scope}[xscale=\s]
          \draw[pulley imp,fill=pulleyGold!48!white] (6,11) .. controls (10,15) and (14,16) .. (14.4,23)
            .. controls (18,19) and (18,10) .. (13,6) -- cycle;
          \draw[pulley imp] (12,2) .. controls (16,2) and (19,3) .. (21,5)
            .. controls (21,-1) and (19,-4) .. (13,-5) -- cycle;
          \fill[pulleyBrown!80!pulleyRed] (14,-3) .. controls (17,-3) and (19,0) .. (19,1) -- (14,0) -- cycle;
        \end{scope} }
      \draw[pulley imp,line width=1pt] (-15.6,-1) .. controls (-16.6,8) and (-10,14) .. (-4,14)
        .. controls (-5,15) and (-5,16) .. (-4,17.7) .. controls (-2,15) and (2,16.7) .. (4,14)
        .. controls (13,13) and (17,6) .. (15.8,-2) .. controls (15,-10) and (8,-14) .. (-1,-14)
        .. controls (-10,-14) and (-15,-9) .. (-15.6,-1);
      \foreach \s in {-1,1}{ \begin{scope}[xscale=\s]
          \draw[pulleyBrown,line width=1.3pt] (2,7.7) .. controls (3.7,5.3) and (6.6,5.1) .. (9,5.4);
          \draw[draw=pulleyBrown,fill=white,line width=.76pt]
            (1.8,2.4) .. controls (1.3,-3.6) and (9,-4.1) .. (9.4,1.5) -- cycle;
          \fill[pulleyBrown] (4.15,1.8) .. controls (3.9,-2) and (7.7,-2) .. (7.3,1.7) -- cycle;
          \draw[pulleyBrown,line width=1.14pt] (1.55,2.5)--(9.8,1.6);
          \draw[pulleyBrown!88!pulleyRed,line width=.68pt] (4,-3.3)
            .. controls (5.4,-4.2) and (8,-3.8) .. (9,-2.8);
        \end{scope} }
      \draw[fill=pulleyBrown,draw=pulleyBrown,line width=.8pt] (-6.9,-7.4)
        .. controls (-6.1,-4.2) and (-1,-4.4) .. (3.5,-5.6) .. controls (6.3,-6.5) and (7,-9.1) .. (5.9,-10)
        .. controls (4.6,-11.8) and (-8.1,-11.7) .. (-6.9,-7.4);
      \fill[white] (-5.6,-6.9)--(-2.8,-5.8)--(-3.4,-8.55)--cycle;
      \draw[fill=red!46!white,draw=pulleyBrown,line width=.82pt] (-1.7,-9.8)
        .. controls (.4,-7.2) and (4.4,-7.9) .. (4.9,-9.8) .. controls (5.3,-12.3) and (7.9,-12.8) .. (7.1,-15.8)
        .. controls (6,-19.7) and (-.5,-18) .. (-.3,-13.8) .. controls (-.3,-11.6) and (-1.2,-10.2) .. (-1.7,-9.8);
      \draw[pulleyBrown!74!pulleyRed,line width=.67pt] (1.8,-10.1)
        .. controls (2.4,-11.4) and (2.1,-12.8) .. (3.3,-14);
      \ImpDrop{11.7}{6.2}{10}{.93}
      \ImpDrop{-12}{-.5}{-8}{.75}
    \end{scope}
    \ImpDrop{26}{33}{49}{1}
    \ImpDrop{29}{25}{77}{.66}
    \ImpDrop{-25}{31}{-51}{.8}
    \ImpDrop{-19}{-17}{0}{.72}
  \end{scope}}
\def\PulleyBackward{%
  \begin{tikzpicture}[pulley drawing]
    \path[use as bounding box] (0,-43) rectangle (450,52);
    \PulleyChain
    \foreach \x/\dx/\dy/\k in {50/24/26/1,132/17/20/.91,196/12/16/.83,
                                245/9/12/.74,282/6/10/.64,309/4/7/.52}{
      \begin{scope}[shift={(\x,0)}]
        \draw[white,line width=3.4pt] (0,0)--(\dx,\dy);
        \draw[loss!80,dash pattern=on 2pt off 1.4pt,line width=1.35pt]
          (0,0)--(\dx,\dy);
        \draw[loss!80,fill=white,line width=.76pt,dash pattern=on 2pt off 1pt]
          (\dx,\dy) ++(0,-3*\k)--++(8*\k,0) arc (-90:90:{2*\k} and {3*\k})
          --++(-8*\k,0) arc (90:270:{2*\k} and {3*\k})--cycle;
      \end{scope}
    }
    \foreach \x/\y/\xx/\yy/\h in {86/28/144/24/10,160/22/204/19/9,
       217/18/250/15/7,263/14/285/13/5,295/12/311/10/4,321/9/346/6/4}
      \draw[pulley turn mark] (\x,\y) .. controls +({.28*(\xx-\x)},\h)
        and +({-.28*(\xx-\x)},\h) .. (\xx,\yy);
\node[loss] at (205,44) {construction step $N$ at fixed $t$};
    \foreach \x in {350,355.5,361} \fill[pulleyInk] (\x,0) circle (1);
    \PulleyWheel{376}{10.5}{26}
    \begin{scope}[shift={(376,0)}]
      \PulleyHandle{6.4}{11.5}
      \draw[pulley turn] (159:16) arc (159:83:16);
    \end{scope}
    \node[text=pulleyInk,scale=2.2] at (376,-23) {$\infty$};
    \PulleyImp
    \node[loss] at (367,28) {work};
    \draw[pulley current] (355,-36)--(85,-36)
      node[midway,above=1.1pt] {inverse energy cascade};
  \end{tikzpicture}}
Imagine an infinite chain of successively smaller pulleys, modelling
eddies in a turbulent fluid flow, one for each length scale.
We compare two ways of driving the chain.
\par\nobreak\medskip
\noindent\begin{minipage}{\linewidth}
\centering
\PulleyForward\par
\medskip
\PulleyBackward\par
\end{minipage}
\par\nobreak\medskip
In the upper drawing we turn the largest pulley. The belts transmit
energy to smaller pulleys and friction at the axles converts mechanical
energy into heat. Now imagine that only the $N$th axle has friction.
We supply a constant power $P>0$ to the largest pulley. In steady
motion every pulley $j<N$ transmits the same power $P$. As $N\to\infty$,
the friction disappears at every fixed axle, yet the total rate of heat
production remains $P$. The devil's barbecue survives the limit.
This illustrates the dissipation anomaly central to Kolmogorov's
theory of turbulence.

In the lower drawing we move the handle instead of the friction.
We start with one pulley. Each time we attach a smaller pulley we
move the handle to it. At step $N$ we turn pulley $N$.
In the limit the handle has moved beyond every fixed pulley. We picture
a little devil at infinity turning it and supplying energy to the chain.
This illustrates an inverse energy cascade.

The moving handle illustrates convex integration
(Section~\ref{sec:convex-integration}). At fixed $t$, finer
oscillations bring the energy of the $N$th approximation closer
to $E(t)$ from below. This increase with $N$ is compatible with
$E'(t)<0$ in physical time.

The power transmitted past a pulley in the upper drawing corresponds
to the energy flux through a length scale in the fluid. We recall
how the estimate of this flux singles out the space in
\eqref{eq:true-besov}.

Let $\phi$ be a nonnegative smooth function supported in the unit ball
of $\R^3$, of integral one. At length $\ell>0$ write
$\phi_\ell(h)=\ell^{-3}\phi(h/\ell)$ and $v_\ell=\phi_\ell*v$ for spatial
convolution. For vector fields $v,w$ let
\[
    R_\ell(v,w)=(v\otimes w)_\ell-v_\ell\otimes w_\ell,
    \qquad \Pi_\ell(v)=-\nabla v_\ell:R_\ell(v,v).
\]
Here $A:B=\sum_{i,j}A_{ij}B_{ij}$ and $(\nabla v)_{ij}=\partial_jv_i$.
The tensor $R_\ell(u,u)$ is the part of the momentum flux lost by replacing
$u$ by its average. Taking the scalar product of the mollified momentum
equation with $u_\ell$, we obtain
\begin{equation}\label{eq:energyell}
 \partial_t\frac{|u_\ell|^2}{2} +\diver\left[\left(\frac{|u_\ell|^2}{2}+p_\ell\right)u_\ell
       +R_\ell(u,u)u_\ell\right]=-\Pi_\ell(u).
\end{equation}
At fixed $\ell>0$, \eqref{eq:euler} yields
$\partial_tu_\ell\in L^1_{t,{\rm loc}}C^1_x$, which justifies the
scalar product. For $u\in L^3_{\rm loc}$ and $p\in L^{3/2}_{\rm loc}$,
$R_\ell(u,u)\to0$ in $L^{3/2}_{\rm loc}$ and the left hand side
converges to $-\defect[u]$ in distributions. For the total energy
$p\in L^1_{\rm loc}$ suffices since integration in space yields
\[
    \frac{\mathrm d}{\mathrm dt}\int_{\T^3}\frac{|u_\ell|^2}{2}\dd\mathbf{x}
        =-\int_{\T^3}\Pi_\ell(u)\dd\mathbf{x} .
\]
The energy on the left converges to $E$ in $L^1_{\rm loc}$ in time.
Thus if the flux tends to zero in distributions, $E$ is constant
almost everywhere, and everywhere for $u\in C_t L^2_x$.

For $0<\ell<1$ let
$m_\ell(v)=\sup_{|h|\leq\ell}\norm{\delta_h v}_{L^3}$. Since $\int\nabla\phi_\ell=0$,
we have $\norm{\nabla v_\ell}_{L^3}\lesssim\ell^{-1}m_\ell(v)$. Moreover
\begin{align*}
 R_\ell(v,w) &=\int\phi_\ell(h)\,\delta_{-h}v\otimes\delta_{-h}w\dd h
                  -(v_\ell-v)\otimes(w_\ell-w),\\
 \norm{R_\ell(v,w)}_{L^{3/2}}&\leq 2m_\ell(v)m_\ell(w).
\end{align*}
Applying these estimates to the three factors, and then to a
difference in each factor, we obtain the commutator bound of
Constantin, E and Titi \cite{CET94} and its difference form,
\begin{equation}\label{eq:cet}
\begin{aligned}
    \norm{\Pi_\ell(u)}_1&\lesssim\ell^{-1}m_\ell(u)^3\lesssim\ell^{3\alpha-1}\norm{u}_{B^\alpha_{3,\infty}}^3,\\
    \norm{\Pi_\ell(u)-\Pi_\ell(v)}_1&\lesssim\ell^{-1}m_\ell(u-v)\big(m_\ell(u)+m_\ell(v)\big)^2 .
\end{aligned}
\end{equation}
The first bound tends to zero in $L^1_t$ for
$u\in L^3_t B^\alpha_{3,\infty}$ and $\alpha>1/3$. See also Eyink \cite{Ey94}
for a Fourier formulation of the energy flux. At $\alpha=1/3$ the estimate
yields a bound uniform in $\ell$. For $u\in L^3_t B^{1/3}_{3,\infty}$,
dominated convergence still implies conservation of total energy if
$\ell^{-1/3}m_\ell(u)\to0$ almost everywhere in time. This condition
holds in the closure of smooth functions in $B^{1/3}_{3,\infty}$. Indeed
for a smooth $v$,
\[
    \ell^{-1/3}m_\ell(u)\leq \norm{u-v}_{B^{1/3}_{3,\infty}} +\ell^{2/3}\norm{\nabla v}_3 .
\]
We first let $\ell\to0$, then approximate $u$ by $v$.
Cheskidov, Constantin, Friedlander and \mbox{Shvydkoy}
\cite[Proposition~3.2 and Theorem~3.3]{CCFS08} established scale
locality of the energy flux and deduced the Littlewood--Paley
criterion for energy conservation. See also the lectures of
\mbox{Shvydkoy}~\cite{Shv10}.
For formulations of the problem at the critical exponent see
Constantin \cite[Section~3.2]{Con07}, Buckmaster and Vicol
\cite[Problem~4]{BV19a} and Drivas \cite[Question~3.7]{Dri26}.

Let $\Delta_j$ project smoothly to frequencies of order $2^j$, $j\geq0$,
and let $w_j$ have Fourier support in $2^j\leq|k|\leq2^{j+1}$.
The Littlewood--Paley characterization of Besov spaces yields
\[
    2^{j/3}\norm{\Delta_j u}_3\lesssim\norm u_{B^{1/3}_{3,\infty}},\qquad
    \norm{w_j}_{B^{1/3}_{3,\infty}}\sim2^{j/3}\norm{w_j}_3 .
\]

The divergence-free field constructed in \cite[Section~3]{CCFS08}
belongs to $B^{1/3}_{3,\infty}(\R^3)$ and has positive energy flux
at every sufficiently high dyadic cutoff. In their study of anomalous work,
Cheskidov and Luo \cite[Lemma~5.1]{CL21} constructed smooth
divergence-free fields $w_j$ on $\T^3$ with Fourier support in the
above annuli for all large $j$. For $2^{-j/3}w_j/\norm{w_j}_3$ the
critical norm and the flux at cutoff $j$ are of order one. The
flux vanishes at all other dyadic cutoffs. In \cite[Lemma~6.1]{CL21}
they also exhibit a single $L^2$ field with positive flux at every
sufficiently high dyadic cutoff.

On $\T^2$, Cheskidov, Lopes Filho, Nussenzveig Lopes and Shvydkoy
\cite[Theorems~1 and~3]{CLNS16} constructed a divergence-free field
in $B^{1/3}_{3,\infty}$ with vorticity in every $L^p$, $1\leq p<3/2$,
whose dyadic flux fails to tend to zero. At the endpoint they
obtained the local energy equality for weak Euler solutions with
vorticity in $L^\infty_t L^{3/2}_x$.

For Euler solutions Isett \cite[Theorem~1.3 and Section~2]{IseEnd} showed that
\[
 u\in C_t B^{1/3}_{3,\infty}\quad\Longrightarrow\quad
 E\in C^1,\qquad \int_{\T^3}\Pi_\ell(u(t))\dd\mathbf{x}\to -E'(t)
\]
locally uniformly in time. Indeed \eqref{eq:cet} yields
equicontinuity in time and the distributional limit is independent
of the kernel. For our solutions $-E'(t)>0$. By \eqref{eq:spatialflux}
the error in $(C^1)^*$ between $\Pi_\ell(u(t))\dd\mathbf{x}$ and the
prescribed area measure is of order $\ell$, uniformly up to both endpoints.

\goodbreak
The forward cascade illustrated by the pulley chain occurs in the
inviscid dyadic model of Desnyanskiy and Novikov \cite{DN74a,DN74b}.
For this model Cheskidov, Friedlander and Pavlovi\'c established
both directions of Onsager's conjecture
\cite[Theorem~4.1]{CFP07}, \cite[Theorem~4.5]{CFP10}.
Let $a_j^2$ denote the energy at frequency $2^j$, $j\geq0$.
Take $a_{-1}=0$, forcing $(f_j)_{j\geq0}=(f_0,0,\ldots)$ and
coupling coefficients $\lambda^j$ with $\lambda>1$. We write the
shell equations alongside the balance obtained by summing against $a_j$,
\[
 \dot a_j=\lambda^{j-1}a_{j-1}^2-\lambda^j a_j a_{j+1}+f_j,
 \qquad \frac12\frac{\mathrm d}{\mathrm dt}\sum_{j=0}^N a_j^2
 =f_0 a_0-\lambda^N a_N^2a_{N+1}.
\]
All internal transfers cancel. By H\"older's inequality,
\[
 \lambda^{j/3}a_j\to0\ \text{in }L^3(0,T)
 \quad\Longrightarrow\quad
 \lambda^N a_N^2a_{N+1}\to0\ \text{in }L^1(0,T).
\]
Thus the energy equality holds. At the critical scaling the
stationary solution
\[
 f_0=\lambda^{-1/3},\qquad a_j=\lambda^{-j/3},\qquad
 \lambda^N a_N^2a_{N+1}=f_0a_0=\lambda^{-1/3}
\]
transmits the entire input through every shell. For $\lambda=2^{5/2}$
this steady state is the global attractor \cite[Theorems~4.4 and~5.4]{CFP10}.
Every solution with nonnegative initial data in $\ell^2$ converges to it
exponentially in $\ell^2$ and is thus asymptotically Onsager critical.

With viscous dissipation $-\nu 2^{2j}a_j$, every such solution converges
to the unique steady state $a^\nu$. Cheskidov and Friedlander
\cite[Theorem~2.2, Lemma~2.3 and Theorem~3.4]{CF09} showed that the
viscous global attractor $\{a^\nu\}$ converges in $\ell^2$ to the
inviscid one as $\nu\to0$. We first take the long-time limit at fixed
viscosity. Monotonicity of the rescaled steady state and the stationary
energy balance then yield $2^{5j/6}a_j^\nu\to1$ as $\nu\to0$ whenever
$\nu 2^{j/3}\to0$. Thus the Onsager critical scaling is recovered
throughout the inertial range
$1\ll 2^j\ll\nu^{-3}$.
For the Navier--Stokes equations on $\T^3$ the same exponent
appears in the energy equality criterion of Cheskidov, Friedlander
and Shvydkoy \cite[Theorem~1.1]{CFS10}. It suffices that a weak
solution in the energy class belong to $L^3_t H^{5/6}_x$.

Dai and Friedlander \cite[Lemma~6.1]{DF22} found stationary cascades
with the same critical scaling in a dyadic model of ideal magnetohydrodynamics.
For $\lambda=2$ and $f_0=0$, Barbato, Flandoli and Morandin
\cite[Theorem~10]{BFM11} constructed solutions
$a_j(t)=b_j/(1+t)$ with $b_j\sim2^{-j/3}$ as $j\to\infty$.
Their energy decays as $(1+t)^{-2}$.

For the inviscid Sabra model, Constantin, Levant and Titi
\cite[Theorem~2]{CLT07} obtained a conservation criterion at exponent
$1/3$.
For finite-time blowup in dyadic models see Katz and Pavlovi\'c
\cite{KP05} and Cheskidov \cite[Theorem~5.3]{Che08}.
With the $d$-dimensional Navier--Stokes scaling $\lambda=2^{1+d/2}$,
the viscous dissipation $\nu 2^{2j}\lambda^{-2j/3}=\nu 2^{(4-d)j/3}$
of the Onsager profile is summable over the shells precisely for $d>4$.
In this supercritical range \cite{Che08} yields blowup arbitrarily
close to the Onsager exponent. For each $\eps>0$ there are nonnegative
initial data of finite support such that
$(\lambda^{j(1/3+\eps)}a_j)_{j\geq0}\notin L^3(0,T;\ell^2)$
for some finite $T$.
See also the survey \cite{CDF23}.

Cheskidov, Shvydkoy and Friedlander \cite[Sections~2--3]{CSF12}
modeled the cascade over a continuous range of wavenumbers $k\geq1$.
In the Kolmogorov case, with unit energy input, their stationary
spectrum $k^{-5/3}$ recovers the same shell amplitude,
\[
    \left(\int_{2^j}^{2^{j+1}} k^{-5/3}\dd k\right)^{1/2}\sim 2^{-j/3}.
\]

Cheskidov, Dai and Palasek \cite{CDP25} used concentration in time
to produce an inverse cascade for the Navier--Stokes equations.
In the inviscid Obukhov model they obtained a forward cascade
by time reversal \cite[Corollary~1.8]{CDP26}. The energy stays
constant until a prescribed time and then drops to zero.

For Euler flows with smooth forcing and nonzero mean work, the exponent $1/3$ was
first reached by Cheskidov and Shvydkoy in $L^{18/11}$ \cite{IMA10}, \cite[end of Section~5]{ChS14}:

\begin{theorem}[Stationary flow with smooth forcing, \cite{ChS14}]\label{thm:forced}
Let $f=\e_3\cos(2\pi x)$. On $\T^3$ there exists a distributional
solution $(u,p)\in(L^2\cap B^{1/3}_{18/11,\infty})\times L^1$ of
\[
    \diver(u\otimes u)+\nabla p=f,\qquad \diver u=0,\qquad
    \int_{\T^3}u\dd\mathbf{x}=0,\qquad \int_{\T^3} f\cdot u\dd\mathbf{x}>0.
\]
\end{theorem}
\noindent\begin{minipage}{\linewidth}
By stationarity, all the input power passes to arbitrarily small scales,
\[
    P=\int_{\T^3}f\cdot u\dd\mathbf{x}
      =\lim_{\ell\to0}\int_{\T^3}\Pi_\ell(u)\dd\mathbf{x}>0 .
\]
\centering
\begin{tikzpicture}[pulley drawing]
  \path[use as bounding box] (0,-42) rectangle (450,53);
  \begin{scope}[shift={(2,0)},scale=.79]
    \PulleyDrive
  \end{scope}
  \node[loss] at (39,36) {input power $P$};
  \draw[pulley current] (69,-34)--(276,-34)
    node[midway,above=1.1pt] {forward energy cascade};
  \foreach \x in {282,290,298} \fill[pulleyInk] (\x,0) circle (1.14);
  \node[text=pulleyInk,scale=2.2] at (290,-19) {$\infty$};
  \node[loss] at (318,41) {output power $P$};
  \node[text=pulleyInk] at (330,-31) {generator};
  \begin{scope}[shift={(315,0)},line width=.85pt]
    \draw[fill=pulleySteel] (4,-12)--(1,-20)--(33,-20)--(29,-12)--cycle;
    \draw[fill=flow,rounded corners=.8pt] (-2,-21) rectangle (37,-18);
    \draw[fill=pulleySteel] (26,-12.5)--(32,-12.5)
      arc (-90:90:5 and 12.5)--(26,12.5)--cycle;
    \draw[fill=flow!82!pulleySteel] (0,-14.5)--(26,-14.5)
      arc (-90:90:6 and 14.5)--(0,14.5)--cycle;
    \draw[pulleySteel,line width=.9pt] (2,12.1)--(25,12.1);
    \draw[flow!70!black,line width=1.5pt] (1,-12)--(26,-12);
    \foreach \x in {22.5,25,27.5}
      \draw[pulleyInk,line width=1.1pt] (\x,-6)--(\x,6);
    \draw[fill=pulleySteel] (0,0) ellipse (7.6 and 14.5);
    \draw[fill=pulleyBrown] (0,0) ellipse (5.7 and 11.4);
    \foreach \a in {0,45,...,315}
      \draw[pulleyGold,line width=1.1pt] (\a:2.6 and 5.2)--(\a:4.55 and 9.1);
    \draw[fill=pulleySteel] (0,0) ellipse (3 and 6);
    \draw[fill=pulleySteel] (-10,-2.1)--(0,-2.1) arc (-90:90:1 and 2.1)
      --(-10,2.1) arc (90:270:1 and 2.1)--cycle;
    \draw[fill=pulleyGold] (-10,0) ellipse (1.35 and 3.3);
    \fill[pulleyGold!75!yellow] (13.8,7.8)--(19,7.8)--(15.1,1.6)
      --(20,1.6)--(11.1,-8.2)--(13.1,-1)--(9.25,-1)--cycle;
    \foreach \x/\c in {10/pulleyRed,21/pulleyInk}{
      \draw[fill=\c] (\x-1.8,14.5) rectangle (\x+1.8,19);
      \draw[fill=pulleyGold] (\x,19) circle (1.38);
    }
  \end{scope}
  \draw[pulleyRed,line width=1.6pt] (325,19)
    .. controls (326,36) and (345,34) .. (353,21)
    .. controls (362,6) and (368,7) .. (373,12);
  \draw[pulleyInk,line width=1.6pt] (336,19)
    .. controls (339,28) and (344,28) .. (350,17)
    .. controls (357,3) and (368,1) .. (376,12);
  \PulleyDevil{%
    \draw[pulleyInk,line width=4.9pt] (-48,16.1)--(-6,2.64);
    \draw[pulleySteel,line width=3pt] (-48,16.1)--(-6,2.64);
    \begin{scope}[shift={(-48,16)}]
      \shade[inner color=pulleyGold!65!yellow,outer color=white] (0,23) circle (22);
      \foreach \a in {-30,0,...,210}
        \draw[orange!90!pulleyGold,line width=1.35pt] (0,23) ++(\a:16)--++(\a:5.2);
      \draw[draw=loss,fill=yellow!50!white,line width=1.15pt] (-5.2,8)
        .. controls (-5.2,14) and (-11.6,14.8) .. (-11.6,23)
        arc (180:0:11.6)
        .. controls (11.6,14.8) and (5.2,14) .. (5.2,8)--cycle;
      \draw[white,line width=2.25pt] (0,23) ++(111:8.3) arc (111:164:8.3);
      \draw[loss,line width=.9pt] (-2,8)--(-4.2,22)--(-1.9,19.7)
        --(0,22)--(1.9,19.7)--(4.2,22)--(2,8);
      \draw[fill=pulleySteel,line width=.95pt] (-5.4,8)--(5.4,8)
        --(5.4,0)--(3.1,-2.6)--(-3.1,-2.6)--(-5.4,0)--cycle;
      \foreach \y in {1.5,4,6.5}
        \draw[pulleyInk,line width=.87pt] (-5.2,\y)--++(10.4,.9);
    \end{scope}}
\end{tikzpicture}\par
\smallskip
{\small The pulleys turn without friction. The power $P$ supplied at the handle lights the lamp at infinity.\par}
\end{minipage}
\par\medskip

The proof in Appendix~\ref{app:forced}, obtained jointly with
Roman Shvydkoy in 2009--2010, can be viewed as an elementary
form of convex integration in Fourier space
(Figure~\ref{fig:forced}). Two velocity modes at $\xi$ and
$\xi-k$, with $|\xi|\gg|k|$, produce the difference frequency $k$ in
$u\otimes u$ without changing $\wh u(k)$. Then packets of such pairs are used
to cancel the error on an expanding ball of frequencies while preserving
the work of the force. At each step the radius of the ball doubles, while
the characteristic frequency of the new oscillations quadruples.
In Section~\ref{sec:pipegain} we also outline its extension to
$u\in B^{1/3}_{p,\infty}$ for some $p>2$ using the \emph{Mikado flows}
of Daneri and Sz\'ekelyhidi \cite{DS17}. The plane waves in
Appendix~\ref{app:forcedlayers} can be viewed as the limiting case of
infinitely elongated Mikado flows. The construction provides a
stationary solution with positive mean work and $u\in B^{1/3}_{p,1}$
for every $1\le p<3$. Hence this solution anomalously dissipates energy via a forward energy cascade.
 Its dissipation is a positive measure whose
support can be confined to an arbitrarily small disk in the plane $x=1/4$.

This realizes the stationary cascade of the inviscid dyadic model
in the full Euler equations. The entire input power passes through
every sharp Fourier cutoff above the forcing frequency.

Integrating the flux estimate of \cite[Proposition~3.2]{CCFS08}
in time, we see that a weak solution of \eqref{eq:euler} with $u$
weakly continuous in $L^2$ conserves energy if
\[
    \lim_{j\to\infty}2^j\int_0^T\norm{\Delta_j u(t)}_3^3\dd t=0 .
\]
Boundedness of this sequence alone allows anomalous dissipation.
Cheskidov and Peng \cite[Theorem~3.3, (3.6) and Section~7]{CP25}
constructed such an example for the forced Euler equations. They localize
the fields of \cite[Lemma~5.1]{CL21} in time. The energy drops at
the terminal time, with zero anomalous work of the force
\cite[Lemma~7.6(ii) and Propositions~7.7--7.8]{CP25}.
For a planar flow transporting a third velocity component see
also \cite[Theorems~3.1 and~3.2]{CP25}.

By \eqref{eq:true-besov} and the estimate for $\Delta_j$ above, this
sequence is bounded for the unforced solution of
Theorem~\ref{thm:rectangle}, although $E'(t)=-a_*|I|<0$.
\par
\endgroup

\subsection{Convex integration}\label{sec:convex-integration}
We first recall how spatial averaging affects the momentum flux.
Let $v=u_\ell$ and $R=R_\ell(u,u)$. Mollifying \eqref{eq:euler}
in space, we obtain the Euler--Reynolds equations
\[
    \partial_t v+\diver(v\otimes v+R)+\nabla p_\ell=0,\qquad \diver v=0 .
\]
Convex integration reverses this operation. Starting with a solution
of the Euler--Reynolds equations, we seek oscillations of mean zero
whose quadratic flux accounts for the stress $R$. To make $R$ positive
definite we may add a multiple of the identity matrix to $R$ and
subtract the same scalar from the pressure.

To see how the kinetic energy enters, take $v$ and $R$ constant,
with $R$ symmetric and positive definite. Take a smooth stationary flow $W$ on
$\T^3$ at zero pressure with
\[
    \int_{\T^3}W\dd\mathbf{x}=0,\qquad \int_{\T^3}W\otimes W\dd\mathbf{x}=R .
\]
Since $W$ has mean zero, the cross terms vanish upon integration.
Expanding the tensor product and taking the trace, we obtain
\[
    \int_{\T^3}(v+W)\otimes(v+W)\dd\mathbf{x}=v\otimes v+R,\qquad
    \int_{\T^3}\frac{|v+W|^2}{2}\dd\mathbf{x}=\frac{|v|^2}{2}+\frac12\tr R .
\]
Thus the oscillations add precisely $\frac12\tr R$ to the kinetic
energy. When $v$ and $R$ vary, we choose the oscillations so that
the error in the momentum equation is the divergence of a smaller
stress. We then repeat the construction at a finer scale.

Scheffer \cite{Sch93} and Shnirelman \cite{Shn97} constructed nonzero
weak solutions of compact support in time, and Shnirelman \cite{Shn00}
obtained decreasing energy. De Lellis and Sz\'ekelyhidi in groundbreaking works
\cite{DLS09,DLS10} introduced convex integration for Euler by writing
the equations as a differential inclusion. For the origins of the
method in the work of Nash and Kuiper \cite{Nas54,Kui55}, Gromov
\cite{Gro86} and M\"uller and \v{S}ver\'ak \cite{MS03}, see \cite{DLS12}.

De Lellis and Sz\'ekelyhidi \cite{DLS13,DLS14} used Beltrami waves
to prescribe a smooth positive energy profile, first for continuous
flows and then for H\"older exponents below $1/10$. Isett \cite{Ise17}
reached exponents below $1/5$ for flows of compact support in time,
and Buckmaster, De Lellis, Isett and Sz\'ekelyhidi \cite{BDIS15}
prescribed $E(t)$ in this range.
For $0<\alpha<1/3$, Buckmaster \cite{Buc15} obtained $C^\alpha_x$
regularity at almost every time and Buckmaster, De Lellis and
Sz\'ekelyhidi \cite{BDS16} obtained $L^1_t C^\alpha_x$ regularity.
By gluing smooth Euler flows and using Mikado flows, Isett \cite{Ise18}
resolved the existence part of Onsager's conjecture \cite{Ons49}
in $C^\alpha_{t,x}$ throughout this range. Buckmaster, De Lellis,
Sz\'ekelyhidi and Vicol \cite{BDLSV19} prescribed $E(t)$ in the
same class. On $\T^2$, Giri and Radu \cite{GR24} used a Newton--Nash
iteration to construct nonzero $C^\alpha_{t,x}$ solutions of compact
support in time for every $0<\alpha<1/3$.

For Navier--Stokes, rescaling a smooth, compactly supported
divergence-free perturbation $w$ on $\R^d$ to $r^{-d/2}w(\mathbf{x}/r)$
preserves $\int w\otimes w$ and multiplies the $L^1$ norm of the
viscous stress by $r^{d/2-1}$.
Buckmaster and Vicol \cite{BV19b} used intermittent Beltrami flows
to prescribe any smooth nonnegative energy profile for weak
Navier--Stokes solutions on $\T^3$ in $C_t H^\beta_x$ for some
$\beta>0$. Buckmaster, Colombo and Vicol \cite{BCV22} joined two
smooth mean-zero solutions by a weak solution whose singular times
have Hausdorff dimension less than one.

In two dimensions the spatial gain disappears. An $L^2_t$-normalized
pulse of duration $\tau$ has $L^p_t$ norm at most $\tau^{1/p-1/2}$
for $1\leq p<2$.
Cheskidov and Luo \cite{CL22} combined spatial and temporal
concentration to obtain nonuniqueness for the Navier--Stokes
equations in $L^p_t L^\infty_x$ on $\T^d$ for every $d\geq2$ and
$1\leq p<2$. In two dimensions they also obtained nonuniqueness
in $C_t L^p_x$ for $1\leq p<2$ \cite{CL23}.

The construction in \cite{CL22} also applies when $\nu=0$.
For small $\eps>0$ it yields nonconservative Euler solutions in
$L^{3/2-\eps}_t C^{1/3}_x$. The spatial exponent is critical,
but the time exponent falls short of the $L^3_t$ integrability
suggested by the cubic estimate \eqref{eq:cet}.

Moving vortices provide another way to concentrate the perturbations.
On $\T^2$, Bru\`e, Colombo and Kumar \cite{BCK26} used traveling
Lamb--Chaplygin dipoles to construct nonconservative Euler flows
with vorticity in $C_t L^p_x$ for some $p>1$. On $\T^3$, Nguyen
and Wang \cite[Theorem~1.2]{NW26} used Hill's spherical vortices
to obtain nonuniqueness for Navier--Stokes with
$\nabla u\in C_t L^p_x$ for some $p>6/5$.

For the surface quasi-geostrophic equation on $\T^2$, Isett and
Vicol \cite[Theorem~1.4]{IV15} proved that the Hamiltonian
$\tfrac12\norm{\theta}_{\dot H^{-1/2}}^2$ is constant for temperatures
$\theta\in L^3_{t,x}$. Buckmaster, Shkoller and Vicol
\cite[Theorem~1.2 and Conjecture~1.5]{BSV19} constructed solutions
with nonconstant Hamiltonian and formulated Onsager's conjecture for
this equation. Dai, Giri and Radu \cite{DGR26} and, independently,
Isett and Looi \cite{IL26} showed that for each $1/2<\gamma<1$ the
Hamiltonian can vary even when $(-\Delta)^{-1/2}\theta\in C_t C^\gamma_x$.

For ideal electron magnetohydrodynamics, Dai, Krol and Liu
\cite[Theorem~1.8]{DKL22} proved a criterion for conservation of magnetic
helicity at Besov exponent $1/3$, and Dai and Liu \cite[Theorem~1.1]{DL19}
constructed weak solutions with nonconstant magnetic energy and helicity.

We now turn to the energy inequality for prescribed initial data.
For every divergence-free $u_0\in L^2(\T^3)$, Cheskidov, Zeng and
Zhang \cite{CZZ26a} used backward convex integration to obtain
infinitely many weak Navier--Stokes solutions in $C([0,\infty);L^2)$
starting from $u_0$. If $u_0\in H^{1/2}$ has zero mean and positive
energy, they also obtained infinitely many solutions with continuous
decreasing energy \cite{CZZ26b}, showing that Lions' weak--strong
uniqueness principle for Euler \cite[Proposition~4.1]{Lio96} does not
extend to this class of weak Navier--Stokes solutions.
Weak--strong uniqueness holds in the Leray--Hopf class
\cite[Remark~10.3(a)]{CF88}.

For Euler on $\T^d$, $d\geq2$, Demmel and Wiedemann \cite{DW26}
obtained a global weak solution for every divergence-free initial
datum in $L^2$. Its energy satisfies $E(t)\leq E(0)$ for all $t\geq0$
and $E(t)=E(0)$ for almost every $t$. For each $0<\alpha<1$, Mengual
\cite{Men24} established nonuniqueness of admissible solutions for
initial data given by a stationary vortex in $C^\alpha(\R^2)$.
Cheskidov, Zeng and Zhang
\cite{CZZ26c} constructed infinitely many solutions with decreasing
energy starting from a single shear in $C^\alpha(\T^3)$.

How much does $E(t)$ tell us about the local dissipation?
Whenever \eqref{eq:defect} is defined, testing it with a function
of time alone yields
\[
    \langle\defect[u],\eta(t)\rangle=\int_0^T E(t)\eta'(t)\dd t,
    \qquad \eta\in C^\infty_c(0,T).
\]
If $E$ is nonincreasing, the right hand side is nonnegative for
$\eta\geq0$. The local energy inequality requires the same sign for
every nonnegative space-time test $\eta$. We must therefore also control
the energy current $(e+p)u$.

Even at zero pressure the first two moments leave the energy current
undetermined. Consider two stationary shears $v_\pm(x)\e_2$ with
$v_\pm=1\pm a w$, where $0<a<1/2$ and $w(x)=2$ for
$0\leq x<1/3$ and $w(x)=-1$ for $1/3\leq x<1$. Both flows move upwards. Since
$\int_0^1w\dd x=0$ and $\int_0^1w^2\dd x=\int_0^1w^3\dd x=2$,
the mean fluxes of mass, vertical momentum and energy across a
horizontal section are
\[
    \int_0^1\big(v_\pm,v_\pm^2,\tfrac12v_\pm^3\big)\dd x
      =\big(1,1+2a^2,\tfrac12+3a^2\pm a^3\big).
\]
The energy fluxes differ by $2a^3$. Each shear separately conserves
energy. If we joined them across $y=0$, the jump in the mass flux
would be $v_+-v_-=2aw$. Its average vanishes over a full period,
but it has a fixed sign on each of the two subintervals. In
Section~\ref{sec:channels} we must match mass and momentum fluxes
on every part of the inlet.

De Lellis and Sz\'ekelyhidi \cite[proof of Theorem~1.1(b)]{DLS10}
obtained bounded solutions satisfying the local energy inequality
with strict loss of total energy. In two dimensions Gebhard and
Kolumb\'an \cite{GK22} preserved the pressure and dissipation measure
of a suitable subsolution, in particular for flat vortex sheet data.
For admissible flows starting from vortex sheets see also
\cite{Sze11,MS23}. For a flat vortex sheet on $\T^3$, Enciso,
Pe\~nafiel-Tom\'as and Peralta-Salas \cite{EPP25} obtained admissible
solutions in $C^\alpha_{\rm loc}(\T^3\times(0,T))$, $0<\alpha<1/3$,
which agree with the initial shear outside a layer of width $O(t)$.

In three dimensions Isett \cite{Ise22} incorporated
the energy current into the iteration and obtained the local inequality
with strict energy loss for H\"older exponents below $1/15$.
De Lellis and Kwon \cite{DK22} reached exponents below $1/7$.

Concentrating the oscillations in thin tubes allows us to vary the
third absolute moment at fixed second moment. Buckmaster, Masmoudi,
Novack and Vicol \cite{BMNV23} used this intermittency to construct
nonconservative solutions in $C_t H^s_x$ for $0<s<1/2$. Novack and
Vicol \cite{NV23} combined this regularity with higher integrability
to obtain, by interpolation, nonconservative solutions in
$C_t B^\beta_{3,\infty}$ for each fixed $0<\beta<1/3$. Building on
\cite{GKN24}, Giri, Kwon and Novack \cite[Theorem~1.1]{GKN26}
corrected the stress and the energy current separately. For the
same range of $\beta$ they obtained strict loss of total energy
and the local energy inequality with
\[
    u\in C\big([0,T];B^\beta_{3,\infty}\cap L^{1/(1-3\beta)}\big).
\]
Their iteration starts from a shear $b(t)\rho(x,y)\e_3$ with decreasing
positive amplitude $b$ and smooth profile $\rho$ supported in thin
tubes. The limiting flow retains the smooth dissipation density
$-\partial_t(b^2\rho^2/2)=-bb'\rho^2$.
Using intermittent convex integration, Giri, Kwon and Novack
\cite[Theorem~1.4]{GKN26b} prescribed the kinetic energy and a
generalized helicity independently as smooth functions of time.

Isett \cite[Theorem~1.1]{IseEnd}
constructed a single nonconservative flow in every $C^\alpha_{t,x}$
with $0<\alpha<1/3$. These bounds need not be uniform in $\alpha$.
At the critical Besov exponent, smooth approximations may remain
bounded in $L^3_t B^{1/3}_{3,\infty}$, but strong convergence in
this norm would imply conservation \cite{CET94,CCFS08}.

The solution of Theorem~\ref{thm:rectangle} stays a positive distance
from smooth fields in the critical norm. Indeed, taking $f=1$ in
\eqref{eq:spatialflux} and using \eqref{eq:cet} together with the
subsequent estimate for smooth $v$, we obtain at every time
\[
    (a_*|I|)^{1/3}\lesssim\liminf_{\ell\to0}\ell^{-1/3}m_\ell(u(t))
       \leq\inf_{v\in C^\infty(\T^3;\R^3)}\norm{u(t)-v}_{B^{1/3}_{3,\infty}} .
\]

In the proof of Theorem~\ref{thm:rectangle} we use convex integration
to balance the pressure forces on the channel walls. Choffrut and Sz\'ekelyhidi
\cite{CS14} prescribed the kinetic energy density of stationary
flows on the torus. In the fluid surrounding our channels
(Figure~\ref{fig:channels}) we prescribe the pressure on the walls.
At each step of Proposition~\ref{prop:step} we fill disjoint rods
with rotating fluid and correct the stress in the remaining region. By
\eqref{eq:iterationaction} the force on every part of the wall
is unchanged. No energy crosses the walls.

The loss occurs where a traveling shear enters a stationary strip.
Rows of vortex pairs accumulate at the inlet $\Sigma$
(Figure~\ref{fig:rows}). The resulting oscillations persist at
arbitrarily small scales (Proposition~\ref{prop:lower}).
Across every part of $\Sigma$ the weak normal fluxes of mass and
momentum agree, while the energy flux drops by $a_*$ per unit area.
This accounts for the surface measure in \eqref{eq:rectangle}.

\goodbreak
\begin{samepage}
In our forthcoming paper \emph{Onsager's conjecture at the critical
exponent. II.~The H\"older case} we introduce a new convex integration
scheme. Its main novelty is the use of \emph{exponential frequency growth}
to obtain uniform positive dissipation at the critical H\"older exponent
$1/3$. We are currently finalizing and polishing the proofs by hand.

\begin{announcement}[Announcement]\label{thm:announcement}
There exists a weak solution $(u,p)$ of \eqref{eq:euler} on
$[0,1]\times\T^3$ with the following properties.
\begin{enumerate}
\item The velocity and pressure are jointly H\"older continuous in space and time,
\[
    u\in C^{1/3}([0,1]\times\T^3),\qquad p\in C^{2/3}([0,1]\times\T^3).
\]
\item For some constant $\eps>0$ the dissipation and the kinetic energy satisfy
\[
    \defect[u]=\eps\dd t\dd\mathbf{x},\qquad E(t)=E(0)-\eps t .
\]
\end{enumerate}
\end{announcement}
\end{samepage}

The same growth rate occurs in the Fourier construction of
Theorem~\ref{thm:forced} and in the convex integration scheme of
Isett and Oh \cite{IO16} for H\"older exponents below $1/5$.
At the Onsager threshold, locality of the energy flux
\cite[Proposition~3.2]{CCFS08} rules out super-exponential frequency
growth in dissipative convex integration schemes with
frequency-localized perturbations.

The main difficulty is to sustain a forward energy cascade at a fixed
frequency ratio. If two successive shears have the same normal,
the leading term in the energy transfer vanishes. We therefore couple
the finer shear to a wave of intermediate wavelength which turns its
normal and allows us to control the sign of the transfer.

As we explain below, $C^{1/3}_{x,t}$ regularity forces the dissipation
to have a bounded density in space-time, ruling out the stationary
pseudo-shock of Theorem~\ref{thm:rectangle}.

\subsection{Why a surface can carry dissipation}\label{sec:surface-dissipation}
There is a simple restriction on how concentrated the dissipation can
be. Suppose that $u,p$ are bounded and $\defect[u]\geq0$. Let $B_r$ be a
space-time ball of radius $r$ with $B_{2r}$ contained in the interior of
the time interval. Take $0\leq\chi\leq1$ smooth, equal to one on $B_r$ and
supported in $B_{2r}$, with $|\partial_t\chi|+|\nabla\chi|\lesssim 1/r$.
From \eqref{eq:defect},
\[
    \defect[u](B_r) \leq\int_{B_{2r}}\big(e\partial_t\chi+(e+p)u\cdot\nabla\chi\big)
                      \dd\mathbf{x}\dd t \lesssim \frac{|B_{2r}|}{r}\lesssim r^3 .
\]
Thus the dissipation vanishes on subsets of zero three-dimensional
Hausdorff measure in space-time, by covering them with balls. The
measure in \eqref{eq:rectangle} attains this order on balls centered
in the interior of $(0,T)\times\Sigma$.

Shvydkoy \cite[Theorem~2.1]{Shv13} and later Leslie and Shvydkoy
\cite[Theorem~5.1]{LeS18} obtained lower bounds on the Hausdorff
dimension of spatial sets charged by the weak limit of
$|u(t)|^2\dd\mathbf{x}$ as $t$ approaches the first possible singular
time. For restrictions on the dimension of sets carrying dissipation
in space-time see De Rosa and Isett \cite[Theorem~2.9 and Remark~2.10]{DRI24},
De Rosa, Drivas and Inversi \cite{DDI24} and De Rosa, Drivas, Inversi
and Isett \cite{DDII26}.

Critical scaling alone does not ensure a nonzero flux.
Consider a stationary Euler flow in $\R^d$ homogeneous of degree
$-(d-1)/3$. The energy flux through a sphere centered at the
origin is independent of its radius $r$, since
$r^{d-1}(r^{-(d-1)/3})^3=1$. For the planar flows of degree
$-1/3$, Luo and Shvydkoy \cite[Section~4.3]{LuS15} explained
why the angular integral vanishes.
Shvydkoy \cite[Section~6.3]{Shv18} obtained the same cancellation
in three dimensions for degree $-2/3$ and smooth angular profiles.

For $h=\ell\e_2$ we compare two ways of attaining the critical size
$\norm{\delta_h u}_3^3\sim\ell$ in \eqref{eq:true-besov}. The last column
shows how much of the fluid has increments of the indicated size.
\[
\begin{array}{lcc}
    &\text{increment size}&\text{active volume}\\ \hline
    \text{H\"older scaling}&\ell^{1/3}&1\\
    \text{Our intermittent scaling}&1&\ell
\end{array}
\]
The vortex sheet and our inlet exhibit the second scaling in layers
of width $\sim\ell$. Only the inlet dissipates energy
(Figure~\ref{fig:sheetinlet}). For $2<p<q$ both have limiting intermittency
dimension two in the sense of Cheskidov and Shvydkoy \cite{ChS23}
(Section~\ref{sec:sheet}).
For a related definition based on saturation of Bernstein's
inequality see \cite[(3.12)]{CD19} and \cite{Dai25}.

Why does a jump across a smooth surface conserve energy?

Let $n$ be the unit normal from the minus to the plus side and
let $s$ be the normal speed of the surface. Write $[f]=f^+-f^-$
for the difference of the traces. For piecewise smooth flows, mass
conservation requires $[u\cdot n]=0$. The relative speed
$a=u^\pm\cdot n-s$ is then common to both sides. Since
$[e]=\tfrac12(u^++u^-)\cdot[u]$, the jump of the energy flux
relative to the surface is
\begin{equation}\label{eq:jumpwork}
    [(e+p)u\cdot n]-s[e]=a[e]+(a+s)[p]=\frac{u^++u^-}{2}\cdot\big(a[u]+[p]n\big) .
\end{equation}
The momentum equation requires $a[u]+[p]n=0$, so the right hand
side vanishes. Taking the normal component also yields $[p]=0$.
Thus if the velocity jumps, $a=0$ and the surface moves with the
fluid in the normal direction.

This obstruction extends well beyond piecewise smooth flows. See Shvydkoy
\cite{Shv09} for conservation in the presence of singular interfaces. De
Rosa, Inversi and Nesi \cite[Theorem~1.3]{DIN26} showed that for bounded
velocity and pressure with bilateral traces on Lipschitz space-time
hypersurfaces, a Radon measure $\defect[u]$ cannot charge a countably
three-rectifiable subset of space-time. At the stationary pseudo-shock
$\Sigma$ the normal fluxes have weak traces, but neither the velocity
nor the pressure admits a strong trace from the strip side
(Proposition~\ref{prop:lower}).

Isett \cite[Theorem~3.2]{IseEnd} proved that if $u\in L^q_t B^{1/3}_{q,\infty}$
with $q>3$, then $\defect[u]$ has a density in $L^{q/3}_{t,x}$.
Thus $q=3$ is sharp in the scale $L^q_t B^{1/3}_{q,\infty}$ for the
surface dissipation in Theorem~\ref{thm:rectangle}.

We can see the distinction between the two critical spaces directly
from the energy flux. For $u\in C^{1/3}_{x,t}$ the commutator
calculation in \eqref{eq:cet} yields
\[
    \norm{\Pi_\ell(u)}_{L^\infty_{t,x}} \lesssim \ell^{-1}\sup_{|h|\leq\ell}
    \norm{\delta_h u}_{L^\infty_{t,x}}^3 \lesssim \norm{u}_{C^{1/3}_{x,t}}^3 .
\]
Since $\Pi_\ell(u)\to\defect[u]$ in distributions by \eqref{eq:energyell},
we obtain $\defect[u]\in L^\infty_{t,x}$. Thus any nonzero dissipation
must occupy positive space-time volume. In $B^{1/3}_{3,\infty}$ the
corresponding estimate controls only the $L^1_x$ norm of the flux.
This allows the dissipation to concentrate on a surface, as in
Theorem~\ref{thm:rectangle}.

There is a related restriction on the first derivatives. For bounded
solutions, De Rosa and Inversi \cite{DI24} obtained local energy
conservation for velocities in $L^1_t BV_x$. Inversi
\cite[Theorem~1.2]{Inv26} established the same conclusion in $L^1_t BD_x$.
Here $BV$ denotes bounded variation and $BD$ bounded deformation.
In the second space only the symmetric part of the spatial derivative
has to be a finite measure. In the stationary strip we can see
directly why both signs of vorticity must accumulate at the inlet.
By \eqref{eq:vortexsigns} the circulation of each sign grows at
least logarithmically as we approach any part of the inlet.
Section~\ref{sec:sharp} treats all the components of the strain
and the vorticity.

\subsection{Organization and notation}
In Section~\ref{sec:channels} we explain the mechanism of energy loss.
A toy model in Section~\ref{sec:toy}
illustrates why cancellation of the total force alone is insufficient.
We then reduce Theorem~\ref{thm:rectangle}
to two independent stationary problems. Sections~\ref{sec:model}--\ref{sec:coupling}
treat the planar strip and Sections~\ref{sec:stress}--\ref{sec:replace}
treat the three-dimensional exterior. This completes the construction for
Theorem~\ref{thm:rectangle}. In Section~\ref{sec:sharp} we distinguish
the oscillations at the junctions from the ordinary jumps elsewhere
and locate the energy transfer in Proposition~\ref{prop:jumps}.
We also examine how the flux estimates depend on the width $\ell$
of the rectangle $\Sigma_\ell$.

Section~\ref{sec:affine} treats Theorem~\ref{thm:energy}.
In Section~\ref{sec:limits} we prescribe weak limits of the dissipation
measures, including uniform dissipation (Theorem~\ref{thm:limits}).
Sections~\ref{sec:bends} and~\ref{sec:returns} treat Theorem~\ref{thm:smooth},
the exact laws of Proposition~\ref{prop:signedlaws}, the distance
to shears and the growth of time derivatives.

We prove Theorems~\ref{thm:rectangle}--\ref{thm:smooth}
in the main text. Appendix~\ref{app:patches} treats
vortex patches. At vertical incidence the first row determines
both the separation and the core radius (Appendix~\ref{app:radii}).

In Appendix~\ref{app:finite} we truncate the strip to finitely
many rows and derive the dyadic limit of the pressure work in
Section~\ref{sec:workcuts}. For any prescribed integer $j\geq1$
we can choose the strip so that, at distance $y$ from the
junction, the fluxes tested against smooth functions have
error $O(y^j)$ by \eqref{eq:parallel}.
In Appendix~\ref{app:one} we shrink the cores at the three lossless
junctions to confine both signs of the limiting transfer to one
rectangle. Their densities can depend on the ratio of the averaging
length to the row spacing even for a radially decreasing kernel.
Their difference stays fixed (Proposition~\ref{prop:signs}).
Appendices~\ref{app:forced} and~\ref{app:forcedlayers} treat the forced equation.

Throughout the paper we write $A\lesssim B$ or $A=O(B)$ when
$|A|\leq C B$ for a constant $C$ independent of the parameters
under consideration. We write $A\sim B$ if $A\lesssim B\lesssim A$.
Subscripts indicate additional dependence.

We denote $j$-dimensional Hausdorff measure by $\mathcal H^j$ and
its restriction to $S$ by $\mathcal H^j\restr S$.
We write $f^0$ for extension by zero, $\Id$ for the identity matrix
and $n$ for the outward unit normal. On nonsmooth boundaries we specify
normal fluxes by their action on test functions.

\section{The mechanism}\label{sec:channels}

How can the stationary pseudo-shock at $\Sigma$ dissipate energy
while the kinetic energy stored in the surrounding layer remains
constant? In the flow of Theorem~\ref{thm:rectangle}, the vortex
pairs accumulating at $\Sigma$ remain fixed as the fluid crosses
the inlet. Spatial oscillations of the velocity allow us to match
the weak normal fluxes of mass and momentum despite the drop in
energy flux.

The excess of incoming over outgoing power is dissipated at $\Sigma$.
A traveling shear upstream loses kinetic energy at the same rate.
To understand this transfer, consider a refrigeration cycle.

Can a window air conditioner cool a closed, insulated room with both
coils inside? In one cycle an ideal battery supplies work $A$ to the compressor
and the cold coil draws heat $Q$ from the air. The refrigerant returns
to its initial state, so the hot coil releases $Q+A$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small,line width=.55pt,
    pipe/.style={line width=1.1pt,rounded corners=2pt},
    power/.style={->,line width=1.1pt}]
  \draw[draw=black!55,fill=black!7,line width=.36pt] (0,-.16) rectangle (15.35,4.13);
  \draw[draw=black!55,fill=white,line width=.36pt] (.08,-.08) rectangle (15.27,4.05);
  \node[anchor=west] at (.27,3.66) {insulated room};
  \filldraw[rounded corners=2pt,draw=black!45,fill=black!2]
    (4.24,.09) rectangle (11.11,2.88);
  \foreach \pos/\side/\col/\name in {4.54/1/flow/cold coil,10.81/-1/loss/hot coil}{
    \begin{scope}[shift={(\pos,0)},xscale=\side]
      \fill[\col!7] (-.04,.67) rectangle (1.39,2.25);
      \foreach \j in {0,...,9}
        \draw[\col!27,line width=.55pt] (.09+.13*\j,.67)--(.09+.13*\j,2.25);
      \draw[\col,pipe] (1.35,.78)--(.12,.78) arc(-90:-270:.136)
        --(1.23,1.052) arc(-90:90:.136)--(.12,1.324) arc(-90:-270:.136)
        --(1.23,1.596) arc(-90:90:.136)--(.12,1.868) arc(-90:-270:.136)
        --(1.35,2.14);
      \node[\col] at (.68,2.55) {\name};
    \end{scope}
  }
  \draw[flow,pipe] (5.89,2.14)--(7.235,2.14);
  \draw[loss,pipe] (8.115,2.14)--(9.46,2.14);
  \draw[flow,power] (6.19,2.14)--(6.83,2.14);
  \draw[loss,power] (8.52,2.14)--(9.16,2.14);
  \draw[flow,pipe] (5.89,.78)--(7.38,.78);
  \draw[loss,pipe] (7.97,.78)--(9.46,.78);
  \draw[flow,power] (6.95,.78)--(6.25,.78);
  \draw[loss,power] (9.10,.78)--(8.4,.78);
  \draw[drive,fill=white,thick] (7.675,2.14) circle (.44);
  \draw[drive,fill=drive!18] (7.35,1.86)--(7.35,2.42)--(8.08,2.25)--(8.08,2.03)--cycle;
  \node[drive] at (7.675,1.43) {compressor};
  \draw[valve mark] (7.32,.55)--(8.03,1.01)--(8.03,.55)--(7.32,1.01)--cycle;
  \node[text=valvegold!42!black] at (7.675,.32) {expansion valve};
  \draw[drive,fill=drive!5,rounded corners=1.3pt] (7.01,3.35) rectangle (8.34,3.86);
  \fill[drive] (8.34,3.49) rectangle (8.43,3.72);
  \foreach \i in {0,1,2,3} \fill[drive!78] (7.09+.30*\i,3.43) rectangle ++(.23,.35);
  \node[drive,anchor=east] at (6.93,3.60) {battery};
  \draw[drive,power] (7.675,3.35)--(7.675,2.59) node[pos=.28,right=3pt,inner sep=1pt] {work $A$};
  \draw[flow,->,line width=1.58pt] (2.24,1.54)--(4.09,1.54)
    node[midway,above=3pt] {heat $Q$} node[midway,below=4pt,text=black] {room air};
  \draw[loss,->,line width=1.58pt] (11.26,1.54)--(13.11,1.54)
    node[midway,above=3pt] {heat $Q+A$} node[midway,below=4pt,text=black] {room air};
  \definecolor{impRed}{RGB}{221,74,46}
  \definecolor{impGold}{RGB}{246,175,71}
  \definecolor{impBrown}{RGB}{91,40,31}
  \colorlet{impBody}{impRed}
  \colorlet{impLine}{impBrown}
  \tikzset{imp/.style={draw=impLine,fill=impBody,line width=.86pt},
    imp pose/.style={x=1pt,y=1pt,line cap=round,line join=round}}
  \def\ImpHead{%
    \foreach \sign in {-1,1}{
      \begin{scope}[xscale=\sign]
        \draw[imp,fill=impGold!48!white] (6,11)
          .. controls (10,15) and (14,16) .. (14.4,23)
          .. controls (18,19) and (18,10) .. (13,6) -- cycle;
        \draw[imp] (12,2) .. controls (16,2) and (19,3) .. (21,5)
          .. controls (21,-1) and (19,-4) .. (13,-5) -- cycle;
        \fill[impLine!70!impBody] (14,-3)
          .. controls (17,-3) and (19,0) .. (19,1) -- (14,0) -- cycle;
      \end{scope}
    }
    \draw[imp,line width=1pt]
      (-15.6,-1) .. controls (-16.6,8) and (-10,14) .. (-4,14)
      .. controls (-5,15) and (-5,16) .. (-4,17.7)
      .. controls (-2,15) and (2,16.7) .. (4,14)
      .. controls (13,13) and (17,6) .. (15.8,-2)
      .. controls (15,-10) and (8,-14) .. (-1,-14)
      .. controls (-10,-14) and (-15,-9) .. (-15.6,-1);}
  \begin{scope}[shift={(1.21,1.08)},imp pose,scale=.91]
    \definecolor{impBody}{RGB}{99,179,218}
    \definecolor{impLine}{RGB}{25,57,90}
    \draw[impLine,line width=2.65pt] (-7,-11)
      .. controls (-22,-23) and (-31,-11) .. (-27,0);
    \draw[impBody,line width=1.28pt] (-7,-11)
      .. controls (-22,-23) and (-31,-11) .. (-27,0);
    \draw[imp] (-32,-1.3) .. controls (-29,1) and (-27,4) .. (-25,7.8)
      .. controls (-25,4.1) and (-24,1.5) .. (-23,-2.9) -- (-26.5,0) -- cycle;
    \foreach \sign in {-1,1}{
      \begin{scope}[xscale=\sign]
        \draw[imp] (3,-11) .. controls (.4,-18) and (1.9,-21) .. (3.7,-25)
          -- (9.7,-25.4) .. controls (8.5,-20.5) and (8.5,-16) .. (10,-11) -- cycle;
        \draw[imp,fill=impLine] (3,-23.2) -- (10,-23.2)
          .. controls (10.6,-24.3) and (13.8,-24.6) .. (14,-27.7)
          -- (11.4,-27.7) -- (9.35,-25.9) -- (10,-27.7)
          -- (2.6,-27.7) -- cycle;
      \end{scope}
    }
    \draw[imp] (-9,7) .. controls (-14,2) and (-15,-10) .. (-9,-15)
       .. controls (-5,-19) and (8,-18) .. (11,-13.5)
       .. controls (14,-8) and (15,5) .. (8,8) -- cycle;
    \fill[white!74!impBody] (1,-7) ellipse (7.9 and 8.6);
    \draw[imp,fill=impRed,draw=impBrown] (-10,4)
      .. controls (-17,1) and (-11,-11) .. (-18,-18)
      -- (-11,-21) .. controls (-6,-15) and (-8,-7) .. (-3,3) -- cycle;
    \draw[impGold!45!white,line width=1.8pt] (-13.9,-12.3)--(-8.8,-14.8)
       (-15.1,-15.2)--(-10,-17.4);
    \draw[impBrown,line width=.84pt] (-17,-18.7)--(-18.6,-20.7)
       (-14.7,-19.5)--(-16,-21.8) (-12.2,-20.6)--(-13.5,-23);
    \draw[imp,draw=impBrown,fill=impRed] (-13.6,7)
      .. controls (-9,11) and (10,11) .. (14,6.6)
      .. controls (16,-4) and (-15,-5) .. (-13.6,7);
    \draw[impGold!52!white,line width=1.45pt]
      (-10,3.4) .. controls (-6,.3) and (7,-.2) .. (12,4);
    \draw[imp,fill=impBody!80!impLine] (9,1)
       .. controls (13,4) and (18,-4) .. (11,-8.2)
       .. controls (7,-11) and (-5,-6) .. (-8.5,-3.7)
       -- (-5,1.1) .. controls (-.5,-1.2) and (6,-3) .. (9,1);
    \draw[imp] (-11,.9)
       .. controls (-15,3) and (-18,-5.2) .. (-12.2,-8)
       .. controls (-6,-11.6) and (1,-7.5) .. (8,-4.4)
       -- (6,.8) .. controls (1,-1) and (-6,-4.7) .. (-11,.9);
    \foreach \sign in {-1,1}{
      \begin{scope}[xscale=\sign]
        \draw[imp] (5.9,.6)
          .. controls (6.9,3.9) and (11.4,4.2) .. (11.2,2)
          .. controls (14.1,2.6) and (15,.7) .. (13.9,-.7)
          .. controls (16.1,-2.3) and (13,-3.6) .. (12.3,-3.2)
          .. controls (11.9,-5.8) and (8.6,-5.9) .. (6.7,-3.8);
        \draw[impLine,line width=.66pt] (11.2,2)--(10,.9)
          (13.9,-.7)--(12.4,-.8) (12.3,-3.2)--(11.2,-3);
        \draw[flow,line width=1.06pt]
          (18.5,6.8)--(20,3)--(18.7,-.3)--(20.5,-3.7);
      \end{scope}
    }
    \begin{scope}[shift={(.7,18.8)},rotate=-4,scale=1.07]
      \ImpHead
      \draw[white!74!impBody,line width=1.22pt] (-12,6)
        .. controls (-10.6,9) and (-8.6,10.7) .. (-6,11.2);
      \foreach \sign in {-1,1}{
        \begin{scope}[xscale=\sign]
          \draw[impLine,line width=1.4pt] (2.1,8.5)
            .. controls (3.4,5.7) and (6,5.7) .. (8.2,6.5);
          \draw[impLine,line width=1.73pt] (9.3,3.7)--(3.3,1.5)--(9.1,.15);
          \fill[red!35!white] (11,-2.3) ellipse (2.45 and 1.5);
        \end{scope}
      }
      \draw[draw=impLine,line width=.92pt,fill=white]
        (-7.5,-7.4) .. controls (-5.2,-2.2) and (5.2,-2.2) .. (7.5,-7.4)
          .. controls (8.8,-11.1) and (3.3,-9) .. (0,-9)
          .. controls (-3.3,-9) and (-8.8,-11.1) .. (-7.5,-7.4);
      \draw[impLine,line width=.63pt] (-7.4,-7.5) .. controls (-3,-5.8) and (3,-5.8) .. (7.4,-7.5)
        (-4.5,-4.8)--(-4.5,-9.2) (0,-3.8)--(0,-9) (4.5,-4.8)--(4.5,-9.2);
    \end{scope}
    \foreach \x/\y/\a in {-25/26/15,24/30/-8}{
      \begin{scope}[shift={(\x,\y)},rotate=\a]
        \draw[flow,line width=.98pt] (0,-4)--(-1.9,-.3)--(.1,3)--(-1.4,6.6);
      \end{scope}
    }
  \end{scope}
  \begin{scope}[shift={(14.08,1.08)},imp pose,scale=.91]
    \def\ImpDrop#1#2#3#4{%
      \begin{scope}[shift={(#1,#2)},rotate=#3,scale=#4]
        \draw[draw=flow,fill=cyan!40!white,line width=.62pt]
          (0,4) .. controls (-.6,1.5) and (-2.3,-.5) .. (-2.3,-2)
          .. controls (-2.3,-5.4) and (2.5,-5.3) .. (2.5,-2)
          .. controls (2.5,-.25) and (.6,1.6) .. (0,4);
        \draw[white,line width=.84pt] (-1.2,-1.6) .. controls +(-.2,-.55) and +(-.4,.3) .. (-.72,-2.9);
      \end{scope}}
    \draw[impBrown,line width=2.55pt] (11,-13) .. controls (15.7,-23) and (24,-27) .. (30,-25);
    \draw[impRed,line width=1.25pt] (11,-13) .. controls (15.7,-23) and (24,-27) .. (30,-25);
    \draw[imp] (25.8,-21) .. controls (29,-22.4) and (32,-23.3) .. (35,-23.3)
      .. controls (31.9,-25.3) and (30.2,-27.9) .. (29,-29.1) -- (28.9,-25) -- cycle;
    \draw[imp,fill=impRed!81!impBrown] (-6,-9) .. controls (-10,-11) and (-15,-13) .. (-14,-17)
      .. controls (-13.2,-20.3) and (-9,-21.6) .. (-9,-25.4)
      -- (-3,-25.8) -- (-5.7,-17.5) -- (2,-16) -- cycle;
    \draw[imp] (4,-13) .. controls (2,-19) and (7,-20.5) .. (8.5,-25)
      -- (15,-25) .. controls (14,-22) and (9,-18.4) .. (13,-10) -- cycle;
    \foreach \x in {-9,9}{
      \begin{scope}[shift={(\x,-25)}]
        \path[draw=impBrown,fill=impBrown,line width=.8pt]
          (0,1) .. controls (-2,.8) and (-5,.5) .. (-6,-2.8)
          -- (-3.4,-2.8) -- (-1.2,-1) -- (-1.7,-2.8) -- (6.5,-2.8) -- (6,1) -- cycle;
      \end{scope} }
    \draw[imp] (-8,7) .. controls (-8,0) and (-11,-3) .. (-9,-11)
      .. controls (-6.5,-20) and (12,-21) .. (15,-11) .. controls (18,1) and (8.4,6) .. (6,9) -- cycle;
    \fill[impGold!49!white] (-5,1) .. controls (-10,-4) and (-9,-15) .. (.2,-15)
      .. controls (11,-15) and (4,1) .. (-5,1);
    \begin{scope}[shift={(-.3,.1)},xscale=-.88]
      \draw[imp,yscale=.875] (9,2) .. controls (14,0) and (15,-6) .. (15,-11.5)
        .. controls (14.3,-14) and (13.6,-17.3) .. (15.7,-17.2)
        .. controls (15.5,-19.1) and (18,-19) .. (18.4,-17.5)
        .. controls (21.8,-17.6) and (20.7,-13.7) .. (20.2,-11)
        .. controls (20,-4.3) and (19.5,6.3) .. (9.6,6.65);
      \draw[impBrown,line width=.66pt,yscale=.875] (15.7,-17.2)--(16,-15.2)
        (18.4,-17.5)--(18.6,-15.5);
    \end{scope}
    \draw[imp] (11,-5.5) .. controls (22,-4.4) and (31,7) .. (26,21)
      .. controls (25,24) and (21,26) .. (14.1,28.5)
      -- (11,23) .. controls (29,16) and (18.3,2.2) .. (11,2.2);
    \begin{scope}[shift={(-1.7,17.8)},rotate=-11,scale=1.075]
      \ImpHead
      \foreach \s in {-1,1}{ \begin{scope}[xscale=\s]
          \draw[impBrown,line width=1.3pt] (2,7.7) .. controls (3.7,5.3) and (6.6,5.1) .. (9,5.4);
          \draw[draw=impBrown,fill=white,line width=.76pt]
            (1.8,2.4) .. controls (1.3,-3.6) and (9,-4.1) .. (9.4,1.5) -- cycle;
          \fill[impBrown] (4.15,1.8) .. controls (3.9,-2) and (7.7,-2) .. (7.3,1.7) -- cycle;
          \draw[impBrown,line width=1.14pt] (1.55,2.5)--(9.8,1.6);
          \draw[impBrown!88!impRed,line width=.68pt] (4,-3.3)
            .. controls (5.4,-4.2) and (8,-3.8) .. (9,-2.8);
        \end{scope} }
      \draw[fill=impBrown,draw=impBrown,line width=.8pt] (-6.9,-7.4)
        .. controls (-6.1,-4.2) and (-1,-4.4) .. (3.5,-5.6) .. controls (6.3,-6.5) and (7,-9.1) .. (5.9,-10)
        .. controls (4.6,-11.8) and (-8.1,-11.7) .. (-6.9,-7.4);
      \fill[white] (-5.6,-6.9)--(-2.8,-5.8)--(-3.4,-8.55)--cycle;
      \draw[fill=red!46!white,draw=impBrown,line width=.82pt] (-1.7,-9.8)
        .. controls (.4,-7.2) and (4.4,-7.9) .. (4.9,-9.8) .. controls (5.3,-12.3) and (7.9,-12.8) .. (7.1,-15.8)
        .. controls (6,-19.7) and (-.5,-18) .. (-.3,-13.8) .. controls (-.3,-11.6) and (-1.2,-10.2) .. (-1.7,-9.8);
      \draw[impBrown!74!impRed,line width=.67pt] (1.8,-10.1)
        .. controls (2.4,-11.4) and (2.1,-12.8) .. (3.3,-14);
      \ImpDrop{12}{2.4}{10}{.78}
      \ImpDrop{-12}{-.5}{-8}{.75}
    \end{scope}
    \draw[imp] (19.5,25) .. controls (16,27.8) and (9,31.5) .. (4.9,31)
      .. controls (1.5,30.7) and (1.5,28.2) .. (3.4,27.6)
      .. controls (1.6,25.5) and (3,24.1) .. (5.2,24)
      .. controls (5.6,22) and (10.2,21.6) .. (13.1,22)
      .. controls (14.4,21.6) and (16.4,20.1) .. (17.5,19);
    \draw[impBrown,line width=.74pt] (3.4,27.6) .. controls (5,27.6) and (7,27) .. (8,26.5)
      (5.2,24)--(7.4,23.7);
    \draw[draw=impBrown,fill=white,line width=.8pt] (15.8,26.9)
      .. controls (16.7,23.8) and (15.2,21.7) .. (13.7,21.2)
      -- (17.3,18.7) .. controls (19.5,19.8) and (21,24) .. (20.2,25.1) -- cycle;
    \draw[loss,line width=.95pt] (17.8,25.5) .. controls (18.1,23) and (17.3,21.2) .. (15.8,20);
    \ImpDrop{23}{36}{47}{1}
    \ImpDrop{30}{28}{70}{.72}
    \ImpDrop{-22}{35}{-51}{.85}
    \ImpDrop{-21}{-21}{0}{.74}
  \end{scope}
\end{tikzpicture}
\end{center}

We feel a cold draft, yet the air gains exactly the energy lost by the battery,
\[
    \Delta E_{\rm air}=\textcolor{loss}{(Q+A)}-\textcolor{flow}{Q}
    =\textcolor{drive}{A}=-\Delta E_{\rm battery}.
\]

At the expansion valve, adiabatic throttling lowers the pressure
without heat exchange or shaft work. If changes in
kinetic and potential energy are negligible, the specific enthalpy
stays constant while the entropy increases.

In the channel of Figure~\ref{fig:balance}, periodic in $y$, the
traveling shear plays the role of the battery. The stationary layer
around $\Sigma$ corresponds to the room. The return flow supplies
power to the layer through pressure work. Part of this power
increases the outgoing kinetic energy flux. The rest is dissipated
at $\Sigma$.

Write $\av f$ for the integral of $f$ over a cross section divided
by the inlet area. In units with $\av{u_2}=1$, the energy flux
$J_E=(e+p)u_2$ has two contributions,
\[
\av{J_E}=\underbrace{\av{eu_2}}_{\text{kinetic flux }K}
    +\underbrace{\av{pu_2}}_{\text{pressure flux}},\qquad e=\tfrac12|u|^2 .
\]
Choose $0<s<r$ with the cut $y=s$ in the middle half of a gap
between two rows of vortices. A traveling shear approaches
the fixed inlet $\Sigma$ at $y=0$,
\[
    u=(w(y-t),1,0),\qquad p=0,\qquad -r<y<0 .
\]
Let $w$ rise smoothly from zero to a small $d>0$, with the transition
confined to $(-r,-s)$. The layer $|y|<s$ and the return flow from
$s$ back to $-r$ are stationary. Let $W=W(s)=-\av{pu_2}(s)$ be the power
per unit area supplied by pressure to the layer.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,line width=.55pt]
  \path[fill=flow!6,even odd rule]
    (2,0)--(13.45,0) arc(-90:90:2)--(2,4) arc(90:270:2)--cycle
    (2,.88)--(13.45,.88) arc(-90:90:1.12)--(2,3.12) arc(90:270:1.12)--cycle;
  \fill[drive!20] (4.95,3.12) rectangle (9.4,4);
  \foreach \k in {0,...,47}{
    \pgfmathsetmacro{\tint}{6+14*(1-cos(180*\k/47))/2}
    \fill[drive!\tint] ({3.75+.025*\k},3.12) rectangle ({3.78+.025*\k},4);
  }
  \draw[flow!75!black]
    (2,0)--(13.45,0) arc(-90:90:2)--(2,4) arc(90:270:2)--cycle
    (2,.88)--(13.45,.88) arc(-90:90:1.12)--(2,3.12) arc(90:270:1.12)--cycle;
  \foreach \x/\lab in {2.55/{-r},7.05/{-s},11.75/s}{
    \draw[dashed] (\x,3.12)--(\x,4) node[above=1.5pt] {$\lab$};
  }
  \node[drive] at (4.8,4.26) {traveling shear};
  \node at (9.4,4.26) {stationary layer};
  \draw[inlet mark] (9.4,4)--(9.4,3.12);
  \node[text=valvegold!40!black] at (9.06,3.56) {$\Sigma$};
  \draw[drive,line width=1.06pt,->] (9.4,3.12)--(9.4,1.36);
  \node[drive,left] at (9.30,1.36) {loss $d^2/2$};
  \foreach \x in {1.82,4.9,7.84,10.52,12.75}
    \draw[flow,->,line width=1.04pt] (\x-.47,3.56)--(\x+.47,3.56);
  \draw[flow,->,line width=1.04pt] (2,.44) arc(270:211:1.56);
  \draw[flow,->,line width=1.04pt] (13.45,3.56) arc(90:31:1.56);
  \draw[flow,->,line width=1.04pt] (.44,2) arc(180:132:1.56);
  \draw[flow,->,line width=1.04pt] (15.01,2) arc(0:-50:1.56);
  \foreach \x in {2.87,12.58}
    \draw[flow,->,line width=1.04pt] (\x+.68,.44)--(\x-.68,.44);
  \node at (7.72,.44) {kinetic flux drops by $\textcolor{loss}{W}$ on the stationary return};
  \node at (2.55,2.58) {$K=\dfrac12$};
  \node at (7.05,2.58) {$K=\dfrac{1+d^2}2$};
  \node at (11.75,2.58) {$K=\dfrac12+W$};
  \draw[gray,dashed] (11.75,2.05)--(11.75,1.10);
  \node[loss,fill=white,inner sep=1pt] at (11.75,1.81) {pressure work};
  \draw[loss,line width=1.15pt,->] (12.7,1.35)--(10.8,1.35);
  \node[loss,left] at (10.8,1.35) {$+W$};
  \node[loss,right] at (12.7,1.35) {$-W$};
  \node[drive] at (4.8,1.85) {compressor input};
  \node[drive] at (4.8,1.34) {$K(-s)-K(-r)=d^2/2$};
\end{tikzpicture}
\par\medskip
\begin{tikzpicture}[x=.60cm,y=1cm,font=\small,>=Latex,line width=.55pt]
  \fill[flow!5] (0,0) rectangle (13,2.6);
  \fill[drive!20] (3.2,0)--(10.4,0)--(10.4,2.6)--(5.8,2.6)--cycle;
  \begin{scope}[xslant=.60]
    \foreach \k in {0,...,47}{
      \pgfmathsetmacro{\tint}{5+15*(1-cos(180*\k/47))/2}
      \fill[drive!\tint] ({1.52+.035*\k},0) rectangle ({1.56+.035*\k},2.6);
    }
    \draw[flow!70,densely dotted] (1.52,0)--(1.52,2.6) (3.2,0)--(3.2,2.6);
  \end{scope}
  \draw[flow,->,thick] (2.86,.17)--(5.11,2.42)
    node[midway,sloped,above=0pt,text=black] {$\dot y=1$};
  \draw[gray] (0,2.6)--(13,2.6)--(13,0);
  \draw[black!70,dashed] (7.8,0)--(7.8,2.6);
  \draw[inlet mark] (10.4,0)--(10.4,2.6);
  \node[below left=2pt,text=valvegold!40!black] at (10.4,2.6) {$\Sigma$};
  \draw[->] (0,0)--(0,3.26) node[left] {$t$};
  \draw[->] (0,0)--(13.68,0) node[right] {$y$};
  \foreach \x/\v in {0/-r,7.8/-s,10.4/0,13/s}
    \draw (\x,0)--(\x,-.08) node[below] {$\v$};
  \foreach \x/\v in {1.44/{\frac12},6.35/{\frac{1+d^2}2},11.7/{\frac12}}
    \node at (\x,1.30) {$\displaystyle\v$};
  \foreach \a/\b/\titletext in {.10/7.72/{traveling shear},7.88/13/{stationary layer}}
    \draw[gray] (\a,2.79)--(\a,3.02)--(\b,3.02) node[midway,fill=white,text=black] {\titletext}--(\b,2.79);
  \begin{scope}[x=1cm,y=1cm,shift={(9.23,0)}]
    \fill[drive!10] (0,0) rectangle (6.1,.82);
    \draw[gray,densely dashed] (0,0)--(4.18,0) (1.72,.82)--(6.1,.82);
    \draw[line width=1pt] (0,.82)--(1.72,.82);
    \node at (.78,2.26) {at $-s$};
    \node at (.78,1.53) {$\dfrac{1+d^2}2$};
    \draw[flow,->,line width=1.15pt] (1.72,.82)--(1.72,2.65);
    \draw[flow,line width=1.15pt] (1.72,2.65)--(4.18,2.65) node[midway,above=1pt] {kinetic flux $K(s)$};
    \node[flow] at (2.95,2.31) {gain};
    \node[flow,font=\footnotesize] at (2.95,1.84) {$K(s)-K(-s)$};
    \node[flow] at (2.95,1.14) {cold coil};
    \draw[loss,->,line width=1.15pt] (4.18,2.65)--(4.18,0);
    \node[loss,align=center] at (5.18,2.13) {pressure\\flux $-W$};
    \node[loss] at (5.18,1.14) {hot coil};
    \draw[line width=1pt] (4.18,0)--(6.1,0) node[midway,below=1pt] {total at $s$};
    \node at (5.14,.41) {$\frac12$};
    \draw[drive,<->] (.48,0)--(.48,.82) node[midway,right=2pt] {loss $d^2/2$};
  \end{scope}
\end{tikzpicture}
\caption{One period of the channel. At $s$ kinetic energy flows right
and pressure transfers power $W$ to the left. Below, a particle path
and the total flux (left) and the two transfers across the layer
(right), colored as in the air conditioner.}
\label{fig:balance}
\end{figure}

Where does the power $W$ come from? At the smooth cut $s$, the
pressure force per unit area on the layer is $-p\e_2$. Its power
$(-p\e_2)\cdot u=-pu_2$ is the negative of the outward pressure flux.
On the return the opposite force acts at the same velocity.

Between two cuts $a,b$ in the direction of increasing $y$ let
$E_{a,b}$ be the kinetic energy and $D_{a,b}$ the power dissipated,
both per unit inlet area. By \eqref{eq:defect} and zero flux at the walls,
\[
    E_{a,b}=\int_a^b\av e\,\dd y,\qquad E'_{a,b}+D_{a,b}=\av{J_E}(a)-\av{J_E}(b).
\]
Only the shear varies in time and only the layer dissipates. Since $p=0$ in the shear,
\[
\begin{alignedat}{3}
  \text{stationary return}\qquad &&0&=K(s)-K(-r)&&{}-W,\\
  \text{stationary layer}\qquad &&D_{-s,s}&=K(-s)-K(s)&&{}+W,\\
  \text{traveling shear}\qquad &&E'_{-r,-s}&=K(-r)-K(-s).&&
\end{alignedat}
\]
The return supplies $W$ to the layer as its kinetic flux drops
from $1/2+W$ to $1/2$. Adding a constant to $p$ shifts all three
pressure fluxes equally since $\av{u_2}=1$.

When we add the balances, $W$ and $-W$ cancel, as does $K$ at each cut. Thus
\[
    D_{-s,s}=-E'_{-r,-s}=K(-s)-K(-r)=\tfrac12(1+d^2)-\tfrac12=\tfrac12d^2 .
\]
On the torus the pressure term in \eqref{eq:defect} vanishes for every test depending only on time.

What plays the role of the compressor? The shear supplies power
without compression. Since $\dot y=1$, $w(y-t)$ stays constant
along each path. While fluid with tangential speed $d$ leaves at $-s$,
an equal volume enters at $-r$ with zero tangential speed.

Pressure supplies energy to the layer (hot~coil) and advection
carries part of it away (cold~coil). For comparison with one cycle
of duration $\Delta t$, we have per unit inlet area
\[
    D_{-s,s}\,\Delta t
    =\underbrace{W(s)\,\Delta t}_{\textcolor{loss}{\substack{Q+A\\\text{hot coil}}}}
    -\underbrace{\big[K(s)-K(-s)\big]\,\Delta t}_{\textcolor{flow}{\substack{Q\\\text{cold coil}}}}
    =\underbrace{\tfrac12d^2\,\Delta t}_{\textcolor{drive}{\substack{A\\\text{compressor}}}}
    =-\Delta E_{-r,-s}.
\]
Gold marks irreversibility at the valve and at $\Sigma$. The net
heat gained by the air corresponds to the loss of mechanical energy
at $\Sigma$, where the fluid does not expand.

Why is $K(s)>K(-s)$? On the cut $y=s$ between rows accumulating
at $\Sigma$, Section~\ref{sec:stripmoments} yields
\[
    u_2>0,\quad \av{u_2}=1,\quad u_2\not\equiv 1,\qquad
    u_3=0,\quad \av{u_1u_2}=d,\quad e+p=\tfrac12 .
\]
Where $u_2$ is larger, both the mass flux $u_2$ and the normal
kinetic energy per unit mass $u_2^2/2$ are larger. By strict
convexity and Cauchy--Schwarz,
\[
    \av{u_2^3}>\av{u_2}^3=1,\qquad \av{u_1^2u_2}\geq\frac{\av{u_1u_2}^2}{\av{u_2}}=d^2 .
\]
Thus the normal part increases and the tangential part cannot decrease. Since $p=1/2-e$,
\[
    K(s)=\tfrac12\av{u_2^3+u_1^2u_2}>\tfrac12(1+d^2),\qquad
    W(s)=K(s)-\tfrac12>\tfrac12d^2 .
\]

For two cuts in the smooth inlet collar, integrating $\diver(eu)=-u\cdot\nabla p$ yields
\[
    W(s')-W(s)=-\int_s^{s'}\av{u\cdot\nabla p}\dd y=K(s')-K(s).
\]
Thus the total flux $K(s)-W(s)=1/2$ is independent of the cut.
The two transfers $W(s)$ and $K(s)-K(-s)$ oscillate together,
with constant difference $d^2/2$. Neither has a limit as
$s\to0^+$, even on the middle halves of the gaps
(Section~\ref{sec:workcuts}). For smooth cores, however,
\[
    \lim_{n\to\infty}W(2^{-n}s)=W_*(s),\qquad W_*(2s)=W_*(s).
\]
See the \hyperref[sec:dyadicwork]{end of Appendix~\ref*{app:finite}}
for the proof and Figure~\ref{fig:workprofile} for a numerical approximation.

We can compare this balance with Joule's paddle-wheel experiment
\cite[pp.~64--70]{Jou50}. Two lead weights of about $13\,\mathrm{kg}$
each drove brass paddles in a vessel of water (Figure~\ref{fig:joule}).
Joule measured the water temperature before and after twenty descents
of about $1.60\,\mathrm{m}$ each. Between descents he detached the
drum to rewind the cords. He computed the work from the loss of
potential energy of the weights. To correct for heat exchange with
the room, he repeated the temperature measurements over the same
interval with the wheel at rest. In the first series Joule's
corrected mean work per run was $6067.114$ foot-pounds
(about $8.23\,\mathrm{kJ}$), including the correction for the
elasticity of the cord. The mean temperature rise was about
$0.31\,{}^\circ\mathrm C$.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\makeatletter\def\@captype{figure}\makeatother
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,line width=.55pt,
    shell/.style={draw=loss!87!black,fill=loss!27},
    moving/.style={draw=flow!70!black,fill=flow!48},
    fixed/.style={draw=black!80,fill=black!18},
    guide/.style={draw=black!65,line width=.42pt},
    motion/.style={draw=flow,line width=1pt,->}]
  \fill[flow!8] (-2,.35) rectangle (2,3.48);
  \draw[shell] (-2.12,3.5)--(-2.12,.32) arc(180:270:.12)
    --(2,.20) arc(270:360:.12)--(2.12,3.5)--(2,3.5)--(2,.36)--(-2,.36)--(-2,3.5)--cycle;
  \draw[black!75,line width=.8pt] (-2.5,.18)--(2.5,.18);
  \foreach \x in {-1.96,-1.74,...,2.06}
    \draw[black!55,line width=.38pt] (\x,.18)--++(-.12,-.12);
  \draw[fixed] (-.26,.36)--(-.19,.53)--(.19,.53)--(.26,.36)--cycle;
  \draw[moving] (-.085,.52) rectangle (.085,4.98);
  \draw[white,line width=.7pt] (-.032,.54)--(-.032,4.82);
  \foreach \y in {.76,1.42,2.08,2.74}{
    \foreach \s in {-1,1}{
      \begin{scope}[shift={(0,\y)},xscale=\s]
        \draw[moving] (.08,-.075)--(.75,-.075)--(.75,-.145)--(1.58,-.145)
          --(1.58,.145)--(.75,.145)--(.75,.075)--(.08,.075)--cycle;
        \draw[white,line width=.55pt] (.80,.09)--(1.52,.09);
      \end{scope}
    }
    \draw[moving] (-.16,\y-.12) rectangle (.16,\y+.12);
    \fill[flow!90!black] (0,\y) circle (.037);
  }
  \foreach \y in {1.09,1.75,2.41}{
    \foreach \s in {-1,1}{
      \begin{scope}[shift={(0,\y)},xscale=\s]
        \draw[fixed] (.99,-.08) rectangle (2,.08);
        \draw[fixed] (1.88,-.135) rectangle (2,.135);
        \fill (1.94,0) circle (.027);
      \end{scope}
    }
  }
  \node[flow] at (-1.12,3.17) {water};
  \draw[shell] (-2.23,3.43) rectangle (2.23,3.55);
  \foreach \x in {-2.06,2.06} \draw[fixed] (\x-.07,3.55) rectangle (\x+.07,3.62);
  \draw[fixed] (-.24,3.43) rectangle (.24,3.69);
  \draw[moving] (-.085,3.42) rectangle (.085,3.72);
  \draw[shell] (1.55,3.43) rectangle (1.91,3.68);
  \draw[rounded corners=1.2pt,fill=white] (1.652,3.04) rectangle (1.808,4.67);
  \draw[loss,line width=1.25pt] (1.73,3.04)--(1.73,4.18);
  \filldraw[draw=loss!80!black,fill=loss!85] (1.73,3.05) circle (.094);
  \foreach \y in {3.79,3.89,...,4.59}
    \draw[black!80,line width=.38pt] (1.808,\y)--++(-.05,0);
  \draw[black!70,dashed] (-.74,4.14) arc (180:0:.74 and .23);
  \draw[motion] (-.74,4.14) arc (180:334:.74 and .23);
  \draw[guide] (-.09,4.59)--(-1.00,4.59) node[left,text=black] {shaft};
  \draw (-5.98,5.23)--(0,5.23);
  \draw[fixed] (-.60,4.79) arc (180:360:.60 and .12)--(.60,4.9)--(-.60,4.9)--cycle;
  \draw[fixed] (-.47,4.88) arc (180:360:.47 and .095)--(.47,5.45)--(-.47,5.45)--cycle;
  \foreach \y in {4.96,5.055,...,5.42}
    \draw[black!80] (-.47,\y) arc (180:360:.47 and .095);
  \draw[fixed] (-.60,5.43) arc (180:360:.60 and .12)--(.60,5.54)--(-.60,5.54)--cycle;
  \draw[fixed,fill=black!7] (0,5.54) ellipse (.60 and .12);
  \draw[moving] (0,5.54) ellipse (.14 and .048);
  \node at (0,5.98) {drum};
  \draw (0,5.055)--(5.98,5.055);
  \path (-7.90,1)--(7.90,1);
  \definecolor{impRed}{RGB}{221,74,46}
  \definecolor{impGold}{RGB}{246,175,71}
  \definecolor{impBrown}{RGB}{91,40,31}
  \colorlet{impBody}{impRed}
  \colorlet{impLine}{impBrown}
  \tikzset{imp/.style={draw=impLine,fill=impBody,line width=.86pt},
    imp pose/.style={x=1pt,y=1pt,line cap=round,line join=round}}
  \def\ImpHead{%
    \foreach \sign in {-1,1}{
      \begin{scope}[xscale=\sign]
        \draw[imp,fill=impGold!48!white] (6,11)
          .. controls (10,15) and (14,16) .. (14.4,23)
          .. controls (18,19) and (18,10) .. (13,6) -- cycle;
        \draw[imp] (12,2) .. controls (16,2) and (19,3) .. (21,5)
          .. controls (21,-1) and (19,-4) .. (13,-5) -- cycle;
        \fill[impLine!70!impBody] (14,-3)
          .. controls (17,-3) and (19,0) .. (19,1) -- (14,0) -- cycle;
      \end{scope}
    }
    \draw[imp,line width=.84pt]
      (-15.6,-1) .. controls (-16.6,8) and (-10,14) .. (-4,14)
      .. controls (-5,15) and (-5,16) .. (-4,17.7)
      .. controls (-2,15) and (2,16.7) .. (4,14)
      .. controls (13,13) and (17,6) .. (15.8,-2)
      .. controls (15,-10) and (8,-14) .. (-1,-14)
      .. controls (-10,-14) and (-15,-9) .. (-15.6,-1);}
  \foreach \s/\y in {-1/4.45,1/4.275}{
    \begin{scope}[xscale=\s]
      \begin{scope}[shift={(5.98,\y)}]
        \draw[fixed] (0,0) circle (.78);
        \draw[fill=white,draw=black!75] (0,0) circle (.67);
        \foreach \a in {0,60,...,300}
          \draw[black!55,line width=1.35pt] (\a:.19)--(\a:.67);
        \draw[fixed] (0,0) circle (.22);
        \fill[black!80] (0,0) circle (.066);
        \draw[line width=.7pt] (0,.78) arc (90:17:.78);
      \end{scope}
      \draw[line width=.7pt] (6.20,\y)--(6.20,2.07);
      \draw[motion] (3.03,\y+.78)--(4.24,\y+.78);
      \begin{scope}[yshift=-.30cm]
        \draw (6.20,2.26) circle (.11);
        \draw[fixed] (5.77,1.19) arc(180:360:.43 and .105)
           --(6.63,2.14)--(5.77,2.14)--cycle;
        \draw[fill=black!6] (6.2,2.14) ellipse (.43 and .105);
        \draw[white,line width=1.6pt] (5.92,1.21)--(5.92,2.025);
        \draw[loss,->,line width=1.05pt] (7.63,2.51)--(7.63,.99);
      \end{scope}
      \begin{scope}[shift={(6.20,1.84)},imp pose,scale=.76]
        \tikzset{imp/.append style={line width=.73pt}}
        \def\Grip{%
          \draw[imp] (4,2.2)
            .. controls (2,4.7) and (-2.1,4.6) .. (-3,3)
            .. controls (-4.1,2.4) and (-4.1,1) .. (-3.2,.55)
            .. controls (-4.5,-.4) and (-3.9,-1.6) .. (-3,-2)
            .. controls (-3.3,-4) and (2.9,-4.2) .. (4,-2.1);
          \draw[impLine,line width=.57pt] (-3.2,.55)--(-1.1,.55)
            (-3,-2)--(-1.2,-2) (2.8,1.85) .. controls (.3,1) and (1.5,-.8) .. (2.1,-1);}
        \draw[impLine,line width=2.23pt] (18,4)
          .. controls (28,-9) and (43,-11) .. (40,1.4);
        \draw[impBody,line width=1.04pt] (18,4)
          .. controls (28,-9) and (43,-11) .. (40,1.4);
        \draw[imp] (36,-1.6) -- (38,9.4) -- (45,.7) -- (40,1.8) -- cycle;
        \draw[imp,fill=impBody!78!impLine] (12,3)
          .. controls (5,3) and (-4.8,4.2) .. (-7,.2)
          .. controls (-9,-4.9) and (-10,-7) .. (-14,-10)
          -- (-10,-14) .. controls (-6,-13) and (-3,-8) .. (-1.2,-4.4)
          .. controls (4,-6.6) and (14,-5.3) .. (15,-2) -- cycle;
        \draw[imp,fill=impLine] (-14,-8.6)
          .. controls (-17,-6.9) and (-20,-8.1) .. (-21,-10.8)
          -- (-19,-12.2)--(-16.6,-12.3)--(-17.8,-13.45)
          -- (-13,-17.5)--(-8.8,-13.1)--cycle;
        \ifnum\s=1
          \draw[imp] (16,18) .. controls (10,16) and (9,19) .. (3.5,25.1)
            -- (2,20.8) .. controls (6,12) and (10,10) .. (17,11);
          \begin{scope}[shift={(0,22.8)}]\Grip\end{scope}
        \else
          \draw[imp] (16,19) .. controls (9,14) and (7,14) .. (3,18)
            -- (1,13) .. controls (8,5) and (12,8) .. (18,10);
          \begin{scope}[shift={(0,15.5)}]\Grip\end{scope}
        \fi
        \draw[imp] (14.2,22)
          .. controls (9,16) and (6,7.4) .. (7,2)
          .. controls (8,-3.6) and (17,-4.5) .. (21.9,.4)
          .. controls (26.6,5.2) and (28,16) .. (25,21) -- cycle;
        \fill[impGold!50!white] (15.5,17.4)
          .. controls (10,15.2) and (5,4) .. (10,1.5)
          .. controls (21,-3) and (22.3,11.8) .. (15.5,17.4);
        \draw[imp] (19,2.4) .. controls (12,4.1) and (5,5.5) .. (3,1.3)
          .. controls (1.8,-2.8) and (4,-9) .. (3.3,-14.1)
          -- (9.3,-14.5) .. controls (10,-11) and (10,-7) .. (9.1,-3.4)
          .. controls (15,-5.5) and (18.8,-4.1) .. (21,-1);
        \draw[imp,fill=impLine] (3.2,-12.6)
          .. controls (-1.3,-13) and (-2,-15.2) .. (-2,-18.6)
          -- (.8,-18.9) -- (3,-17.2) -- (2.2,-19.1)
          -- (9.8,-20) -- (10,-13.5) -- cycle;
        \ifnum\s=1
          \draw[imp] (24,17.2)
            .. controls (16.8,18) and (14,7.4) .. (3.4,16.1)
            -- (2.5,10.8) .. controls (10.5,1.5) and (21.6,6.7) .. (25,11);
          \begin{scope}[shift={(0,13.4)}]\Grip\end{scope}
        \else
          \draw[imp] (24,17) .. controls (33,14) and (43,19) .. (48.7,25.3)
            -- (53.1,22.4) .. controls (44,11.5) and (35,8) .. (25,10);
          \begin{scope}[shift={(51.2,24.3)},rotate=-27]
            \draw[imp] (-2.8,-.8)
              .. controls (-5,1.2) and (-6.4,3.5) .. (-5.3,4.6)
              .. controls (-4.4,5.2) and (-3.5,4.5) .. (-2.3,3.1)
              .. controls (-4,9.3) and (-1.1,10.1) .. (-.1,5.2)
              .. controls (.2,11) and (3.2,10.1) .. (2.6,4.8)
              .. controls (5.9,9.3) and (7,6) .. (5.1,2.3)
              .. controls (4.7,.7) and (4,-.7) .. (2.6,-1.2);
            \draw[impLine,line width=.55pt] (-2.3,3.1) .. controls (-1.2,3.8) and (.1,2.4) .. (.3,1.5);
            \draw[impLine,line width=.7pt] (-6,8) .. controls (-5,10) and (-3,11.7) .. (-1.5,12.2)
               (7,10) .. controls (8,9) and (9,7) .. (9,5);
          \end{scope}
        \fi
        \ifnum\s=1
          \begin{scope}[shift={(24.8,31)},rotate=8]
            \ImpHead
            \foreach \sign in {-1,1}{
              \begin{scope}[xscale=\sign]
                \draw[impLine,line width=1.04pt] (2,10.3)
                  .. controls (4,8.2) and (7,8.2) .. (9.3,8.6);
                \draw[imp,fill=white] (5.3,1.7) ellipse (4.4 and 4.9);
                \fill[impLine] (4.1,.1) ellipse (1.88 and 2.6);
                \fill[white] (3.55,1.12) circle (.69);
              \end{scope}
            }
            \draw[imp,fill=impLine] (-4.8,-9)
              .. controls (-4.3,-4) and (5.1,-3.3) .. (5.4,-8.7)
              .. controls (5.7,-11.9) and (-5,-12.2) .. (-4.8,-9);
            \fill[red!50!white] (-3.1,-9.9) .. controls (-1,-7.6) and (2,-8) .. (3.3,-9.8)
              .. controls (1.1,-10.7) and (-1.4,-10.7) .. (-3.1,-9.9);
            \draw[flow,line width=.65pt,fill=cyan!30] (11,-5.5)
              .. controls (7,-5.4) and (10,-1.4) .. (11,.6)
              .. controls (12,-1.4) and (15,-5.4) .. (11,-5.5);
          \end{scope}
        \else
          \begin{scope}[shift={(24.1,31.5)},rotate=-9]
            \ImpHead
            \foreach \sign in {-1,1}{
              \begin{scope}[xscale=\sign]
                \draw[impLine,line width=.95pt] (3,8.2) .. controls (4,9.5) and (7,10.3) .. (9,8.7);
                \draw[impLine,line width=1.42pt] (2.7,1.7) .. controls (4.9,6.5) and (8,6) .. (10,2.9);
                \fill[red!45!white] (11,-1.6) ellipse (2.2 and 1.3);
              \end{scope}
            }
            \draw[imp,fill=impLine] (-8.5,-1.5)
              .. controls (-4,-2.7) and (5,-2.9) .. (8.6,-1.2)
              .. controls (6,-14.9) and (-5,-15) .. (-8.5,-1.5);
            \fill[white] (-6.85,-2.4)--(-3.4,-3)--(-5,-6) -- cycle
              (6.6,-2.5)--(3.6,-3)--(5,-6) -- cycle;
            \fill[red!47!white] (-4.1,-8.6)
              .. controls (-2.6,-6.7) and (2,-6.5) .. (4.4,-8.7)
              .. controls (2,-11.4) and (-1.7,-11.5) .. (-4.1,-8.6);
          \end{scope}
        \fi
      \end{scope}
    \end{scope}
    \node at (6.2*\s,.35) {lead weight};
  }
  \draw[guide] (-5.32,4.45)--(-4.67,4.45) node[right,text=black] {pulley};
  \draw[guide] (1.81,4.32)--(2.46,4.32) node[right,text=black] {thermometer};
  \draw[guide] (-1.37,2.74)--(-2.55,2.74) node[left,text=flow] {rotating paddles};
  \draw[guide] (1.32,2.41)--(2.55,2.41) node[right,text=black] {fixed vanes};
  \draw[guide] (2.07,1.09)--(2.55,1.09) node[right,text=black] {copper vessel};
  \foreach \x/\y in {-1.37/2.74,1.32/2.41,2.07/1.09}
    \fill[black!85] (\x,\y) circle (.038);
\end{tikzpicture}
\caption{Joule's apparatus (schematic, see \cite[Plate~VII]{Jou50}).
The cords unwind from opposite sides of the drum. The fixed
vanes keep the water from turning as a whole with the paddles.
We assume the devils have negligible mass.}
\label{fig:joule}
\end{minipage}
\par\medskip

The traveling shear in Figure~\ref{fig:balance} plays the role of
the falling weights. If the fluid retained
all the energy dissipated at $\Sigma$, it would gain $d^2\Delta t/2$
in internal energy per unit inlet area. The pressure work
$W(s)\Delta t$ can be much larger, but cancels between the layer
and the return. The Euler equations describe only the mechanical balance.

How can we realize the drop $d^2/2$ in total flux while matching mass
and momentum on every part of $\Sigma$? By \eqref{eq:jumpwork} a single
jump cannot suffice.

\subsection{A vortex sheet at the critical exponent}\label{sec:sheet}
Consider the following periodic version of the vortex sheet as in \cite[Section~5]{ChS14}:
\[
    u_{\rm sheet}=\chi(y)\e_1,\qquad \chi=\one_{(0,1/2)},\qquad p=0 .
\]
Here $\one_A$ denotes the indicator of $A$. For $q>0$ we average
$|\delta_{\ell\omega}v|^q$ over positions and directions to obtain
the \emph{$q$-th order structure function} of $v$ \cite[(1)]{ChS23},
\[
    \av{F}_\omega=\frac1{4\pi}\int_{\mathbb S^2}F(\omega)\dd S(\omega),\qquad
    S_q(v,\ell)=\int_{\T^3}\av{|\delta_{\ell\omega}v|^q}_\omega\dd\mathbf{x} .
\]
For $0<\ell<1/2$ the increment has length one precisely when the
segment crosses a sheet. The two sheets therefore contribute
\[
    S_q(u_{\rm sheet},\ell)=2\ell\av{|\omega\cdot\e_2|}_\omega=\ell .
\]
The bound in \eqref{eq:cet} need not decay. Yet $\chi^2=\chi$, so
\[
    \Pi_\ell(u_{\rm sheet})=-\chi_\ell'(\chi_\ell-\chi_\ell^2)
    (\e_1\otimes\e_2):(\e_1\otimes\e_1)=0 .
\]

The gradient of the shear differentiates in the normal direction,
whereas the stress acts in the tangential direction. We will see
the same cancellation at the curved walls of the stationary fluid
in Proposition~\ref{prop:jumps}.

We compare the sheet with the solution of Theorem~\ref{thm:rectangle}
constructed at the end of this section. Its traveling shears border
fluid at rest. Fix a small ball $B$ centered in the relative interior
of the dissipative rectangle $\Sigma$. For $q>2$ and
$|\omega\cdot\e_3|\leq1/2$ the planar displacement has length
comparable to $\ell$. By Proposition~\ref{prop:lower} and the Besov bound,
\[
    \ell\lesssim_q\int_B|\delta_{\ell\omega}u_1|^q\dd\mathbf{x}
    \leq\int_{\T^3}|\delta_{\ell\omega}u|^q\dd\mathbf{x}\lesssim_q\ell .
\]
The upper bound holds in every direction. Thus
$S_q(u(t),\ell)\sim_q\ell$ as $\ell\to0$, uniformly in time.

To measure how much of the fluid contributes to the moments,
Cheskidov and Shvydkoy \cite[(18)--(19)]{ChS23} compare two different
orders $0<p<q$. Writing $S_q=S_q(v,\ell)$, their volume factor and
intermittency dimension are
\[
    V_{q,p}(\ell)=\left(\frac{S_p^q}{S_q^p}\right)^{1/(q-p)},
    \qquad D_{q,p}(\ell)=3-\frac{\log V_{q,p}(\ell)}{\log\ell}.
\]
For the sheet the fraction of nonzero increments is $V_{q,p}(\ell)=\ell$,
so $D_{q,p}(\ell)=2$ for $0<\ell<1/2$. For our flow and $2<p<q$,
$V_{q,p}(\ell)\sim_{q,p}\ell$ and $D_{q,p}(\ell)\to2$ as $\ell\to0$.

\subsubsection*{An analogy with inelastic collisions}
How does a shock dissipate energy? Consider the inviscid Burgers
equation on the line. Let $a>b$ be the velocities on the two sides
of a shock moving with speed $c$,
\[
    \partial_t v+\partial_x\frac{v^2}{2}=0,\qquad v(t,x)=
    \begin{cases}
        a&x<ct,\\
        b&x>ct.
    \end{cases}
\]
Matching the flux across the shock yields the Rankine--Hugoniot condition
\[
    \frac{a^2}{2}-ca=\frac{b^2}{2}-cb,\qquad c=\frac{a+b}{2},\qquad a-c=c-b>0 .
\]
In the frame of the shock the particles approach from opposite
sides at equal speeds. With uniform initial mass density, equal
masses arrive from the two sides in each time interval. In the
sticky particle description (see, for example, \cite[Section~6]{ED15}),
they collide and stick together. For two particles of unit mass, conservation
of momentum forces their common velocity to be $(a+b)/2$, exactly
the speed of the shock. They lose the kinetic energy of their
relative motion,
\[
    a+b=2c,\qquad e_{\rm rel}=\frac{a^2+b^2}{2}-c^2=\frac14(a-b)^2 .
\]
In Figure~\ref{fig:burgers} take $a=3$, $b=1$ and $\tau>0$.
The particle starting at $-\tau$ catches the one starting at
$\tau$ at time $\tau$, since $-\tau+3\tau=\tau+\tau=2\tau$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,line width=.55pt]
  \begin{scope}[shift={(1.86,0)}]
    \begin{scope}
      \clip (-1.60,0) rectangle (4.3,3.12);
      \foreach \r in {.5,1.5,2,2.5,3,3.5,4,4.5,5,5.5,6}{
        \draw[flow!22] (-1.32*\r,0)--(2.64*\r,2*\r)--(1.32*\r,0);
      }
    \end{scope}
    \draw[->] (-1.67,0)--(4.44,0) node[right] {$x$};
    \draw[->] (-1.65,0)--(-1.65,3.38) node[above] {$t$};
    \draw[gray,densely dashed] (-1.65,2)--(2.64,2)--(2.64,0);
    \node[left] at (-1.65,2) {$\tau$};
    \node[below=2pt] at (0,0) {$0$};
    \node[below=2pt] at (2.64,0) {$2\tau$};
    \draw[loss!65,line width=1pt] (0,0)--(2.64,2);
    \foreach \x/\lab in {-1.32/{-\tau},1.32/{\tau}}{
      \draw[flow,line width=1.2pt] (\x,0)--(2.64,2);
      \draw[flow,->,line width=1.2pt] (\x,0)--({.5*\x+1.32},1);
      \fill[flow] (\x,0) circle (.073) node[below=2pt,text=black] {$\lab$};
    }
    \node[flow,fill=white,inner sep=1pt] at (-.10,1.2) {$v=3$};
    \node[flow,fill=white,inner sep=1pt] at (3.42,1.04) {$v=1$};
    \draw[loss,->,line width=1.55pt] (2.64,2)--(4.224,3.2);
    \fill[loss] (2.64,2) circle (.093);
    \node[loss,fill=white,inner sep=1pt] at (2.58,2.90) {$c=2$};
  \end{scope}
  \begin{scope}[shift={(6.95,0)}]
    \node at (2.55,3.09) {two unit masses};
    \node at (5.28,3.09) {momentum};
    \node at (7.58,3.09) {kinetic energy};
    \draw[black!55] (0,2.76)--(8.8,2.76) (0,-.07)--(8.8,-.07);
    \draw[black!22] (0,1.38)--(8.8,1.38);
    \node at (.53,2.06) {$t\geq\tau$};
    \node at (.53,.59) {$t=0$};
    \foreach \x/\speed in {1.27/3,3.05/1}{
      \filldraw[draw=flow,fill=flow!25,line width=.85pt] (\x,.53) circle (.153);
      \draw[flow,->,line width=1.05pt] (\x+.21,.53)--(\x+.21+.42*\speed,.53)
        node[midway,above=1pt] {$\speed$};
    }
    \foreach \s in {-1,1}
      \filldraw[draw=loss,fill=loss!25,line width=.85pt] (3.10+.153*\s,1.96) circle (.153);
    \draw[loss,->,line width=1.05pt] (3.46,1.96)--(4.30,1.96) node[midway,above=1pt] {$2$};
    \node at (5.28,.59) {$3+1=4$};
    \node at (7.08,.59) {$\tfrac92+\tfrac12=5$};
    \node at (5.28,2.06) {$2\cdot2=4$};
    \node[loss] at (7.08,2.06) {$2^2=4$};
    \node[loss,fill=white,inner sep=2pt] at (7.08,1.38) {loss $1$};
  \end{scope}
  \definecolor{impRed}{RGB}{221,74,46}
  \definecolor{impGold}{RGB}{246,175,71}
  \definecolor{impBrown}{RGB}{91,40,31}
  \colorlet{impBody}{impRed}
  \colorlet{impLine}{impBrown}
  \tikzset{imp/.style={draw=impLine,fill=impBody,line width=.59pt},
    imp pose/.style={x=1pt,y=1pt,line cap=round,line join=round}}
  \def\ImpHead{%
    \foreach \sign in {-1,1}{
      \begin{scope}[xscale=\sign]
        \draw[imp,fill=impGold!48!white] (6,11)
          .. controls (10,15) and (14,16) .. (14.4,23)
          .. controls (18,19) and (18,10) .. (13,6) -- cycle;
        \draw[imp] (12,2) .. controls (16,2) and (19,3) .. (21,5)
          .. controls (21,-1) and (19,-4) .. (13,-5) -- cycle;
        \fill[impLine!70!impBody] (14,-3)
          .. controls (17,-3) and (19,0) .. (19,1) -- (14,0) -- cycle;
      \end{scope}
    }
    \draw[imp,line width=.68pt]
      (-15.6,-1) .. controls (-16.6,8) and (-10,14) .. (-4,14)
      .. controls (-5,15) and (-5,16) .. (-4,17.7)
      .. controls (-2,15) and (2,16.7) .. (4,14)
      .. controls (13,13) and (17,6) .. (15.8,-2)
      .. controls (15,-10) and (8,-14) .. (-1,-14)
      .. controls (-10,-14) and (-15,-9) .. (-15.6,-1);}
  \begin{scope}[shift={(15.20,1.38)},imp pose,scale=.647]
    \draw[imp] (-15,.8)
      .. controls (-15,9.5) and (-11,15.6) .. (-3,16)
      .. controls (8,16.8) and (14,12.3) .. (14,.7) -- cycle;
    \fill[impGold!50!white] (-8,1.25)
      .. controls (-9,13) and (5,11.5) .. (5,1.25)--cycle;
    \draw[imp] (11,12.8) .. controls (14.5,11.6) and (19,6) .. (17,2)
      --(10.9,2) .. controls (12.5,6) and (7.8,6.4) .. (7.2,9.9);
    \begin{scope}[shift={(10.1,1)}]
      \draw[imp] (-4.4,1)
        .. controls (-4.6,-2.9) and (-1.9,-4.1) .. (-.6,-2.5)
        .. controls (.9,-4.5) and (3.4,-3.8) .. (3.8,-2.1)
        .. controls (6.1,-3.5) and (7.5,-1.8) .. (7.1,1.3)
        .. controls (5.9,6.6) and (-3.3,6.1) .. (-4.4,1);
      \draw[impLine,line width=.56pt] (-.6,-2.5)--(-.6,.4) (3.8,-2.1)--(3.8,.5);
    \end{scope}
    \begin{scope}[shift={(-1,25.6)},rotate=8,scale=1.07]
      \ImpHead
      \draw[impLine,line width=1.05pt] (2,7)
        .. controls (4,5.4) and (7,6.45) .. (9.6,8.9);
      \draw[imp,fill=white] (5.05,1) ellipse (4.32 and 4.32);
      \fill[impLine] (3.25,1.19) ellipse (2.08 and 2.66);
      \fill[white] (2.64,2.4) circle (.77);
      \draw[impLine,line width=.98pt] (-4,-9.3)
        .. controls (-.6,-5.9) and (1,-8.9) .. (5.1,-6.6);
      \draw[imp,fill=white,line width=.5pt] (.6,-7.9)--(4.1,-7.3)--(2.7,-10.9)--cycle;
      \draw[impLine,line width=.7pt] (6.1,-5.1) .. controls (7.4,-5.5) and (7.8,-6.4) .. (7.8,-7);
      \draw[impLine,line width=2.55pt] (-15.2,-6.5)--(-25,-18.4);
      \draw[impGold,line width=1.07pt] (-15.2,-6.5)--(-25,-18.4);
      \draw[imp,fill=impGold,line width=.93pt] (-10.1,1.5) circle[radius=10.8];
      \draw[imp,fill=flow!11,line width=.69pt] (-10.1,1.5) circle[radius=8.94];
      \draw[imp,fill=white,line width=.65pt] (-10.3,1.54) ellipse (7.2 and 7.65);
      \fill[impLine] (-12.92,1.51) ellipse (4.23 and 5.1);
      \fill[white] (-14.3,4.12) circle (1.51) (-11.7,2.5) circle (.73);
      \draw[white,line width=1.26pt] (-6.8,8.3) .. controls (-4.9,7.3) and (-3.5,5.6) .. (-3,3.75);
    \end{scope}
    \draw[imp] (-11.4,6.6)
      .. controls (-11.1,3.6) and (-19,-2.4) .. (-22,2)
      --(-19,7) .. controls (-17,6.5) and (-14.9,11) .. (-14,11.8);
    \begin{scope}[shift={(-18.5,6.4)},rotate=-20]
      \draw[imp] (2.8,1.7)
        .. controls (2.4,4.7) and (-2,5.5) .. (-2.9,3.5)
        .. controls (-4.5,3.4) and (-5,1.2) .. (-4,.5)
        .. controls (-5.5,-.4) and (-4.5,-2.3) .. (-3.5,-2.4)
        .. controls (-3.6,-4.4) and (1.7,-4.8) .. (2.9,-1.7);
      \draw[impLine,line width=.58pt] (-4,.5)--(-1.95,.6)
        (-3.5,-2.4)--(-1.5,-2.3) (2.5,2.1) .. controls (-.9,2.8) and (-1,.4) .. (.1,-.2);
    \end{scope}
  \end{scope}
  \begin{scope}[shift={(.21,-3.75)},
    velocity/.style={flow,-{Latex[length=1.8mm,width=1.35mm]},line width=.9pt}]
    \fill[flow!5] (0,0) rectangle (5.96,2.46);
    \draw[->] (0,-1.42)--(0,2.57) node[above] {$y$};
    \draw[->] (0,-1.38)--(6.09,-1.38) node[right] {$x$};
    \draw[loss,line width=1.2pt] (0,0)--(5.96,0) node[right] {$\Sigma$};
    \node[left] at (0,0) {$0$};
    \foreach \x in {.31,.85,1.39,1.93,3.83,4.37,4.91,5.45}
      \draw[velocity] (\x,-1.09)--++(.2,.81);
    \node[flow] at (2.98,-.68) {$(d,1)$};
    \foreach \n/\h/\radius in {1/1.24/2.35,2/.62/1.52,3/.31/1.14,4/.155/.76}{
      \pgfmathtruncatemacro{\last}{2^\n-1}
      \draw[flow!16,thin] (0,\h)--(5.96,\h);
      \foreach \j in {0,...,\last}{
        \pgfmathsetmacro{\xc}{5.96*(\j+2/3)/(2^\n)}
        \foreach \sign/\col in {-1/black!63,1/flow}{
          \begin{scope}[shift={(\xc+.24*\sign*\h,\h)},xscale=\sign]
            \fill[\col] (0,0) circle[radius=\radius pt];
            \ifnum\n<3
              \draw[\col,line width=.6pt,-{Latex[length=.092*\h cm,width=.084*\h cm]}]
                (55:.18*\h) arc[start angle=55,end angle=349,radius=.18*\h];
            \fi
          \end{scope}
        }
      }
    }
    \foreach \j in {0,...,11}{
      \pgfmathsetmacro{\phase}{60*\j-30}
      \draw[velocity] ({5.96*(\j+.5)/12},1.67)
        --++({.24*sin(\phase)},{.53-.16*cos(\phase)+.08*sin(\phase)});
    }
  \end{scope}
  \begin{scope}[shift={(6.95,-3.75)}]
    \node at (.87,1.71) {at $\Sigma$};
    \node at (2.70,1.71) {mass flux};
    \node at (5.15,1.71) {momentum flux};
    \node at (7.58,1.71) {energy flux};
    \draw[black!55] (0,1.38)--(8.8,1.38) (0,-1.38)--(8.8,-1.38);
    \draw[black!22] (0,0)--(8.8,0);
    \foreach \y/\side in {.69/outgoing,-.69/incoming}{
      \node at (.87,\y) {\side};
      \node at (2.70,\y) {$1$};
      \node at (5.15,\y) {$(d,1)$};
    }
    \node[loss] at (7.58,.69) {$\tfrac12$};
    \node[loss,fill=white,inner sep=2pt] at (7.58,0) {loss $d^2/2$};
    \node at (7.58,-.69) {$\tfrac12(1+d^2)$};
  \end{scope}
\end{tikzpicture}
\caption{\emph{Burgers shock (top).} In the $(x,t)$-plane the paths
merge at $(2\tau,\tau)$ and follow $x=2t$. The pair loses one unit
of kinetic energy at fixed momentum. The devil has ruled out a rounding error.\newline
\emph{Stationary pseudo-shock for Euler (bottom).} Fluid crosses $\Sigma$
while rows of counter-rotating vortex pairs accumulate there
(four rows shown, cores enlarged). The velocity arrows in the
$(x,y)$-plane are schematic. The table compares the weak normal fluxes
across $\Sigma$. The energy flux includes pressure work.}
\label{fig:burgers}
\end{figure}

We now compute the rate of energy dissipation at the shock. For smooth
$v$, multiplication by $v$ yields
$\partial_t(v^2/2)+\partial_x(v^3/3)=0$. Thus the net energy
flux into the moving shock is
\[
    \left(\frac{a^3}{3}-c\frac{a^2}{2}\right)-\left(\frac{b^3}{3}-c\frac{b^2}{2}\right)
    =\frac{(a-b)^3}{12}=\frac13(a-b)e_{\rm rel} .
\]
Let $h=(a-b)/2$. In the shock frame the incoming velocities are
$h$ and $-h$. At unit initial density, a mass $h\dd t$ arrives
from each side. The respective rates of energy loss are therefore
\[
    \underbrace{2h\cdot\tfrac12h^2}_{\text{sticking particles}}=h^3,
    \qquad
    \underbrace{(a-b)^3/12}_{\text{Burgers entropy}}=\tfrac23h^3 .
\]
For the particles we count the incoming mass, whereas the Burgers
entropy is $v^2/2$ per unit length. For $a=3$ and $b=1$
the rates are $1$ and $2/3$, respectively.

We look for the same product of approach speed and relative kinetic
energy in incompressible Euler. Are pairs with large velocity
differences approaching or separating? For velocities $a=v(\mathbf{x})$ and
$b=v(\mathbf{x}+\ell\omega)$ we again have $e_{\rm rel}=|b-a|^2/4$.
At smooth points the distance between the particles changes at
rate $\dot\ell=\omega\cdot(b-a)$. For each $0<\ell<1/2$ and almost
every center $\mathbf{x}$, incompressibility yields
\[
    \av{\dot\ell}_\omega=\frac1{4\pi\ell^2}\int_{\partial B_\ell(\mathbf{x})}v\cdot n\dd S=0 ,
\]
where $n$ is the outward unit normal. Indeed,
$\nabla\one_{B_\ell}=-n\mathcal H^2\restr\partial B_\ell$ and
$(\diver v)*\one_{B_\ell}=0$. Fubini's theorem identifies the
surface integral for almost every center at each fixed radius.
Since $\int_{\partial B_\ell}n\dd S=0$, the rates of approach and
separation balance. Do they still balance when weighted by
$e_{\rm rel}$?

For the sheet, reflection in $\omega_1$ reverses $\dot\ell$ and
preserves $e_{\rm rel}$. In the channel, approaching pairs carry
more relative kinetic energy inwards than separating pairs carry
outwards. Indeed, for all sufficiently small $\ell>0$,
\[
    4\int_{\T^3}\av{\dot\ell\,e_{\rm rel}}_\omega\dd\mathbf{x}
      =\int_{\T^3}\av{(\omega\cdot\delta_{\ell\omega}v)|\delta_{\ell\omega}v|^2}_\omega\dd\mathbf{x}=\begin{cases}
          0&v=u_{\rm sheet},\\
          -\tfrac43 a_*|I|\ell+\tfrac12a_*\ell^2&v=u(t).
      \end{cases}
\]
We derive the second identity in Section~\ref{sec:signed}
from the loss $-E'=a_*|I|$ and the width $|I|$ of the incoming stream.

The local $4/3$ law locates this excess at $\Sigma$.
View $Y=\ell\omega$ as the displacement
from the first particle to the second. Approaching pairs cross
the sphere $|Y|=\ell$ inwards, separating pairs outwards.
The inward normal velocity is $-\dot\ell$. Since
$|\partial B_\ell|/|B_\ell|=3/\ell$, the local $4/3$ law
\eqref{eq:locallaws} for $v=u(t)$ reads, in spatial distributions
at every time,
\[
    \frac1{|B_\ell|}\int_{|Y|=\ell}(-\dot\ell)e_{\rm rel}\dd S(Y)
    =\frac3\ell\av{(-\dot\ell)e_{\rm rel}}_\omega\ \to\ a_*\mathcal H^2\restr\Sigma\quad\text{as }\ell\to0.
\]
Thus the energy loss equals the limiting net flux of relative kinetic
energy towards smaller separations, per unit volume of the ball.

We will use two channels, each with two junctions. All four have
large velocity differences. Center a ball of small radius $R$ at
an interior point $\mathbf{x}_0$ of one junction. Take
$f(\mathbf{x})=\eta((\mathbf{x}-\mathbf{x}_0)/R)$, with $\eta\geq0$ smooth, supported in the unit
ball and normalized by $\int_{\R^2}\eta(x,0,z)\dd x\dd z=1$.
For the weighted third moment $M_f$ we obtain
\[
    M_f(t,\ell)=4\int_{\T^3}f\av{\dot\ell\,e_{\rm rel}}_\omega\dd\mathbf{x},\qquad
    -\frac{3M_f(t,\ell)}{4R^2\ell}=a_*\one_\Sigma(\mathbf{x}_0)+O_\eta(\ell/R),\qquad 0<\ell\ll R.
\]
Only at $\Sigma$ does the excess persist as $\ell/R\to0$.
We derive this estimate after Proposition~\ref{prop:lower}.

\subsubsection*{A remark on spontaneous stochasticity}
Do two streams collide at $\Sigma$? In the units of
Figure~\ref{fig:balance} the incoming particles all have velocity
$(d,1,0)$ near the inlet. Their paths are parallel. A path in the
strip cannot reach the interior of $\Sigma$ from above. It would
have to cross downwards through sections on which $u_2\geq1/2$.
Such sections lie between successive rows of vortices and accumulate
at $\Sigma$ (Section~\ref{sec:stripmoments}).
The inward flux above concerns particle separations. Across the
inlet itself the kinetic energy flux can even increase by pressure work.

Return to the collision at $(2\tau,\tau)$ in Figure~\ref{fig:burgers}.
Trace two particles \emph{backwards} to time zero, adding independent
Brownian motions of diffusivity $\kappa$. In the coordinate $x-2t$
the shock is stationary. As $\kappa\to0$ the limiting law of each
initial position assigns probability $1/2$ to each of $-\tau$ and $\tau$
\cite[Section~7]{ED15}. By independence the two particles choose
opposite sides with probability $1/2$, so their limiting mean
squared separation is $\tfrac12(2\tau)^2=2\tau^2$.
This persistence of randomness is called \emph{spontaneous
stochasticity} \cite[Section~3.1.3.2]{Ey24}.

In our channel the rows accumulate on the outgoing side. Release
two tracers at the same interior point of $\Sigma$ and follow them
\emph{forwards} with independent Brownian perturbations of diffusivity
$\kappa$. Can their mean squared separation at a fixed later time
have a positive limit as $\kappa\to0$? The local $4/3$ law compares
velocities at one time and leaves this question open.

\subsection{A toy model with two traveling shears}\label{sec:toy}
Suppose the fluid loses its tangential velocity on crossing $y=0$.
Can a second stream compensate for the change of momentum?
We will see why cancellation of the total force alone is insufficient.

For a velocity $v=(v_1,v_2,0)$ denote by $J_m$ the mass flux, by
$J_x,J_y$ the two momentum fluxes and by $J_E$ the energy flux
across a unit area oriented in the direction $\e_2$. We have
\[
    J_m=v_2,\qquad J_x=v_1v_2,\qquad J_y=v_2^2+p,\qquad
    J_E=\left(\tfrac12|v|^2+p\right)v_2 .
\]
The scalar coordinate $y$ is defined modulo one. We take
$0\leq y<1$, identifying $y=1$ with $y=0$.
Let $d>0$ denote the incoming tangential speed. For $0<t<1/2$ let
$a=a(t)=1/2-t$ be the length of the portion of each shear still
carrying this speed. At $p=0$ take
\[
    v_+=\big(d\one_{(1-a,1)}(y),1,0\big),\qquad v_-=\big(-d\one_{(0,a)}(y),-1,0\big).
\]
At $y=0$ the tangential velocities change from $\pm d$ to zero
(Figure~\ref{fig:toy}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,line width=.55pt]
  \fill[flow!4] (0,0) rectangle (11.4,2.6);
  \fill[flow!18] (0,1.3) rectangle (3.8,2.6) (7.6,0) rectangle (11.4,1.3);
  \draw (0,0) rectangle (11.4,2.6) (0,1.3)--(11.4,1.3);
  \draw[loss,line width=1.4pt] (0,0)--(0,2.6) (11.4,0)--(11.4,2.6);
  \draw[densely dashed,flow] (3.8,1.3)--(3.8,2.6) (7.6,0)--(7.6,1.3);
  \foreach \x/\z/\u/\s in {1.9/1.95/-d/-1,7.6/1.95/0/-1,3.8/.65/0/1,9.5/.65/d/1}{
    \node[anchor=west] at (\x-.23,\z+.27) {$v_1=\u$};
    \node[anchor=west] at (\x-.23,\z-.26) {$v_2=\s$};
    \draw[flow,->,thick] (\x-.84-.47*\s,\z-.26)--(\x-.84+.47*\s,\z-.26);
  }
  \draw[flow,semithick,shift={(1.06,2.22)}] (0,0) circle (4.25pt)
    (-3pt,-3pt)--(3pt,3pt) (-3pt,3pt)--(3pt,-3pt);
  \draw[flow,semithick] (8.66,.92) circle (4.25pt); \fill[flow] (8.66,.92) circle (1.3pt);
  \path (-1.59,.65) node[left] {$v_+$} (-1.59,1.95) node[left] {$v_-$};
  \node[above] at (3.8,2.63) {$a(t)$};
  \node[below] at (7.6,-.03) {$1-a(t)$};
  \path (0,-.03) node[below] {$0$} (11.4,-.03) node[below] {$1$};
  \draw[->] (-2.68,.45)--(-2.68,2.12) node[above] {$z$};
  \draw[->] (4.45,-.33)--(5.85,-.33) node[right] {$y$};
  \definecolor{impRed}{RGB}{221,74,46}
  \definecolor{impGold}{RGB}{246,175,71}
  \definecolor{impBrown}{RGB}{91,40,31}
  \colorlet{impBody}{impRed}
  \colorlet{impLine}{impBrown}
  \tikzset{imp/.style={draw=impLine,fill=impBody,line width=.72pt},
    imp pose/.style={x=1pt,y=1pt,line cap=round,line join=round}}
  \def\ImpHead{%
    \foreach \sign in {-1,1}{
      \begin{scope}[xscale=\sign]
        \draw[imp,fill=impGold!48!white] (6,11)
          .. controls (10,15) and (14,16) .. (14.4,23)
          .. controls (18,19) and (18,10) .. (13,6) -- cycle;
        \draw[imp] (12,2) .. controls (16,2) and (19,3) .. (21,5)
          .. controls (21,-1) and (19,-4) .. (13,-5) -- cycle;
        \fill[impLine!70!impBody] (14,-3)
          .. controls (17,-3) and (19,0) .. (19,1) -- (14,0) -- cycle;
      \end{scope}
    }
    \draw[imp,line width=.86pt]
      (-15.6,-1) .. controls (-16.6,8) and (-10,14) .. (-4,14)
      .. controls (-5,15) and (-5,16) .. (-4,17.7)
      .. controls (-2,15) and (2,16.7) .. (4,14)
      .. controls (13,13) and (17,6) .. (15.8,-2)
      .. controls (15,-10) and (8,-14) .. (-1,-14)
      .. controls (-10,-14) and (-15,-9) .. (-15.6,-1);}
  \foreach \edge/\side in {0/1,11.4/-1}{
    \begin{scope}[shift={(\edge,1.3)},imp pose,xscale=\side,scale=.76]
      \draw[impLine,line width=2.28pt] (-11,-20)
        .. controls (-24,-35) and (-36,-25) .. (-36,-14);
      \draw[impBody,line width=1.05pt] (-11,-20)
        .. controls (-24,-35) and (-36,-25) .. (-36,-14);
      \draw[imp] (-41,-16)--(-37,-5.8)--(-31,-15.3)--(-36,-13.7)--cycle;
      \draw[imp,fill=impBody!81!impLine] (-11,-21)
        .. controls (-11,-29) and (-9,-33) .. (-8,-38.4)
        --(-3,-38.2) ..controls (-2,-34) and (-2,-27)..(-4,-20)--cycle;
      \draw[imp,fill=impLine] (-8.3,-36.1)--(-2.5,-36)
        ..controls (-1,-37) and (1.3,-38) .. (1.6,-41.7)
        --(-1.1,-41.7)--(-2.4,-40.2)--(-2,-41.8)--(-8.5,-41.9)--cycle;
      \draw[imp] (-12,-9)
        .. controls (-8,-2) and (-11,20.9) .. (-2,27.6)
        --(-1.2,20.9) .. controls (-5.1,17.2) and (-2.1,-4) .. (-5,-12)--cycle;
      \draw[imp] (-22,-.1) .. controls (-26,-5.8) and (-24,-22) .. (-16.7,-24.2)
        .. controls (-11,-27.4) and (-4,-25) .. (-3.4,-18)
        .. controls (-2,-12.2) and (-5,-5) .. (-9,.7)--cycle;
      \fill[impGold!49!white] (-8,-7)
         ..controls (-17.8,-9.4) and (-16,-24)..(-9.1,-22.7)
         ..controls (-3.2,-21.3) and (-4.2,-8)..(-8,-7);
      \draw[imp] (-19,-17.9)
        ..controls (-29,-20.7) and (-26.5,-28.3)..(-17.2,-33.6)
        --(-13.4,-29.3) ..controls (-15,-26.2) and (-20,-22.1)..(-13.9,-21.4);
      \draw[imp,fill=impLine] (-19.5,-32.6)--(-14.3,-28)
         ..controls (-11,-27.3) and (-8.5,-28.4)..(-8.8,-31)
         --(-10.2,-32.5)--(-12.6,-32.1)--(-11.2,-33.6)--(-16.2,-37.9)--cycle;
      \begin{scope}[shift={(-21.8,10.8)},rotate=10,scale=1.03]
        \ImpHead
        \draw[impLine,line width=1.04pt] (-8.6,8.4)
          .. controls (-5,8.1) and (-2.7,7.8) .. (-1,6.2)
          (4.1,9.3)..controls (6,11.1) and (9.7,10.4)..(11,8.3);
        \draw[impLine,line width=1.5pt] (-9.2,1.1)
          ..controls (-7.3,4.1) and (-4.45,4.9)..(-2,2.3);
        \draw[imp,fill=white] (6.65,2.55) ellipse (4.76 and 5.15);
        \fill[impLine] (8,2.35) ellipse (2.65 and 3.55);
        \fill[white] (8.65,3.95) circle (.99);
        \fill[red!44!white] (-10.2,-2.1) ellipse (2.25 and 1.38);
        \draw[imp,fill=impLine] (-7.4,-2)
          ..controls (-1,-4.8) and (6.2,-4) ..(10,-1.4)
          ..controls (8.2,-11.8) and (-1.1,-15.3)..(-7.4,-2);
        \fill[white] (-5,-3.7)--(-1.4,-4.4)--(-2.8,-7)--cycle
          (8.3,-3.24)--(5,-4.6)--(6.8,-6.5)--cycle;
        \fill[red!52!white] (-1.2,-8.85)
          ..controls (.15,-6.82) and (3.6,-6.6)..(5.3,-8.26)
          ..controls (4,-10.2) and (1,-11.2)..(-1.2,-8.85);
      \end{scope}
      \draw[imp] (-20.2,-4)
        ..controls (-20.4,-16) and (-8,-19.1)..(-2,-11.4)
        --(-3.1,-6.5) ..controls (-7.7,-10.8) and (-12,-12.2)..(-14,-4.3);
      \foreach \h in {-9.2,24.9}{
        \begin{scope}[shift={(0,\h)}]
          \draw[imp] (-3.3,2)
             .. controls (-3.4,5.5) and (2.2,5.8)..(3.9,3.9)
             .. controls (5.1,3.2) and (5.1,1.74)..(4.2,1)
             .. controls (5.8,.5) and (5.1,-1.8)..(4.1,-2.1)
             .. controls (4,-5.1) and (-1.6,-5.5)..(-3.7,-2.4);
          \draw[impLine,line width=.59pt] (4.2,1)--(1.8,1) (4.1,-2.1)--(1.6,-2.1)
            (-3.1,2.25)..controls (-.8,2.15) and (.2,1.1)..(-1.2,-.7);
        \end{scope}
      }
    \end{scope}
  }
\end{tikzpicture}
\caption{The two layers at $t=1/6$ in the $yz$-plane. The arrows show the $y$-component $v_2$.
The $x$-component $v_1$ points into the page~($\otimes$) or out of it~($\odot$)
in the darker regions. Both thick lines mark the same section $y=0$.\newline
The devil's second invoice was rejected on grounds of periodicity.}
\label{fig:toy}
\end{figure}

Since $a'(t)=-1$, the dashed lines move with the fluid.
Thus $(\partial_t\pm\partial_y)(v_\pm,|v_\pm|^2)=0$ for $0<y<1$.
The cross section $y=0$ stays fixed. Its part in the slab $z\in I$
is the rectangle $\Sigma=\T\times\{0\}\times I$. Since $-s\equiv1-s$
for $0<s<1$, the jump of a flux $J$ in the direction of increasing
$y$ is $[J]=J(0+)-J(1-)$. By \eqref{eq:jumpwork},
\[
    [J_m](v_\pm)=[J_y](v_\pm)=0,\qquad [J_x](v_\pm)=\mp d,\qquad
    [J_E](v_\pm)=\frac{\pm d}{2}(\mp d)=-\frac{d^2}{2}.
\]
The momentum errors have opposite signs. Their work has the same
sign because the tangential velocities also change sign.

\subsubsection*{Alternating layers}
Divide $I$ into $2N$ layers of thickness $h=|I|/(2N)$. In order
of increasing $z$ let $\sigma_N$ take the values $+1,-1,\ldots,+1,-1$.
Take $u_N=v_{\sigma_N}$ in the slab and $u_N=0$ outside
(Figure~\ref{fig:layers}). The two shears have opposite means.
All fluxes across the layers vanish since $(u_N)_3=p=0$.
With $\mu=\dd t\,(\mathcal H^2\restr\Sigma)$ we obtain in distributions
\[
\begin{aligned}
    \partial_t u_N+\diver(u_N\otimes u_N)&=-d\sigma_N\e_1\,\mu,\qquad \diver u_N=0,\\
    -\partial_t\frac{|u_N|^2}{2}-\diver\left(\frac{|u_N|^2}{2}u_N\right)&=\frac{d^2}{2}\mu .
\end{aligned}
\]

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.58cm,font=\small,>=Latex,line width=.55pt]
  \fill[flow!4] (0,0) rectangle (6,6);
  \foreach \j in {0,2,4}{
    \fill[flow!18] (0,\j) rectangle (3,\j+1);
    \fill[flow!18] (3,\j+1) rectangle (6,\j+2);
    \draw[flow] (.38,\j+.5) circle (3.55pt) (5.62,\j+1.5) circle (3.55pt);
    \fill[flow] (.38,\j+.5) circle (1.1pt);
    \draw[flow,shift={(5.62,\j+1.5)}] (-2.5pt,-2.5pt)--(2.5pt,2.5pt) (-2.5pt,2.5pt)--(2.5pt,-2.5pt);
  }
  \foreach \j in {0,...,6}{
    \draw[gray!45,line width=.35pt] (6.98,\j)--(12.55,\j);
    \draw (0,\j)--(6,\j);
  }
  \draw[loss,line width=1.4pt] (3,0)--(3,6);
  \foreach \j/\s/\v in {0/1/+,1/-1/-,2/1/+,3/-1/-,4/1/+,5/-1/-}{
    \node at (-.45,\j+.5) {$v_{\v}$};
    \foreach \x in {1.5,4.5}
      \draw[flow,->,thick] (\x-.8*\s,\j+.5)--(\x+.8*\s,\j+.5);
    \fill[flow!82] (8.40,\j+.21) rectangle (8.40-1.15*\s,\j+.79);
    \fill[loss!80] (10.85,\j+.21) rectangle (12.35,\j+.79);
  }
  \draw[->] (-1.92,0)--(-1.92,6.1) node[above] {$z$};
  \draw (-1.28,0)--(-1.08,0) (-1.28,6)--(-1.08,6);
  \draw (-1.18,0)--(-1.18,6) node[midway,fill=white] {$|I|$};
  \draw (6.10,5)--(6.30,5) (6.10,6)--(6.30,6);
  \draw (6.20,5)--(6.20,6) node[midway,right] {$h$};
  \path (1.5,6.58) node {$u_N=0$} (1.5,-.60) node {$u_N=0$};
  \path (3,6.58) node {$\Sigma$} (3,-.60) node {$y=0$};
  \draw[->] (4.05,-.60)--(5.25,-.60) node[right] {$y$};
  \node at (8.40,6.58) {$[J_x]$};
  \node at (11.60,6.58) {$-[J_E]$};
  \draw (8.40,0)--(8.40,6) (10.85,0)--(10.85,6);
  \foreach \x/\v in {7.25/{-d},8.40/0,9.55/d,10.85/0,12.35/{d^2/2}}
    \node at (\x,-.60) {$\v$};
\end{tikzpicture}
\caption{Alternating shears for $N=3$. Darker shading marks
$|(u_N)_1|=d$. At~$\Sigma$ the momentum jumps cancel in pairs
and the energy losses add.}
\label{fig:layers}
\end{figure}

The kinetic energy loss at $\Sigma$ is $d^2/2$ per unit area
and unit time. In each layer the interval of length $a(t)$
carrying tangential speed $d$ shrinks at unit speed.
Thus the total kinetic energy satisfies
\[
    E[u_N](t):=\tfrac12\norm{u_N(t)}_2^2 =\frac{|I|}{2}\big(1+d^2a(t)\big),\qquad
    -\frac{\mathrm d}{\mathrm dt}E[u_N](t)=\frac{d^2}{2}|I| .
\]
For finite $N$ the force $-d\sigma_N\e_1\,\mu$ in the
momentum equation is nonzero. Can we obtain a dissipative Euler
solution by letting $N\to\infty$? For every smooth test $f$ we have
\[
    \left|\int_I\sigma_N(z)f(z)\dd z\right| =\left|\int_{\{\sigma_N=1\}}\big(f(z)-f(z+h)\big)\dd z\right|
      \leq\tfrac12|I|h\norm{f'}_\infty\to0 .
\]
Thus the force tends to zero in distributions. The same pairing
yields the weak limits of the velocity and the momentum flux,
\begin{align*}
    u_N&\to\bar u=\tfrac d2\one_I(z)\big(\one_{(1-a,1)}(y)-\one_{(0,a)}(y)\big)\e_1,\\
    (u_N)_1(u_N)_2&\to\overline{u_1u_2}=\tfrac d2\one_I(z)\big(\one_{(1-a,1)}(y)+\one_{(0,a)}(y)\big).
\end{align*}
In the slab the normal velocities are opposite and the tangential
components have disjoint supports. Hence for $e(v)=|v|^2/2$ the
energy of the fluctuations about $\bar u=(v_++v_-)/2$ is
\[
    \frac{e(v_+)+e(v_-)}2-e(\bar u)=\frac{|v_+-v_-|^2}8=\frac12+e(\bar u) .
\]
Thus the mean flow loses energy at half the rate of $u_N$,
\[
    E[\bar u](t)=\frac{d^2}{4}|I|a(t),\qquad -\frac{\mathrm d}{\mathrm dt}E[\bar u](t)=\frac{d^2}{4}|I| .
\]

\subsubsection*{Why the limit fails to solve Euler}
In the limit no fluid crosses $\Sigma$ since $\bar u_2=0$.
Yet both fronts still move at unit speed. The decrease in kinetic
energy is now concentrated at these fronts. Writing $\delta_b$ for
the Dirac mass at $y=b$, we obtain
\[
    -\partial_t\frac{|\bar u|^2}{2}=\frac{d^2}{8}\one_I(z)(\delta_a+\delta_{1-a}),\qquad
    \diver\left(\frac{|\bar u|^2}{2}\bar u\right)=0 .
\]
The correlation of the velocity fluctuations supplies the momentum
flux that moves the fronts,
\[
    \partial_t\bar u_1=-\partial_y\overline{u_1u_2}=\tfrac d2\one_I(z)(\delta_a-\delta_{1-a})\ne0,\qquad
    \bar u_1\bar u_2=0\ne\overline{u_1u_2} .
\]
No periodic pressure can replace this flux. Indeed, averaging the
first momentum equation in $x$ would require
\[
    0=\int_\T\big(\partial_t\bar u_1+\diver(\bar u_1\bar u)+\partial_x p\big)\dd x=\partial_t\bar u_1\ne0 .
\]

This failure can also occur for weak limits of exact Euler flows.
In Remark~\ref{rem:weakbalance} we recover the two moving fronts
(Figure~\ref{fig:frontbalance}) by shrinking the stationary strips
and increasing the number of channels.

There is also a cost in the critical norm. Translation by $h\e_3$
reverses $(u_N)_2$ on all but the last layer. Hence
\[
    \norm{u_N(t)}_{B^{1/3}_{3,\infty}}^3\geq \frac1h\norm{\delta_{h\e_3}u_N(t)}_3^3
       \geq \frac{8(|I|-h)}{h}=8(2N-1).
\]
We will match the momentum flux on every portion of $\Sigma$
with a single flow. To keep the critical norm finite we use rows
of vortices accumulating at the inlet. The rows of spacing $h$
occupy only a volume $O(h)$.

\subsection{Matching the fluxes at a stationary strip}
We return to the inlet of Figure~\ref{fig:balance}, now drawing $y$ vertically.
The stationary strip lies above $y=0$. Below the inlet we have
\[
    v(t,x,y)=(w(y-t),1),\qquad p=0 .
\]
Take $0<d<1$ and $w$ smooth with $w(y-t)=d$ just below $y=0$
throughout the time interval. A particle starting at $(x_0,y_0)$ with
$y_0<0$ follows a straight line until it reaches the inlet
(Figure~\ref{fig:inletshear}),
\[
    x(t)=x_0+t\,w(y_0),\qquad y(t)=y_0+t,\qquad w(y(t)-t)=w(y_0).
\]

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,line width=.55pt,
  trajectory/.style={drive,line width=1.1pt,-{Latex[length=4pt,width=4.2pt]}},
  initial/.style={circle,inner sep=0pt,minimum size=4.25pt,fill=drive,draw=drive},
  final/.style={circle,inner sep=0pt,minimum size=4.25pt,fill=white,draw=drive,line width=.95pt}]
  \fill[flow!10] (0,0) rectangle (6.45,.68);
  \node at (3.22,.34) {stationary strip};
  \draw[->] (0,-3.55)--(0,.9) node[above] {$y$};
  \draw[->] (0,-3.43)--(6.75,-3.43) node[right] {$x$};
  \draw[loss,line width=1.3pt] (0,0)--(6.45,0);
  \node[left] at (0,0) {$0$};
  \foreach \y/\u in {-3.18/0,-2.52/.033584,-1.86/.25,-1.20/.466416,-.54/.5}{
    \foreach \x in {.46,1.30,2.14,4.46,5.30,6.14}
      \draw[flow,->,thick] (\x,\y)--++({.43*\u},.43);
  }
  \foreach \y/\u in {-3.18/0,-2.52/.033584,-.54/.5}
    \draw[flow,->,thick] (3.30,\y)--++({.43*\u},.43);
  \draw[trajectory,shorten >=2.1pt] (2.975,-1.86)--++(.145,.58);
  \node[initial] at (2.975,-1.86) {};
  \node[final] at (3.12,-1.28) {};
  \node[drive,anchor=west,inner sep=1.5pt] at (3.075,-1.87) {$t$};
  \node[drive,anchor=west,inner sep=1.5pt] at (3.215,-1.28) {$t+\Delta t$};
  \begin{scope}[shift={(8.4,0)}]
    \draw[->] (0,-3.55)--(0,.9) node[above] {$y$};
    \draw[->] (-.12,-3.43)--(4.8,-3.43) node[right] {$v_1$};
    \draw[loss,line width=1.3pt] (0,0)--(4.35,0);
    \node[left] at (0,0) {$0$};
    \node[below] at (0,-3.43) {$0$};
    \draw[gray,dashed] (3.85,-3.43)--(3.85,0);
    \node[below] at (3.85,-3.43) {$d$};
    \draw[drive!80,densely dotted] (1.925,-3.43)--(1.925,-1.86);
    \node[below,drive] at (1.925,-3.43) {$d/2$};
    \draw[flow,line width=1.1pt] (0,-3.43)--(0,-2.96)
      .. controls (0,-1.89) and (3.85,-1.83) .. (3.85,-.76)--(3.85,0);
    \draw[densely dashed,line width=1pt] (0,-3.43)--(0,-2.38)
      .. controls (0,-1.31) and (3.85,-1.25) .. (3.85,-.18)--(3.85,0);
    \fill[loss] (3.85,0) circle[radius=1.55pt];
    \node[flow] at (2.88,-1.98) {$t$};
    \node at (1.03,-.94) {$t+\Delta t$};
    \draw[trajectory,shorten >=2.1pt] (1.925,-1.86)--(1.925,-1.28);
    \node[initial] at (1.925,-1.86) {};
    \node[final] at (1.925,-1.28) {};
    \node at (1.92,.34) {inlet};
  \end{scope}
\end{tikzpicture}
\caption{The blue arrows show the incoming shear at time $t$
for $d=1/2$. In both panels we follow the same particle. It rises
by $\Delta t$ and moves to the right by $(d/2)\Delta t$.
Its horizontal velocity remains $d/2$ as the profile moves up.}
\label{fig:inletshear}
\end{figure}

We want to transmit the tangential momentum $d$ but lose the energy
$d^2/2$ carried by the tangential motion. Across the stationary pseudo-shock
we require the following upward fluxes
\[
    (J_m,J_x,J_y,J_E)=
    \begin{cases}
        \big(1,d,1,\tfrac12(1+d^2)\big)&\text{below the inlet},\\
        \big(1,d,1,\tfrac12\big)&\text{above the inlet}.
    \end{cases}
\]
No single state realizes the second line. Its first three entries
force $v=(d,1)$ and $p=0$, hence $J_E=(1+d^2)/2$.

\subsubsection*{How oscillations carry tangential momentum}
The vertical stream $v=(0,1)$ at $p=0$ has all the desired fluxes
except $J_x$. Can we transmit $d$ without changing the mean velocity?
Let $\mathbb E$ denote an average over the states above the inlet.
Write $\theta=v_2-1$ for the fluctuation in normal speed. We require
\[
    \mathbb E v_1=\mathbb E\theta=0,\qquad \mathbb E J_x=\mathbb E\big(v_1(1+\theta)\big)=\mathbb E(v_1\theta)=d .
\]
We minimize the kinetic energy of the fluctuations subject to these
constraints. We have
\[
    \tfrac12\mathbb E(v_1^2+\theta^2)=d+\tfrac12\mathbb E(v_1-\theta)^2\geq d .
\]
Equality requires $v_1=\theta$. Take two states of equal weight.
Then $\mathbb E\theta=0$ and $\mathbb E\theta^2=d$ force
$\theta=\pm\sqrt d$. The state moving to the right carries more
mass across the inlet. Indeed,
\[
    v=(\theta,1+\theta),\qquad \mathbb E J_x=\frac{\sqrt d\,(1+\sqrt d)-\sqrt d\,(1-\sqrt d)}2=d .
\]

The remaining two fluxes determine the pressures. Normal momentum
requires $\mathbb E p=1-\mathbb E(1+\theta)^2=-d$. Thus for the
Bernoulli function $B=p+|v|^2/2$ we obtain
\[
    \mathbb E B=-d+\tfrac12(1+2d)=\tfrac12,\qquad \mathbb E(B\theta)=\mathbb E J_E-\mathbb E B=0 .
\]
Since $\theta$ takes opposite nonzero values, $B$ is the same in
both states. We conclude that
\[
    B=\tfrac12,\qquad p=-\theta-d,\qquad J_m=J_y=2J_E=1+\theta,\qquad
    \mathbb E(J_m,J_x,J_y,J_E)=\big(1,d,1,\tfrac12\big).
\]

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,line width=.55pt]
  \begin{scope}[x=1.85cm,y=1.85cm]
    \draw[->] (-1.03,0)--(1.08,0) node[right] {$v_1$};
    \draw[->] (0,-.12)--(0,1.96) node[right] {$v_2$};
    \draw[gray,dashed] (-.7071,0)--(-.7071,.2929)
                       (.7071,0)--(.7071,1.7071);
    \node[below] at (-.7071,0) {$-\sqrt d$};
    \node[below] at (.7071,0) {$\sqrt d$};
    \draw[densely dashed] (-.7071,.2929)--(.7071,1.7071);
    \draw[->,flow,very thick] (0,0)--(-.7071,.2929);
    \draw[->,flow,very thick] (0,0)--(.7071,1.7071);
    \fill (0,1) circle[radius=1.15pt] node[left=2pt] {$(0,1)$};
    \node[above left=-1pt] at (-.7071,.2929) {$p>0$};
    \node[above right=-2pt] at (.7071,1.7071) {$p<0$};
  \end{scope}
  \begin{scope}[shift={(5.78,0)},x=4.05cm,y=1cm]
    \fill[loss!14] (.5,0) rectangle (.625,3.02);
    \draw[gray] (0,-.12)--(0,3.17);
    \draw[loss,densely dotted] (.5,0)--(.5,3.02) (.625,0)--(.625,3.02);
    \draw[gray,densely dashed] (-.42,2.59)--(1.55,2.59);
    \node[left] at (-.025,3.02) {below};
    \node[left] at (-.025,1.02) {above};
    \draw[->,very thick] (0,3.02)--(.625,3.02) node[midway,above] {total $5/8$};
    \draw[loss] (.5625,2.8)--(.77,3.26) node[right] {loss $1/8$};
    \draw[->,flow,very thick] (0,1.94)--(1.5,1.94) node[pos=.74,above] {kinetic flux $3/2$};
    \draw[densely dotted] (1.5,1.94)--(1.5,1.02);
\draw[->,loss,very thick] (1.5,1.02)--(.5,1.02)
  node[midway,above] {pressure flux $-1$};
    \draw[->,very thick] (0,0)--(.5,0) node[midway,above] {total $1/2$};
  \end{scope}
\end{tikzpicture}
\caption{The two states at $d=1/2$ in the algebraic example.
The dot marks the mean velocity $(0,1)$. On the right the arrows
give the upward energy flux below the inlet and the average
above it. The kinetic flux $3/2$ and pressure flux $-1$ give
a total of $1/2$ above the inlet. The pressure power supplied
to the layer is $W=+1$.}
\label{fig:pressurework}
\end{figure}

\subsubsection*{The work of the pressure}
On the faster half of the section $p=-d-\sqrt d<0$ and on the
slower half $p=-d+\sqrt d>0$. The mean pressure is negative.
The faster half carries more mass, so its lower pressure has
more weight in the work integral. Since $v_2=1+\theta$,
the two effects contribute equally,
\[
    \mathbb E(pv_2)=\underbrace{\mathbb E p}_{-d}+\underbrace{\mathbb E(p\theta)}_{-d}=-2d,\qquad
    \mathbb E\left(\tfrac12|v|^2v_2\right)=\tfrac12+2d .
\]
At $d=1/2$ the kinetic flux rises from $5/8$ to $3/2$ while the
total flux falls from $5/8$ to $1/2$ (Figure~\ref{fig:pressurework}).
Pressure supplies one unit of power. The kinetic flux increases
by $7/8$, leaving $1/8$ for dissipation.

We record the balance for any incoming velocity $u_{\rm in}$ with
normal component $a$ at zero pressure. Let $\mathbb E$ now denote
any average on the other side. Matching mass and momentum yields
\[
    \mathbb E v_2=a,\qquad \mathbb E(v_2v+p\e_2)=a u_{\rm in},\qquad
    \mathbb E p=a^2-\mathbb E v_2^2=-\mathbb E(v_2-a)^2 .
\]
View the inlet from a frame moving with $u_{\rm in}$. In this
frame the inlet moves at normal speed $-a$, so the fluid crosses
it at speed $(v_2-a)-(-a)=v_2$. The pressure does work at speed
$v_2-a$. As in \eqref{eq:jumpwork}, the energy flux relative to
the moving inlet is therefore
\[
    \frac{v_2}2|v-u_{\rm in}|^2+(v_2-a)p =J_E-u_{\rm in}\cdot(v_2v+p\e_2)+\frac{|u_{\rm in}|^2}2J_m .
\]
The last two terms have the same averages on both sides. Thus the
loss is unchanged. The fluid below the inlet is now at rest, so
the loss equals minus the mean relative flux on the strip side,
\begin{equation}\label{eq:pressurework}
    \frac{a|u_{\rm in}|^2}{2}-\mathbb E J_E=-\mathbb E\big((v_2-a)p\big)-\frac12\mathbb E\big(v_2|v-u_{\rm in}|^2\big) .
\end{equation}
Thus if $v_2\geq0$, a loss requires a negative correlation between
pressure and normal speed. It must account both for the loss and for
the transport of kinetic energy relative to $u_{\rm in}$. In our
two states, with $u_{\rm in}=(d,1)$,
\[
    -\mathbb E(\theta p)=d,\qquad \tfrac12\mathbb E\big((1+\theta)((\theta-d)^2+\theta^2)\big)=d-\tfrac12d^2 .
\]
Their difference is the desired loss $d^2/2$. In
Section~\ref{sec:affine} we make the pressure arbitrarily small
at fixed loss. We will see that even a small variation of pressure
within the strip then forces some fluid to move back towards the inlet.

\subsubsection*{From averages to boundary fluxes}
The two states solve only an algebraic problem. Their pressures
differ by $2\sqrt d$, whereas two constant states meeting across
a stationary interface must have equal pressures. We seek a single
stationary Euler flow whose fluxes have the four prescribed averages
on \emph{every} portion of the inlet.

For a divergence-free current $J$ on a domain $\Omega$ we say that
its outward flux is $j$ if
\begin{equation}\label{eq:boundary}
    \int_\Omega J\cdot\nabla f\dd\mathbf{x} =\int_{\partial\Omega}jf\dd S
\end{equation}
for every smooth $f$ on the closure. We denote the mass current,
the momentum flux tensor and the energy current, respectively, by
\[
    \mathbf{J}_m=v,\qquad \mathbf{T}=v\otimes v+p\Id,\qquad
    \mathbf{J}_E=\left(\frac{|v|^2}{2}+p\right)v .
\]
We apply \eqref{eq:boundary} to each row of $\mathbf{T}$. For our
planar flow and normal $\e_2$ we have
\[
    \mathbf{J}_m\cdot\e_2=J_m,\qquad \mathbf{T}\e_2=J_x\e_1+J_y\e_2,\qquad
    \mathbf{J}_E\cdot\e_2=J_E .
\]
To see the local meaning of \eqref{eq:boundary}, take any one
of these planar currents $J$ in the strip. Suppose that $J$ is
bounded and smooth for $0<y<s_*$ and has constant upward flux $j$
at $y=0$. On an interval $A=(x_1,x_2)$ of the inlet we have
\[
    \int_A J_2(x,s)\dd x-j|A|=\int_0^s\big(J_1(x_1,y)-J_1(x_2,y)\big)\dd y,\qquad 0<s<s_* .
\]
Indeed we integrate over $A\times(0,s)$ by approximating its
indicator in \eqref{eq:boundary}. The lateral flux is at most
$2s\norm{J_1}_\infty$ in absolute value. Thus every such interval
receives the prescribed flux in the limit $s\to0$, even though
the velocity may oscillate on the upper face of this rectangle.

Near the inlet both flows are stationary. With opposite outward
normals the matching mass and momentum fluxes cancel. For $f$ supported
near an interior point of the inlet, \eqref{eq:defect} becomes
\[
    \av{\defect[u],f}=\int\int_{y=0}\left(\frac{1+d^2}{2}-\frac12\right) f\dd S\dd t
    =\frac{d^2}{2}\int\int_{y=0} f\dd S\dd t .
\]

\subsubsection*{Where does the kinetic energy decrease?}
Join the stationary strip $0<y<2H$ to the shear on $2H<y<L$,
identifying $y=L$ with $y=0$. The cuts at $-r$ and $-s$ in
Figure~\ref{fig:balance} now lie at $L-r$ and $L-s$. We translate
$w$ accordingly. At $y=2H$ all four fluxes agree.
Choose $w$ with long enough constant portions that
$w(2H-t)=0$ and $w(L-t)=d$ throughout the time interval.
For the kinetic energy $E_{\rm sh}$
of the shear per unit area we obtain
\[
    \frac{\mathrm d E_{\rm sh}}{\mathrm dt}=\frac{\mathrm d}{\mathrm dt}\int_{2H}^L\frac{1+w(y-t)^2}{2}\dd y
    =-\int_{2H}^L w(y-t)w'(y-t)\dd y=-\frac{d^2}{2}.
\]
Figure~\ref{fig:energyprofile} extends two time slices of the lower
left panel of Figure~\ref{fig:balance} to the full period. In the moving transition
$\partial_t e=-\partial_y e$ and $\defect[u]=0$. At the fixed inlet
$\partial_t e=0$ and the energy flux drops by $d^2/2$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.92cm,font=\small,>=Latex,line width=.55pt]
  \fill[flow!6] (0,0) rectangle (4.15,3.13);
  \draw[gray!65,dashed] (0,2.57)--(12,2.57);
  \draw[gray!65,dashed] (0,.74)--(12,.74);
  \draw[gray,dashed] (4.15,0)--(4.15,3.13);
  \draw[gray,dashed] (12,0)--(12,3.13);
  \draw[->] (-.15,0)--(12.74,0) node[right] {$y$};
  \node[below] at (0,0) {$0$};
  \node[below] at (4.15,0) {$2H$};
  \node[below] at (12,0) {$L$};
  \node[below] at (2.05,0) {stationary strip};
  \node[below] at (8.1,0) {traveling shear};
  \node[left] at (-.11,2.57) {$\frac{1+d^2}{2}$};
  \node[left] at (-.11,.74) {$\frac12$};
  \fill[flow!19] (5.1,.74) .. controls (6.56,.74) and (6.54,2.57) .. (8,2.57)
    --(10.25,2.57) .. controls (8.79,2.57) and (8.81,.74) .. (7.35,.74)--cycle;
  \draw[flow,line width=1pt] (0,.74)--(5.1,.74) .. controls (6.56,.74)
    and (6.54,2.57) .. (8,2.57)--(12,2.57);
  \draw[black,densely dashed,line width=.95pt] (4.15,.74)--(7.35,.74)
    .. controls (8.81,.74) and (8.79,2.57) .. (10.25,2.57)--(12,2.57);
  \node[flow] at (5.9,2.1) {$t$};
  \node at (9.8,1.21) {$t+\Delta t$};
  \draw[flow,->] (6.55,2.93)--(8.8,2.93) node[midway,above] {$\Delta t$};
  \draw[loss,->,line width=1.1pt] (0,2.57)--(0,.75);
  \node[right,text=loss] at (.14,1.66) {loss $d^2/2$};
  \fill[flow] (0,.74) circle[radius=1.6pt];
  \fill[loss] (0,2.57) circle[radius=1.6pt];
  \fill[flow] (12,2.57) circle[radius=1.6pt];
  \definecolor{impRed}{RGB}{221,74,46}
  \definecolor{impGold}{RGB}{246,175,71}
  \definecolor{impBrown}{RGB}{91,40,31}
  \colorlet{impBody}{impRed}
  \colorlet{impLine}{impBrown}
  \tikzset{imp/.style={draw=impLine,fill=impBody,line width=.68pt},
    imp pose/.style={x=1pt,y=1pt,line cap=round,line join=round}}
  \def\ImpHead{%
    \foreach \sign in {-1,1}{
      \begin{scope}[xscale=\sign]
        \draw[imp,fill=impGold!48!white] (6,11)
          .. controls (10,15) and (14,16) .. (14.4,23)
          .. controls (18,19) and (18,10) .. (13,6) -- cycle;
        \draw[imp] (12,2) .. controls (16,2) and (19,3) .. (21,5)
          .. controls (21,-1) and (19,-4) .. (13,-5) -- cycle;
        \fill[impLine!70!impBody] (14,-3)
          .. controls (17,-3) and (19,0) .. (19,1) -- (14,0) -- cycle;
      \end{scope}
    }
    \draw[imp,line width=.78pt]
      (-15.6,-1) .. controls (-16.6,8) and (-10,14) .. (-4,14)
      .. controls (-5,15) and (-5,16) .. (-4,17.7)
      .. controls (-2,15) and (2,16.7) .. (4,14)
      .. controls (13,13) and (17,6) .. (15.8,-2)
      .. controls (15,-10) and (8,-14) .. (-1,-14)
      .. controls (-10,-14) and (-15,-9) .. (-15.6,-1);}
  \begin{scope}[shift={(2.66,.77)},imp pose,scale=.69]
    \draw[impLine,line width=2.12pt] (28,15)
       ..controls (38,12) and (49,17)..(44,28);
    \draw[impBody,line width=.96pt] (28,15)
       ..controls (38,12) and (49,17)..(44,28);
    \draw[imp] (40,23.6)--(39.8,35.4)--(49.7,28.9)--(44.4,28.1)--cycle;
    \draw[imp,fill=impBody!80!impLine] (26,8)
      ..controls (31,2) and (38,3.1)..(43.9,5.6)
      --(43,10.8)--(25,15)--cycle;
    \draw[imp,fill=impLine] (41.4,3.9)--(44.1,11.4)
      ..controls (45.7,12.5) and (47.3,13.3)..(49.3,11.9)
      --(49.4,9.8)--(47.7,8.3)--(49.6,8.8)
      ..controls (49.9,3.7) and (46.6,1.5)..(41.4,3.9);
    \draw[imp] (5.5,7)
      .. controls (4.9,20.4) and (20.5,28.4)..(30.9,22.6)
      .. controls (40.5,17) and (35,6.1)..(28.3,4.4)
      .. controls (20,2.2) and (12.9,2.7)..(5.5,7);
    \fill[impGold!50!white] (12,6.6) .. controls (16,4.8) and (21.4,4) .. (27,6.1)
      .. controls (22.1,14.2) and (15.2,14)..(12,6.6);
    \draw[imp] (27.5,15.9)
      ..controls (20.9,16.6) and (18.6,6.3)..(25,3.8)
      ..controls (28,2.3) and (33.9,2.7)..(35.4,3.9)
      --(35.3,9) ..controls (32.3,8) and (28.4,9.2)..(29.2,10.8);
    \draw[imp,fill=impLine] (34.3,3.1)--(34.9,9.1)
      ..controls (36,11.7) and (39.2,13.4)..(41.5,11.1)
      --(41.7,9.9)--(40,8.4)--(42.2,8.9)
      ..controls (42.2,5.2) and (40.4,2.1)..(34.3,3.1);
    \draw[draw=flow,fill=white,line width=.62pt] (-25,2)
      ..controls (-23,4.4) and (-24,8.4)..(-26,10)
      ..controls (-19.7,9.8) and (6,16)..(16,9)
      ..controls (14.4,6.7) and (15.3,4)..(16.8,2)
      ..controls (7.2,3.6) and (-11,-.4)..(-25,2);
    \draw[flow!74,line width=.54pt] (-23.6,3)--(-21.4,4.7) (-24.9,9.5)--(-22,7.9)
      (15,3)--(12,5.7);
    \draw[imp] (16.6,15.4)
      ..controls (20.8,14.4) and (20.9,8.3)..(15.1,5.7)
      ..controls (11.3,3.6) and (2.3,5.1)..(-3.4,6.2)
      --(-1.7,10.5) .. controls (6.9,9) and (9.9,10.7)..(10.8,13.5);
    \begin{scope}[shift={(-4.3,20.4)},rotate=17,scale=1.04]
      \ImpHead
      \draw[impLine,line width=.86pt] (-9.6,6.9)
        ..controls (-7.5,8.5) and (-5.8,8.2)..(-3.6,7.7)
        (3.2,7.6)..controls (5.9,8.5) and (8.2,8.1)..(9.6,6.8);
      \foreach \sign in {-1,1}{
        \begin{scope}[xscale=\sign]
          \draw[impLine,line width=1.27pt] (2.7,1.6)
            ..controls (4,-.8) and (7.8,-1.7)..(10,1.1);
          \fill[red!41!white] (10,-3.7) ellipse (2.35 and 1.28);
        \end{scope}
      }
      \draw[imp,fill=impLine] (-2.8,-6.55)
        ..controls (-3.1,-2.5) and (2.6,-2.7)..(2.5,-6)
        ..controls (2.5,-9.8) and (-2.7,-9.5)..(-2.8,-6.55);
      \fill[red!43!white] (-1.5,-7.7) ..controls (-1,-6.2) and (1,-6.5)..(1.25,-7.35)
        ..controls (1,-8.2) and (-1,-8.3)..(-1.5,-7.7);
    \end{scope}
    \draw[imp] (8,9) ..controls (3.1,12.4) and (-2.5,9.8)..(-1,7)
      ..controls (-2.1,4.6) and (.5,3.8)..(1.8,4.9)
      ..controls (3.2,3) and (5,4.4)..(5.3,5.2)
      ..controls (7.2,3.7) and (8.3,6.8)..(8.9,7);
    \draw[impLine,line width=.54pt] (1.8,4.9)--(2.1,6.4) (5.3,5.2)--(5.3,6.7);
    \foreach \sx/\sy/\size in {18/32/.57,25/40/.78,34/49/1}{
      \begin{scope}[shift={(\sx,\sy)},scale=\size,rotate=10]
        \draw[drive,line width=.97pt] (0,8)--(7.5,8)--(0,0)--(8,0);
      \end{scope}
    }
  \end{scope}
\end{tikzpicture}
\caption{Energy flux in direction $\e_2$ integrated over a unit
cross section, with $0$ and $L$ identified. In the shear the flux
equals the kinetic energy density. The shaded area between the two
curves is the energy loss $d^2\Delta t/2$.\newline
The devil reports $\partial_t e=0$ at the inlet. We have checked this independently.}
\label{fig:energyprofile}
\end{figure}

\subsection{A stationary flow with two prescribed moments}\label{sec:stripmoments}
We take $H$ large and $d>0$ small. We confine the vorticity to
small disks, called the vortex cores. Outside the cores we take the
Bernoulli function equal to $1/2$. For the complex velocity
$F=v_2+\ii v_1$ in the variable
$Z=x+\ii y$, where $\ii^2=-1$, we have
\[
    (\partial_x+\ii\partial_y)F=(\partial_x v_2-\partial_y v_1)+\ii\diver v=0 .
\]
Thus $F$ is holomorphic. Since $F^2=v_2^2-v_1^2+2\ii v_1v_2$,
\[
    J_m=\Re F,\qquad J_x=\tfrac12\Im F^2,\qquad J_y=\tfrac12(1+\Re F^2),\qquad J_E=\tfrac12\Re F .
\]
For the two states above $F=1+(1+\ii)\theta$, so
\[
    \mathbb E F=1,\qquad \mathbb E F^2=1+(1+\ii)^2\mathbb E\theta^2=1+2\ii d .
\]
Only the real part of the first moment enters the fluxes. In the
strip we leave the mean tangential velocity free. Thus we can
transport momentum both by the mean flow and by fluctuations,
\[
    \mathbb E J_x=\mathbb E v_1+\mathbb E\big(v_1(v_2-1)\big).
\]
Let $s$ be the distance from either end in a collar disjoint
from the hole. For $h=H2^{-n}$ the nominal gap is $h/2<s<h$.
Write $\av f=\int_\T f\dd x$. For each of the four currents
$J=(J_1,J_2)$ let $j$ be its prescribed upward flux at that end.
We summarize the estimates of Sections~\ref{sec:model}--\ref{sec:coupling}.
For the first line apply \eqref{eq:boundary} on the rectangle
between any interval $A$ of the cut and the end.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\emph{Every cut in the collar} &
$\av{J_2}=j,\quad \big|\int_A(J_2-j)\dd x\big|\leq 2s\norm{J_1}_\infty$.\\[4pt]
\emph{Cuts missing the cores} &
$B=1/2,\quad\av{F^2}=2\av{J_y}-1+2\ii\av{J_x}$.\\[4pt]
\emph{Middle half, $5h/8\leq s\leq7h/8$} &
$|F^2-1|<1/2,\quad v_2>1/2$ for vertical incidence.\\[4pt]
\emph{Midpoint, $s=3h/4$} &
We impose the row equations here and obtain \eqref{eq:gapweighted}.
\end{tabular}
\end{center}
On the midpoint cuts we seek the weak limits in $x$
\[
    (\Re F,F^2)\to
    \begin{cases}
        (1,1+2\ii d)&\text{at the inlet }y=0,\\
        (1,1)&\text{at the outlet }y=2H .
    \end{cases}
\]
The difference from the incoming square is twice the loss,
$(1+2\ii d)-(1+\ii d)^2=d^2$.

Why must the oscillations persist up to the inlet? On every inlet
cut missing the disks, $\av{v_2}=1$ and $\av{F^2}=1+2\ii d$.
Taking real and imaginary parts and using $2p=1-|v|^2$, we obtain
\[
    \av{(v_2-1)^2}=\av{v_2^2}-1=\av{v_1^2}=-\av p,\qquad \av{v_1v_2}=d .
\]
By Cauchy--Schwarz the variance $\sigma^2=\av{(v_2-1)^2}$ satisfies
\[
    d^2\leq\av{v_1^2}\av{v_2^2}=\sigma^2(1+\sigma^2),\qquad
    \sigma^2\geq\frac{\sqrt{1+4d^2}-1}{2}>0 .
\]
In particular $v_2$ cannot converge strongly to one in $L^2$
along such cuts. Since $0<d<1$, they also satisfy
\[
    \av{\tfrac12|v|^2}-\tfrac12(1+d^2)=\sigma^2-\tfrac12 d^2
      \geq d^2\left(\frac{2}{1+\sqrt{1+4d^2}}-\frac12\right)>0 .
\]
Thus the mean kinetic energy density is higher on the strip side.

Even on a cut through a core the current means satisfy
$\av p=1-\av{v_2^2}$ and $\av{pv_2}=(1-\av{v_2|v|^2})/2$.
Completing the square as in \eqref{eq:pressurework}, we obtain
\[
 \begin{aligned}
 \av p-\av{pv_2}
 &=\tfrac12\av{v_2|v-(0,1)|^2}\\
 &=\tfrac12d^2+\tfrac12\av{v_2|v-(d,1)|^2}.
 \end{aligned}
\]
Here we used $\av{v_2}=1$ and $\av{v_1v_2}=d$. Missing the
cores alone does not control the sign of $v_2$.

For $5h/8\leq s\leq7h/8$ the distance to either nominal row is
at least $h/8$. For large $H$ the cut misses the nominal disks.
By \eqref{eq:exterior} and \eqref{eq:separated}, on the branch near $1$,
\[
    |F-1|=\frac{|F^2-1|}{|F+1|}<\tfrac12
    \quad\Longrightarrow\quad v_2>\tfrac12
    \quad\Longrightarrow\quad\av{pv_2}<\av p=-\sigma^2 .
\]
Thus the pressure weighted by crossing mass is lower than the
area average. The gain in kinetic flux is
\[
 K(s)-K(-s)=W(s)-\tfrac12d^2
 =\sigma^2+\tfrac12\av{v_2|v-(d,1)|^2}>0 .
\]

Why introduce a hole? In a full periodic strip the first momentum
equation would imply
\[
    \partial_y\av{J_x}=-\int_\T\partial_x(v_1^2+p)\dd x=0 ,
\]
whereas $\av{J_x}$ must decrease from $d$ to zero. We remove
one disk from the middle of the strip.
Pressure on the fixed circle supplies the force. It does no work
since $(-pn)\cdot v=-p(v\cdot n)=0$ on the circle.
We arrange the vortices in rows to match the fluxes locally.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,line width=.55pt]
  \fill[flow!4] (0,0) rectangle (11.2,7.6);
  \draw[gray!60,densely dotted] (0,0)--(0,7.6) (11.2,0)--(11.2,7.6);
  \draw[loss,line width=1pt] (0,0)--(11.2,0);
  \draw[line width=.9pt] (0,7.6)--(11.2,7.6);
  \node[below] at (5.6,-.11) {inlet \quad $J_x=d$};
  \node[above] at (5.6,7.71) {outlet \quad $J_x=0$};
  \foreach \x in {1.7,3.1,8.1,9.5}{
    \draw[flow,->,thick] (\x,-.54)--(\x,-.05);
    \draw[flow,->,thick] (\x,7.65)--(\x,8.14);
  }
  \foreach \h/\v in {0/0,.95/{H/4},1.9/{H/2},3.8/H,5.7/{3H/2},7.6/{2H}}{
    \draw (-.12,\h)--(0,\h);
    \node[left] at (-.13,\h) {$\v$};
  }
  \foreach \h in {2.85,4.75}{
    \draw[gray,dashed] (0,\h)--(11.39,\h);
    \node[right] at (11.43,\h) {cut};
  }
  \foreach \n/\h/\offset/\rad in {1/1.9/.52/3.15,2/.95/.26/2.05,3/.475/.13/1.32,4/.2375/.065/.91}{
    \pgfmathtruncatemacro{\last}{2^\n-1}
    \foreach \side in {0,1}{
      \pgfmathsetmacro{\yy}{\h+\side*(7.6-2*\h)}
      \draw[flow!20,thin] (0,\yy)--(11.2,\yy);
      \foreach \j in {0,...,\last}{
        \pgfmathsetmacro{\xx}{11.2*(\j+2/3)/(2^\n)}
        \fill[black!60] (\xx-\offset,\yy) circle[radius=\rad pt];
        \fill[flow] (\xx+\offset,\yy) circle[radius=\rad pt];
      }
    }
  }
  \foreach \h/\n in {1.9/1,.95/2,5.7/1,6.65/2}{
    \draw[flow!65] (11.2,\h)--(11.39,\h);
    \node[right] at (11.43,\h) {row $\n$};
  }
  \draw[<->,thin] (3.7333,5.24)--(9.3333,5.24)
     node[midway,fill=flow!4,inner sep=2pt] {$\ell_1=1/2$};
  \draw[<->,thin] (4.6667,1.39)--(7.4667,1.39)
     node[midway,fill=flow!4,inner sep=2pt] {$\ell_2=1/4$};
  \foreach \x in {3.7333,9.3333}
    \draw[gray,thin] (\x,5.16)--(\x,5.63);
  \foreach \x in {4.6667,7.4667}
    \draw[gray,thin] (\x,1.01)--(\x,1.47);
  \begin{scope}[shift={(7.4667,3.8)}]
    \draw (0,0) ellipse[x radius=1.42,y radius=.73];
    \draw[->] (0,.73)--(-.12,.728);
    \node[right] at (1.52,0) {$\Gamma$};
    \draw[fill=white,thick] (0,0) circle[radius=.43];
    \node at (0,0) {$Z_0$};
    \draw[flow,->,thick] (.60,-.40) .. controls (.80,-.18) and (.80,.18) .. (.60,.40);
    \draw[flow,->,thick] (-.60,-.40) .. controls (-.80,-.18) and (-.80,.18) .. (-.60,.40);
    \draw[->,loss,thick] (-1.62,0)--(-2.88,0);
    \node[left,loss] at (-2.88,0) {$-d\e_1$};
    \fill[black!60] (-6.9,.33) circle[radius=3.15pt];
    \fill[flow] (-6.9,-.33) circle[radius=3.15pt];
    \node[right,font=\footnotesize] at (-6.68,.33) {negative core};
    \node[right,font=\footnotesize] at (-6.68,-.33) {positive core};
  \end{scope}
  \node[right] at (11.43,3.8) {row $0$};
\end{tikzpicture}
\caption{One period of the strip. The dashed cuts lie on either
side of a circular hole centered at $Z_0$. The horizontal arrow
indicates the force of the wall on the strip fluid. The filled
disks mark pairs of vortices with opposite circulations.
We show the first four rows at each end before displacement,
with heights compressed and the hole and cores enlarged.}
\label{fig:rows}
\end{figure}

\subsubsection*{Why a simple pole at the center?}
Let $\Gamma$ be a simple
closed curve oriented counterclockwise, with unit normal $n$ pointing
out of its interior. On $\Gamma$ we have
\[
    n\dd S=(\dd y,-\dd x),\qquad \mathbf T=\left(p+\tfrac12|v|^2\right)\Id+\frac12
      \begin{pmatrix}-\Re F^2&\Im F^2\\\Im F^2&\Re F^2\end{pmatrix}.
\]
When the Bernoulli function is constant along $\Gamma$, its
contribution integrates to zero. Thus
\begin{equation}\label{eq:complexcurrents}
\begin{aligned}
    \oint_\Gamma F\dd Z&=-\int_\Gamma v\cdot n\dd S+\ii\oint_\Gamma(v_1\dd x+v_2\dd y),\\
    \int_\Gamma\mathbf T n\dd S&=-\frac12\left(\Im\oint_\Gamma F^2\dd Z,\ \Re\oint_\Gamma F^2\dd Z\right).
\end{aligned}
\end{equation}
In particular the force depends only on the integral of the square.

Take $\Gamma$ around the hole between the two dashed cuts in
Figure~\ref{fig:rows}. The mean momentum flux is constant from
each end to the nearer cut. Integrate $F^2$ around the period
rectangle between the cuts. The vertical sides cancel by periodicity,
so Cauchy's theorem yields
\[
    \oint_\Gamma F^2\dd Z=\av{F^2}_{\rm below}-\av{F^2}_{\rm above}=(1+2\ii d)-1=2\ii d,\qquad
    \int_\Gamma\mathbf T n\dd S=-d\e_1 .
\]

Let $Z_0=b+\ii H$ be the center of the hole. We take $b=-1/3$
modulo one, as in the figure. In the Laurent expansion of $F^2$
about $Z_0$ only $(Z-Z_0)^{-1}$ contributes to the integral. Its
coefficient must be $2\ii d/(2\pi\ii)=d/\pi$.

How does the pressure on the circle produce this term? Consider
first a single hole of radius $r$ in the plane. In the coordinate
$\zeta=(Z-Z_0)/r$ the unit stream has normal velocity $\sin\theta$
on $\zeta=e^{\ii\theta}$. We cancel it by adding $\zeta^{-2}$ and
then allow a circulation $2\pi r\gamma$ with $\gamma$ real. Indeed
\[
   F=1+\zeta^{-2}+\gamma\zeta^{-1},\qquad \zeta F=2\cos\theta+\gamma,\quad |\zeta|=1.
\]
The normal velocity $\Im(\zeta F)$ is zero. The tangential
velocity $\Re(\zeta F)$ determines the pressure on the wall,
\[
   p(\theta)=\tfrac12-\tfrac12(2\cos\theta+\gamma)^2,\qquad
   r\int_0^{2\pi}p(\theta)\,(\cos\theta,\sin\theta)\dd\theta=-2\pi r\gamma\e_1 .
\]
For $\gamma>0$ the stream is faster on the right. The pressure
is higher on the left, $p(\pi)-p(0)=4\gamma$. The wall therefore
pushes the fluid to the left. It does no work since $p\,v\cdot n=0$.
The term $2r\gamma/(Z-Z_0)$ in $F^2$ yields the same force by
\eqref{eq:complexcurrents}. We need $2\pi r\gamma=d$.
Section~\ref{sec:circular} treats a nonconstant incident velocity.

We repeat the simple pole with period one. By the geometric series,
\begin{equation}\label{eq:cotwaves}
    K_1(Z)=\pi\cot(\pi Z)=\ii\pi\left(1+2\sum_{k\geq1}e^{-2\pi\ii kZ}\right),\qquad \Im Z<0 .
\end{equation}
Above the pole we use conjugation. The two means of $K_1$ are
therefore $\ii\pi$ and $-\ii\pi$. Adding the midpoint of the
desired means, we obtain
\[
    \av{1+\ii d+\tfrac d\pi K_1(Z-Z_0)}=
    \begin{cases}
        1+2\ii d&\text{for }y<H,\\
        1&\text{for }y>H .
    \end{cases}
\]
This accounts for the two means of $F^2$. With these terms alone
the first harmonic of the tangential momentum flux would survive
at the inlet,
\[
    J_x(x,0)=d+d\sum_{k\geq1}e^{-2\pi kH}\cos(2\pi k(x-b)),\qquad
    \int_\T J_x(x,0)\cos(2\pi(x-b))\dd x=\tfrac d2 e^{-2\pi H}\ne0 .
\]

\subsubsection*{Why double poles for the other vortices?}
We want to cancel all nonconstant modes while preserving both
means of $F^2$. Differentiating $K_1$ in $x$ removes its mean
on every horizontal cut away from the pole line. Thus we take
\[
    K_2(Z)=-K_1'(Z)=\frac{\pi^2}{\sin^2(\pi Z)}=\frac1{Z^2}+O(1)\quad\text{as }Z\to0.
\]

For a vortex of positive radius, the coefficient of the double pole
measures the integral of the Bernoulli deficit over the core.
Let $\Omega$ be a disk centered at $Z_*$ enclosing one
ordinary core. Write $B=p+|v|^2/2$ and let $B_0$ be its constant
value in the irrotational collar around $\partial\Omega$.
By the formula for $\mathbf T$ above,
\[
    \diver\mathbf T=0\quad\Longleftrightarrow\quad (\partial_x+\ii\partial_y)F^2=2(\partial_x-\ii\partial_y)B .
\]
Take any holomorphic $Q$ on a neighborhood of $\overline\Omega$.
With $\dd A=\dd x\dd y$, Green's formula and integration by parts yield
\begin{equation}\label{eq:corepressure}
    \frac1{2\pi\ii}\oint_{\partial\Omega} QF^2\dd Z =\frac1\pi\int_\Omega Q(\partial_x-\ii\partial_y)(B-B_0)\dd A
    =\frac2\pi\int_\Omega Q'(B_0-B)\dd A .
\end{equation}
Write $F^2=\sum_{j\in\Z}a_j(Z-Z_*)^{-j}$ near the circle.
Taking $Q=1$ and $Q=Z-Z_*$ we obtain
\[
    a_1=0,\qquad a_2=\frac2\pi\int_\Omega(B_0-B)\dd A .
\]
The first vanishes because there is no net force on the core.
The second measures the drop in the Bernoulli function inside it.
For our cores $B\leq B_0$ by \eqref{eq:diskB}.

For example, take a disk of radius $R$ in rigid rotation with
circulation $2\pi\gamma$. The tangential velocity at distance
$r$ from the center equals $\gamma r/R^2$ inside and $\gamma/r$
outside. For $0<r<R$ the radial momentum equation yields
\[
    p'(r)=\frac{\gamma^2r}{R^4},\qquad B_0-B(r)=\frac{\gamma^2(R^2-r^2)}{R^4},\qquad
    4\int_0^R r(B_0-B(r))\dd r=\gamma^2 .
\]
Thus the two senses of rotation produce the same double pole,
independently of $R$. The vortex conserves energy since the
velocity is tangent to the circles on which $B$ is constant.

How can we keep a vortex at rest in a stream?
Pass to the point model with the same circulation $2\pi\gamma\ne0$.
Let $\zeta$ be the coordinate centered at the vortex and $A$ the
complex velocity there due to the rest of the flow. Then
\[
    F=\frac{\gamma}{\zeta}+A+O(\zeta),\qquad F^2=\frac{\gamma^2}{\zeta^2}+\frac{2\gamma A}{\zeta}+O(1).
\]
The residue $2\gamma A$ must vanish, so we need $A=0$.

\goodbreak
\begin{samepage}
A single vortex in a unit stream has $A=1$. We place two vortices
at $\pm1/2$ with residues $\pm g$. At either vortex the other
contributes $-g$, so $1-g=0$ (Figure~\ref{fig:stationarypair}).
In coordinates centered at the midpoint we obtain
\begin{equation}\label{eq:pairzero}
\begin{aligned}
    F_{\rm pair}(\zeta)&=1+\frac{1}{\zeta-1/2}-\frac{1}{\zeta+1/2},\\
    F_{\rm pair}(\zeta)^2&=1+\frac{1}{(\zeta-1/2)^2}+\frac{1}{(\zeta+1/2)^2}.
\end{aligned}
\end{equation}
\nopagebreak
\noindent\begin{minipage}{\linewidth}
\makeatletter\def\@captype{figure}\makeatother
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,>=Latex,
    line cap=round,line join=round,inner sep=1.5pt]
  \path[use as bounding box] (0,0) rectangle (454,166);
  \node at (100,155) {Drift of each point vortex};
  \node at (336,155) {Streamlines of the pair};
  \foreach \x/\clr/\sgn in {46/black!60/-,154/flow/+}{
    \draw[flow,line width=1.15pt,->] (\x,84)--(\x,126);
    \draw[loss,line width=1.15pt,->] (\x,68)--(\x,26);
    \fill[\clr] (\x,76) circle[radius=6pt];
    \node[white] at (\x,76) {$\sgn$};
  }
  \draw[black!64,line width=.85pt,->] (37,62) arc[start angle=237,end angle=123,radius=16.64pt];
  \draw[flow,line width=.85pt,->] (163,62) arc[start angle=-57,end angle=57,radius=16.64pt];
  \node[flow] at (100,114) {uniform stream};
  \node[flow] at (100,98) {$\e_2$};
  \node[loss] at (100,54) {$-\e_2$};
  \node[loss] at (100,38) {from its partner};
  \node at (100,9) {net drift $\e_2-\e_2=0$};
  \begin{scope}[shift={(336,76)},x=49pt,y=49pt]
    \foreach \sx in {1,-1}{
      \begin{scope}[xscale=\sx]
      \foreach \sy in {1,-1}{
        \begin{scope}[yscale=\sy]
        \draw[flow!86,line width=.58pt] (1.15340,0)
          .. controls (1.15340,0.21667) and (1.08255,0.43333) .. (0.92633,0.65000)
          .. controls (0.88728,0.70417) and (0.84287,0.75833) .. (0.79523,0.81250)
          .. controls (0.74759,0.86667) and (0.69673,0.92083) .. (0.64876,0.97500)
          .. controls (0.60080,1.02917) and (0.55644,1.08333) .. (0.51978,1.13750)
          .. controls (0.48311,1.19167) and (0.45385,1.24583) .. (0.43033,1.30000);
        \draw[flow!86,line width=.58pt] (1.34250,0)
          .. controls (1.34250,0.10833) and (1.33049,0.21667) .. (1.30691,0.32500)
          .. controls (1.28333,0.43333) and (1.24798,0.54167) .. (1.20370,0.65000)
          .. controls (1.11512,0.86667) and (0.98991,1.08333) .. (0.89972,1.30000);
        \draw[flow!86,line width=.58pt] (1.58374,0)
          .. controls (1.58374,0.21667) and (1.55160,0.43333) .. (1.49772,0.65000)
          .. controls (1.44383,0.86667) and (1.36972,1.08333) .. (1.30484,1.30000);
        \draw[flow!86,line width=.58pt] (1.87618,0)
          .. controls (1.87618,0.21667) and (1.85621,0.43333) .. (1.82262,0.65000)
          .. controls (1.78902,0.86667) and (1.74266,1.08333) .. (1.69779,1.30000);
        \draw[flow!86,line width=.58pt] (2.21037,0)
          .. controls (2.21037,0.21667) and (2.19789,0.43333) .. (2.17644,0.65000)
          .. controls (2.15500,0.86667) and (2.12502,1.08333) .. (2.09403,1.30000);
        \draw[draw=flow,fill=flow!7,line width=.87pt] (0,0) -- (0,0.86603)
          .. controls (0.13661,0.86603) and (0.27317,0.84428) .. (0.39938,0.80194)
          .. controls (0.52559,0.75960) and (0.64136,0.69661) .. (0.73796,0.61699)
          .. controls (0.83455,0.53738) and (0.91191,0.44116) .. (0.96419,0.33553)
          .. controls (1.01646,0.22990) and (1.04363,0.11499) .. (1.04363,0);
        \draw[flow,line width=.60pt] (0.13839,0)
          .. controls (0.13839,0.06354) and (0.14795,0.12693) .. (0.16635,0.18327)
          .. controls (0.18475,0.23961) and (0.21198,0.28883) .. (0.24598,0.32740)
          .. controls (0.31398,0.40454) and (0.40956,0.43814) .. (0.50573,0.42889)
          .. controls (0.60189,0.41963) and (0.69747,0.36806) .. (0.76547,0.28948)
          .. controls (0.83347,0.21089) and (0.87306,0.10568) .. (0.87306,0);
        \draw[flow,line width=.60pt] (0.30447,0)
          .. controls (0.30447,0.05408) and (0.32560,0.10774) .. (0.36188,0.14547)
          .. controls (0.39817,0.18319) and (0.44917,0.20457) .. (0.50048,0.20400)
          .. controls (0.55180,0.20343) and (0.60280,0.18102) .. (0.63909,0.14328)
          .. controls (0.67537,0.10554) and (0.69650,0.05292) .. (0.69650,0);
        \end{scope}
      }
      \fill[flow] (0.71916,0.89732) -- (0.75815,0.78840) -- (0.82350,0.84734) -- cycle;
      \fill[flow] (1.22911,-0.58715) -- (1.14824,-0.66988) -- (1.22983,-0.70284) -- cycle;
      \fill[flow] (1.54161,0.45125) -- (1.51545,0.33856) -- (1.60229,0.35275) -- cycle;
      \fill[flow] (1.85303,-0.42341) -- (1.79649,-0.52435) -- (1.88385,-0.53492) -- cycle;
      \fill[flow] (2.20857,0.15699) -- (2.16638,0.04926) -- (2.25437,0.05075) -- cycle;
      \fill[flow] (0.66113,0.67586) -- (0.71561,0.58442) -- (0.76418,0.64920) -- cycle;
      \fill[flow] (0.74505,-0.61295) -- (0.64200,-0.63961) -- (0.69057,-0.70439) -- cycle;
      \fill[flow] (0.37696,0.41982) -- (0.48014,0.39371) -- (0.46866,0.47385) -- cycle;
      \fill[flow] (0.48078,-0.43470) -- (0.38907,-0.38066) -- (0.37759,-0.46081) -- cycle;
      \fill[flow] (0.61205,0.17500) -- (0.64580,0.07405) -- (0.70705,0.12699) -- cycle;
      \fill[flow] (0.68063,-0.09565) -- (0.58563,-0.14365) -- (0.64688,-0.19660) -- cycle;
      \end{scope}
    }
    \draw[flow,line width=.84pt] (0,-1.30)--(0,1.30);
    \foreach \h in {-.8660254,.8660254}{
      \fill[white,draw=flow,line width=.72pt] (0,\h) circle[radius=1.72pt];
    }
    \foreach \h in {-1.12,1.12}{
      \fill[flow] (0,\h) -- (-.044,\h-.108) -- (.044,\h-.108) -- cycle;
    }
    \fill[flow] (0,-.055) -- (-.045,.06) -- (.045,.06) -- cycle;
    \foreach \x/\clr/\sgn in {-.5/black!60/-,.5/flow/+}{
      \fill[\clr] (\x,0) circle[radius=5.05pt];
      \node[white,font=\footnotesize] at (\x,0) {$\sgn$};
    }
  \end{scope}
\end{tikzpicture}
\caption{The stationary pair in \eqref{eq:pairzero}. Each vortex induces
$-\e_2$ at its partner, canceling the uniform stream $\e_2$.
The streamlines on the right are level curves of
$\Re\zeta+\log|(\zeta-1/2)/(\zeta+1/2)|$. The flow is downward
between the stagnation points $\zeta=\pm\ii\sqrt{3}/2$ (open circles).}
\label{fig:stationarypair}
\end{minipage}
\par
\end{samepage}
\medskip

For a pair of separation $r$ about $Z_*$ take $\zeta=(Z-Z_*)/r$.
At distances much larger than $r$,
\[
    F_{\rm pair}(\zeta)^2=1+\frac{2r^2}{(Z-Z_*)^2} +O\left(\frac{r^4}{|Z-Z_*|^4}\right).
\]
Thus each pair contributes $2r^2 K_2(Z-Z_*)$ to leading order.
For the circle with $\gamma=0$ we have $F^2=1+2\zeta^{-2}+\zeta^{-4}$.
Its leading double pole has exactly the same strength.

\subsubsection*{Why both signs of vorticity at small scales?}
Take any interval $A$ of the inlet. We show that both signs of
vorticity occur above $A$ within a bounded number of successive
dyadic scales. Consider a bounded stationary Euler flow, smooth in a collar
$\T\times(0,h)$ without holes, with bounded pressure. Assume only the
prescribed boundary fluxes at $y=0$. Let $a$ be the incoming
normal speed, here $a=1$, and let $u_{\rm in}=(d,1)$.

In the incoming frame the relative energy current is a linear
combination of the three conserved currents. Its upward flux at the
inlet is $-d^2/2$ by \eqref{eq:pressurework}. The two sides of
$A\times(0,y)$ contribute $O(y)$. Splitting $v_2=a+(v_2-a)$ in
the kinetic term yields
\[
   \frac a2\int_A|v-u_{\rm in}|^2\dd x+\int_A(v_2-a)\left(p+\frac{|v-u_{\rm in}|^2}2\right)\dd x
      =-\frac{d^2}2|A|+O(y).
\]
The first term is nonnegative. By boundedness and Cauchy's
inequality, for $0<y\leq c|A|$ with $c$ sufficiently small,
\[
   |A|\lesssim\int_A |v_2-a|\dd x\leq |A|^{1/2}\left(\int_A(v_2-a)^2\dd x\right)^{1/2} .
\]
This estimate holds even on lines through the vortex cores.

To relate this fluctuation to the vorticity
$\omega=\partial_xv_2-\partial_yv_1$, let $V$ be the tangential
velocity averaged from the inlet up to height $y$. If $|v|\leq m$,
\[
   \Theta(x,y)=\int_0^y v_1(x,s)\dd s,\qquad V=\Theta/y,\qquad |V|\leq m .
\]
Testing mass conservation between the inlet and height $y$ by a
function of $x$ yields $\partial_x\Theta=a-v_2$. Thus
\[
   y\partial_x V=a-v_2,\qquad y\partial_y V=v_1-V .
\]
To estimate $\omega_\pm=\max\{\pm\omega,0\}$ separately, we
use $0\leq\pm(V\pm m)\leq2m$. By the product rule,
\begin{equation}\label{eq:vortexsigns}
\begin{aligned}
    2m\omega_\pm\geq (V\pm m)\omega
      &=\partial_x\big((V\pm m)(v_2-a)\big)-\partial_y\big((V\pm m)v_1-V^2/2\big)\\
      &\quad+\frac{(v_2-a)^2+(v_1-V)^2}{y} .
\end{aligned}
\end{equation}
For $0<s<t\leq c|A|$ integration over $A\times(s,t)$ costs
$O(|A|)$ on the boundary. The last term contributes at least a
constant times $|A|\int_s^t\dd y/y$. Thus for $t/s$ sufficiently large,
\[
   \int_s^t\int_A\omega_\pm\dd x\dd y\gtrsim |A|\log(t/s).
\]
Thus both signs occur within a bounded number of successive dyadic
scales. For our strip $|\nabla v|\lesssim 1/y$ by
Proposition~\ref{prop:strip}, so the reverse inequalities also hold.

\subsubsection*{Pressure between two rows}
In a gap the mean normal momentum flux is $a^2$. Thus with
$\bar p(y)=\av p$ and $\sigma^2(y)=\av{(v_2-a)^2}$,
\[
   -\bar p=\sigma^2=\av{(v_2-a)v_2}=\av{\Theta\partial_x v_2}\leq my\av{|F'|^2}^{1/2}.
\]
Since $p+|F|^2/2$ is constant there and $F$ is holomorphic,
\begin{equation}\label{eq:curvature}
   -\bar p''(y)=\tfrac12\av{\Delta |F|^2}=2\av{|F'|^2}\geq\frac{2\sigma^4}{m^2 y^2}.
\end{equation}
Thus the fluctuation of the normal velocity forces the mean
pressure to be strictly concave even where the vorticity vanishes.

\subsubsection*{Does the pressure work have a limit at the inlet?}\label{sec:workcuts}
We return to Figure~\ref{fig:balance} with $a=1$. In any
open horizontal band missing the core disks in the inlet
collar, holomorphy and periodicity imply
\[
    \frac{\mathrm d}{\mathrm ds}\av{F^j}(s)=\ii\int_\T\partial_x(F^j)(x+\ii s)\dd x=0,\qquad j=1,2 .
\]
The kinetic flux involves a complex conjugate,
\[
    K(s)=\tfrac12\Re\av{F^2\bar F}(s),\qquad W(s)=-\av{pv_2}(s)=K(s)-\tfrac12 .
\]
At $\Sigma$ we prescribe the combined flux $K-W$ on the strip side.

\goodbreak
\begin{samepage}
Consider first two waves in a band about height $s_0$.
For an integer $k\geq1$ let
\[
    q=e^{2\pi\ii k(Z-\ii s_0)},\qquad F=1+\sqrt d\,(q+\ii/q),\qquad p=\tfrac12(1-|F|^2).
\]
We have $\av F=1$ and $\av{F^2}=1+2\ii d$ at every height.
The modes of $F-1$ are $\pm k$ and those of $(F-1)^2$ are $0,\pm2k$.
Thus $\av{(F-1)^2\overline{(F-1)}}=0$ and
\[
    W(s)=\av{|F-1|^2}=d(|q|^2+|q|^{-2})=2d\cosh(4\pi k(s-s_0)).
\]
At $s=s_0$ we recover $v_1=v_2-1$ and $W=2d$ as in the two-state
calculation. Moving the cut from $s_0$ by $1/(4\pi k)$ multiplies
$W$ by $\cosh(1)$ for every $k$.
\end{samepage}

How much does $W$ vary in the actual strip? For large $n$ take
consecutive rows at nominal heights $h=H2^{-n}$ and $h/2$. The
middle half of the gap, $5h/8\leq s\leq7h/8$, lies outside the
cores. By \eqref{eq:exterior} and \eqref{eq:separated} we have $|F^2-1|<1/2$,
so $v_2=\Re F\geq1/2$ for the root near one. On each such cut
$\av{v_2}=1$ and $\av{F^2}=1+2\ii d$. Thus $\sigma^2(s)\geq d^2/2$
by the variance bound above.

By the Cauchy--Riemann equations,
\[
    \Delta v_2=0,\qquad \nabla v_1\cdot\nabla v_2=0,\qquad |\nabla v_1|^2=|\nabla v_2|^2=|F'|^2 .
\]
Consequently
\[
    \Delta(v_2|F|^2)=v_2\Delta|F|^2+2\nabla v_2\cdot\nabla |F|^2=8v_2|F'|^2 .
\]
The horizontal second derivative integrates to zero. Thus by
\eqref{eq:curvature} the work is strictly convex in this interval,
\[
    W''(s)=K''(s)=4\av{v_2|F'|^2}\geq-\bar p''(s)\gtrsim\frac{d^4}{m^2h^2}.
\]
The factor $h^{-2}$ compensates for the shrinking gap. Comparing the
two ends of our interval with the midpoint, we obtain
\[
    W(5h/8)+W(7h/8)-2W(3h/4)=\int_{-h/8}^{h/8}(h/8-|r|)W''(3h/4+r)\dd r\gtrsim\frac{d^4}{m^2}.
\]
If $W(s)$ had a limit at zero, the left hand side would tend to
zero. Since $d>0$ is fixed, neither $W(s)$ nor $K(s)$ has a limit.

Halving the height preserves the position relative to the rows.
For smooth cores the comparison at the
\hyperref[sec:dyadicwork]{end of Appendix~\ref*{app:finite}}
includes cuts crossing a core. We obtain a continuous function
$W_*$ such that, locally uniformly for $y>0$,
\[
    W(2^{-n}y)\to W_*(y),\qquad W_*(2y)=W_*(y).
\]
The midpoint inequality passes to the limit, so $W_*$ is nonconstant.
Write $s=2^{-n}y$ with $H/2\leq y\leq H$. By uniform convergence,
\[
    W(s)=W_*(s)+o(1)\quad\text{as }s\to0^+.
\]
Thus the oscillations are asymptotically periodic in $\log_2 s$.
The subsequential limits form the interval $W_*([H/2,H])$.
Figure~\ref{fig:workprofile} shows the oscillations for a finite
approximation of the strip.

\subsubsection*{Why do we also need vortices near the outlet?}
There is no loss at the outlet, so the preceding lower bound on
the variance need not hold there.
Suppose a whole band next to either end were free of vortices.
Since $\partial_y F^2=\ii\partial_x F^2$ there, integration by parts
yields for $k\in\Z$
\[
    \wh{F^2}(k,y)=\int_\T F^2(x+\ii y)e^{2\pi\ii kx}\dd x,\qquad
    \partial_y\wh{F^2}(k,y)=2\pi k\wh{F^2}(k,y).
\]
Thus $e^{-2\pi ky}\wh{F^2}(k,y)$ is constant in the band. For
$k\ne0$ its limit at the end must be zero. Hence $F^2$ is constant
in the band and, by analytic continuation, in the connected exterior
of the cores and the hole. The two end means would coincide.

\subsubsection*{At what height can we correct a given frequency?}
Consider a double pole at $x_0+\ii h$ above the inlet. Differentiating
the series for $K_1$ we obtain
\[
    K_2(x-x_0-\ii h)=-4\pi^2\sum_{k\geq1} k e^{-2\pi kh}e^{2\pi\ii kx_0}e^{-2\pi\ii kx}.
\]
Moving the pair horizontally changes the phase. Since $e^{-2\pi kh}$
decays exponentially in $k$ at fixed height, we bring the pairs
closer to the inlet as the wavelength decreases.

Starting at the circle, we halve the distance to the chosen
end and double the number of pairs at each step (Figure~\ref{fig:rows}).
Row $n\geq1$ has spacing $\ell_n=2^{-n}$ and $2^n$ sites at distance
$H\ell_n$ from the end. For small $\delta>0$ we take $r=\delta\ell_n$
so that $|2r^2/(Z-Z_*)^2|=2\delta^2$ at distance $\ell_n$ from the pair.
In the point model each row then has total circulation $2\pi r\,2^n=2\pi\delta$
of each sign, as suggested by \eqref{eq:vortexsigns}.

Horizontal displacements allow us to correct the Fourier modes
missing from an equally spaced row. At the equally spaced sites $x=(j+b)\ell_n$
we can factor out the common phase $e^{2\pi\ii k b\ell_n}$.
The remaining average is
\[
    \ell_n\sum_{j=0}^{2^n-1}e^{2\pi\ii k j\ell_n}=
    \begin{cases}1&\text{if }2^n\text{ divides }k,\\0&\text{otherwise}.\end{cases}
\]
Thus the undisplaced row contributes nothing for $0<k<2^n$.
Let $\Delta x_j$ be the horizontal displacement of pair $j$ in units of
the row spacing. To first order the change in the average is
\[
    2\pi\ii k\ell_n\left(\ell_n\sum_{j=0}^{2^n-1}\Delta x_j\,e^{2\pi\ii k j\ell_n}\right).
\]
The expression in parentheses is a Fourier coefficient of the
displacements. For every $k\geq1$ we choose the unique row with
\[
    1\leq 2\pi kH\ell_n<2,\qquad\text{so that}\qquad e^{-2}<e^{-2\pi kH\ell_n}\leq e^{-1}.
\]
Both the attenuation and the factor $k\ell_n$ are now bounded
away from zero uniformly in $k$ for fixed $H$. All frequencies
assigned to this row are less than $2^n/2$ for large $H$, so their
sines and cosines are independent on the $2^n$ sites. We can thus
vary both the real and imaginary parts of each assigned coefficient.
We account for the effect on the other frequencies when we invert
the full system in Section~\ref{sec:inverse}.

\subsubsection*{How to preserve the mass flux}
The double poles have mean zero in $F^2$, but taking the square root
can change the mean mass flux. Consider their contribution alone in a unit
stream. In the model $F^2=1+2\delta^2 U$ every site of row $n$
contributes a translate of $\ell_n^2 K_2$ to $U$. On a cut
between rows $\av U=0$. Taking the square root near one we obtain
\[
    F=1+\delta^2 U-\tfrac12\delta^4 U^2+O(\delta^6),\qquad
    \av{J_m}=1-\tfrac12\delta^4\Re\av{U^2}+O(\delta^6).
\]
With the same Fourier convention as above,
\[
    \av{U^2}=2\sum_{k\geq1}\wh U(k)\wh U(-k).
\]
By \eqref{eq:waves} the two factors come from opposite sides of
the cut. Thus the first possible change of mean mass flux comes
from the interaction of the rows across the cut. This is why in
\eqref{eq:datapair} we prescribe changes in the fluxes of order
$\delta^4$.

We must also prevent each pair from acting as a source or sink.
In the lower half let $M_n$ be the upward mass flux between rows $n$
and $n+1$. For pair $j$ in row $n\geq1$ let $Q_j$ be the mass flux
out of a small circle enclosing it. First make all the $Q_j$
equal on this row. If $M_n=1$ on every cut, the divergence theorem
between cuts implies
\[
    Q_j=2^{-n}\sum_{i=0}^{2^n-1}Q_i=2^{-n}(M_{n-1}-M_n)=0 .
\]
We use this identity also for the full flow in \eqref{eq:masscontour}.

To compute the effect of a displacement on $Q_j$, we expand $U$
near pair $j$. In the coordinate $z$ centered
at pair $j$ and measured in units of $\ell_n$, write
$U=z^{-2}+U_j(z)$ with $U_j$ regular at zero. The coefficient of
$1/z$ in $U^2$ is $2U_j'(0)$. Integrating the square root expansion
around the circle at fixed $n$ we obtain
\[
    Q_j=-\Re\oint F\dd Z=-2\pi\ell_n\delta^4\Im U_j'(0)+O(\ell_n\delta^6).
\]
Displace the sites by $\Delta x_j+\ii\Delta y_j$ in units of
the spacing. The neighbor with index $j-l$
contributes $-2/l^3$ to $U_j'(0)$ before displacement, including
the periodic images. Since $(z^{-2})''=6z^{-4}$, the
linear change in $\Im U_j'(0)$ due to the row itself is
\[
    6\sum_{l\ne0}\frac{\Delta y_j-\Delta y_{j-l}}{l^4}.
\]
The horizontal displacements remain free to correct the incoming
waves. A vertical displacement proportional to $e^{2\pi\ii qj}$
has response factor
\[
    6\sum_{l\ne0}\frac{1-\cos(2\pi lq)}{l^4}\sim q^2,\qquad 0<|q|\leq1/2 .
\]
The upper bound follows from $1-\cos t\leq t^2/2$ and the lower
bound from $l=1$. At the smallest frequency $q=2^{-n}$ we would
lose a factor $4^n$ on inversion.

\subsubsection*{How to move the pairs to correct a long wave}
The horizontal displacements used to correct the incoming waves have relative
frequency $q=k\ell_n$ with $1\leq2\pi H|q|<2$. We can still move
the even sites to the left and the odd sites to the right. This
motion has frequency $1/2$. How can it affect a long wave?

Consider the first harmonic of the coarser row $n-1$. It has
wavelength $2\ell_n$ and travels a distance $H\ell_n$ to row $n$.
Its amplitude is reduced by the factor $\tau=e^{-\pi H}$.
Let $\xi=x/\ell_n-b$, so that the finer sites are at $\xi=j$ and
the coarser sites at $\xi=2j+b$. By the formula for $K_2$ the
contribution of this harmonic to $\Im U_j'(0)$, in units
of $4\pi^3$, is the value at $\xi=j$ of
\[
    A(\xi)=\Im\big(\ii\tau e^{-\pi\ii(\xi-b)}\big)=\tau\cos\big(\pi(\xi-b)\big).
\]
At successive sites both the value and the slope change sign,
\[
    A(j)=\tfrac12\tau(-1)^j,\qquad A'(j)=\pi\tau\sin(\pi b)(-1)^j,\qquad b=-1/3.
\]
If the two rows were aligned, $b=0$, every slope would vanish.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.95cm,font=\small,>=Latex,line width=.55pt]
  \fill[flow!4] (-.68,.7) rectangle (8.32,2.95);
  \draw[flow!30] (-.68,2.55)--(8.32,2.55) (-.68,1.05)--(8.32,1.05);
  \draw[dashed,gray] (-.68,1.8)--(8.32,1.8);
  \foreach \j in {0,2,4,6}{
    \fill[flow] (1.1*\j-.36667,2.55) circle[radius=2.3pt];
  }
  \draw[<->,thin] (1.833,3.25)--(4.033,3.25) node[midway,fill=white] {$2\ell_n$};
  \draw[gray,thin] (1.833,2.67)--(1.833,3.32) (4.033,2.67)--(4.033,3.32);
  \draw[<->,thin] (2.2,.35)--(3.3,.35) node[midway,fill=white,inner sep=1pt] {$\ell_n$};
  \draw[->,thin] (-.68,-1.04)--(8.4,-1.04) node[right] {$\xi$};
  \draw[flow,thick,domain=-.61:8.23,samples=140,smooth]
     plot (\x,{-1.04+.69*cos(180*\x/1.1+60)});
  \foreach \j in {0,...,7}{
    \pgfmathsetmacro{\parity}{cos(180*\j)}
    \pgfmathsetmacro{\xx}{1.1*\j}
    \pgfmathsetmacro{\yy}{-1.04+.345*\parity}
    \pgfmathsetmacro{\xm}{\xx-.275*\parity}
    \pgfmathsetmacro{\ym}{-1.04+.69*cos(180*\xm/1.1+60)}
    \draw[gray,densely dotted] (\xx,1.04)--(\xx,\yy);
    \draw[loss,->,line width=.8pt] (\xx,1.35)--({\xx-.36*\parity},1.35);
    \filldraw[flow,fill=white] (\xx,1.05) circle[radius=2.15pt];
    \fill[loss] (\xm,1.05) circle[radius=2.15pt];
    \filldraw[flow,fill=white] (\xx,\yy) circle[radius=2.15pt];
    \fill[loss] (\xm,\ym) circle[radius=2.15pt];
  }
  \draw[<->] (8.64,1.05)--(8.64,2.55);
  \node[right,fill=white,inner sep=1pt] at (8.72,1.8) {$H\ell_n$};
  \node[right] at (10.05,2.55) {row $n-1$};
  \node[right] at (10.05,1.8) {cut};
  \node[right] at (10.05,1.05) {row $n$};
  \node[right] at (9.25,-1.04) {wave $A(\xi)$};
\end{tikzpicture}
\caption{The first harmonic from row $n-1$ sampled by row $n$.
Open circles mark the original sites and the corresponding values
of the wave. The arrows indicate exaggerated horizontal displacements.
Each filled point on the graph lies above its open neighbor.
The two motions change the sampled values in the same direction.}
\label{fig:alternation}
\end{figure}

First cancel $A(j)$ by moving the sites vertically. At frequency
$1/2$ the response of their own row in the same units is $\pi/16$
by \eqref{eq:fourth}. Thus we take
\[
   \frac{\pi}{16}\Delta y_j+A(j)=0,\qquad \Delta y_j=-\frac{8\tau}{\pi}(-1)^j .
\]
Let $L_n(j)$ vary slowly along row $n$, with Fourier coefficients
\[
   \wh L_n(q)=\ell_n\sum_{j=0}^{2^n-1} L_n(j)e^{2\pi\ii qj},\qquad q\in\ell_n\Z/\Z .
\]
Move the sites horizontally as in Figure~\ref{fig:alternation}.
To first order the change in $A$ is
\[
   \Delta x_j=\frac{\tau(-1)^j}{\pi\sin(\pi b)}L_n(j),\qquad A'(j)\Delta x_j=\tau^2 L_n(j).
\]
The two alternating signs have canceled. We can therefore produce
a slowly varying response without dividing by $q^2$.

Why can such a small displacement change the mean flux in the
gap above row $n$? Recall that $\av{U^2}$ pairs waves of equal
wavelength from opposite sides of the cut. Before displacement
the longest common wavelength is $\ell_n$. Alternating the sites
creates a wave of twice the wavelength on the finer row. Its
amplitude is only of order $\tau$, but it decays more slowly.
Halfway between the rows the two products have the same order,
\[
    \underbrace{\tau\cdot\tau}_{\text{wavelength }\ell_n}
      =\tau^2=\underbrace{\sqrt\tau\cdot(\tau\sqrt\tau)}_{\text{wavelength }2\ell_n}.
\]
Write $\av{U^2}_n$ for the mean on the cut between rows $n$
and $n+1$. At vertical incidence the calculation leading to
\eqref{eq:gapresult} yields for fixed $n$ as $H\to\infty$,
\[
    \frac{\av{U^2}_{n-1}}{16\pi^4\tau^2}=\underbrace{4e^{2\pi\ii b}}_{\text{undisplaced rows}}
       -\underbrace{8e^{\pi\ii b}}_{\text{vertical motion}}
       -\underbrace{\frac{\ii e^{\pi\ii b}}{\sin(\pi b)}\wh L_n(0)}_{\text{horizontal motion}}+o(1) .
\]
The mass condition cancels the real part. Since $b=-1/3$, we need
$-2-4+\wh L_n(0)=o(1)$, hence $\wh L_n(0)=6+o(1)$. The
imaginary part is then $4\sqrt3+o(1)$. We return to its physical
meaning below.

Why do we prescribe the flux itself if no pair can supply mass?
Compare the coefficients of $\delta^4$ in
$\sum_jQ_j=M_{n-1}-M_n$. By the preceding calculation on the
two sides of row $n$,
\[
   \frac{\ell_n\sum_j\Im U_j'(0)}{4\pi^3\tau^2}=\frac{\Re\av{U^2}_{n-1}-\Re\av{U^2}_n}{16\pi^4\tau^2}
      =\wh L_n(0)-\wh L_{n+1}(0)+o(1).
\]
Changing all the means $\wh L_n(0)$ by the same amount changes
the flux in every gap equally to leading order. The difference
alone cannot determine the common value.

For a nonconstant long wave the two rows still act at the same
physical frequency (Figure~\ref{fig:rowfrequency}, right). Indeed on
passing from row $n+1$ to row $n$ the number of sites halves and
\[
    e^{2\pi\ii(1/2+q/2)2j}=e^{2\pi\ii qj},\qquad \frac{q/2}{\ell_{n+1}}=\frac q{\ell_n} .
\]
With the vertical motion fixed as above, the corresponding
difference in \eqref{eq:lowresult} is, to leading order,
\[
    \wh L_n(q)-m(2\pi Hq)\wh L_{n+1}(q/2),\qquad 0<2\pi H|q|<1.
\]
Here the two side frequencies $1\pm q$ decay by factors
$\tau e^{\mp\pi Hq}$ on crossing the distance $H\ell_n/2$. Combining
them yields
\[
    m(t)=\cosh(t/2)+\frac{\ii}{\sqrt3}\sinh(t/2),\qquad
    \prod_{j=0}^{N-1}|m(2^{-j}t)|\leq e^{|t|},\quad |t|<1.
\]
Indeed $|m(t)|\leq e^{|t|/2}$ and the argument halves at each step
towards the inlet. If the differences vanish at a fixed physical
frequency $k=q/\ell_n$, then
\[
    |\wh L_n(q)|\leq \mathrm e\,|\wh L_{n+N}(2^{-N}q)|,\qquad N\geq1.
\]
Thus decay at fixed $k\ne0$ rules out a nonzero solution of
the homogeneous difference equation. In Section~\ref{sec:rows} we choose a norm ensuring geometric decay,
so we can also sum the inhomogeneous differences.

\subsubsection*{From point vortices to a bounded velocity}
Near the stagnation points $\zeta=\pm\ii\sqrt{3}/2$ in
Figure~\ref{fig:stationarypair}, a perturbation of $F_{\rm pair}^2$
could split a double zero into two simple zeros and destroy the
holomorphic square root. We therefore construct the velocity itself.
In each ordinary core we seek a stream function $\psi$ and a smooth
function $G$ of $\psi$ such that
\[
    v=(-\psi_y,\psi_x),\qquad \Delta\psi=G'(\psi),\qquad p=G(\psi)-\tfrac12|v|^2 .
\]
Then $\diver v=0$ and
\[
    (v\cdot\nabla)v+\nabla p=\nabla G(\psi)-(\Delta\psi)\nabla\psi=0 .
\]
What keeps a vortex of positive radius at rest? Let
$\omega=\Delta\psi$. Since $\omega=G'(\psi)$ vanishes near
the matching circle, integration over the disk yields
\[
    \diver(\omega v)=0,\qquad 0=\int\diver\big((x,y)\otimes(\omega v)\big)\dd A=\int\omega v\dd A .
\]
The vortex cannot move its own center of vorticity. Indeed its
own field $F_{\rm self}$ comes from the stream function
$(2\pi)^{-1}\int\log|Z-W|\,\omega(W)\dd A(W)$. Differentiating the logarithm we obtain
\[
    F_{\rm self}(Z)=\frac1{2\pi}\int\frac{\omega(W)}{Z-W}\dd A(W),\qquad
    \int F_{\rm self}\,\omega\dd A=\frac1{2\pi}\iint\frac{\omega(Z)\omega(W)}{Z-W}\dd A(W)\dd A(Z)=0
\]
by interchanging the two points. Thus the velocity $A=F-F_{\rm self}$
due to the rest of the flow satisfies
$\int A\omega\dd A=0$. This replaces the condition $A=0$ at a point
vortex. In \eqref{eq:coreforce} we recover this same average from
the force integral.

We arrange $G'(\psi)=0$ and $G(\psi)=1/2$ near the matching circle
(Section~\ref{sec:cores}). In Section~\ref{sec:coupling} we match the
velocities and solve the perturbed row equations by the implicit
function theorem.

\subsubsection*{Which way does the fluid move along the inlet?}
In Figure~\ref{fig:pressurework} the two tangential velocities
cancel in the mean. Take the cut
halfway between rows $n$ and $n+1$ near the inlet. Write
$\phi=2\pi(x/\ell_n-b)$. For $H$ large and then both sizes
sufficiently small, \eqref{eq:wavematch} and the square root
calculation in Section~\ref{sec:coupling} yield
\[
   \frac{(v_1,v_2-1,p)}{4\pi^2\delta^2\sqrt\tau}=(\sin\phi,-\cos\phi,\cos\phi)+O(\sqrt\tau).
\]
To leading order the velocity describes a circle and the pressure
is lowest where the fluid crosses fastest. The two components of
the fluctuation are a quarter period apart, so the product of
their leading terms has mean zero.

The interaction of adjacent rows produces a smaller but decisive
correlation. Since $F-1$ has leading term $\delta^2U$, the imaginary
part $4\sqrt3$ in the mass calculation determines its sign. Indeed
by \eqref{eq:gapdrift}, uniformly over these cuts,
\[
    \av{v_1(v_2-1)}=\tfrac12\Im\av{(F-1)^2}\sim\delta^4\tau^2 .
\]
For fixed sizes take $d>0$ sufficiently small. Then
\[
    \av{v_1}=d-\av{v_1(v_2-1)}<0,\qquad \av{v_1v_2}=d>0 .
\]
The mean tangential velocity points to the left, yet the fluid
carries tangential momentum to the right
(Figure~\ref{fig:gapdrift}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small,line width=.55pt]
  \begin{scope}[shift={(2.55,1.93)}]
    \fill[flow!8] (-1.36,0) arc[start angle=180,end angle=0,radius=1.36] -- cycle;
    \fill[loss!7] (-1.36,0) arc[start angle=180,end angle=360,radius=1.36] -- cycle;
    \draw[gray,->] (-2.26,0)--(2.22,0) node[right,black] {$v_1$};
    \draw[gray,->] (0,-1.73)--(0,1.8) node[right,black] {$v_2-1$};
    \draw[very thick,flow] (1.36,0) arc[start angle=0,end angle=180,radius=1.36];
    \draw[very thick,loss] (-1.36,0) arc[start angle=180,end angle=360,radius=1.36];
    \draw[very thick,flow,->] (18:1.36) arc[start angle=18,end angle=48,radius=1.36];
    \draw[very thick,loss,->] (198:1.36) arc[start angle=198,end angle=228,radius=1.36];
    \draw[thick,->] (0,0)--(130:1.36);
    \node[flow,anchor=east] at (-1.25,1.18) {$p<0$};
    \node[loss,anchor=west] at (1.25,-1.18) {$p>0$};
    \fill (0,0) circle[radius=1.15pt];
  \end{scope}
  \begin{scope}[shift={(6.12,0)}]
    \draw[gray,densely dotted] (0,1.70)--(0,3.28) (4.27,.25)--(4.27,3.28) (6.6,.25)--(6.6,1.98);
    \draw[loss,very thick,->] (4.27,3.16)--(0,3.16) node[midway,above] {mean velocity $\av{v_1}$};
    \draw[flow,very thick,->] (0,1.81)--(6.6,1.81) node[midway,above] {correlation $\av{v_1(v_2-1)}$};
    \draw[very thick,->] (4.27,.46)--(6.6,.46);
    \node[anchor=east] at (4.16,.46) {momentum flux $\av{v_1v_2}$};
    \node[above] at (5.44,.46) {$d$};
  \end{scope}
  \definecolor{impRed}{RGB}{221,74,46}
  \definecolor{impGold}{RGB}{246,175,71}
  \definecolor{impBrown}{RGB}{91,40,31}
  \colorlet{impBody}{impRed}
  \colorlet{impLine}{impBrown}
  \tikzset{imp/.style={draw=impLine,fill=impBody,line width=.76pt},
    imp pose/.style={x=1pt,y=1pt,line cap=round,line join=round}}
  \def\ImpHead{%
    \foreach \sign in {-1,1}{
      \begin{scope}[xscale=\sign]
        \draw[imp,fill=impGold!48!white] (6,11)
          .. controls (10,15) and (14,16) .. (14.4,23)
          .. controls (18,19) and (18,10) .. (13,6) -- cycle;
        \draw[imp] (12,2) .. controls (16,2) and (19,3) .. (21,5)
          .. controls (21,-1) and (19,-4) .. (13,-5) -- cycle;
        \fill[impLine!70!impBody] (14,-3)
          .. controls (17,-3) and (19,0) .. (19,1) -- (14,0) -- cycle;
      \end{scope}
    }
    \draw[imp,line width=.87pt]
      (-15.6,-1) .. controls (-16.6,8) and (-10,14) .. (-4,14)
      .. controls (-5,15) and (-5,16) .. (-4,17.7)
      .. controls (-2,15) and (2,16.7) .. (4,14)
      .. controls (13,13) and (17,6) .. (15.8,-2)
      .. controls (15,-10) and (8,-14) .. (-1,-14)
      .. controls (-10,-14) and (-15,-9) .. (-15.6,-1);}
  \begin{scope}[shift={(14.26,1.48)},imp pose,scale=.78]
    \draw[impLine,line width=2.23pt] (10,-11)
      .. controls (22,-21) and (36,-19) .. (34,-5);
    \draw[impBody,line width=1.07pt] (10,-11)
      .. controls (22,-21) and (36,-19) .. (34,-5);
    \draw[imp] (29,-9) -- (34,.8) -- (40,-7.5) -- (34,-5) -- cycle;
    \foreach \sign in {-1,1}{
      \begin{scope}[xscale=\sign]
        \draw[imp] (3,-11) .. controls (1,-18) and (3.5,-21) .. (5,-25)
          -- (10.7,-25) .. controls (11,-20) and (8.4,-17) .. (10,-11) -- cycle;
        \draw[imp,fill=impLine] (4,-23.2) -- (10.5,-23.2)
          .. controls (11.7,-24.7) and (15.2,-24.5) .. (15.4,-27.6)
          -- (12.5,-27.6) -- (10.35,-25.9) -- (11,-27.6)
          -- (3.5,-27.6) -- cycle;
      \end{scope}
    }
    \draw[imp] (7,4.5)
      .. controls (25,-.3) and (31,13) .. (22,23.6)
      -- (26.4,27) .. controls (39,11) and (28,-9) .. (7,-2.5) -- cycle;
    \draw[imp] (-6,9)
      .. controls (-11,3) and (-15,-6) .. (-10,-13)
      .. controls (-6,-19) and (9,-19) .. (12.4,-12)
      .. controls (15,-6) and (10,5) .. (7,9) -- cycle;
    \fill[impGold!49!white] (-2,1)
      .. controls (-9,0) and (-11,-14) .. (-3,-14.2)
      .. controls (8,-14.6) and (6,-.9) .. (-2,1);
    \draw[imp] (-8,5.3) .. controls (-15,.8) and (-18,-1.2) .. (-24,5.8)
      -- (-28.6,2) .. controls (-23,-8) and (-14,-8.6) .. (-8,-2);
    \begin{scope}[shift={(-26,4)},rotate=11]
      \draw[imp] (2.9,1)
        .. controls (1.5,4.7) and (1.7,6.5) .. (-.4,6.1)
        .. controls (-1.7,5.8) and (-1.4,4.2) .. (-1.3,3.3)
        .. controls (-3.2,4.4) and (-6.4,9.5) .. (-7.2,6.4)
        .. controls (-7.7,5.2) and (-6.3,4.2) .. (-5.5,3.6)
        .. controls (-8.7,6.1) and (-11.5,6) .. (-9.2,2.8)
        .. controls (-12,3.3) and (-11,1.4) .. (-9.3,.4)
        .. controls (-6.6,-1.4) and (-5.1,-2.2) .. (-2.2,-2.3);
      \draw[impLine,line width=.57pt] (-9.2,2.8)--(-6,1.1) (-5.5,3.6)--(-4,2.4)
        (-1.3,3.3) .. controls (-2.5,3.2) and (-3.2,2.2) .. (-3.2,1.2);
    \end{scope}
    \begin{scope}[shift={(-1.3,18.4)},rotate=-11,scale=1.09]
      \ImpHead
      \draw[impLine,line width=1.1pt] (-11,8.2)
        .. controls (-10.4,10.4) and (-7.6,11.9) .. (-4.8,11.3)
        (2.2,6) .. controls (5,4.7) and (7.5,5.1) .. (9.7,7.2);
      \draw[imp,fill=white] (-6.9,1.8) ellipse (4.55 and 5.1);
      \draw[imp,fill=white] (3.4,.56) ellipse (4.2 and 3.7);
      \fill[impLine] (-8.6,2) ellipse (2.19 and 2.83)
         (1.6,1) ellipse (2.0 and 2.46);
      \fill[white] (-9.2,3.15) circle (.78) (1.04,2.15) circle (.78);
      \draw[imp,fill=impLine] (-7.3,-7.7)
         .. controls (-6.4,-4.3) and (-1.1,-4.8) .. (.9,-6.7)
         .. controls (3.1,-8.4) and (3,-10) .. (.9,-9.8)
         .. controls (-2.3,-9.1) and (-8.4,-11.4) .. (-7.3,-7.7);
      \fill[white] (-5.1,-6.3)--(-2,-6.4)--(-3.5,-8.6)--cycle;
      \draw[impLine,line width=.65pt] (4,-6)..controls(6,-6.7) and (6.7,-8)..(6.6,-9);
    \end{scope}
    \begin{scope}[shift={(23.8,25)},rotate=-40]
      \draw[imp] (3,-1)
        .. controls (5.1,1) and (3.3,5.7) .. (1.2,6.1)
        .. controls (-1.1,7.9) and (-4.3,8.2) .. (-4.8,6)
        .. controls (-5.3,4.9) and (-3.3,4.6) .. (-2.3,4.3)
        .. controls (-5.6,5.3) and (-7.3,2.9) .. (-5.1,1.7)
        .. controls (-7.5,.2) and (-4.6,-1.3) .. (-2.4,-1.3)
        .. controls (-2.5,-2.5) and (-1,-3.2) .. (.1,-2.5);
      \draw[impLine,line width=.56pt] (-2.3,4.3)--(.1,3.5) (-5.1,1.7)--(-1.5,1.4);
    \end{scope}
    \draw[impLine,line width=.9pt] (26,31.2) .. controls (29,30) and (30.8,27.7) .. (31.4,26.5)
      (28,34.4) .. controls (30.4,33.8) and (32.8,31.5) .. (33.3,30);
    \begin{scope}[shift={(-30,38)},rotate=14]
      \draw[drive,line width=1.92pt] (-4,3)
        .. controls (-4.1,9.2) and (5,9.4) .. (4.5,3.7)
        .. controls (4.1,.4) and (-.4,.4) .. (-.4,-3.4);
      \fill[drive] (-.5,-8) circle (1.62);
    \end{scope}
  \end{scope}
\end{tikzpicture}
\caption{A midpoint cut near the inlet at vertical incidence. On the left we
show the leading velocity fluctuation as $x$ increases through one
row spacing. On the right the two contributions to the momentum
flux point in opposite directions for sufficiently small $d>0$.
The arrow lengths are schematic.\newline
The devil's confusion remains of order one as $d\to0^+$.}
\label{fig:gapdrift}
\end{figure}

\subsubsection*{Computing the oscillations in the energy flux}
How large is the variation over one period of $W_*$? On the cut
halfway between adjacent rows let $f=F-1$. Since
$\Re\av f=\Re\av{f^2}=0$, we have
\[
   W=\av{(\Re f+\tfrac12|f|^2)(1+\Re f)}=\av{|f|^2(1+\tfrac12\Re f)}=16\pi^4\delta^4\tau(1+O(\sqrt\tau)).
\]
Here $2\av{(\Re f)^2}=\av{|f|^2}$, and on the midpoint cut
\eqref{eq:wavematch} and the size choices in
Section~\ref{sec:coupling} give
$f=-4\pi^2\delta^2\sqrt\tau\,E_n+O(\delta^2\tau)$ with
$E_n=e^{2\pi\ii(b-x/\ell_n)}$. Thus the work in the middle
of the gap is small. Near a vortex the variation can be large.
Use $B=1/2$ outside and, in the local variables of \eqref{eq:diskB},
\[
 B=\tfrac12+\frac{\gamma_\sigma^2}{\eps^2 M_\sigma^2}G(\Psi_\sigma),
 \qquad G'=g,\quad G=0\ \text{in the irrotational collar}.
\]
We integrate the fluxes separately,
\[
 K=\tfrac12\av{|v|^2v_2},\qquad W=\av{\big(\tfrac12|v|^2-B\big)v_2}.
\]

Let $W^{(N)}$ be the work with $N$ rows retained at each end
as in Appendix~\ref{app:finite}. For Figure~\ref{fig:workprofile} take
\[
    2\pi H=12,\qquad b=-1/3,\qquad \delta=0.015,\qquad
    \eps=0.1,\qquad d=1000\delta^4 e^{-12}.
\]
The core radius is $\eps\delta\ell_n$. For the radial law of
Section~\ref{sec:cores} we solve
\[
    (rq')'=36r\,S(2q-1),\qquad q(0)=q'(0)=0,
\]
where $S(t)=(1+\exp((1-t)^{-1}-t^{-1}))^{-1}$ for $0<t<1$.
Extend $S$ by one to the left and by zero to the right. With
$M=q'(1)\simeq1.50970$ the normalized core has
\[
    \omega_0=36S(2q-1)/M,\qquad \Psi_0=(q-q(1))/M .
\]
Numerically the vorticity vanishes beyond radius $0.342$.

For each $N$ we sample the last band at $s=2^{-N}y$, using
the same $521$ values of $y$ in $[3H/4,3H/2]$. For $N=7$ the sampled
extrema are
\[
    \min_y W^{(7)}(2^{-7}y)\simeq5.1\cdot10^{-8},\qquad
    \max_y W^{(7)}(2^{-7}y)\simeq4.3\cdot10^{-2}.
\]

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line width=.5pt,>=Latex,
    guide/.style={black!19,line width=.35pt},curve/.style={line width=1.05pt,line join=round}]
  \node at (3.15,5.63) {\textcolor{loss}{$W(s)$} and \textcolor{flow}{$K(s)-1/2$}};
  \fill[loss!22] (5.365,0) rectangle (5.492,5.18);
  \foreach \j in {1,...,7}{
    \draw[guide] (0,{.74*\j})--(6.3,{.74*\j});
    \node[left] at (0,{.74*\j}) {$10^{\the\numexpr\j-8\relax}$};
  }
  \foreach \n/\x in {5/1.2284,6/3.3284,7/5.4284}{
    \draw[black!45,densely dotted] (\x,0)--(\x,5.18);
    \draw (\x,0)--(\x,-.09) node[below] {$\n$};
  }
  \draw (0,5.18)--(0,0)--(6.3,0);
  \draw[curve,loss] plot coordinates {
    (-0.0000,0.9614)(0.1308,0.7231)(0.1848,0.6366)(0.2259,0.5810)(0.2676,0.5400)
    (0.2957,0.5250)(0.3241,0.5232)(0.3527,0.5368)(0.3816,0.5669)(0.4108,0.6130)
    (0.4403,0.6731)(0.4850,0.7838)(0.5765,1.0484)(0.7684,1.6458)(0.8861,2.0367)
    (0.9657,2.3385)(1.0028,2.5014)(1.0348,2.6608)(1.0862,2.9754)(1.1200,3.2507)
    (1.1491,3.5704)(1.1759,4.0079)(1.2028,4.6852)(1.2057,4.7084)(1.2097,4.6850)
    (1.2182,4.8720)(1.2199,4.8748)(1.2225,4.8570)(1.2275,4.8937)(1.2306,4.8982)
    (1.2325,4.8952)(1.2346,4.9110)(1.2413,4.7228)(1.2458,4.8185)(1.2502,4.7831)
    (1.2716,4.2051)(1.2900,3.8442)(1.3067,3.6035)(1.3280,3.3659)(1.3553,3.1305)
    (1.3903,2.8960)(1.4352,2.6604)(1.4825,2.4608)(1.5447,2.2434)(1.6276,2.0003)
    (1.7303,1.7406)(1.8546,1.4592)(2.0224,1.1125)(2.1910,0.7927)(2.2442,0.7006)
    (2.2984,0.6169)(2.3397,0.5653)(2.3676,0.5400)(2.3957,0.5250)(2.4241,0.5232)
    (2.4527,0.5368)(2.4671,0.5498)(2.4962,0.5881)(2.5255,0.6415)(2.5850,0.7838)
    (2.7077,1.1435)(2.9183,1.8070)(3.0206,2.1617)(3.0940,2.4611)(3.1348,2.6608)
    (3.1687,2.8577)(3.2018,3.0931)(3.2282,3.3300)(3.2521,3.6110)(3.2695,3.8836)
    (3.3028,4.6850)(3.3057,4.7081)(3.3097,4.6853)(3.3182,4.8718)(3.3199,4.8746)
    (3.3222,4.8569)(3.3270,4.8916)(3.3303,4.8976)(3.3322,4.8947)(3.3346,4.9106)
    (3.3413,4.7248)(3.3458,4.8179)(3.3502,4.7830)(3.3710,4.2195)(3.3885,3.8685)
    (3.4036,3.6435)(3.4241,3.4054)(3.4503,3.1697)(3.4838,2.9351)(3.5269,2.6998)
    (3.5722,2.5011)(3.6283,2.2968)(3.6942,2.0936)(3.7785,1.8674)(3.8829,1.6181)
    (4.0280,1.3038)(4.1804,0.9990)(4.3175,0.7460)(4.3712,0.6572)(4.4121,0.5983)
    (4.4536,0.5515)(4.4816,0.5311)(4.5098,0.5223)(4.5383,0.5280)(4.5671,0.5498)
    (4.5962,0.5881)(4.6255,0.6415)(4.6551,0.7076)(4.7001,0.8247)(4.7611,1.0018)
    (4.9849,1.6987)(5.1033,2.0981)(5.1755,2.3797)(5.2194,2.5814)(5.2624,2.8185)
    (5.2968,3.0538)(5.3242,3.2903)(5.3491,3.5705)(5.3681,3.8585)(5.4031,4.6885)
    (5.4057,4.7080)(5.4097,4.6854)(5.4182,4.8717)(5.4199,4.8745)(5.4222,4.8569)
    (5.4270,4.8917)(5.4303,4.8975)(5.4322,4.8947)(5.4346,4.9105)(5.4413,4.7252)
    (5.4458,4.8178)(5.4497,4.7919)(5.4806,4.0110)(5.4978,3.7235)(5.5167,3.4844)
    (5.5408,3.2481)(5.5717,3.0133)(5.6040,2.8177)(5.6439,2.6208)(5.6932,2.4203)
    (5.7447,2.2434)(5.8108,2.0464)(5.8785,1.8674)(5.9653,1.6585)(6.0728,1.4201)
    (6.1843,1.1887)(6.3000,0.9614)};
    \filldraw[fill=white,draw=flow,line width=.7pt] (0.3098,0.5223) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (0.7031,1.4397) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (1.0194,2.5814) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (1.2284,4.8945) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (1.4352,2.6604) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (1.7303,1.7406) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (2.4098,0.5223) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (2.8031,1.4397) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (3.1194,2.5814) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (3.3284,4.8942) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (3.5352,2.6604) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (3.8303,1.7406) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (4.5098,0.5223) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (4.9031,1.4397) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (5.2194,2.5814) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (5.4284,4.8944) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (5.6352,2.6604) circle (1.45pt);
    \filldraw[fill=white,draw=flow,line width=.7pt] (5.9303,1.7406) circle (1.45pt);
  \node at (3.15,-.81) {$\log_2(H/s)$};
  \begin{scope}[shift={(7.93,0)}]
    \node at (3.275,5.63) {Fluxes near the seventh row};
    \foreach \y/\val in {4.76/{0.54},3.88/{0.52},3/{0.50},2.2/0,1.32/{-0.02},.44/{-0.04}}{
      \draw[guide] (0,\y)--(6.55,\y);
      \node[left] at (0,\y) {$\val$};
    }
    \draw (0,5.2)--(0,3) (0,2.2)--(0,0)--(6.55,0);
    \foreach \x/\val in {0/{6.97},3.275/7,6.55/{7.03}}{
      \draw (\x,0)--(\x,-.09) node[below] {$\val$};
    }
    \draw[black!45,densely dotted] (3.275,0)--(3.275,2.2) (3.275,3)--(3.275,5.2);
    \draw[curve,flow] plot coordinates {
    (0.0000,3.0624)(0.2126,3.0779)(0.4250,3.0991)(0.6073,3.1238)(0.7594,3.1511)
    (0.9117,3.1868)(1.0336,3.2237)(1.1556,3.2704)(1.2471,3.3136)(1.3387,3.3655)
    (1.3998,3.4056)(1.4610,3.4508)(1.5221,3.5012)(1.6445,3.6186)(1.8957,3.8968)
    (1.9570,3.9534)(2.0061,3.9876)(2.0551,4.0082)(2.0797,4.0125)(2.1043,4.0124)
    (2.1411,4.0035)(2.1657,3.9917)(2.2271,3.9444)(2.2517,3.9328)(2.2762,3.9325)
    (2.2885,3.9364)(2.3131,3.9548)(2.3377,3.9827)(2.3992,4.0747)(2.5592,4.3416)
    (2.5838,4.3936)(2.6331,4.5168)(2.6824,4.6125)(2.7194,4.6629)(2.7440,4.6859)
    (2.7810,4.7046)(2.8057,4.7067)(2.8303,4.7009)(2.8673,4.6782)(2.9290,4.6197)
    (2.9414,4.6122)(2.9537,4.6101)(2.9661,4.6138)(2.9908,4.6323)(3.0402,4.6900)
    (3.0649,4.7119)(3.1143,4.7391)(3.1637,4.7733)(3.2008,4.7940)(3.2379,4.8082)
    (3.2997,4.8098)(3.3740,4.8270)(3.4235,4.8253)(3.4730,4.8110)(3.4854,4.8149)
    (3.4978,4.8234)(3.5598,4.8880)(3.5845,4.9006)(3.5969,4.9021)(3.6217,4.8951)
    (3.6465,4.8741)(3.6713,4.8387)(3.6961,4.7885)(3.7209,4.7237)(3.7457,4.6446)
    (3.8202,4.3640)(3.8699,4.1956)(3.9071,4.1161)(3.9320,4.0794)(3.9444,4.0686)
    (3.9568,4.0659)(3.9692,4.0717)(3.9941,4.1024)(4.0189,4.1477)(4.0935,4.3144)
    (4.1184,4.3581)(4.1433,4.3923)(4.1681,4.4169)(4.1930,4.4322)(4.2179,4.4388)
    (4.2552,4.4333)(4.2801,4.4206)(4.3175,4.3899)(4.3798,4.3151)(4.4421,4.2213)
    (4.5917,3.9741)(4.6665,3.8575)(4.7539,3.7352)(4.8288,3.6435)(4.8913,3.5761)
    (4.9851,3.4891)(5.0789,3.4169)(5.1727,3.3571)(5.2980,3.2930)(5.4233,3.2426)
    (5.5488,3.2028)(5.7057,3.1642)(5.8943,3.1296)(6.0830,3.1039)(6.3036,3.0819)
    (6.5500,3.0642)};
    \draw[curve,loss] plot coordinates {
    (0.0000,2.1376)(0.2126,2.1221)(0.4250,2.1009)(0.6073,2.0762)(0.7594,2.0489)
    (0.9117,2.0132)(1.0336,1.9763)(1.1556,1.9296)(1.2471,1.8864)(1.3387,1.8345)
    (1.3998,1.7944)(1.4610,1.7492)(1.5221,1.6988)(1.6445,1.5814)(1.8957,1.3032)
    (1.9570,1.2466)(2.0061,1.2124)(2.0551,1.1918)(2.0797,1.1875)(2.1043,1.1876)
    (2.1411,1.1965)(2.1657,1.2083)(2.2271,1.2556)(2.2517,1.2672)(2.2762,1.2675)
    (2.2885,1.2636)(2.3131,1.2452)(2.3377,1.2173)(2.3992,1.1253)(2.5592,0.8584)
    (2.5838,0.8064)(2.6331,0.6832)(2.6824,0.5875)(2.7194,0.5371)(2.7440,0.5141)
    (2.7810,0.4954)(2.8057,0.4933)(2.8303,0.4991)(2.8673,0.5218)(2.9290,0.5803)
    (2.9414,0.5878)(2.9537,0.5899)(2.9661,0.5862)(2.9908,0.5677)(3.0402,0.5100)
    (3.0649,0.4881)(3.1143,0.4609)(3.1637,0.4267)(3.2008,0.4060)(3.2379,0.3918)
    (3.2997,0.3902)(3.3740,0.3730)(3.4235,0.3747)(3.4730,0.3890)(3.4854,0.3851)
    (3.4978,0.3766)(3.5598,0.3120)(3.5845,0.2994)(3.5969,0.2979)(3.6217,0.3049)
    (3.6465,0.3259)(3.6713,0.3613)(3.6961,0.4115)(3.7209,0.4763)(3.7457,0.5554)
    (3.8202,0.8360)(3.8699,1.0044)(3.9071,1.0839)(3.9320,1.1206)(3.9444,1.1314)
    (3.9568,1.1341)(3.9692,1.1283)(3.9941,1.0976)(4.0189,1.0523)(4.0935,0.8856)
    (4.1184,0.8419)(4.1433,0.8077)(4.1681,0.7831)(4.1930,0.7678)(4.2179,0.7612)
    (4.2552,0.7667)(4.2801,0.7794)(4.3175,0.8101)(4.3798,0.8849)(4.4421,0.9787)
    (4.5917,1.2259)(4.6665,1.3425)(4.7539,1.4648)(4.8288,1.5565)(4.8913,1.6239)
    (4.9851,1.7109)(5.0789,1.7831)(5.1727,1.8429)(5.2980,1.9070)(5.4233,1.9574)
    (5.5488,1.9972)(5.7057,2.0358)(5.8943,2.0704)(6.0830,2.0961)(6.3036,2.1181)
    (6.5500,2.1358)};
    \draw[black,line width=.85pt,dash pattern=on 4pt off 2pt] (0,3)--(6.55,3);
    \node[flow] at (1,4.51) {kinetic $K$};
    \node at (3.275,2.60) {total $K-W=1/2$};
    \node[loss] at (1.22,.70) {pressure $-W$};
    \node at (3.275,-.81) {$\log_2(H/s)$};
  \end{scope}
\end{tikzpicture}
\caption{Energy fluxes with seven rows at each end. Moving one
unit to the right halves the distance $s$ to the inlet. Left, the
excess kinetic flux $K-1/2$ (circles) follows the pressure work
$W$ (solid line) over three successive bands. Right, the shaded
interval enlarged. The signed pressure flux is $-W$, so the total
energy flux stays at $1/2$ (dashed).}
\label{fig:workprofile}
\end{figure}

On the same grid we compare successive truncations,
\[
    \max_y\big|W^{(N+1)}(2^{-N-1}y)-W^{(N)}(2^{-N}y)\big|\simeq
    \begin{cases}
       5.4\cdot10^{-5} & N=6,\\
       1.1\cdot10^{-5} & N=7 .
    \end{cases}
\]
Here $R_0\delta=0.24>1/16>1/256$, so the smallness assumptions
of Section~\ref{sec:coupling} fail. The estimate in
Appendix~\ref{app:finite} provides no error bound for these data.

The peaks occur as a cut crosses a row. The numerical balance
$|K-W-1/2|<6\cdot10^{-10}$ tests mass and quadrature. To see
why it cannot detect the core correction, take a complete disk
chord $[x_-,x_+]$. Since $v_2=\partial_x\psi$ in physical units,
\[
    \int_{x_-}^{x_+}(B-\tfrac12)v_2\dd x
    =\int_{\psi(x_-)}^{\psi(x_+)}(B(q)-\tfrac12)\dd q=0 .
\]
Indeed $B=1/2$ on the interval of stream values of the connected
collar. The correction is essential in the local momentum equation.
The energy flux drop $d^2/2\simeq4.84\cdot10^{-20}$ follows from
the inlet data and lies below the resolution of this computation.

\subsubsection*{Matching on every inlet interval}
Let $A$ be any interval of the inlet.
On the cut at $s=3H2^{-n}/4$ take $f=F$ or $F^2$ and write
$\wh f(k)=\int_\T f(x)e^{2\pi\ii kx}\dd x$. The wave of frequency
$k\ne0$ has period $1/|k|$. We use a norm that controls the sum
of the amplitudes weighted by the periods in units of $\ell_n$.
The square root series converges in this norm. In particular
\eqref{eq:gapweighted} yields
\[
    \sum_{k\ne0}\frac{|\wh f(k)|}{|k|}\lesssim\ell_n,\qquad
    \left|\int_A e^{-2\pi\ii kx}\dd x\right|\leq\frac1{\pi|k|},\quad k\ne0,
\]
where we use exponent one in Section~\ref{sec:rows}.
Thus the prescribed means yield
\[
    \int_A(\Re F,F^2)\dd x=|A|(1,1+2\ii d)+O(\ell_n)
\]
at the inlet. At the outlet we replace $d$ by zero. Integrating
between the cuts and passing to the limit yields \eqref{eq:boundary}.

We can measure the correlation in Figure~\ref{fig:gapdrift} by
circulation. Let $y_n=3H\ell_n/4$ be the height of the cut. On
the positively oriented boundary of $A\times(-y_n,y_n)$ the two
vertical sides contribute $O(y_n)$. Thus
\[
   \oint(v_1\dd x+v_2\dd y)=\int_A(d-v_1(x,y_n))\dd x+O(y_n)
      =\int_A v_1(x,y_n)(v_2(x,y_n)-1)\dd x+O(y_n).
\]
The estimate above also applies to $v_1$ minus its mean. Thus the
circulation tends to a positive multiple of $|A|$ by \eqref{eq:gapdrift}
and the convergence of the means at the end of Section~\ref{sec:coupling}.

\subsubsection*{The critical size of the increments}
On row $n$ each derivative costs the reciprocal of the spacing
$\ell_n$. Thus for the velocity and the pressure, denoted here by
$f$, the bounds we seek at distance $s$ from the nearer end are
\[
    |f|\lesssim1,\qquad |\nabla f|\lesssim s^{-1}.
\]
Let $0<\ell=|h|<1$. Within $2\ell$ of the ends and the circular wall we
use boundedness on an area $O(\ell)$. Elsewhere integration along
the segment yields $|\delta_h f|\lesssim\ell/s$. Thus for $q>1$
\begin{equation}\label{eq:layerestimate}
    \int_{\T\times\R}|\delta_h f^0|^q\dd x\dd y\lesssim_q\ell+\ell^q\int_\ell^{2H}s^{-q}\dd s\lesssim_q\ell .
\end{equation}
In particular, rows at all finer spacings combined cost only
$O(\ell)$ at $q=3$.

\subsubsection*{Which scales carry the energy away?}
These bounds also locate the transfer to small scales in \eqref{eq:energyell}.
Take $s>0$ small and $0<\ell<s/2$. We work in one period of the
channel at distance greater than $\ell$ from its sides in $z$.
For $|y|<2s$ the flow is stationary and independent of $z$. Thus
for $|y|\leq s$
\[
    \Pi_\ell(u)=-\diver J_\ell,\qquad J_\ell=\left(\frac{|u_\ell|^2}{2}+p_\ell\right)u_\ell+R_\ell(u,u)u_\ell .
\]
At $y=-s$ the velocity is constant and $J_\ell\cdot\e_2=(1+d^2)/2$.
At $y=s$ the variations of $u,p$ on a ball of radius $\ell$ are
$O(\ell/s)$. In the average of any product the terms linear in
deviations from the means vanish. Hence on this section
\[
    |R_\ell(u,u)|+|J_\ell-(\mathbf J_E)_\ell|\lesssim(\ell/s)^2 .
\]
The mean upward energy flux in the strip is $1/2$ on every section
below the hole, so averaging preserves it. Integrating over the
thin region about the inlet, we obtain
\[
    \int_{-s}^s\int_\T\Pi_\ell(u)\dd x\dd y=\frac{1+d^2}{2}-\int_\T J_\ell(x,s)\cdot\e_2\dd x
       =\frac{d^2}{2}+O\big((\ell/s)^2\big).
\]
Take $s=M\ell$ with $M$ large. This layer captures the loss up to
$O(M^{-2})$. A layer of thickness $o(\ell)$ would contribute $o(1)$
since $\norm{\Pi_\ell(u)}_\infty\lesssim\ell^{-1}$. In Figure~\ref{fig:sheetinlet}
we compare the inlet with the vortex sheet of Section~\ref{sec:sheet}
at the same filter scale $\ell$. In both flows $S_3\sim\ell$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,line width=.55pt,
    velocity/.style={draw=flow,-{Latex[length=2.15mm]},line width=.93pt},
    cut/.style={draw=black!65,dashed,line width=.52pt},
    inlet/.style={draw=valvegold!46!black,line width=.88pt,
                  preaction={draw=valvegold,line width=3.3pt}}]
  \node[font=\normalsize\bfseries,text height=1.65ex,text depth=.4ex] at (3.5,3.36) {Vortex sheet};
  \node[font=\normalsize\bfseries,text height=1.65ex,text depth=.4ex] at (12.1,3.36) {Stationary pseudo-shock};
  \node[font=\normalsize] at (3.5,2.78) {$S_3(u_{\rm sheet},\ell)=\ell$};
  \node[font=\normalsize] at (12.1,2.78) {$S_3(u,\ell)\sim\ell$};
  \foreach \offset in {0,8.6}{
    \begin{scope}[shift={(\offset,0)}]
      \fill[flow!5] (0,-1.66) rectangle (7,1.66);
      \fill[drive!11] (3.5,0) circle[radius=.55];
      \draw[cut] (0,1.66)--(7,1.66) (0,-1.66)--(7,-1.66);
    \end{scope}
  }
  \foreach \y/\lab in {1.66/{M\ell},0/0,-1.66/{-M\ell}}
    \node at (7.8,\y) {$\lab$};
  \node at (7.8,2.13) {$y$};
  \foreach \y in {.39,.91,1.43}{
    \foreach \x in {.17,1.55,4.33,5.71}
      \draw[velocity] (\x,\y)--++(1.10,0);
  }
  \node[flow] at (3.50,1.10) {$u=\e_1$};
  \node[flow] at (3.50,-1.13) {fluid at rest};
  \draw[black!80,thick] (0,0)--(7,0);
  \begin{scope}[shift={(8.6,0)}]
    \foreach \n/\h/\shiftx/\rad in {1/1.34/.188/2.75,2/.67/.105/1.96,3/.335/.065/1.36,4/.1675/.039/.86}{
      \draw[flow!17,thin] (0,\h)--(7,\h);
      \pgfmathtruncatemacro{\last}{2^\n-1}
      \foreach \j in {0,...,\last}{
        \pgfmathsetmacro{\xx}{7*(\j+2/3)/(2^\n)}
        \fill[black!62] (\xx-\shiftx,\h) circle[radius=\rad pt];
        \fill[flow]     (\xx+\shiftx,\h) circle[radius=\rad pt];
      }
    }
    \draw[inlet] (0,0)--(7,0);
    \node[text=valvegold!40!black] at (6.66,-.30) {$\Sigma$};
    \foreach \x in {.37,1.14,1.91,4.80,5.57,6.34}
      \draw[velocity] (\x,-1.43)--++(.25,.98);
    \node[flow] at (3.50,-1.13) {$u=(d,1,0)$};
  \end{scope}
  \foreach \x in {3.50,12.1}{
    \draw[drive,line width=.84pt] (\x,0) circle[radius=.55];
    \fill[drive] (\x,0) circle[radius=1.2pt];
    \draw[drive,-{Latex[length=1.25mm]}] (\x,0)--++(0,-.55)
       node[midway,right=1pt,inner sep=.6pt] {$\ell$};
  }
  \node at (3.5,2.12) {outgoing flux $\,0$};
  \node at (3.5,-2.12) {incoming flux $\,0$};
  \node at (12.10,2.12) {outgoing flux $\,\tfrac12+O(M^{-2})$};
  \node at (12.10,-2.12) {incoming flux $\,\tfrac12(1+d^2)$};
  \node[font=\normalsize] at (3.5,-2.98) {$\displaystyle \Pi_\ell(u_{\rm sheet})=0$};
  \node[font=\normalsize] at (12.10,-2.98)
    {$\displaystyle \int_{-M\ell}^{M\ell}\,\int_\T\Pi_\ell(u)\dd x\dd y
              =\tfrac12d^2+O(M^{-2})$};
\end{tikzpicture}
\caption{Energy transfer at the critical exponent. A ball of radius~$\ell$
meets a tangential jump at the sheet and infinitely many rows of
vortices at $\Sigma$ (four shown, cores enlarged). We average
$J_\ell\cdot\e_2$ over one period at each dashed cut. For fixed $M$
large enough, the net transfer at $\Sigma$ stays positive as~$\ell\to0$.}
\label{fig:sheetinlet}
\end{figure}

\subsubsection*{Transfer in the opposite direction at the sides}
What does the filter measure where the traveling shear borders
fluid at rest? Let $\chi(z)$ be the indicator of the channel
in the transverse direction. In the moving transition we have
\[
   u=\chi(z)(w(y-t),1,0),\qquad u_\ell=(W,\chi_\ell,0),\qquad W=(\chi w)_\ell .
\]
Only the $12$ entry of $R_\ell$ contributes to $\Pi_\ell$, since
$\partial_x u_\ell=\partial_y\chi_\ell=0$ and $u_3=0$. Thus
\begin{equation}\label{eq:sideflux}
    (R_\ell)_{12}=W(1-\chi_\ell),\qquad \Pi_\ell=-(1-\chi_\ell)\partial_y\frac{W^2}2 .
\end{equation}
Take $y_-,y_+$ on the two constant portions of the shear, with
$w=0,d$, respectively, throughout the averaging balls. Then
\[
   \int_{y_-}^{y_+}\Pi_\ell\dd y=-\tfrac12 d^2\chi_\ell^2(1-\chi_\ell).
\]
The integral is negative wherever the filter samples both streams.
Only a layer of thickness $2\ell$ about each side contributes.
This effect vanishes as $\ell\to0$. We compute its contribution
at positive $\ell$ in Section~\ref{sec:signed}.

\subsection{How does the surrounding fluid supply the force?}
The strip receives tangential momentum $d$ per period and sends
out zero. Let $n$ on the circular wall $\Gamma$ now point out of
the strip fluid, into the hole. The force on the strip fluid is
\[
    -\int_\Gamma p n\dd S=-d\e_1 .
\]
Can we fill the hole with a stationary planar fluid? Testing
momentum in the disk by constants would require the same integral
to vanish.

We extend the strip in $z$ over a height $h$, leaving the hole
open. It now connects the regions above and below the channel
(Figure~\ref{fig:channels}). The surrounding fluid must transmit the
opposite force $hd\e_1$ to another channel. In that channel, of
height $h'$, we want a nonzero change in tangential momentum
and zero energy loss. To see how, let $(U,a)$ and $(\gamma,a)$
be the velocities of the shears entering and leaving a strip
at zero pressure, with $a>0$. Taking differences of their fluxes,
we have
\begin{equation}\label{eq:throughwork}
    J_x^{\rm in}-J_x^{\rm out}=a(U-\gamma),\qquad J_E^{\rm in}-J_E^{\rm out}=\frac{U+\gamma}{2}(J_x^{\rm in}-J_x^{\rm out}).
\end{equation}
For the first channel $a=1$, $U=d$, $\gamma=0$, so the loss is
$d^2/2$. For the second take $a=1$ and $U=-\gamma=-d'$. Thus we require
\[
    2h'd'=hd,\qquad J_E=\tfrac12(1+(d')^2)\quad\text{at both ends of the second strip}.
\]
The first condition balances the forces. The second conserves
energy at both ends. In \eqref{eq:throughwork} we compare the
shears at \emph{opposite} ends. At each junction the shear and
the strip have the same momentum flux.

We must still match the pressure locally. By a \emph{wall with pressure
$g$} we mean an interface with outward unit normal $n$ where, in the
sense of \eqref{eq:boundary},
\[
    \mathbf{J}_m\cdot n=0,\qquad \mathbf{T}n=gn,\qquad \mathbf{J}_E\cdot n=0 .
\]
Thus the wall transmits momentum without doing work.

\subsubsection*{What passes through the holes?}
We can confine the surrounding motion to the length of the two
strips. Work in one period $C=\T\times(0,2H)$ and let $J$ be an
interval of heights containing the two channels. We seek a
stationary flow $(u,p)$ on $C\times J$ with pressure zero on
the outer walls. The only open faces are the two ends of each
strip. Let $J_1=(0,h)$ and $J_2$ be the height intervals of
the two channels, with $J_2$ above $J_1$. The decrease $f$ of
the $x$ momentum flux between the two cuts is
\[
    f(z)=J_x(0,z)-J_x(2H,z)=d\one_{J_1}(z)-2d'\one_{J_2}(z).
\]
At height $z$ let $Q(z)$ be the flux of $x$ momentum in the
direction $\e_3$. We claim that
\begin{equation}\label{eq:holetransport}
    Q(z):=\int_C u_1u_3\dd x\dd y=\int_{\inf J}^z f(s)\dd s,\qquad
    \int_C\big(u_3,\mathbf J_E\cdot\e_3,u_3^2+p\big)\dd x\dd y=0
\end{equation}
for almost every $z$ (see the left panel of Figure~\ref{fig:box}
for the profile of $Q$). Indeed, testing the $x$ momentum equation
by a smooth function $\phi(z)$ yields
\[
    \int_J Q\phi'\dd z=-\int_J f\phi\dd z .
\]
The test is free on both outer faces, so $Q'=f$ with zero end
values. For mass, energy and $z$ momentum the right hand side
vanishes. Here we use the energy flux at the two ends \emph{inside}
each stationary strip. The loss occurs where the shear joins it.

In particular $Q(z)=d\,z$ in the first channel. Since $u_3=0$ in
the planar fluid, the holes carry this entire flux. Thus for
almost every $0<z<h$,
\[
    \int_C\max\{u_3,0\}\dd x\dd y=\int_C\max\{-u_3,0\}\dd x\dd y>0,\qquad
    \int_C p\dd x\dd y=-\int_C u_3^2\dd x\dd y<0 .
\]
Thus just as much fluid goes down as up. What distinguishes the
two streams? Let $\av{\cdot}_\pm$ denote averages on $C$ with
weights $\max\{\pm u_3,0\}$, each divided by its integral. By
\eqref{eq:holetransport},
\[
    \av{u_1}_+-\av{u_1}_-=\frac{Q(z)}{\int_C\max\{u_3,0\}\dd x\dd y}>0,\qquad
    \av{\tfrac12|u|^2+p}_+=\av{\tfrac12|u|^2+p}_- .
\]
The rising fluid carries more $x$ momentum per unit mass.
The mean energy transported per unit mass, including the work
of pressure, is the same in both directions.

\subsubsection*{Motion close to a wall}
Why must the exterior fluid move arbitrarily close to the wall?
On the upper side of the channel measure $z$ upwards from the
wall into the exterior. Take a gap between rows near the inlet.
On this part of the wall $g(x,y)$ is the pressure in the strip.
By \eqref{eq:curvature} its $x$ average is strictly concave in $y$.
Thus we can take a smooth nonnegative function $\varphi(y)$
supported inside the gap with $\int\varphi' g\ne0$. Here and below
we integrate in $(x,y)$ over a full period in $x$.

The exterior flow $(V,p)$ in Proposition~\ref{prop:pressure}
satisfies $|V|^2+|p-g|\lesssim z$ on this patch. Integrate mass
and $y$ momentum from the wall to height $z$ against $\varphi$.
Both wall fluxes vanish. Hence for almost every small $z>0$,
\[
\begin{aligned}
   \int\varphi V_3(z)&=\int_0^z\!\!\int\varphi' V_2(s)\dd s=O_\varphi(z^{3/2}),\\
   \int\varphi V_2(z)V_3(z)&=\int_0^z\!\!\int\varphi'\big(V_2^2+p\big)(s)\dd s
      =z\int\varphi' g+O_\varphi(z^2).
\end{aligned}
\]
Since $|V_2|\lesssim\sqrt z$, the second identity requires
$\int\varphi|V_3|\gtrsim_\varphi\sqrt z$. The first then yields
\[
    \int\varphi\max\{V_3,0\}\sim_\varphi\int\varphi\max\{-V_3,0\}\sim_\varphi\sqrt z .
\]
The upward and downward mass fluxes agree to leading order.
The net transport of $y$ momentum balances the pressure force on
the intervening layer to the same order. A $C^1$ velocity vanishing
on this wall would be $O(z)$ and could not supply this transport.

\subsubsection*{From a pressure on the wall to a rotating fluid}
Let $D$ denote the region occupied by the exterior fluid. We first
seek a symmetric tensor $S$ with the required boundary action,
\[
    \int_D S:\nabla f\dd\mathbf{x}=\int_{\partial D}gn\cdot f\dd S
\]
for every smooth vector field $f$. We solve this linear problem in
Section~\ref{sec:stress} and then realize the same action by an Euler
momentum tensor. For comparison, Choffrut and Sz\'ekelyhidi
\cite[Theorem~1]{CS14} with zero background give bounded
stationary flows with prescribed smooth positive squared speed
on the torus. The construction below prescribes boundary
traction and controls velocity increments. We prove these
properties directly.

In \eqref{eq:axialstress} we decompose $S$ along the six unit
vectors $e$ parallel to the face diagonals of a cube. Their
projections $e\otimes e$ form a basis for the symmetric
matrices and sum to $2\Id$. Increasing the reference pressure $P_*$
therefore allows us to write
\[
    S=P_*\Id-\sum_e a_e\,e\otimes e,\qquad a_e\geq0 .
\]
Each $a_e$ measures a reduction in axial stress relative to $P_*$.
Take a cylinder with unit axial vector $e$ and transverse disk
$A$ of radius $a$. At distance $r$ from the axis take a circular
velocity $u=u_\theta(r)\e_\theta$, where $\e_\theta$ is the
unit tangent at polar angle $\theta$. Its centripetal acceleration
requires a pressure $P$ increasing outwards. We have
\[
    P'(r)=\frac{u_\theta(r)^2}r,\qquad \int_A(P-P(a))\dd S=-\pi\int_0^a r^2P'(r)\dd r=-\pi\int_0^a r u_\theta(r)^2\dd r .
\]
Since $\int_0^{2\pi}\e_\theta\otimes\e_\theta\dd\theta
=\pi(\Id-e\otimes e)$, the two transverse contributions cancel,
\begin{equation}\label{eq:axial}
    \int_A\big(u\otimes u+(P-P(a))\Id\big)\dd S=-\left(\int_A\frac{|u|^2}{2}\dd S\right)e\otimes e .
\end{equation}
Thus the reduction of axial force relative to the rim pressure
equals the kinetic energy per unit length.

\subsubsection*{How the axial force can vary}
The stress must be divergence free. In the above decomposition
this means
\[
    \nabla P_*=\sum_e e\,\partial_e a_e,\qquad \partial_e=e\cdot\nabla .
\]
In general the axial force must vary along each cylinder.
Could we simply vary its radius $a(t)$ with the axial coordinate
$t$? In pure rotation $\partial_t P=0$. The change of force relative
to the pressure on the rim would then satisfy
\[
    \frac{\dd}{\dd t}\int_0^{a(t)}2\pi r\big(P(a(t))-P(r)\big)\dd r
       =\pi a(t)^2\frac{\dd}{\dd t}P(a(t)).
\]
We need to vary the force even when the reference pressure is
constant. We join two cylinders of radius $1/2$ by one of radius one. Let
$\Delta P=P^1-P^0$ be the difference of the pressure profiles on the
two wide end disks. The cylindrical side exerts no axial force, so
\[
    2\pi\int_0^{1/2} r\Delta P(r)\dd r=-2\pi\int_{1/2}^1 r\Delta P(r)\dd r .
\]
Thus the annular shoulders compensate the change on the narrow disks.
Figure~\ref{fig:forceprofile} illustrates the balance for
$r\Delta P(r)=\varphi(r)-\varphi(1-r)$ with a smooth nonnegative bump
$\varphi$ supported in $(0,1/2)$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,line width=.55pt]
  \begin{scope}
    \node at (2.22,1.94) {axial section};
    \fill[flow!8] (0,-.68) rectangle (4.44,.68);
    \fill[loss!8] (1,-1.36) rectangle (3.44,-.68);
    \fill[loss!8] (1,.68) rectangle (3.44,1.36);
    \foreach \s in {-1,1}{
      \draw (0,{\s*.68})--(1,{\s*.68}) (1,{\s*1.36})--(3.44,{\s*1.36}) (3.44,{\s*.68})--(4.44,{\s*.68});
      \foreach \x in {1,3.44}{
        \draw[loss,line width=1.5pt] (\x,{\s*.68})--(\x,{\s*1.36});
      }
    }
    \foreach \x in {1,3.44}{\draw[flow,thick,densely dashed] (\x,-.68)--(\x,.68);}
    \foreach \s in {-1,1}{
      \draw[gray,densely dotted] (1,{\s*.68})--(3.44,{\s*.68});
      \foreach \x in {1.55,2.22,2.89}{
        \draw[flow,->,line width=.88pt] (\x,{\s*1.04})--(\x,{\s*.31});
      }
    }
    \draw[->] (-.16,0)--(4.67,0) node[right] {$e$};
    \node[above] at (.53,.82) {$P^0$};
    \node[above] at (3.91,.82) {$P^1$};
    \draw[loss,<-] (1,-1.08)--(.66,-1.08)--(.66,-1.6)--(1.18,-1.6);
    \draw[loss,<-] (3.44,-1.08)--(3.78,-1.08)--(3.78,-1.6)--(3.26,-1.6);
    \node[text=loss] at (2.22,-1.60) {shoulders};
  \end{scope}
  \begin{scope}[shift={(7.16,0)}]
    \node at (0,1.94) {wide end disk};
    \filldraw[draw=loss,thick,fill=loss!12] (0,0) circle[radius=1.36];
    \filldraw[draw=flow,thick,fill=flow!16] (0,0) circle[radius=.68];
    \fill (0,0) circle[radius=1pt];
    \draw[->] (0,0)--(-.68,0);
    \node[font=\scriptsize] at (-.275,.289) {$\tfrac12$};
    \draw[->] (0,0)--(0,-1.36) node[pos=.72,right] {$1$};
    \draw[flow,thin] (.29,-.34)--(.69,-.96)--(.69,-1.54);
    \node[text=flow] at (-.38,-1.60) {narrow disk};
  \end{scope}
  \begin{scope}[shift={(9.66,0)},x=.85cm,y=.90cm]
    \node at (3,2.15) {weighted pressure difference};
    \fill[flow!22] (.22,0) .. controls (1.06,0) and (.66,1.42) .. (1.5,1.42)
      .. controls (2.34,1.42) and (1.94,0) .. (2.78,0)--cycle;
    \fill[loss!20] (3.22,0) .. controls (4.06,0) and (3.66,-1.42) .. (4.50,-1.42)
      .. controls (5.34,-1.42) and (4.94,0) .. (5.78,0)--cycle;
    \draw[->] (0,-1.63)--(0,1.73) node[right] {$r\Delta P(r)$};
    \draw[->] (-.14,0)--(6.4,0) node[right] {$r$};
    \draw[flow,thick] (.22,0) .. controls (1.06,0) and (.66,1.42) .. (1.5,1.42)
      .. controls (2.34,1.42) and (1.94,0) .. (2.78,0);
    \draw[loss,thick] (3.22,0) .. controls (4.06,0) and (3.66,-1.42) .. (4.50,-1.42)
      .. controls (5.34,-1.42) and (4.94,0) .. (5.78,0);
    \node at (1.50,.60) {$+$};
    \node at (4.50,-.60) {$-$};
    \node[below left] at (0,0) {$0$};
    \draw (3,.1)--(3,-.1) node[below] {$\frac12$};
    \draw (6,.1)--(6,-.1) node[below] {$1$};
  \end{scope}
\end{tikzpicture}
\caption{A wide cylinder joins two narrow ones. The dashed
segments represent the narrow disks. The two shaded regions on the
right have equal area. The pressure integral on the narrow disk
is larger at the right end. The arrows across the dotted lines
indicate the inward transport of axial momentum.}
\label{fig:forceprofile}
\end{figure}

How does the force pass from the annulus to the inner disk?
On the cylindrical surface $\mathcal S_r$ of radius $r$ between
the wide disks, pressure acts radially. Thus only fluid motion can
carry axial momentum across it. Write $u_r,u_e$ for the outward
radial and axial components of velocity.

Let $A(r)=2\pi\int_0^r s\Delta P(s)\dd s$. We have $A(0)=A(1)=0$.
Since the disks are impermeable, testing momentum by $\zeta(r)e$
with $\zeta$ smooth and constant near zero yields
\[
    \int_0^1\zeta'(r)\int_{\mathcal S_r}u_r u_e\dd S\dd r
         =\int_0^1\zeta A'\dd r=-\int_0^1\zeta' A\dd r .
\]
Testing mass by $\zeta$ as well, we obtain for almost every $0<r<1$
\[
    \int_{\mathcal S_r} u_r\dd S=0,\qquad \int_{\mathcal S_r}u_r u_e\dd S=-A(r).
\]
For the profiles in Figure~\ref{fig:forceprofile}, $A(r)>0$ near
$r=1/2$. Thus as much fluid crosses inwards as outwards, but
the inward stream carries more axial momentum.

\subsubsection*{A circulation with zero mass flux and nonzero momentum flux}
We illustrate this effect by an exact planar Euler flow
(Figure~\ref{fig:ellipse}). In a plane through the axis let $x$
point along the axis and $y$ outwards. Shear the unit disk into
an ellipse by taking $s=x+\lambda y$, where $\lambda\geq0$ measures
the tilt. In $s^2+y^2<1$ take
\[
    v=(-y-\lambda s,s),\qquad p=\tfrac12(x^2+y^2).
\]
Along a particle path $\dot s=-y$ and $\dot y=s$. Thus the orbits
$s^2+y^2=\mathrm{const.}$ are closed, and
\[
    \diver v=-\lambda+\lambda=0,\qquad (v\cdot\nabla)v=(-s+\lambda y,-y)=-\nabla p .
\]
On a chord at height $y$ let $b=\sqrt{1-y^2}$ and
$x_\pm=-\lambda y\pm b$. Since $\dd x=\dd s$ along the chord,
\[
\begin{aligned}
    \int_{x_-}^{x_+}v_2\dd x&=\int_{-b}^b s\dd s=0,\\
    \int_{x_-}^{x_+}v_1v_2\dd x&=-\int_{-b}^b(ys+\lambda s^2)\dd s=-\tfrac23\lambda b^3 .
\end{aligned}
\]
A circular orbit yields no net transport. For $\lambda>0$ the
inward stream at $-s$ has axial velocity larger by $2\lambda s$
than the outward stream at $s>0$. The pressure difference across
the chord balances the change of this momentum flux,
\[
    p(x_+,y)-p(x_-,y)=-2\lambda y b=-\frac{\dd}{\dd y}\int_{x_-}^{x_+}v_1v_2\dd x .
\]

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.64cm,y=1.64cm,font=\small,>=Latex,line width=.55pt]
  \foreach \offset/\slope in {0/0,4.65/.8}{
    \begin{scope}[shift={(\offset,0)}]
      \begin{scope}[xslant=-\slope]
        \fill[flow!6] (0,0) circle[radius=1];
        \draw[flow,thick] (0,0) circle[radius=1];
        \foreach \r in {.32,.6}{
          \draw[flow!65,thin] (0,0) circle[radius=\r];
          \draw[flow,->,line width=.58pt] (77:\r) arc[start angle=77,end angle=106,radius=\r];
          \draw[flow,->,line width=.58pt] (257:\r) arc[start angle=257,end angle=286,radius=\r];
        }
      \end{scope}
      \draw[gray,->] (0,-1.13)--(0,1.24) node[above,text=black] {$y$};
      \draw[gray,->] (-1.54,0)--(1.63,0) node[right,text=black] {$x$};
      \draw[dashed] (-1,0)--(1,0);
      \foreach \d in {-1,1}{
        \fill[loss] ({\d*.6},0) circle[radius=1.55pt];
        \draw[loss,->,line width=1.1pt] ({\d*.6},0)--({\d*(.6-\slope*.36)},{\d*.36});
      }
    \end{scope}
  }
  \node at (0,-1.36) {Circular orbits, $\lambda=0$};
  \begin{scope}[shift={(4.65,0)}]
    \foreach \d in {-1,1}{
      \draw[loss,densely dotted,line width=.72pt] ({\d*.6},0)--({\d*.6},{\d*.36})--({\d*.312},{\d*.36});
    }
    \node at (0,-1.36) {Tilted orbits, $\lambda=4/5$};
  \end{scope}
\end{tikzpicture}
\caption{On the diameter $y=0$ the two marked particles cross
in opposite directions with equal speeds in $y$. In the ellipse
the inward particle moves to the right and the outward particle
to the left. Both contribute $v_1v_2=-\lambda x^2<0$.}
\label{fig:ellipse}
\end{figure}

To rotate this picture around an axis we must account for the
circumference $2\pi r$. Also, for the tilted ellipse the derivatives
of the two pressures are singular at $y=\pm1$. In
Section~\ref{sec:swirl} we choose the shape of the rotating
region to match smooth pressures which agree near both tips.

\subsubsection*{The two changes of pressure}
To separate the transport near the axis from that near the rim,
we split $A$ with a smooth cutoff $\chi$ equal to one near zero.
Both changes of pressure then balance separately,
\[
    2\pi r\Delta P_\chi=(\chi A)',\qquad \Delta P=\Delta P_\chi+\Delta P_{1-\chi},\qquad \int_0^1 r\Delta P_\chi(r)\dd r=0 .
\]
We arrange that most of the radial increase in pressure occurs
near $r=1/2$. There we produce the flux $-(1-\chi)A$ by circulation
in a plane through the axis, inside one solid torus. Near the axis
the pressure is almost constant. We leave a cylindrical cavity
there for the next step to supply the flux $-\chi A$
(Figure~\ref{fig:cavity}).

\subsubsection*{The cost of the new interfaces}
In a cube $Q$ of side $d_Q$ let $m_Q$ bound the stress relative
to a constant pressure. We use cylinders at spacing $l_Q\ll d_Q$.
For the part of $a_e$ assigned to $Q$, the bound
$a_e+d_Q|\nabla a_e|\lesssim m_Q$ controls the force and its change,
\[
    l_Q^2 a_e\lesssim l_Q^2 m_Q,\qquad l_Q^2|\delta_{l_Qe} a_e|\lesssim(l_Q/d_Q)l_Q^2m_Q .
\]
By \eqref{eq:axial} a speed of order $\sqrt{m_Q}$ suffices for
the force. To vary it we need a pressure change of order
$(l_Q/d_Q)m_Q$ on the shoulders. This small factor allows us to
repeat the construction while preserving the boundary action
by \eqref{eq:iterationaction}. Each cube loses a fixed fraction of
its volume to the cylinders. Every remaining point is within
$2l_Q$ of a new wall. Thus the next cubes are smaller by a factor
$O(l_Q/d_Q)$, and the rotating flows fill almost all of $D$.

For $q>2$, the decay of the velocities makes the contributions of
the interfaces summable. At step $n$ take
$l_Q=h_nd_Q$, $h_n\sim2^{-n}$. The cylinders of $Q$ have total
surface area $\lesssim d_Q^3/l_Q$. For an increment $Y$
the volume swept out by these surfaces is at most a constant times
$|Y|d_Q^3/l_Q$. By \eqref{eq:rodincrements} the cost in the interiors
obeys the same bound as at the surfaces,
\[
    |Y|\,\frac{d_Q^3}{l_Q}m_Q^{q/2}=|Y|\,h_n^{-1}(d_Q^2m_Q)m_Q^{q/2-1}.
\]
At $q=3$ the last factor is $\sqrt{m_Q}$. At $q=2$ it is one.
Let $R$ be the distance to the curves of pressure jumps, truncated at
one, and $c_Q$ the center of $Q$. We take $m_Q=N_n d_Q/R(c_Q)$ with
$N_n\lesssim C^n$ and $R\sim R(c_Q)$ on $Q$. Tubes of radius $r$
around the curves have volume $O(r^2)$, so
\[
    \sum_Q d_Q^2 m_Q=N_n\sum_Q\frac{|Q|}{R(c_Q)}\lesssim N_n\int_D R^{-1}\dd\mathbf{x}\lesssim N_n .
\]
At most two occupied pieces meet the endpoints of an increment. Thus
for the exterior velocity $V$, using $m_Q\lesssim2^{-n(n+1)/2}$
from \eqref{eq:lambda}, we obtain for $q>2$
\[
    \int|\delta_Y V^0|^q\dd\mathbf{x}\lesssim_q |Y|\sum_{n\geq0}C_q^{n+1}
    2^{-\frac{n(n+1)}2(\frac q2-1)}\lesssim_q |Y| .
\]

\goodbreak
\begin{samepage}
\subsection{The two stationary problems}
Let $w_+,w_-$ be the tangential velocities of the shear at the
inlet and outlet. At normal speed one we want to prescribe the
energy flux $(1+\beta)/2$ independently of $w_+,w_-$.

\begin{proposition}[Flow through a strip]\label{prop:strip}
There exist $H>0$ and $0<\delta<\min\{H,1/2\}$ such that for
all sufficiently small $|w_+|+|w_-|+|\beta|$ there is a bounded
stationary Euler flow $(v,p)$ on $\T\times(0,2H)$ with the closed
disk of radius $\delta$ about $(-1/3,H)$ removed. It satisfies
the following properties.
\begin{enumerate}
\item The flow is smooth up to the circle in the open strip.
The circle is a wall with pressure $p$.
\item At the two ends the fluxes in the direction $\mathbf{e}_2$ are
\begingroup\upshape
\begin{equation}\label{eq:stripflux}
\begin{array}{c|ccc}
 &\textup{mass } J_m&\textup{momentum } (J_x,J_y)&\textup{energy } J_E\\ \hline
 y=0  & 1 &(w_+,1)&(1+\beta)/2\\
 y=2H & 1 &(w_-,1)&(1+\beta)/2 .
\end{array}
\end{equation}
\endgroup
The three currents are divergence free in the strip.
\item Let $s_0$ be the distance to the nearer end. For $f=v,p$ we have
\[
    |\nabla^k f|\lesssim_k s_0^{-k},\quad k\geq1,\qquad \int_{\T\times\R}|\delta_h f^0|^q\lesssim_q |h|,\quad q>1.
\]
\end{enumerate}
\end{proposition}
\end{samepage}
\goodbreak

On the circle $\Gamma$ the outward normal points into the hole.
At $y=0$ the outward normal is $-\e_2$, so constant tests in \eqref{eq:boundary} yield
\[
    \int_\Gamma p n\dd S=(w_+\e_1+\e_2)-(w_-\e_1+\e_2)=(w_+-w_-)\e_1 .
\]
Since $\int_\Gamma n\dd S=0$, a change of tangential momentum
requires a nonconstant pressure on the circle.

To supply this force we solve a second stationary problem. For $L>0$
let $\T_L=\R/L\Z$ with length measure of total mass $L$. We consider
a bounded connected Lipschitz domain $D$
in either of two geometries. In $\T_L^3$ we assume that $D$ contains
two closed paths whose lifts have displacements $L\e_1$ and $L\e_2$.
In $\T\times\R^2$ we require only a closed path winding once in $x$ and
take $L=1$. The distinction concerns the balance of torque, as we
explain in Section~\ref{sec:stress}.

The wall pressure may jump on a compact $\Gamma\subset\partial D$.
With $R$ the truncated distance to $\Gamma$ in the maximum norm,
we assume
\[
    R(\mathbf{x})=\min\{1,\dist_\infty(\mathbf{x},\Gamma)\},\qquad \int_D R^{-1}\dd\mathbf{x}<\infty .
\]
For finitely many smooth closed curves this follows from
\eqref{eq:integrable} below. We take $R=1$ if $\Gamma$ is empty.

\goodbreak
\begin{samepage}
\begin{proposition}[Flow with prescribed wall pressure]\label{prop:pressure}
Let $D,\Gamma$ be as above. Assume $g\in L^\infty(\partial D)$ satisfies
\begin{equation}\label{eq:loads}
    \int_{\partial D}g n\dd S=0,\qquad |g(\mathbf{x})-g(\mathbf{y})|\lesssim \frac{|\mathbf{x}-\mathbf{y}|}{R(\mathbf{x})}
\end{equation}
for $\mathbf{x},\mathbf{y}\in\partial D$, $0<|\mathbf{x}-\mathbf{y}|\leq c R(\mathbf{x})$, with some fixed $c>0$.
In $\T\times\R^2$ assume also $\int_{\partial D}g n\cdot(0,-z,y)\dd S=0$.
There is a bounded stationary weak solution $(V,p)$ on $D$ with
zero integral velocity and the following properties.
\begin{enumerate}
\item The three currents are divergence free in $D$, and $\partial D$
is a wall with pressure $g$. For $\mathbf{x}\in D$, $\mathbf{y}\in\partial D\setminus\Gamma$,
\[
    |V(\mathbf{x})|^2+|p(\mathbf{x})-g(\mathbf{y})|\lesssim\frac{|\mathbf{x}-\mathbf{y}|}{R(\mathbf{y})} .
\]
\item The pressure is continuous in $D$. The zero extensions satisfy
\[
    V^0\in B^{1/q}_{q,\infty},\quad q>2,\qquad V^0\otimes V^0,\,p^0\in B^{1/r}_{r,\infty},\quad r>1.
\]
\end{enumerate}
\end{proposition}
\end{samepage}

\subsection{Two channels with opposite changes of momentum}
\begin{proof}[Proof of Theorem~\ref{thm:rectangle} assuming Propositions~\ref{prop:strip} and~\ref{prop:pressure}]
Let $L>2H+3$ be an integer. We work on $\T_L^3$ for $0\leq t\leq1$,
measuring $z$ from the lower endpoint of $LI$.
In a slab of height $h$ we repeat the strip $L$ times in $x$ and take
$u=(v_1,v_2,0)$, with $v,p$ independent of $z$. We complete the
channel $A$ by the shear
\begin{equation}\label{eq:travelshear}
    u=(w(y-t),1,0),\qquad p=0,\qquad 2H<y<L .
\end{equation}
Take $w\in C^\infty(\R)$ equal to $w_-$ on $(-\infty,2H+1/2]$
and to $w_+$ on $[L-3/2,\infty)$. Then
\[
    \diver u=0,\qquad (\partial_t+u\cdot\nabla)(u,e) =(\partial_t+\partial_y)(u,e)=0 .
\]
Let $s=+1$ at $y=0\equiv L$ and $s=-1$ at $y=2H$.
By \eqref{eq:travelshear} and \eqref{eq:stripflux} the outward fluxes are
\[
    (\mathbf{J}_m\cdot n,\mathbf{T}n,\mathbf{J}_E\cdot n)=
    \begin{cases}
        \phantom{-}s\big(1,w_s\e_1+\e_2,\tfrac12(1+w_s^2)\big)& n=s\e_2\ \text{(shear)},\\
        -s\big(1,w_s\e_1+\e_2,\tfrac12(1+\beta)\big)& n=-s\e_2\ \text{(strip)}.
    \end{cases}
\]
The mass and momentum fluxes cancel. Thus the two losses per
unit area in \eqref{eq:defect} are
\begin{equation}\label{eq:losses}
    a_+=\tfrac12(w_+^2-\beta),\qquad a_-=\tfrac12(\beta-w_-^2).
\end{equation}
Only the shear contributes to the change of momentum,
\begin{equation}\label{eq:momshear}
    \frac{\mathrm d}{\mathrm dt}\int_A u\dd\mathbf{x} =-Lh\e_1\int_{2H}^L w'(y-t)\dd y=Lh(w_--w_+)\e_1 .
\end{equation}

We compensate the momentum loss of the first channel by reversing
the tangential velocity in a second channel. Take three intervals
in this order in $\T_L$, with disjoint closures, the first equal
to $LI$ and the lengths $h=L|I|$, $h'$, $h''$, respectively.
For $d>0$ small and
$d'=hd/(2h')$, \eqref{eq:losses} and \eqref{eq:momshear} yield
\[
\begin{array}{c|ccc|cc|c}
 \text{height}& w_+&w_-&\beta&a_+&a_-& \text{rate of change of $x$-momentum}\\ \hline
 h  & d&0&0&d^2/2&0&-Lhd\\
 h' &-d'&d'&(d')^2&0&0&2Lh'd'
\end{array}
\]
The total momentum $M$ of the two channels satisfies
\[
    M'=L(2h'd'-hd)\e_1=0,\qquad M\cdot\e_3=0 .
\]
We cancel $M$ by taking $u=-M/(L^2h'')$ and $p=0$ in the third slab.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,line width=.55pt]
  \fill[flow!6] (0,0) rectangle (5.45,3.0);
  \fill[flow!15] (0,0) rectangle (2.1,3.0);
  \draw (0,0) rectangle (5.45,3);
  \draw[loss,line width=1.5pt] (0,0)--(0,3);
  \draw[flow,densely dashed] (2.1,0)--(2.1,3);
  \draw[fill=white] (1.05,2.0) circle[radius=.31];
  \foreach \x in {.36,1.22,2.63} {
    \draw[flow,->] (.32,\x)--(1.78,\x);
    \draw[flow,->] (2.55,\x)--(3.53,\x);
    \draw[flow,->] (4.12,\x-.13)--(5.05,\x+.13);
  }
  \node at (1.05,3.32) {strip};
  \node at (3.78,3.32) {shear};
  \node[below] at (0,-.08) {$0$};
  \node[below] at (2.1,-.08) {$2H$};
  \node[below] at (5.45,-.08) {$L$};
  \draw[->] (-.42,.55)--(-.42,2.39) node[above] {$x$};
  \draw[->] (2.94,-.34)--(4.58,-.34) node[right] {$y$};
  \begin{scope}[shift={(7.1,0)}]
    \draw[fill=loss!10,draw=loss!70!black] (0,0) rectangle (2.5,2.43);
    \node[gray!65!black,font=\footnotesize] at (4.47,1.49) {at rest};
    \foreach \ya/\yb in {.29/1.30,1.70/2.25} {
      \fill[flow!18] (0,\ya) rectangle (2.5,\yb);
      \fill[white] (2.5,\ya) rectangle (6.35,\yb);
      \draw[flow,densely dashed] (2.5,\ya)--(2.5,\yb);
      \draw (1.5,\yb)--(6.35,\yb)--(6.35,\ya)--(1.5,\ya)--cycle;
      \draw (1,\yb)--(0,\yb)--(0,\ya)--(1,\ya)--cycle;
    }
    \draw[loss,line width=1.5pt] (0,.29)--(0,1.30);
    \filldraw[fill=white] (0,2.55) rectangle (6.35,2.92);
    \node at (3.2,2.74) {constant velocity};
    \draw[flow,->] (3.5,.795)--(5.94,.795) node[pos=0,left] {$h$};
    \draw[flow,->] (3.5,1.975)--(5.94,1.975) node[pos=0,left] {$h'$};
    \draw[loss!80!black,densely dashed,->] (1.25,.35)--(1.25,2.21);
    \draw[->] (-.42,.55)--(-.42,2.39) node[above] {$z$};
    \node at (3.17,3.32) {channels and exterior};
    \node[below,align=center,text=loss!80!black] at (1.25,-.08) {$Q(z)$};
    \draw[->] (3.45,-.34)--(5.09,-.34) node[right] {$y$};
  \end{scope}
\end{tikzpicture}
\caption{One channel in the $(y,x)$ plane and both channels in the
$(y,z)$ plane, with $y=0$ and $y=L$ identified. The thick line marks
the only dissipative junction. The surrounding flow occupies
the shaded region between and through the strips. The dashed arrow
indicates the transport of $x$ momentum in \eqref{eq:holetransport}.}
\label{fig:channels}
\end{figure}

\subsubsection*{The exterior fluid}
We realize the flow in \eqref{eq:holetransport}. In a lift of
the $z$ circle take a bounded open interval $J$ containing the
closures of the first two intervals and disjoint from the third.
Work in one period $C=\T\times(0,2H)$. Let $D$ be the part of
$C\times J$ outside the two closed strips. Their holes connect
the free layers (Figure~\ref{fig:channels}), so $D$ is connected
and contains a loop winding once in $x$. The right angles at the
rims and ends are Lipschitz corners.

On the walls of each strip take $g$ equal to the strip pressure.
Indeed $u_3=0$ on its horizontal faces, and the circle satisfies
the wall condition of Proposition~\ref{prop:strip}. Take $g=0$ on
the remaining faces of $D$. Write $n_D$ for the outward normal.
For the rotation $W=\e_1\times \mathbf{x}=(0,-z,y)$ we have
\begin{equation}\label{eq:boxmoment}
    \int_{\partial D}g n_D\dd S=-\e_1\int_J f(z)\dd z=0,\qquad \int_{\partial D}g n_D\cdot W\dd S=0 .
\end{equation}
Indeed test momentum on each strip by constants and reverse the
wall normal. The resulting forces cancel since $hd=2h'd'$.
For torque we have $\mathbf T:\nabla W=0$ by symmetry and
$W\cdot\mathbf T\e_2=-zJ_y$ at both open ends. Since $J_y$ is
unchanged, the torque vanishes for each strip separately.

Let $\Gamma$ consist of the eight boundary circles of the four end
rectangles. The pressure agrees across each rim. On every smooth
face Proposition~\ref{prop:strip} yields $|\nabla_{\tan}g|\lesssim R^{-1}$.
For $|\mathbf{x}-\mathbf{y}|\leq cR(\mathbf{x})$ with $c$ small, lift the segment between the
projections of $\mathbf{x},\mathbf{y}$ in a Lipschitz chart to a path $\gamma$ on
$\partial D$. Since $R\sim R(\mathbf{x})$ along $\gamma$, we obtain
\[
    |g(\mathbf{x})-g(\mathbf{y})|\lesssim\int_\gamma\frac{\dd s}{R} 
        \lesssim\frac{\mathcal H^1(\gamma)}{R(\mathbf{x})}\lesssim\frac{|\mathbf{x}-\mathbf{y}|}{R(\mathbf{x})} .
\]
Thus \eqref{eq:loads} holds. We fill $D$ by Proposition~\ref{prop:pressure},
repeat this flow $L$ times in $x$ and leave the rest of the exterior
at zero velocity and pressure. The wall forces cancel since the
pressures agree and the normals are opposite. The combined
fields $(U,P)$ solve \eqref{eq:euler}.
By \eqref{eq:losses}, with $\Sigma_L=\T_L\times\{0\}\times LI$, we have
\[
    \int_{\T_L^3}U\dd\mathbf{x}=0,\qquad \defect[U]=\tfrac12d^2\dd t\,(\mathcal H^2\restr\Sigma_L).
\]

\subsubsection*{Regularity and rescaling}
Consider a planar component $f$ of the velocity or the pressure
on $\T_L^2$, extended over an interval $J\subset\T_L$ in $z$.
For $q>1$ and $Y=(\eta,r)$ with $|Y|\leq1$ we have
\begin{align*}
    \norm{\delta_Y(f\one_J)}_q^q&=|J\cap(J-r)|\norm{\delta_\eta f}_q^q+|J\triangle(J-r)|\norm f_q^q\\
        &\leq |J|\norm{\delta_\eta f}_q^q+2|r|\norm f_q^q .
\end{align*}
For the strip extended by zero we use Proposition~\ref{prop:strip}.
For the shear the region crossing either end has area $O(|\eta|)$,
and on the overlap we use $\norm{w'}_\infty$. In both cases
$\norm{\delta_\eta f}_q^q\lesssim_q|\eta|$. Proposition~\ref{prop:pressure}
accounts for the exterior.

In a shear the change in velocity is
$\one_J(z)(w(y-t)-w(y))\e_1$ for $2H<y<L$. The profile difference
vanishes near both ends. Its extension by zero is smooth in $t$
with values in $C^1(\T_L)$. The preceding identity yields
\[
    \norm{f(y)\one_J(z)}_{L^\infty\cap B^{1/q}_{q,\infty}(\T_L^3)}\lesssim_q\norm f_{C^1(\T_L)} ,
\]
so the dependence on time is smooth also in the asserted norms.

Finally let $\sigma=1/(LT)$ and take on the unit torus
\begin{equation}\label{eq:rescale}
    u(t,\mathbf{x})=\sigma U(\sigma Lt,L\mathbf{x}),\qquad p(\mathbf{x})=\sigma^2 P(L\mathbf{x}).
\end{equation}
Both terms in \eqref{eq:defect} scale by $\sigma^3 L$. Since the
Dirac mass in $y$ scales by $L^{-1}$, we obtain
\[
    \defect[u]=\frac{\sigma^3 d^2}{2}\dd t\,(\mathcal H^2\restr\Sigma),
    \qquad E'(t)=-\frac{\sigma^3d^2}{2}|I| .
\]
For $a_*$ sufficiently small we may take $d=(2a_*/\sigma^3)^{1/2}$.
Integrating in time yields \eqref{eq:rectangle}.
\end{proof}

\section{Stationary vortices in a strip}\label{sec:model}

We construct the strip of Proposition~\ref{prop:strip} for an arbitrary
incident direction. A nearly horizontal flow will allow a large
decrease of tangential speed in Theorem~\ref{thm:energy}.

\subsection{The fluxes to be prescribed}
Let $(w,c)$ be the background velocity, with tangential component
$w$, normal component $c\geq0$ and $w^2+c^2=1$. At end $s$ we change
the tangential momentum flux by $f_s$. At both ends we change the
Bernoulli constant by $\beta/2$. We use $s=+$ at $y=0$ and $s=-$ at $y=2H$. For $c>0$ a
constant exterior velocity $(v_1,c)$ at zero pressure matches momentum
precisely when
\[
    cv_1=cw+f_s,\qquad v_1-w=\frac{f_s}{c}.
\]
Thus even small $f_s$ allow a large change in velocity when $c$ is small.

\goodbreak
\begin{samepage}
\begin{proposition}\label{prop:angled}
There are $H>0$ and $\epsilon_*>0$ independent of $(w,c)$ such that,
if $|f_+|+|f_-|+|\beta|<\epsilon_*$, the conclusions of
Proposition~\ref{prop:strip} hold with the fluxes at end $s\in\{+,-\}$
replaced by
\begin{equation}\label{eq:angleflux}
    J_m=c,\qquad (J_x,J_y)=(cw+f_s,c^2),\qquad J_E=c(1+\beta)/2 .
\end{equation}
The bounds and the circular wall are independent of the parameters.
\end{proposition}
\end{samepage}

For Proposition~\ref{prop:strip} take $(w,c)=(0,1)$ and $f_s=w_s$.
We also record how to join the two shears in \eqref{eq:throughwork},
requiring all the loss to occur at the inlet. We use the exit
speed $S$ as the velocity scale and the exit direction as the
background direction. Take
\begin{equation}\label{eq:physical}
    S^2=a^2+\gamma^2,\qquad (w,c)=\frac{(\gamma,a)}S,\qquad f_+=\frac{a(U-\gamma)}{S^2},\qquad f_-=\beta=0 .
\end{equation}
It suffices that $|f_+|<\epsilon_*$. Indeed after multiplying
velocity by $S$ and pressure by $S^2$, \eqref{eq:angleflux} yields
\[
    J_m=a,\qquad J_x=\begin{cases}aU&\text{at the inlet},\\ a\gamma&\text{at the outlet},\end{cases}
    \qquad J_y=a^2,\qquad J_E=aS^2/2 .
\]
The energy flux agrees with that of the exit shear.

For example, fix $0<f_+=f<\epsilon_*$, take $w=\sqrt{1-c^2}$ and
let $c>0$ be small. In units of normal speed one, the adjoining
shears have tangential speeds
\begin{equation}\label{eq:fast}
    w_-=\frac w c,\qquad w_+=w_-+\frac f{c^2},\qquad \frac{1+w_-^2}{1+w_+^2}\to0\quad\text{as }c\to0.
\end{equation}
Thus the fraction of incoming energy transmitted by the strip
can be arbitrarily small.

\subsection{The complex velocity}
For $Z=x+\ii y$ let $\partial_{\overline Z}=(\partial_x+\ii\partial_y)/2$.
In terms of a local stream function $\psi$ for $v=(-\psi_y,\psi_x)$
the complex velocity satisfies
\begin{equation}\label{eq:complex}
    F=v_2+\ii v_1=\psi_x-\ii\psi_y,\qquad \partial_{\overline Z}F=\tfrac12\Delta\psi .
\end{equation}
For the Bernoulli function $B=p+|v|^2/2$ we have
\[
    (v\cdot\nabla)v+\nabla p=\nabla B-(\Delta\psi)\nabla\psi .
\]
Outside the vortices we solve stationary Euler by taking $F$ holomorphic
and $B=B_0=(1+\beta)/2$. On a horizontal cut there we have
\begin{equation}\label{eq:holoflux}
    J_m=\Re F,\qquad J_x=\tfrac12\Im F^2,\qquad J_y=B_0+\tfrac12\Re F^2,\qquad J_E=B_0\Re F .
\end{equation}
We can now repeat the calculation with two states in
Section~\ref{sec:channels} (Figure~\ref{fig:pressurework}) for any
incident direction. Let $C_+=c+\ii w$ denote the complex background
velocity. For
$\mathbb E F=C_+$ and $B=B_0$ the mass and energy fluxes already
agree on average with \eqref{eq:angleflux}. By \eqref{eq:holoflux}
the two momentum conditions reduce to
\[
    \mathbb E[(F-C_+)^2]=\mathbb E F^2-C_+^2=-\beta+2\ii f_s .
\]
Again we can minimize the kinetic energy of the fluctuations.
Indeed
\[
    \mathbb E|F-C_+|^2\geq\big|\mathbb E[(F-C_+)^2]\big|=\sqrt{\beta^2+4f_s^2} .
\]
Take the two square roots of $-\beta+2\ii f_s$ with equal weights.
In real coordinates,
\[
    v=(w,c)\pm(\eta,\theta),\qquad (\theta+\ii\eta)^2=-\beta+2\ii f_s .
\]
Then $(F-C_+)^2$ is constant and equality holds.
At the inlet take $\beta=0$, $f_+=f>0$, $c>0$ and $w\geq0$. We recover
$\eta=\theta=\sqrt f$. When $c^2<f$ the two streams cross the
section in opposite directions. When does the net transport of
kinetic energy in the incoming frame reverse? Since
$u_{\rm in}=(w+f/c,c)$ and $p=\mp(w+c)\sqrt f-f$, the two terms
in \eqref{eq:pressurework} satisfy
\[
    -\mathbb E\big((v_2-c)p\big)=(w+c)f,\qquad \tfrac12\mathbb E\big(v_2|v-u_{\rm in}|^2\big)=cf-\frac{f^2}{2c}.
\]
Thus the transport reverses only for $c^2<f/2$. The difference
of the two terms is $wf+f^2/(2c)$, the loss per unit area.

For the Euler flow we need only the weak limits in $x$ on cuts
approaching end $s$ in the original coordinates,
\[
    \Re F\to c,\qquad F^2\to C_+^2-\beta+2\ii f_s .
\]
Indeed these determine all four fluxes by \eqref{eq:holoflux}.
We leave the mean tangential velocity free.

Let $\Gamma$ be a counterclockwise contour around a vortex in
the region where $B=B_0$. For $\gamma=(2\pi\ii)^{-1}\oint_\Gamma F\dd Z$,
\eqref{eq:complexcurrents} yields
\[
    \int_\Gamma v\cdot n\dd S=2\pi\Im\gamma,\qquad \oint_\Gamma(v_1\dd x+v_2\dd y)=2\pi\Re\gamma .
\]
We can thus allow circulation while imposing zero mass and
momentum flux around each ordinary core,
\[
    \Im\gamma=0,\qquad \oint_\Gamma F^2\dd Z=0 .
\]
The pair in \eqref{eq:pairzero} satisfies both conditions around
each pole. We first retain only the leading term $2/\zeta^2$
of $F_{\rm pair}^2-1$ at infinity. In Sections~\ref{sec:cores}
and~\ref{sec:coupling} we separate the vortices and smooth the
ordinary cores. Only the central circle may carry a net force.

\subsection{The position of each pair}
We measure height from the nearer end in each family of rows
(Figure~\ref{fig:rows}). At the bottom we keep $Z,F$. At the top we
measure height downwards and reverse the flow after reflection,
\[
   (x,y,v_1,v_2,p)\longmapsto(x,2H-y,-v_1,v_2,p),\qquad
   (Z,F)\longmapsto(2\ii H+\overline Z,\overline F).
\]
This preserves holomorphy. With the positive normal in the new
coordinates,
\[
     (J_m,J_x,J_y,J_E)\longmapsto(J_m,-J_x,J_y,J_E).
\]
In particular the mean mass flux has the same sign at both ends.
We use
$s=1,-1$ for the lower and upper coordinates and write
\begin{equation}\label{eq:phase}
    C_s=c+\ii s w,\qquad \xi_s=C_s^{-3}.
\end{equation}
The number $C_s$ is the incident velocity in these coordinates.
The factor $\xi_s$ occurs in the quadratic term of the square root
in \eqref{eq:binom}.

Row $n\geq0$ has $N_n=2^n$ sites of spacing $\ell_n=2^{-n}$ at
nominal height $H\ell_n$. We take $H$ large. The first harmonic of
row $n$ travels a distance $H\ell_n/2$ to row $n+1$. Its attenuation
factor $\tau$ is independent of $n$,
\[
    a=2\pi H,\qquad \tau=\exp\big(-2\pi N_n H\ell_n/2\big)=e^{-a/2}.
\]
We translate every row by the same fraction $b$ of its spacing.
Both families share the center $Z_0=b+\ii H$. In the coordinates
of its own end the midpoint of pair $j$ on row $n$ is
\begin{equation}\label{eq:sites}
    Z_{n,j}=\ell_n\big(j+b+\ii H+z_n(j)\big),\qquad n\geq1,\quad 0\leq j<N_n .
\end{equation}
The displacement $z_n(j)$ is in units of $\ell_n$. It is periodic
in $j$ of period $N_n$ and may differ at the two ends. We take
$z_0=0$. With a single site index $i$ we write $\ell_i,Z_i$ for
the spacing of its row and its position in the coordinates in use.

Why translate the rows? The first harmonic of row $n$ changes
sign at successive nominal positions of row $n+1$,
\[
    e^{-2\pi\ii N_n(\ell_{n+1}(j+b)-\ell_n b)}=(-1)^j e^{\pi\ii b}.
\]
Moving these sites in opposite directions changes the phase with
opposite signs. The two changes in the wave then \emph{add}. The
projection we need is proportional to $\sin(\pi b)$, as we verify
in \eqref{eq:mixed}. We take, for every incident direction,
\begin{equation}\label{eq:phasecondition}
    b=-\tfrac13,\qquad e^{\pi\ii b}=\tfrac12-\tfrac{\sqrt3}2\ii .
\end{equation}
This choice will also leave room for the side walls in
Section~\ref{sec:bends} (Figure~\ref{fig:streamcorridors}).

\subsection{The model with double poles}
Let $K_l$ denote the periodization of $Z^{-l}$ for integers $l\geq2$.
To each site we assign a double pole with coefficient $\ell_i^2$.
The model field $U$ is their sum,
\begin{equation}\label{eq:modelU}
    K_l(Z)=\sum_{j\in\Z}(Z-j)^{-l},\qquad U(Z)=\sum_i\ell_i^2 K_2(Z-Z_i).
\end{equation}
We sum over both families, counting the center once and reflecting
the sites of the opposite family into the coordinates in use. For small displacements the sum converges normally
on compact subsets of the open strip away from the poles, since
$\sum_{n\geq0}N_n\ell_n^2=\sum_{n\geq0}2^{-n}=2$.

We use the same length scale $\delta\ell_n$ for all pairs on
row $n$, with $\delta>0$ small. This is the distance between the
two vortices in an isolated pair. The ambient flow will change
it slightly. In \eqref{eq:pairzero} take $\zeta=C_s(Z-Z_i)/(\delta\ell_i)$
and multiply the velocity by $C_s$. The leading perturbation of
the square explains the coefficient $\ell_i^2$,
\[
    \frac{2C_s^2}{\zeta^2}=\frac{2\delta^2\ell_i^2}{(Z-Z_i)^2}.
\]
Hence the model for $F^2$ is $C_s^2+2\delta^2 U$. Away from the
rows we expand the square root through $C_s$,
\begin{equation}\label{eq:binom}
    C_s(1+2\delta^2 U/C_s^2)^{1/2} =C_s+\delta^2 C_s^{-1}U-\tfrac12\delta^4\xi_s U^2+O(\delta^6).
\end{equation}
In gap $n$ between rows $n$ and $n+1$ take the cut at height
$3H\ell_n/4$ for $n\geq0$. The linear term in $U$ has mean zero since
\[
    \int_\T K_2(x+\ii y)\dd x=\int_\R\frac{\dd x}{(x+\ii y)^2}=0,\qquad y\ne0.
\]
The first possible change of mean mass flux has order $\delta^4$.
We prescribe the tangential momentum changes at this same order.

At site $i$ in row $n$ let $U_i$ be the regular part in the local
coordinate $z=(Z-Z_i)/\ell_n$. Then
\[
    U(Z_i+\ell_n z)=\frac1{z^2}+U_i(z),\qquad \operatorname{Res}_{Z_i} U^2=2\ell_n U_i'(0).
\]
We encode the possible source at site $j$ and the correction to
the mass flux in gap $n$, respectively, by
\begin{equation}\label{eq:originaloutputs}
    G_n(j)=\Im(\xi_s U_i'(0)),\qquad P_n=\Re\left(\xi_s\int_{\text{gap } n} U^2\dd x\right).
\end{equation}
The integral runs over one period of the cut. Indeed for fixed $n$ consider the
model root \eqref{eq:binom} on a small circle $\Gamma_i$ about
$Z_i$ and on the cut. By \eqref{eq:complexcurrents},
\[
    \int_{\Gamma_i}v\cdot n\dd S=-2\pi\delta^4\ell_n G_n(j)+O(\delta^6),\qquad
    \int_{\text{gap }n}\Re F\dd x=c-\tfrac12\delta^4 P_n+O(\delta^6).
\]

For $n\geq1$ write $\av{h_n}=N_n^{-1}\sum_j h_n(j)$.
Integrate $\xi_s U^2$ counterclockwise
between cuts $n$ and $n-1$. On cut $n$ we move to the right and
the vertical sides cancel. Taking real parts yields
\begin{equation}\label{eq:residuediff}
    P_n-P_{n-1}=\Re\left(4\pi\ii\,\xi_s\sum_{i\ \mathrm{in\ row}\ n}
                    \ell_n U_i'(0)\right)=-4\pi\av{G_n} .
\end{equation}
We impose $P_n=0$ on every cut. Then $\av{G_n}=0$ and it remains
to cancel just the nonconstant modes of $G_n$. At the center the
same contour between the two cuts of index zero
yields $P_0^+-P_0^-=-4\pi G_0$ in the lower coordinates.
Indeed conjugation at the upper end preserves the real part.
In the full problem this argument ensures reality of the residues.

\subsection{The waves arriving at the ends}
We still need the nonconstant modes of the momentum flux to vanish
at each end. For a function $h_n$ on row $n$ we use the convention
\begin{equation}\label{eq:hat}
    \wh h_n(q)=\frac1{N_n}\sum_{j=0}^{N_n-1} h_n(j)e^{2\pi\ii qj},
    \qquad h_n(j)=\sum_{q\in\ell_n\Z/\Z}\wh h_n(q)e^{-2\pi\ii qj}.
\end{equation}
For a positive integer frequency $k$ in $x$, the corresponding
frequencies in units of the source and receiving rows are
\[
    q_m=k\ell_m,\qquad r=k\ell_n=2^{m-n}q_m .
\]
We reduce these numbers modulo one only in the arguments of the
Fourier coefficients in \eqref{eq:hat}.

The difference $K_2(Z)-\pi^2/\sin^2(\pi Z)$ is entire and periodic.
It tends to zero at both imaginary infinities since
\[
    |K_2(x+\ii y)|\leq\sum_{j\in\Z}\frac{1}{(x-j)^2+y^2}
    \lesssim\frac1{|y|},\qquad |y|\geq1.
\]
Thus the difference vanishes. Since $K_2=-K_1'$, differentiating
\eqref{eq:cotwaves} and using conjugation we obtain
\begin{equation}\label{eq:waves}
 K_2(Z)=-4\pi^2\sum_{k\geq1} k
 \begin{cases}
     e^{-2\pi\ii k Z},&\Im Z<0,\\
     e^{2\pi\ii k Z},&\Im Z>0 .
 \end{cases}
\end{equation}
Fix an end $s$. The signs $+,-$ in the next formula refer to waves
observed below and above row $m$, respectively, in the coordinates
of this end. Summing over the sites \eqref{eq:sites} and using
$k\ell_m^2N_m=q_m$,
we obtain the amplitudes before vertical propagation,
\begin{equation}\label{eq:source}
    A_m^\pm(k)=q_m e^{\pm2\pi\ii b q_m} \wh{\exp(\pm2\pi\ii q_m z_m)}(\pm q_m).
\end{equation}
We omit the common factor $-4\pi^2$. For a reflected row $\bar m$,
$m\geq1$, we conjugate the displacements of the other family. The two nominal heights $H\ell_m$ and $2H-H\ell_m$
yield the following coefficient $R_k$ at the end,
\begin{equation}\label{eq:moments}
    R_k=\sum_{m\geq0} e^{-a q_m} A_m^+(k) +\sum_{m\geq1} e^{-a(2k-q_m)} A_{\bar m}^+(k).
\end{equation}
For fixed $k$ both sums converge absolutely since
$|A_m^\pm(k)|\lesssim_k q_m$ and $\sum_{m\geq0}q_m=2k$.
On cut $n$ the modes from rows $m>n$ propagate in the opposite
direction and have total amplitude $O_k(\sum_{m>n}q_m)=O_k(k\ell_n)$.
The modes from the other rows acquire the factor $e^{3ar/4}\to1$
relative to their values at the end. Thus the limiting coefficient
of $U$ at $k$ is $-4\pi^2 R_k$, and at $-k$ it is zero.
We require $R_k=0$ for every $k\geq1$ at both ends.

\subsection{Using the moment equations at small frequencies}
For fixed $k$ the attenuation from row $m$ to row $n>m$ tends to
$e^{-a q_m}>0$ as $n\to\infty$. How can we obtain decay on the fine
rows before solving $R_k=0$?

At an ordinary site write $Z=Z_{n,j}+\ell_n z$. Apart from $-4\pi^2$,
the contributions in \eqref{eq:waves} are
\begin{equation}\label{eq:transfers}
    \begin{cases}
       e^{-a(q_m-r)} A_m^+(k)e^{-2\pi\ii r(j+b+z_n(j)+z)},&m<n,\\
       e^{-a(r-q_m)} A_m^-(k)e^{ 2\pi\ii r(j+b+z_n(j)+z)},&m>n .
    \end{cases}
\end{equation}
Reflected rows contribute to the first line with $2k-q_m$ in place of
$q_m$ in the attenuation. We sum row $n$ directly in physical space,
omitting the pole at the site itself.

The number $ar=2\pi kH\ell_n$ measures the attenuation between
row $n$ and the end. When $0<ar<1$ this attenuation is weak. We
use \eqref{eq:moments} to rewrite
the incoming amplitude, suppressing the argument $k$,
\begin{equation}\label{eq:replace}
 \sum_{m<n} e^{-a(q_m-r)} A_m^+ +\sum_{m\geq1}e^{-a(2k-q_m-r)} A_{\bar m}^+
 =e^{ar}R_k-\sum_{m\geq n} e^{a(r-q_m)} A_m^+ .
\end{equation}
We subtract $e^{ar}R_k$ from the incoming amplitude, retaining
the phase in \eqref{eq:transfers}. The new equations agree with the
original ones whenever $R_k=0$. For arbitrary trial arrays only
rows $m\geq n$ remain at these frequencies. Since
$q_m\leq r<1/a$ for $m\geq n$, the new amplitude satisfies
\[
    \sum_{m\geq n}e^{a(r-q_m)}|A_m^+|\lesssim e^{ar}\sum_{m\geq n}q_m\leq2\mathrm e r .
\]
The term $m=n$ here belongs to the incoming wave. We keep the
physical sum over row $n$ unchanged.

On cut $n$ we use $3r/4$ in the attenuation and $e^{\mp2\pi\ii kx}$
for the phases. Row $n$ is above this cut, so for $0<ar<1$ the
modified incoming amplitude is
\[
    -\sum_{m\geq n+1}e^{a(3r/4-q_m)} A_m^+ .
\]
Let $Y_i$ and $U_n^\circ$ denote the modified regular part and cut
field, respectively, with $Y_0=U_0$ at the center. We write
$G_n^\circ,P_n^\circ$ for \eqref{eq:originaloutputs} evaluated with
these fields.

\section{The equations for the rows}\label{sec:rows}

We use only the positions of the pairs. Two motions of a uniform
row play different roles. To first order the mass flux at each
site detects just one component of the displacement. We use the
other component to cancel the incoming waves and, by alternating
its sign, to adjust the mass crossing the gaps.

\subsection{A norm adapted to the change of spacing}
We compare row $n$ with two copies of row $n-1$. In site
coordinates this means repeating $h_{n-1}$ with period $2^{n-1}$.
At a frequency $q\in\ell_n\Z$ the two copies cancel precisely
on the new half of the frequency grid,
\[
    \frac1{2^n}\sum_{j=0}^{2^n-1}h_{n-1}(j)e^{2\pi\ii qj}=\begin{cases}
          \wh h_{n-1}(q),&2^{n-1}q\in\Z,\\
          0,&2^{n-1}q\in\Z+\tfrac12 .
       \end{cases}
\]
Thus we use the dyadic rationals modulo one, $\Z[1/2]/\Z$,
and extend every row of coefficients by zero at missing frequencies. For a representative $-1/2<q\leq1/2$ let $J(q)$ be
the first row on which $q$ occurs and $d(q)$ its distance to zero,
\[
    J(q)=\min\{j\in\Z:j\geq0,\ 2^jq\in\Z\},\qquad d(q)=\dist(q,\Z).
\]
For a real array $\wh h_n(-q)=\overline{\wh h_n(q)}$.

On cut $n$ we use $x/\ell_n$ in place of the site index. We retain
all frequencies in $\Z[1/2]$, reducing modulo one only in $J$,
\[
    h_n(x)=\sum_{q\in\ell_n\Z}\wh h_n(q)e^{-2\pi\ii q x/\ell_n},\qquad
    \int_\T h_n\dd x=\wh h_n(0).
\]
Here repetition of $h_{n-1}$ means taking $h_{n-1}(2x)$. On rows
as well as cuts we compare coefficients at the same \emph{relative}
frequency.

Let $D_n h=h_n-h_{n-1}$ with this convention, taking $h_{-1}=0$
and also $h_0=0$ for data on ordinary rows only. For $\alpha>0$
we work in the space $\X=\X_\alpha$ with norm
\begin{equation}\label{eq:arraynorm}
    \norm h_{\X_\alpha}=\sum_{n\geq0}2^{\alpha n}\sum_q|\wh{D_n h}(q)| .
\end{equation}
We use the maximum norm on products. Since $h_n=\sum_{j=0}^n D_jh$,
the space is isometric to a weighted $\ell^1$ space of increments,
hence complete. The first possible change at $q$ is on row $J(q)$.
Summing first over the increments yields
\[
    \sum_q 2^{\alpha J(q)}|\wh h_n(q)|\leq\norm h_\X,\qquad
    \sum_q|\wh h_m(q)-\wh h_n(q)|\leq2^{-\alpha(n+1)}\norm h_\X,\quad m>n.
\]
At fixed physical frequency $k$, the label $q=k\ell_n$ halves
from one row to the next (Figure~\ref{fig:rowfrequency}).
For $k=2^l k_0$ with $k_0$ odd we obtain
\[
    J(k\ell_n)=n-l,\qquad |\wh h_n(k\ell_n)|\leq2^{-\alpha(n-l)}\norm h_\X,\qquad n>l.
\]

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line width=.5pt]
  \node[font=\bfseries\small,flow] at (4.36,3.30) {Fixed relative frequency $q=1/4$};
  \node[font=\bfseries\small,drive] at (11.87,3.30) {Fixed physical frequency $k=1$};
  \foreach \n/\y/\k/\N in {2/2.32/1/4,3/1.16/2/8,4/0/4/16}{
    \node[anchor=east] at (1.06,\y) {$n=\n$};
    \foreach \base/\freq/\ink in {1.31/\k/flow,8.54/1/drive}{
      \begin{scope}[shift={(\base,\y)}]
        \foreach \p in {1,...,\freq}{
          \pgfmathtruncatemacro{\shadefrac}{mod(\p,2)==1 ? 6:12}
          \fill[\ink!\shadefrac] ({5.12*(\p-1)/\freq},-.47)
            rectangle ({5.12*\p/\freq},.47);
          \draw[\ink!44,densely dotted] ({5.12*(\p-1)/\freq},-.47)--++(0,.94);
        }
        \draw[\ink!44,densely dotted] (5.12,-.47)--++(0,.94);
        \draw[black!28] (0,0)--(5.12,0);
        \draw[\ink,line width=.72pt] plot[domain=0:1,samples=129,variable=\t]
          ({5.12*\t},{.36*cos(360*\freq*\t)});
        \pgfmathtruncatemacro{\last}{\N-1}
        \foreach \j in {0,...,\last}{
          \filldraw[fill=\ink,draw=white,line width=.4pt]
            ({5.12*\j/\N},{.36*cos(360*\freq*(\j/\N))}) circle[radius=2.1pt];
        }
      \end{scope}
    }
    \node[flow,anchor=west] at (6.65,\y) {$k=\k$};
    \node[drive,anchor=west] at (13.90,\y) {$q=1/\N$};
  }
  \node[flow] at (3.87,-.89) {$q\ \text{fixed},\quad k\mapsto 2k$};
  \node[drive] at (11.10,-.89) {$k\ \text{fixed},\quad q\mapsto q/2$};
\end{tikzpicture}
\caption{Each dot is the value $\cos(2\pi qj)$ at $j/2^n$, where
$q=k2^{-n}$. For $D_nh$ we compare row $n$ with two copies of row $n-1$
(left). For a fixed physical wave, doubling the number of
sites halves the relative frequency $q$ (right).}
\label{fig:rowfrequency}
\end{figure}

We may take $\alpha=1$ for the main theorems. The constants and the
lower bound on $a$ may depend on $\alpha$.

A product of increments first appears on the later of the two rows,
\[
    D_n(fg)=\sum_{\max(i,j)=n}D_i f\,D_j g,\qquad 2^{\alpha n}\leq2^{\alpha i}2^{\alpha j},
       \quad \max(i,j)=n.
\]
By convolution of Fourier coefficients, $\norm{fg}_\X\leq\norm f_\X\norm g_\X$.
The same estimate holds for complex multilinear maps of norm at
most one. A multiplier depending only on the relative frequency
commutes with $D_n$ and costs at most the supremum of its symbol.
In particular, translation of the site index by a fixed integer
is an isometry.

\subsection{Transfer from one row to another}
In \eqref{eq:transfers} fix the difference $n-m$ of the row indices.
Restrict $q_m$ to a half-open interval of length at most one. For
a bounded multiplier $B$ we consider the transfer
\[
    \wh h_m(q_m)\longmapsto B(r,q_m)\wh h_m(q_m) \quad\text{at }r=2^{m-n}q_m\text{ on row }n .
\]
We add terms with the same image. For instance, from row $n+1$
to row $n$ both $q$ and $q+1/2$ contribute to $2q$ modulo one.
The operator norm is bounded by
\begin{equation}\label{eq:transferbound}
    C_\alpha 2^{\alpha(n-m)_+}\sup|B(r,q_m)|,\qquad x_+=\max\{x,0\}.
\end{equation}
Indeed, consider one increment $D_i h$. From row $i$ on it repeats
unchanged. Each of its labels occurs at most once in the chosen
interval. On increasing $m,n$ together the image $r$ and the
multiplier remain unchanged, since $2^m q_m=2^n r$ stays integral.
Thus the image also consists of a single increment. If the first
permitted source and receiving rows are $m_0,n_0\in\{0,1\}$, its
index is
\[
    \max\{n_0,\max(i,m_0)+n-m\}\leq i+1+(n-m)_+ .
\]
Summing over $i$ yields \eqref{eq:transferbound} with $C_\alpha=2^\alpha$.
The argument applies to either sign of the frequencies and to cuts.

In \eqref{eq:source} and \eqref{eq:transfers} the frequency occurs
inside the displacement exponentials. Expand both exponentials and
multiply at the source before transfer and at the receiver afterwards.
On any of the above intervals where $q_m,r\leq R$, the extra
cost is bounded by
\[
    \sum_{j,l\geq0}\frac{(2\pi R\norm z_\X)^{j+l}}{j!\,l!}=e^{4\pi R\norm z_\X}.
\]

\subsection{The choice of variables}
For each $k\geq1$ we assign $R_k$ to the last row $n=n(k)$
before the replacement \eqref{eq:replace} takes effect,
\begin{equation}\label{eq:assign}
    1\leq ak\ell_n<2,\qquad n(k)=\lfloor\log_2(ak)\rfloor .
\end{equation}
Thus $e^{-2}<e^{-ak\ell_n}\leq e^{-1}$. The signal reaches
the end with a fixed fraction of its amplitude. When $a>8$,
all assigned labels on a row are distinct and lie in $(0,1/4)$.

Consider the linearized interaction on a single row. Translating
all its sites by the same amount has no effect. In fact, the
multiplier of the displacement vanishes quadratically at zero
by \eqref{eq:fourth}. We divide by it only for $ad(q)\geq1$.
At the remaining frequencies we use the interaction of adjacent
rows. The following table specifies three real arrays on the
ordinary rows.
\[
\begin{array}{c|c|l}
 \text{array}&\text{Fourier support}&\text{equations}\\ \hline
 W& ad\geq1 &\text{higher frequencies of }G^\circ\\
 V& 1\leq ad<2 &\text{incoming coefficients}\\
 L& ad<1 &\text{low frequencies of }G^\circ\text{ and gap means}
\end{array}
\]
Let $\omega(j)=(-1)^j$ (see Figure~\ref{fig:alternation}).
We take the displacement in \eqref{eq:sites} to be
\begin{equation}\label{eq:ansatz}
    z_n=\frac{\tau}{\pi}\overline{\xi_s} \left(V_n+\frac{\omega L_n}{\sin(\pi b)}+\ii W_n\right).
\end{equation}
By \eqref{eq:phase} the rotation by $\overline{\xi_s}$ separates
the two directions,
\[
    \Im(\xi_s z_n)=\frac{\tau}{\pi}W_n,\qquad \Re(\xi_s z_n)=\frac{\tau}{\pi}\left(V_n+\frac{\omega L_n}{\sin(\pi b)}\right).
\]
Only $W$ changes the mass sources in the linearized equation
of a single row. The two parts of the perpendicular displacement
have disjoint spectra. Indeed
\[
    \wh{\omega L_n}(q)=\wh L_n(q-1/2),\qquad d(q-1/2)<1/a \quad\text{on its support}.
\]
On the next coarser row the label $1/2+q$ becomes $2q$ modulo one.
This is how we can correct a long wave without moving \emph{any}
row at a low frequency. In particular,
\[
   \wh z_n(q)=0,\quad ad(q)<1,\qquad \norm z_\X\lesssim \tau(\norm W_\X+\norm V_\X+\norm L_\X).
\]
Here $\omega$ has just one increment, on row one.

We divide each equation by the coefficient of its principal
unknown. The first harmonic of row $n-1$ has size $\tau$ on row
$n$. Its interaction with a displacement of size $\tau$ accounts
for the scale $\tau^2$ in the low modes. A gap mean also involves
a product of two waves. We use the normalizations
\begin{equation}\label{eq:normalized}
\begin{aligned}
 \wh{\mathcal H}_n(q)&=\frac{\wh{G^\circ}_n(q)}{4\pi^3\tau d^2(1-d)^2}, && ad\geq1,\\
 \wh{\mathcal R}_n(r)&=\frac{\xi_s e^{ar-2\pi\ii br}}{2\ii\tau r^2}R_k, && r=k\ell_n,\ 1\leq ar<2,\\
 \wh{\mathcal L}_n(q)&=\frac{\wh{G^\circ}_n(q)}{4\pi^3\tau^2}, && 0<ad<1,\\
 \mathcal M_{n+1}&=\frac{P_n^\circ}{16\pi^4\tau^2}, && n\geq0,
\end{aligned}
\end{equation}
where $d=d(q)$. The first three lines start at $n=1$. We complete
$\mathcal R$ by conjugation and use zero off the indicated bands.
Thus one complex $R_k$ corresponds to the two real degrees of
freedom of $V_n$ at $\pm k\ell_n$. The remaining $N_n$ real
unknowns in $W_n,L_n$ account for the $N_n-1$ nonconstant modes of
$G_n^\circ$ and the mean in gap $n-1$. We view $\mathcal M_n$ as
a constant on row $n$.

\goodbreak
\begin{samepage}
\begin{proposition}[Equilibrium of the rows]\label{prop:equilibrium}
For all sufficiently large $a$ the map
\[
    (W,V,L)\longmapsto (\mathcal H,\mathcal R,\mathcal L+\mathcal M)
\]
has a zero with uniformly invertible derivative. At this zero
\[
    \norm{W-W_*\omega}_\X+\norm V_\X+\norm{L-L_*}_\X\lesssim a^{-1},
\]
where at end $s$ we take
\begin{equation}\label{eq:reference}
 W_*=-16\Re(\xi_s e^{\pi\ii b}),\qquad L_*=-4\Re(\xi_s e^{2\pi\ii b})-\tfrac12 W_* .
\end{equation}
Here and below $o(1)$ denotes convergence to zero as $a\to\infty$,
uniformly in the incident direction.
\end{proposition}
\end{samepage}

\subsection{Absolute estimates before rescaling}
For a series $f(z)=\sum_{j\geq0}f_jz^j$ with coefficients in a Banach
space we use the Taylor norm $\sum_j R^j\norm{f_j}$ at radius $R$.
For a single family of sites use \eqref{eq:arraynorm} with the
Taylor norm at $R=1/16$ on each Fourier coefficient. Since the
terms of the norm are nonnegative, for $Y_i(z)=\sum_jY_{i,j}z^j$
we have
\[
    \norm{Y}_\X=\sum_{j\geq0}16^{-j}\norm{(Y_{i,j})_i}_\X .
\]
Apply this identity separately at each end and to the separate
central series. Take the maximum only after the estimate for each
component.
We first differentiate with respect to the displacements themselves,
before \eqref{eq:ansatz}. This distinguishes changes in the field
from changes of its value at a moving site.

\goodbreak
\begin{samepage}
\begin{lemma}\label{lem:raw}
On a fixed small ball about $z_n=0$ the following maps are real
analytic. For $h\geq0$ fixed, the bounds are uniform for large $a$.
\begin{enumerate}
\item The regular parts $Y_i$ are bounded in the Taylor norm.
The contribution of the waves \eqref{eq:transfers}, modified by
\eqref{eq:replace}, to $G^\circ$ has $h$-th derivative of norm
$\lesssim_h a^{-2-h}$.
\item The coefficients $R_k/(r e^{-ar})$ assigned by \eqref{eq:assign}
have $h$-th derivative of norm $\lesssim_h a^{-h}$.
\item The fields $U_n^\circ$ on the cuts have $h$-th derivative of
norm $\lesssim_h a^{-1-h}$ in the space of unreduced frequencies.
\end{enumerate}
\end{lemma}
\end{samepage}

\begin{proof}
The same-row regular part at $(n,j)$ in the local coordinate $z$ is
\begin{equation}\label{eq:self}
    \sum_{l\in\Z\setminus\{0\}} \frac{1}{(l+z+z_n(j)-z_n(j-l))^2}.
\end{equation}
Expanding about $l$ bounds its Taylor norm by
\[
    \sum_{l\ne0}\frac1{l^2}\sum_{j\geq0}(j+1) \left(\frac{1/16+2\norm{(z_n)}_\X}{|l|}\right)^j\lesssim1 .
\]
This includes the periodic copies of the center.

We can estimate all waves from the same end together. Let
$Q=\max\{q_m,r\}$. Before dividing the assigned moments by
$r e^{-ar}$, every propagation factor is $\lesssim e^{-aQ/4}$.
Indeed, at a site and on a cut, respectively,
\[
    |q_m-r|\geq Q/2,\quad m\ne n,\qquad |q_m-3r/4|\geq Q/4 .
\]
In the replacement \eqref{eq:replace} we have $aQ=ar<1$, so
even $e^{ar}\lesssim e^{-aQ/4}$. At the end $ar<2$ by
\eqref{eq:assign}, so $e^{-a q_m}\leq e^2 e^{-aQ}$.

Take $j=0$ for a value and $j=1$ for the derivative in row units.
Each of the $h$ displacement derivatives costs at most $2\pi Q$.
Including the source amplitude in \eqref{eq:source} we have
\[
    q_m r^j Q^h\leq Q^{1+j+h}\min\{1,2^{n-m}\}.
\]
Group the waves by $p\leq aQ<p+1$ for integers $p\geq0$.
At fixed $n-m$ this restricts $q_m$ to an interval of length at
most $1/a$. For $m\geq n$ we sum $2^{n-m}$. For $m<n$ only
$ar\geq1$ remains by \eqref{eq:replace} and \eqref{eq:assign}.
Thus $2^{n-m}\leq aq_m<p+1$, and the cost in \eqref{eq:transferbound}
summed over these differences is
\[
    \sum_{l\geq1,\ 2^l<p+1}2^{\alpha l}\lesssim_\alpha(p+1)^\alpha .
\]
The two displacement exponentials and the Taylor norm at radius
$1/16$ cost at most $e^{C(p+1)/a}$. We obtain the common bound
\begin{equation}\label{eq:highwaves}
    \frac{C_h}{a^{1+j+h}}\sum_{p\geq0}(p+1)^{1+j+h+\alpha} e^{-p/4+C(p+1)/a}\lesssim_h a^{-1-j-h}.
\end{equation}
For the assigned moments $j=0$ and $r e^{-ar}\geq e^{-2}/a$,
as required.

For a reflected source $m\geq1$ we have
\[
    2k-q_m-r\geq
    \begin{cases}
        k,&n\geq1,\\
        k/2,&n=0,
    \end{cases}
    \qquad 2k-q_m-3r/4\geq3k/4 .
\]
A retained term satisfies $2^n\leq ak$. We estimate the rows
separately, using the triangle inequality for each increment and
\[
    \sum_{2^n\leq ak}2^{\alpha n}\lesssim_\alpha(ak)^\alpha,\qquad \sum_{m\geq1}q_m=k .
\]
Thus the reflected contributions are bounded by
\[
    C_h\sum_{k\geq1}(1+ak)^{4+\alpha+h} e^{-ak/2+Ck}.
\]
This includes the assigned moment since $2k-q_m\geq3k/2$.
The power series converge absolutely on a common ball, also after
complexifying the real and imaginary parts of the inputs. This
also justifies termwise differentiation.
\end{proof}

\subsubsection*{Separating the leading waves}
We will compare the attenuation $e^{-a\gamma}$ of a wave with a
given power of $\tau=e^{-a/2}$. If $\gamma\geq\gamma_0+\eta$ with fixed
$\gamma_0\geq0$ and $\eta>0$, then
\begin{equation}\label{eq:gain}
    e^{-a\gamma}\leq e^{-a\gamma_0} e^{-a\eta/2} e^{-\lambda a\gamma},\qquad
    \lambda=\frac{\eta}{2(\gamma_0+\eta)} .
\end{equation}
With $\lambda a$ in the attenuation we can use the same intervals
$p\leq aQ<p+1$ in \eqref{eq:highwaves}, replacing $e^{-p/4}$ by
$e^{-\lambda p/4}$. The cutoff $ar\geq1$ is unchanged.
Thus any group separated in this way contributes
$O_j(a^{-j}e^{-a\gamma_0})$ for every fixed $j$, even with fixed
powers of the frequencies. Here we select terms by the relative
frequencies and the difference of row indices, as in
\eqref{eq:transferbound}. Reflected terms were summed absolutely.

\section{Inverting the equations for the rows}\label{sec:inverse}

\begin{proof}[Proof of Proposition~\ref{prop:equilibrium}]
Let
\[
    x=(W,V,L),\qquad x_*=(W_*\omega,0,L_*),\qquad \mathcal F(x)=(\mathcal H,\mathcal R,\mathcal L+\mathcal M).
\]
The equations have a triangular structure to leading order. On
each row we first cancel the mass sources at the higher frequencies
by moving in the $W$ direction. We then cancel the waves reaching
the ends by moving in the $V$ direction. Finally we use $L$ to
adjust the mass flux between adjacent rows. Only in this last step
will we need to follow a perturbation through infinitely many rows.

The table lists the leading terms. We use the positive lift $r$
before reduction and a signed frequency $0<|q|<1/a$ in the
third row.
\[
\begin{array}{c|l|l}
 \text{output}&\text{label or lift}&\text{entry used in the inversion}\\ \hline
 \mathcal H_n& ad(q)\geq1 & \wh W_n(q)\\
 \mathcal R_n& r=k\ell_n,\quad 1\leq ar<2 &
    \wh V_n(r)\\
 \mathcal L_n& r=1-q,\,1+q &
    \wh L_n(q),\ \wh L_{n+1}(q/2)\\
 \mathcal M_{n+1}& \text{cut }n,\quad (1,-1),\ (2,-2) &
    \wh W_{n+1}(1/2),\ \wh L_{n+1}(0)
\end{array}
\]
The middle equations also contain known terms in $W$. On the
grid we reduce frequencies after computing the attenuation.
On the cut only opposite frequencies contribute to the mean.

We work on a fixed ball about $x_*$. Each variation of the displacement
in \eqref{eq:ansatz} carries a factor $\tau$. All remainder estimates
in $\X$ include the first two derivatives in the variables being
varied. We use Lemma~\ref{lem:raw} on a larger ball for Taylor
remainders.

\subsection{The higher frequencies of the regular derivative}
Let $\Delta_l z_n(j)=z_n(j)-z_n(j-l)$. By \eqref{eq:self} the
contribution of the same row to $G^\circ$ is
\begin{equation}\label{eq:force-self}
    -2\Im\left(\xi_s\sum_{l\ne0}\frac1{(l+\Delta_l z_n(j))^3}\right).
\end{equation}
The constant term vanishes by oddness. Since
$\Im(\xi_s z_n)=\tau W_n/\pi$, the linear term is
\begin{equation}\label{eq:force-linear}
    \frac{6\tau}{\pi}\sum_{l\ne0}\frac{\Delta_l W_n(j)}{l^4}.
\end{equation}
To compute its multiplier, integrate four times by parts,
\[
    \int_0^1 q^2(1-q)^2e^{2\pi\ii lq}\dd q=-\frac{24}{(2\pi l)^4},\qquad l\ne0 .
\]
The endpoint terms through order two cancel. Subtracting the
Fourier series at zero yields
\begin{equation}\label{eq:fourth}
    6\sum_{l\ne0}\frac{1-\cos(2\pi l q)}{l^4}=4\pi^4 d(q)^2(1-d(q))^2 .
\end{equation}
Thus \eqref{eq:force-linear} contributes exactly $W$ to $\mathcal H$.

At the uniform rows \eqref{eq:source} requires $q_m$ to be a
positive integer. The first harmonic from row $n-1$ has $q_m=1$
and $r=1/2$. Its derivative in \eqref{eq:transfers} is
\[
    -4\pi^2(-\pi\ii)e^{-a/2}e^{2\pi\ii b}e^{-\pi\ii(j+b)}
       =4\pi^3\ii\tau e^{\pi\ii b}\omega(j).
\]
After taking $\Im(\xi_s\,\cdot\,)$ and dividing by
$4\pi^3\tau/16$ we obtain $-W_*\omega$. All other harmonics
satisfy
\[
   q_m-r\geq3/4,\quad m<n,\qquad r-q_m\geq1,\quad m>n,\qquad
   2k-q_m-r\geq k\quad\text{at a reflected row}.
\]
The replacement in \eqref{eq:replace} has no uniform harmonic.
By \eqref{eq:gain} the remaining harmonics cost $O(\tau a^{-3})$.
The variation of \emph{all} the waves has the same bound by
\eqref{eq:highwaves} with $j=h=1$. The remainder of
\eqref{eq:force-self} is $O(\tau^2)$. Since $d(1-d)\geq1/(2a)$
on this band, we obtain
\begin{equation}\label{eq:highresult}
    \norm{\mathcal H-W+W_*\omega}_\X\lesssim\frac{a^2}{\tau}\big(\tau a^{-3}+\tau^2\big)\lesssim a^{-1}.
\end{equation}

\subsection{The incoming coefficients}
Consider $1\leq ar<2$. In row $n=n(k)$ the phase derivative
in \eqref{eq:source} produces
\begin{equation}\label{eq:directmoment}
    e^{-ar}r e^{2\pi\ii b r}\,2\pi\ii r\wh z_n(r) =2\ii\tau r^2e^{-ar+2\pi\ii b r}\overline{\xi_s}
       \big(\wh V_n(r)+\ii\wh W_n(r)\big).
\end{equation}
This is the reason for the normalization in \eqref{eq:normalized}.
Finer rows have $aq_m<1$, so their linear terms vanish. On coarser
rows $aq_m\geq2$, so a contribution from $V_m$ requires
$q_m\geq1-2/a$ by periodicity. The alternating displacement
$\omega L_m$ requires $q_m\geq1/2-1/a$ on every row.

At the uniform rows $q_m\geq1$, while reflected sources have
$2k-q_m\geq3k/2$. By \eqref{eq:gain} these terms are $O(a^{-1})$
even after division by $\tau r^2e^{-ar}$. For the other linear
terms in $V,L$ the displacement already supplies the factor
$\tau$, so $q_m\geq1/4$ suffices. This also applies to the
linear term in $W_*\omega$, where $q_m\geq1/2$.

Let $T_a W$ be the full linear term in $W$ after normalization.
By Lemma~\ref{lem:raw} the linear term and the Taylor remainder
cost, respectively, at most a constant times
\[
    \sup_{1\leq ar<2}\frac{\tau a^{-1}}{\tau r}\leq1,\qquad
    \sup_{1\leq ar<2}\frac{\tau^2 a^{-2}}{\tau r}\leq\tau/a .
\]
Thus
\begin{equation}\label{eq:momentresult}
    \mathcal R=V+T_a(W-W_*\omega)+O(a^{-1}),\qquad \norm{T_a}\lesssim1 .
\end{equation}

\subsection{The low nonzero frequencies}
We now project onto $0<ad<1$ and divide by $4\pi^3\tau^2$.
We show that only the two adjacent rows contribute at leading
order, even away from the reference displacement $x_*$.

\subsubsection*{The cancellation within a row}
The linear term \eqref{eq:force-linear} has no frequencies in this
band. For the nonlinear terms pair the contributions of sites at
opposite offsets. With $f_l(j)=(l+\Delta_l z_n(j))^{-3}$ we have
\[
    \sum_{l\ne0} f_l(j)=\sum_{l\geq1}\big(f_l(j)-f_l(j+l)\big).
\]
Indeed the interaction of two sites enters their two equations
with opposite signs. The remainder after the constant and linear
terms in $f_l$ costs $O(\tau^2/l^5)$ for $l>0$. Taking the
difference yields a small factor at every low frequency,
\[
    |1-e^{-2\pi\ii lq}|\leq 2\pi l/a,\qquad \frac1{\tau^2}\sum_{l\geq1}\frac{l}{a}\frac{\tau^2}{l^5}\lesssim a^{-1}.
\]

\subsubsection*{Which waves remain?}
At the uniform rows $q_m$ is integral. For $m>n$ this makes
$r$ integral. For $m<n$ the first harmonic is removed by
\eqref{eq:replace} or has $1/a\leq r\leq1/2$. For $q_m\geq2$,
\[
    q_m-r=q_m(1-2^{m-n})\geq3/2 \quad\text{unless }(m,q_m)=(n-1,2),\quad\text{when }r=1 .
\]
Reflected harmonics have $2k-q_m-r\geq k\geq2$.
Thus \eqref{eq:gain} with $\gamma_0=1$ bounds the projected uniform
term by $O(\tau^2/a)$ before division.

For first variations the displacement supplies one factor of
$\tau$. We can now use \eqref{eq:gain} with $\gamma_0=1/2$.
At the receiver only the first harmonic from row $n-1$ has
attenuation exponent $1/2$. For a source variation with $ar<1$,
\eqref{eq:replace} leaves only $q_m\leq r<1/a$, where
$\wh z_m(\pm q_m)=0$. All other lifts of a low frequency
satisfy $r>1-1/a$. For these we have
\[
    |q_m-r|\geq
    \begin{cases}
       r,&m<n,\\
       3r/4,&m\geq n+2,\\
       r/2,&m=n+1 .
    \end{cases}
\]
Only $m=n+1$ with $|r-1|<1/a$ remains, since the next lift
has $r>2-1/a$. Reflected waves have exponent at least one.
The entire quadratic remainder from the waves costs
$O(\tau^2 a^{-4})$ by Lemma~\ref{lem:raw}.

\subsubsection*{The two adjacent rows}
Moving the receiver in the first harmonic from row $n-1$
introduces the factor $e^{-\pi\ii z_n(j)}$. The normalized
linear change is
\begin{equation}\label{eq:mixed}
    \Im\left(\xi_s\ii e^{\pi\ii b}\omega\,\frac{-\pi\ii z_n}{\tau}\right)
      =L_n+\sin(\pi b)\omega V_n+\tfrac12\omega W_n .
\end{equation}
The term in $V_n$ lies outside the low band. The coefficient
of $L_n$ is one because of the factor $1/\sin(\pi b)$
in \eqref{eq:ansatz}.

For a signed label $0<|q|<1/a$ the wave $e^{2\pi\ii rj}$ has
label $q$ at $r=1-q$. Its source on row $n+1$ has lift $r/2$.
In \eqref{eq:transfers} differentiating in the local coordinate
costs a factor $-8\pi^3\ii r$ including the common $-4\pi^2$.
In \eqref{eq:source} the amplitude contributes $r/2$ and the
phase derivative $-\pi\ii r z_{n+1}$. Since $e^{-ar/2}=\tau e^{aq/2}$
and $\wh V_{n+1}(-r/2)=0$, the resulting coefficient in
$\xi_s Y_i'(0)/(4\pi^3\tau^2)$ is
\begin{equation}\label{eq:twosigns}
   -(1-q)^3 e^{\pi\ii b(1-q)}e^{aq/2} \left(\frac{\wh L_{n+1}(q/2)}{\sin(\pi b)}+\ii\wh{(\omega W_{n+1})}(q/2)\right).
\end{equation}
We can replace $(1-q)^3 e^{\pi\ii b(1-q)}$ by $e^{\pi\ii b}$
at a cost $O(a^{-1})$. We must keep $e^{aq/2}$ since $aq$ need
not be small. The two signs have different attenuations. By
$2\ii\wh{\Im f}(q)=\wh f(q)-\overline{\wh f(-q)}$ the multiplier
of $\wh L_{n+1}(q/2)$ is $-m(aq)$ up to $O(a^{-1})$, where
\[
   m(t)=\frac{e^{\pi\ii b}e^{t/2}-e^{-\pi\ii b}e^{-t/2}}{2\ii\sin(\pi b)}
       =\cosh(t/2)+\frac{\ii}{\sqrt3}\sinh(t/2),\qquad t=aq .
\]
Denote the combined terms in $W$ from \eqref{eq:mixed} and the
imaginary part of \eqref{eq:twosigns} by $B_a W$ on this band.
By \eqref{eq:transferbound} the operator is uniformly bounded.
It vanishes here on $W_*\omega$, since $\omega^2=1$. We conclude
that for $0<|q|<1/a$,
\begin{equation}\label{eq:lowresult}
    \wh{\mathcal L}_n(q)=\wh L_n(q)-m(aq)\wh L_{n+1}(q/2) +\wh{(B_a W)}_n(q)+O(a^{-1}) .
\end{equation}

\subsection{The mean in each gap}
To compute the mean of the square it suffices to keep three
waves of the field and calculate one further coefficient.
Let $E_n(x)=e^{2\pi\ii(b-x/\ell_n)}$ be the first wave coming
from row $n$. In the cut norm we claim that
\begin{equation}\label{eq:wavematch}
    -\frac{U_n^\circ}{4\pi^2} =\sqrt\tau E_n+\tau\big(2E_n^2+e^{2\pi\ii b}E_n^{-2}\big)+O(\tau/a^2).
\end{equation}
Indeed at the uniform rows $q_m$ is a positive integer. For
$j=m-n$ the attenuation $e^{-a\gamma}$ on cut $n$ has exponent
\[
    \gamma=\begin{cases} q_m(1-3\cdot2^j/4),&j\leq0,\\
       q_m(3\cdot2^j/4-1),&j\geq1 .
    \end{cases}
\]
The first two harmonics from row $n$ and the first from row $n+1$
have exponents $1/4,1/2,1/2$. Their phases and coefficients
are those of \eqref{eq:source}. All others have $\gamma\geq5/8$,
including the reflected harmonics. The replacement vanishes
at the uniform rows. Now \eqref{eq:gain} with $\gamma_0=1/2$ bounds
the discarded terms, and Lemma~\ref{lem:raw} bounds the entire
change on displacing the sites by $O(\tau/a^2)$.

The only wave larger than order $\tau$ is $\sqrt\tau E_n$.
In the mean of the square it pairs only with relative frequency
$-1$. At $k=N_n$ the corresponding wave from row $n+j$ has
$q_{n+j}=2^{-j}$. Thus
\[
    -\frac1{4\pi^2}\int_\T E_n U_n^\circ\dd x =e^{2\pi\ii b}\sum_{j\geq1}e^{-a(3/4-2^{-j})}A_{n+j}^-(N_n).
\]
The constant in the phase expansion has no coefficient at
$-2^{-j}$. By \eqref{eq:source} and \eqref{eq:transferbound},
\[
    \norm{(A_{n+j}^-(N_n))_n}_\X\lesssim 2^{-j}\big(e^{2\pi 2^{-j}\norm z_\X}-1\big)\lesssim\tau 2^{-2j}.
\]
Thus the terms with $j\geq2$ cost $O(\tau^2)$ in the sum.
For $j=1$ use $\wh z_{n+1}(-1/2)=\wh z_{n+1}(1/2)$
and $\wh V_{n+1}(1/2)=0$. The linear term yields
\begin{align*}
    -\frac1{4\pi^2}\int_\T E_n U_n^\circ\dd x &=-\tfrac{\pi\ii}2\sqrt\tau\,e^{\pi\ii b}\wh z_{n+1}(1/2)+O(\tau^2)\\
      &=\frac{\tau^{3/2}}2\overline{\xi_s}e^{\pi\ii b}
         \left(\wh W_{n+1}(1/2)-\frac{\ii\wh L_{n+1}(0)}{\sin(\pi b)}\right)+O(\tau^2).
\end{align*}
Squaring \eqref{eq:wavematch} after subtracting $\sqrt\tau E_n$
and using $\int_\T E_n^2\dd x=0$, we get
\[
    \frac1{16\pi^4}\int_\T(U_n^\circ)^2\dd x =-\frac{2\sqrt\tau}{4\pi^2}\int_\T E_n U_n^\circ\dd x
          +4\tau^2 e^{2\pi\ii b}+O(\tau^2/a^2).
\]
Multiplying by $\xi_s/\tau^2$ and taking real parts yields
\begin{equation}\label{eq:gapresult}
    \mathcal M_{n+1}=4\Re(\xi_s e^{2\pi\ii b})+\wh L_{n+1}(0)
       +\tfrac12\wh W_{n+1}(1/2)+O(a^{-2}).
\end{equation}
For example, at vertical incidence the two scalar equations in
\eqref{eq:highresult} and \eqref{eq:gapresult} reduce to
\[
    W_*+8=0,\qquad -2+L_*+\tfrac12 W_*=0,\qquad (W_*,L_*)=(-8,6).
\]
The index $n+1$ matters. It is the alternating displacement of the
\emph{finer} row that controls the mean in gap $n$. In a truncation
at gap $N$ we retain $\wh L_{N+1}(0)$ as an additional unknown
in Appendix~\ref{app:finite}.

\subsection{The inverse}
On the space of $L$ let $S$ transfer the nonconstant low modes
from the next finer row,
\[
    \wh{(Sh)}_n(0)=0,\qquad \wh{(Sh)}_n(q)=m(aq)\wh h_{n+1}(q/2),\quad 0<|q|<1/a.
\]
Although $|m(t)|$ can exceed one, the argument halves at every
step. Since $|m(t)|\leq e^{|t|/2}$,
\[
    \prod_{p=0}^{j-1}|m(aq/2^p)|\leq e^{a|q|}\leq\mathrm e .
\]
Moreover $J(q/2^j)=J(q)+j$, so the first possible increment at
$q/2^j$ maps to the first one at $q$. Thus
\[
    \wh{D_n(S^j h)}(q)=\left(\prod_{p=0}^{j-1}m(aq/2^p)\right)\wh{D_{n+j}h}(q/2^j).
\]
By \eqref{eq:arraynorm} we obtain
\begin{equation}\label{eq:slowinverse}
    \norm{S^j}_{\X\to\X}\leq \mathrm e\,2^{-\alpha j},\qquad
    (I-S)^{-1}=\sum_{j\geq0}S^j,\qquad \norm{(I-S)^{-1}}\lesssim_\alpha1 .
\end{equation}

Complete $B_a$ on the means by $\wh{(B_a W)}_n(0)=\wh W_n(1/2)/2$.
By \eqref{eq:reference}, \eqref{eq:highresult}, \eqref{eq:momentresult},
\eqref{eq:lowresult} and \eqref{eq:gapresult}, on our fixed ball
\[
    \mathcal F(x)=A_a(x-x_*)+O(a^{-1}),\qquad A_a=\begin{pmatrix} I&0&0\\T_a&I&0\\B_a&0&I-S\end{pmatrix}.
\]
The error includes two derivatives. Solving successively for
$W,V,L$ yields $\norm{A_a^{-1}}\lesssim1$. Thus
\[
   \norm{A_a^{-1}\mathcal F(x_*)}+\sup_x\norm{I-A_a^{-1}D\mathcal F(x)}\lesssim a^{-1}.
\]
For large $a$ the map $x\mapsto x-A_a^{-1}\mathcal F(x)$ contracts
the closed ball into itself. At its fixed point we obtain by
the last bound and the Neumann series
\[
    \mathcal F(x)=0,\qquad \norm{x-x_*}\lesssim a^{-1},\qquad
    \norm{(D\mathcal F(x))^{-1}}\leq2\norm{A_a^{-1}} .
\]
Now $R_k=0$ restores the original waves in \eqref{eq:replace}, and
\eqref{eq:residuediff} restores the missing mean of $G$ on every row.
\end{proof}

\section{A pair of smooth vortices}\label{sec:cores}

We measure lengths in units of the nominal separation of the pair.
In these units we enclose each core in a disk of radius $\eps$.
An irrotational collar allows us to match velocities on the circle
while the vorticity moves inside. We will solve for the vortices
in two steps. First, on a fixed disk we prescribe the velocity
due to the rest of the flow, up to a constant drift. Then we
choose the positions and circulations so that neither vortex drifts.

For related desingularizations see Smets and Van Schaftingen
\cite{SVS10}. We treat constant vorticity patches in Appendix~\ref{app:patches}.

\subsection{The stream function in a disk}
Let $\D=\{z\in\C:|z|<1\}$. In this section $z=x+\ii y$ denotes a point
in the disk and $r=|z|$. Let $\omega_0$ be a smooth nonincreasing
nonnegative function of $r$, constant near zero, vanishing for
$r\geq1/2$ and normalized by $\int_0^1 r\omega_0(r)\dd r=1$. The tangential
speed $h$ and radial stream function $\Psi_0$ are
\[
    h(r)=\frac1r\int_0^r s\omega_0(s)\dd s,\qquad \Psi_0(r)=\int_1^r h(s)\dd s .
\]
Thus
\[
    \Delta\Psi_0=\frac1r(rh)'=\omega_0,\qquad h(r)=1/r,\quad\Psi_0(r)=\log r,\quad r\geq1/2.
\]
Since $h(r)>0$ for $r>0$, we can write the vorticity as a function
of the stream. Let $g\in C^\infty(\R)$ satisfy $g(\Psi_0(r))=\omega_0(r)$,
extended by constants at both ends. In particular $g'\leq0$ and
$g=0$ on $[\log(1/2),\infty)$.

The velocity incident on the disk is holomorphic there. On the
circle $z=e^{\ii\theta}$ we can therefore prescribe its positive
Fourier modes. Its constant term is a uniform drift. As for the
point vortices in \eqref{eq:pairzero}, we determine this drift by
requiring zero total force on the core.

For a function $f=\sum_{n\in\Z} f_n e^{\ii n\theta}$ on the circle
let $\mathcal P_+ f=\sum_{n\geq1}f_n e^{\ii n\theta}$.
We write $K(\Psi)$ for the complex velocity and $2\pi M$ for the
circulation. Thus
\[
    K(\Psi)=\Psi_x-\ii\Psi_y,\qquad M=\frac1{2\pi\ii}\oint_{\partial\D}K(\Psi)\dd z
      =\frac1{2\pi}\int_\D\Delta\Psi\dd A ,
\]
where $\dd A$ denotes planar area. For $\Psi_0$ we have
$K(\Psi_0)=z^{-1}$ on $\partial\D$ and $M=1$. Let $\varphi$ be
the incident modes per unit residue. We seek a real stream with
\begin{equation}\label{eq:dirichlet}
   \Delta\Psi=g(\Psi),\qquad \Psi(0)=\Psi_0(0),\qquad
   \Psi_{\pm1}(1)=0,\qquad \mathcal P_+\left.\frac{K(\Psi)}M\right|_{\partial\D}=\varphi .
\end{equation}
The condition at zero fixes the radial mode. Why remove the first
harmonics of the trace? Translating the radial vortex by $t\eta$,
$\eta\in\C$, changes precisely these modes to first order,
\[
    \left.\frac{\dd}{\dd t}\Psi_0(|e^{\ii\theta}-t\eta|)\right|_{t=0}=-h(1)\Re(\bar\eta e^{\ii\theta}),\qquad h(1)=1 .
\]
Thus $\Psi_{\pm1}(1)=0$ fixes the center. We leave the boundary
mean free.

\goodbreak
\begin{samepage}
\begin{lemma}\label{lem:disk}
Let $\varphi=\mathcal P_+\varphi$ be small in $C^{1,1/2}(\partial\D;\C)$.
Then \eqref{eq:dirichlet} admits a solution $\Psi$ near $\Psi_0$ in
$C^{2,1/2}(\overline\D)$ with $g(\Psi)=0$ for $r\geq3/4$.
The map $\varphi\mapsto\Psi$ is smooth with values in $C^{2,1/2}$.
\end{lemma}
\end{samepage}

\begin{proof}
We first bound the projection, also used in Section~\ref{sec:swirl}.
For $f\in C^{1,1/2}(\partial\D;\C)$ let $w$ be the mean-zero
primitive of $f-f_0$ and $W$ its harmonic extension. Since
$K(r^{|n|}e^{\ii n\theta})=(|n|+n)e^{\ii(n-1)\theta}$ at $r=1$,
by \cite[Theorems~6.6 and~6.14]{GT01} we have
\begin{equation}\label{eq:projholder}
    2\mathcal P_+f=\ii e^{\ii\theta}K(W)|_{\partial\D},\qquad
    \norm{\mathcal P_+f}_{C^{1,1/2}}\lesssim\norm w_{C^{2,1/2}}\lesssim\norm f_{C^{1,1/2}} .
\end{equation}

\subsubsection*{The linearized equation}
Let $V=g'(\Psi_0)$. Since $\mathcal P_+ K(\Psi_0)=0$ on the circle,
the variation of $M$ drops out of the linearization. On real
$v\in C^{2,1/2}(\overline\D)$ with $v(0)=v_{\pm1}(1)=0$ we obtain
\begin{equation}\label{eq:disklinear}
    v\longmapsto\big((\Delta-V)v,\ \mathcal P_+ K(v)|_{\partial\D}\big) .
\end{equation}
For $V=0$ and data $(f,\varphi)$ in $C^{0,1/2}(\overline\D)\times
\mathcal P_+ C^{1,1/2}(\partial\D;\C)$ solve $\Delta u=f$ with zero
boundary values. The inverse is
\[
    v(z)=u(z)-u(0)+\Re\int_0^z\left(\varphi-\mathcal P_+K(u)\right)(w)\dd w .
\]
Indeed the integrand extends holomorphically to the disk. Its
primitive vanishes to second order at zero and $K$ of its real
part recovers the integrand. Every harmonic correction with zero constant
and first harmonics has this form. The Dirichlet and Schauder
estimates on the smooth disk \cite[Theorems~6.6 and~6.14]{GT01}
and \eqref{eq:projholder} bound this inverse.
Every bounded sequence in $C^{2,1/2}(\overline\D)$ has a uniformly
convergent subsequence. Since
\[
    \norm{Vv}_{C^{0,1/2}}\lesssim_V
    \norm v_\infty^{1/2}\norm v_{C^1}^{1/2},
\]
the map $v\mapsto(Vv,0)$ is compact. The Fredholm alternative
\cite[Theorem~5.3]{GT01} reduces invertibility of \eqref{eq:disklinear}
to injectivity.
The mean solves $(rv_0')'=rVv_0$, $v_0(0)=0$. Since $V=0$ near
the center, $v_0$ vanishes there and hence everywhere.
For $n\geq1$ the coefficients $v_{\pm n}$ are multiples of the
regular solution of
\begin{equation}\label{eq:radial}
    a_n''+\frac1r a_n'-\left(\frac{n^2}{r^2}+V\right)a_n=0,
          \qquad a_n(r)=r^n\quad\text{near }0.
\end{equation}
Differentiating $h'+h/r=g(\Psi_0)$ we find $a_1=2h/\omega_0(0)$.
Hence $v_{\pm1}=0$ by the boundary conditions and $h(1)=1$.
For $n\geq2$ subtract the equation for $h$ times $a_n$ from
\eqref{eq:radial} times $h$ and integrate with weight $r$,
\[
    r h^2\left(\frac{a_n}{h}\right)'=r(a_n'h-a_n h') =(n^2-1)\int_0^r a_n(s)h(s)\,\frac{\dd s}{s} .
\]
Thus $a_n/h$ increases up to any first zero, which excludes such a
zero. Let $\lambda_n=a_n'(1)/a_n(1)$. Since $h'(1)=-1$, this
comparison and the one with $r^n$ yield
\[
    \lambda_n>-1,\qquad n-\lambda_n =\int_0^1 r^{n+1}|V(r)|\frac{a_n(r)}{a_n(1)}\dd r>0.
\]
For the second identity integrate
$(r^{n+1}a_n'-n r^n a_n)'=r^{n+1}V a_n$ and use $V\leq0$.

On the circle $zK(v)=v_r-\ii v_\theta$. For $n\geq2$ we obtain
\[
    (zK(v))_{\pm n}=(\lambda_n\pm n)v_{\pm n}(1).
\]
Since $\lambda_n+n>0$, vanishing of $\mathcal P_+K(v)$ forces
all $v_n$ to vanish by reality. This yields invertibility.
We record the response to an incident mode for Appendix~\ref{app:radii}.
Writing $K(\Psi)/M=\varphi+\sum_{j\geq0}m_j z^{-j}$ and denoting
variations at $\Psi_0$ by a dot, the same calculation yields
\begin{equation}\label{eq:diskmodes}
   m_1=1,\qquad \dot m_0=\dot m_2=0,\qquad \dot m_{n+1}=\frac{\lambda_n-n}{\lambda_n+n}\overline{\dot\varphi_{n-1}},\qquad n\geq2.
\end{equation}

Finally the map $\Psi\mapsto g(\Psi)$ is smooth from
$C^{2,1/2}$ into $C^{0,1/2}$. Indeed for $j\geq1$,
\[
    D^j(g\circ\Psi)[v_1,\ldots,v_j]=g^{(j)}(\Psi)v_1\cdots v_j,\qquad
    \norm{g^{(j)}(\Psi)}_{C^{0,1/2}}\lesssim_j 1+\norm{\Psi}_{C^{0,1/2}} .
\]
Taylor's formula and the product estimate justify each derivative.
Since $M$ is close to one, the boundary map in \eqref{eq:dirichlet}
is smooth as well. By invertibility of \eqref{eq:disklinear}, the
implicit function theorem \cite[Theorem~3.5.4]{BT03} now yields
the asserted solution.
For $r\geq3/4$ we have $\Psi_0\geq\log(3/4)>\log(1/2)$, hence
$g(\Psi)=0$ there for small data.
\end{proof}

\subsection{Matching the two disks}
Why expand $F^2$ in the strip and solve for $F$ near the pair?
In the pair coordinate $\zeta$ perturb the unit stream in
\eqref{eq:pairzero} to $1+t\zeta$ for small real $t$. Take
\[
    F=1+t\zeta+\frac{1-t/2}{\zeta-1/2}+\frac{-1-t/2}{\zeta+1/2}.
\]
At $\pm1/2$ the other vortex cancels $1\pm t/2$. Thus $F^2$
has no simple poles, yet the pair has circulation $-2\pi t$.
With $\zeta=(Z-Z_i)/r$ and $r=\delta\ell_n$, integrate on a circle
$\Gamma$ enclosing the pair. By residues,
\[
   \frac1{2\pi\ii}\oint_\Gamma F\dd Z=-tr,\qquad \frac1{2\pi\ii}\oint_\Gamma (Z-Z_i)F^2\dd Z=(2+t^2/2)r^2 .
\]
Repeating this trial pair on row $n$, the absolute sums are
$N_n|t|r=\delta|t|$ and $N_n(2+t^2/2)r^2=(2+t^2/2)\delta^2\ell_n$.
Only the second is summable in $n$ for $t\ne0$.

Near the pair an arbitrary perturbation of $F_{\rm pair}^2$ could
split the double zeros at $\pm\ii\sqrt3/2$ (the stagnation points
in Figure~\ref{fig:stationarypair}) and destroy the holomorphic
square root. We prescribe only its regular part and let the
velocity determine the negative Laurent coefficients.

On the outer circle $|\zeta|=R_0=16$ we use the Laurent norm
and the projection onto nonnegative powers,
\[
    \norm f=\sum_{j\in\Z}R_0^j|f_j|,\qquad [f]_{\geq0}=\sum_{j\geq0}f_j\zeta^j,\qquad f=\sum_{j\in\Z}f_j\zeta^j .
\]
Let $\mathcal A$ be the space of Taylor series of finite norm.
The datum $E\in\mathcal A$ is the regular part of the squared velocity.

There are two complex unknowns, the separation $D$ near one and the
total residue $\nu$ near zero. For $\sigma=\pm1$ let
\[
    c_\sigma=\sigma D/2,\qquad \gamma_\sigma=\sigma+\nu/2 .
\]
Here $c_\sigma$ is the center of disk $\sigma$ of radius $\eps$
(Figure~\ref{fig:pair}, left) and
$\gamma_\sigma$ is the residue of the exterior velocity around it.
By \eqref{eq:complexcurrents} the outward mass flux is
$2\pi\Im\gamma_\sigma$. We allow complex residues locally and recover
their reality in Section~\ref{sec:coupling}.

\goodbreak
\begin{samepage}
\begin{lemma}[Local pair]\label{lem:pair}
For $E$ near $1$ and $0<\eps$ sufficiently small there is a holomorphic
velocity $F$ outside the two disks in $|\zeta|<R_0$ with the following
properties.
\begin{enumerate}
\item On a positively oriented contour enclosing just disk $\sigma$,
\begin{equation}\label{eq:localres}
    \frac{1}{2\pi\ii}\oint F\dd\zeta=\gamma_\sigma,\qquad \oint F^2\dd\zeta=0.
\end{equation}
If $\nu$ is real, $F$ extends inside both disks as a smooth stationary
Euler flow with prescribed constant exterior Bernoulli function.
\item On the outer circle we have
\begin{equation}\label{eq:localseries}
    F^2=E+\sum_{l\geq2}a_l\zeta^{-l},\qquad \sum_{l\geq2}|a_l|R_0^{-l}<1/4 .
\end{equation}
The exterior velocity on this circle, $D$, $\nu$ and the series in
\eqref{eq:localseries} depend smoothly on $(E,\eps)$ through
$\eps=0$. At $(1,0)$ the velocity is the one in \eqref{eq:pairzero}
and $a_2=2$.
\end{enumerate}
\end{lemma}
\end{samepage}

\begin{proof}
For disk $\sigma$ take the solution $\Psi_\sigma$ of
Lemma~\ref{lem:disk} with unknown positive modes $\varphi_\sigma$.
Let $M_\sigma$ be its residue and $\mu_\sigma$ its vorticity
normalized to have total mass one. Thus
\[
   \dd\mu_\sigma=\frac{g(\Psi_\sigma)}{2\pi M_\sigma}\dd A,\qquad
   \frac{K(\Psi_\sigma)}{M_\sigma}=\varphi_\sigma+\sum_{j\geq0}m_{\sigma,j}z^{-j},
       \quad |z|=1.
\]
By \eqref{eq:complex} and Green's formula the negative coefficients are moments,
\begin{equation}\label{eq:coremoments}
   m_{\sigma,j+1}=\frac1{2\pi\ii M_\sigma}\oint_{|z|=1}z^j K(\Psi_\sigma)\dd z
     =\int z^j\dd\mu_\sigma(z),\qquad j\geq0.
\end{equation}
In particular $m_{\sigma,1}=1$ and $|m_{\sigma,j+1}|\leq(3/4)^j$.
Take $G'=g$ with $G=0$ on $[\log(1/2),\infty)$. The disk flow has
Bernoulli function $G(\Psi_\sigma)$, since
\[
    \nabla G(\Psi_\sigma)=g(\Psi_\sigma)\nabla\Psi_\sigma=(\Delta\Psi_\sigma)\nabla\Psi_\sigma .
\]
Since $G(\Psi_\sigma)=0$ in the collar, \eqref{eq:corepressure}
with $Q=1$ determines the missing constant mode,
\begin{equation}\label{eq:resdisk}
    0=\frac1{4\pi\ii M_\sigma^2}\oint_{\partial\D}K(\Psi_\sigma)^2\dd z
     =m_{\sigma,0}+\sum_{j\geq1}(\varphi_\sigma)_j m_{\sigma,j+1}
     =m_{\sigma,0}+\int\varphi_\sigma\dd\mu_\sigma .
\end{equation}

We match the negative modes with the prescribed residues. For an
unknown $f\in\mathcal A$ let
\begin{equation}\label{eq:pairF}
    F=f+T_++T_-,\qquad T_\sigma(\zeta)=\gamma_\sigma \sum_{j\geq1}\frac{\eps^{j-1}m_{\sigma,j}}{(\zeta-c_\sigma)^j}.
\end{equation}
In disk coordinates the incident velocity $A_\sigma$ and the
total velocity on the circle are
\[
    A_\sigma(z)=(f+T_{-\sigma})(c_\sigma+\eps z),\qquad
    F(c_\sigma+\eps z)=A_\sigma(z)+\frac{\gamma_\sigma}{\eps}
                       \sum_{j\geq1}m_{\sigma,j}z^{-j}.
\]
For agreement with $\gamma_\sigma K(\Psi_\sigma)/(\eps M_\sigma)$
we still need the positive modes and the constant. Once
$\varphi_\sigma=\eps\mathcal P_+A_\sigma/\gamma_\sigma$, the latter
condition reads
\[
    A_\sigma(0)=\frac{\gamma_\sigma}{\eps}m_{\sigma,0}
      =-\int\big(A_\sigma(z)-A_\sigma(0)\big)\dd\mu_\sigma(z).
\]
Thus the incident velocity must average to zero against the vorticity.
This average also measures the force. Indeed only the cross term
in $F^2$ contributes to the residue, so by \eqref{eq:coremoments}
\begin{equation}\label{eq:coreforce}
    \frac{1}{4\pi\ii\gamma_\sigma}\oint_{|\zeta-c_\sigma|=1/5} F^2\dd\zeta
        =\sum_{j\geq0}(A_\sigma)_j m_{\sigma,j+1}=\int A_\sigma\dd\mu_\sigma ,
\end{equation}
where $(A_\sigma)_j$ is the coefficient of $z^j$. Thus we solve
\begin{equation}\label{eq:localIFT}
    [F^2]_{\geq0}=E,\qquad \varphi_\sigma=\frac{\eps}{\gamma_\sigma}\mathcal P_+A_\sigma,\qquad
    \int A_\sigma\dd\mu_\sigma=0,\quad \sigma=\pm1.
\end{equation}
All three maps are smooth through $\eps=0$. Indeed the
moments are bounded linear functionals of the normalized boundary
velocity in Lemma~\ref{lem:disk}. On the outer circle and in the
Taylor norm of radius four in $z$, respectively, we have
\[
    \norm{(\zeta-c_\sigma)^{-1}}\leq\frac1{R_0-|c_\sigma|},
    \qquad \norm{(c_\sigma-c_{-\sigma}+\eps z)^{-1}}_4 \leq\frac1{|D|-4|\eps|}.
\]
Thus the series in \eqref{eq:pairF} converge normally by the factors
$\eps^{j-1}$, and the moment sum in \eqref{eq:coreforce} by the
factor $4^{-j}$ in the Taylor coefficients of $A_\sigma$.

At $\eps=0$, $E=1$ take $f=D=1$, $\nu=0$ and $\varphi_\sigma=0$.
The derivative in $f$ of the first equation is
\[
    \dot f\longmapsto 2\dot f+2\left[\frac{\dot f}{\zeta^2-1/4}\right]_{\geq0},
    \qquad \norm{(\zeta^2-1/4)^{-1}}=\frac1{R_0^2-1/4}<1 .
\]
It is invertible by a Neumann series. Varying $D,\nu$ produces
only negative powers here, and $F$ at zero radius is independent of
$\varphi_\sigma$. In the middle equation the differential of the left
side in $\varphi_\sigma$ is the identity and that of the right side
vanishes. At zero radius $A_\sigma$ is constant,
so the last two equations reduce to
\begin{equation}\label{eq:pointbalance}
    f(D/2)+\frac{-1+\nu/2}{D}=0,\qquad f(-D/2)-\frac{1+\nu/2}{D}=0 .
\end{equation}
Their derivative in $(D,\nu)$ sends $(\dot D,\dot\nu)$ to
$(\dot D+\dot\nu/2,\dot D-\dot\nu/2)$. Thus the full derivative
is triangular with invertible diagonal. The implicit
function theorem yields a unique nearby solution. By \eqref{eq:coreforce}
and \eqref{eq:pairzero},
\[
    [F^2]_{-1}=\sum_{\sigma=\pm1}\frac1{2\pi\ii} \oint_{|\zeta-c_\sigma|=1/5}F^2\dd\zeta=0,\qquad
    \left.\norm{F^2-E}\right|_{(1,0)}\leq\frac2{(R_0-1/2)^2}.
\]
Here $[\,\cdot\,]_{-1}$ denotes the coefficient of $\zeta^{-1}$.
Continuity yields \eqref{eq:localseries}.

For $\eps>0$ we have matched all modes on $|z|=1$, even for
complex residues. By uniqueness of the Laurent series, $F$ and
the scaled disk velocity therefore agree throughout the collar $3/4<|z|<1$.
If the residues are real, the local stream and Bernoulli functions
inside disk $\sigma$ are
\begin{equation}\label{eq:diskB}
    \psi=\frac{\gamma_\sigma}{M_\sigma}\Psi_\sigma(z),\qquad
    B=B_0+\frac{\gamma_\sigma^2}{\eps^2 M_\sigma^2}G(\Psi_\sigma(z)).
\end{equation}
In the $\zeta$ coordinates,
\[
    \Delta\psi=\frac{\gamma_\sigma}{\eps^2 M_\sigma}g(\Psi_\sigma),
    \qquad \nabla B=(\Delta\psi)\nabla\psi,\qquad \diver(Bv)=(\Delta\psi)v\cdot\nabla\psi=0 .
\]
Hence $p=B-|v|^2/2$ yields stationary Euler. Since $G(\Psi_\sigma)=0$
in the collar, the pressure also matches. Interior Schauder estimates
\cite[Theorems~6.2 and~6.17]{GT01} applied successively to
\eqref{eq:dirichlet} yield smoothness.
\end{proof}

\subsection{The circular wall}\label{sec:circular}
At the central site we prescribe the force on the fluid. Here we
need only one circle, $|\zeta|=1$. Let $f=\sum_{j\geq0}f_j\zeta^j$
belong to $\mathcal A$, and let $\nu$ be the complex residue of
the velocity. We reflect the incident field across the circle,
\begin{equation}\label{eq:circlefield}
    F(\zeta)=f(\zeta)+\frac{\nu}\zeta+\sum_{j\geq0}\overline{f_j}\zeta^{-j-2},\qquad
    \zeta F(\zeta)=\nu+2\Re(\zeta f(\zeta)),\quad |\zeta|=1.
\end{equation}
Indeed the normal velocity in the radial direction is
$\Im(\zeta F)=\Im\nu$ on the circle. Thus reality of $\nu$ will
ensure tangency everywhere on the wall.

As before prescribe $[F^2]_{\geq0}=E$, but allow a small complex
value of $[F^2]_{-1}$. At $f=1$, $\nu=0$ we have
\[
    F=1+\zeta^{-2},\qquad F^2=1+2\zeta^{-2}+\zeta^{-4}.
\]
The coefficient $a_2=2$ agrees with that of the ordinary pair.
The reflected series has Laurent norm at most $R_0^{-2}\norm f$.
The real differential of $(f,\nu)\mapsto([F^2]_{\geq0},[F^2]_{-1})$
at this solution takes $(h,\eta)$ to
\[
    2\big(h+[\zeta^{-2}h]_{\geq0},\,h_1+\eta\big).
\]
Since the shift in the first component has norm at most $R_0^{-2}$,
the differential is invertible. The implicit function theorem yields
the same smooth dependence and bound as in \eqref{eq:localseries}
on the coefficients of $\zeta^{-l}$ for $l\geq2$.

\section{From the model to a stationary Euler flow}\label{sec:coupling}

\begin{proof}[Proof of Proposition~\ref{prop:angled}]
Fix $a$ sufficiently large in Proposition~\ref{prop:equilibrium}.
We vary the nominal separation $\delta$ in row units and the
radius $\eps$ in pair units. The first change in mean mass flux in \eqref{eq:binom}
is of order $\delta^4$. We therefore prescribe the flux data in
\eqref{eq:angleflux} at this order,
\begin{equation}\label{eq:datapair}
    f_s=\delta^4 d_s,\qquad \beta=\delta^4\kappa,\qquad
    d=\frac{d_++d_-}{2},\qquad \lambda=\frac{d_+-d_-}{2\pi}.
\end{equation}
The three parameters $d_+,d_-,\kappa$ vary independently near zero.
The number $d$ controls the average tangential momentum flux and
$\lambda$ its change across the strip.

\subsection{The exterior square}
Each site supplies the singular part of the exterior square and
receives the regular part from all other sites and its periodic
copies. We match these parts in the row coordinate
$z=(Z-Z_i)/\ell_i$ at site $i$, measured from its end. One unit in
the local coordinate $\zeta$ has length $r_i=\delta\ell_i$
in the strip. As in Figure~\ref{fig:pair}, we take
\begin{equation}\label{eq:rotation}
    \zeta=\frac{C_s z}{\delta}=C_s\frac{Z-Z_i}{r_i},\qquad F(Z)=C_s F_i(\zeta).
\end{equation}
Here $F_i$ is the velocity of Lemma~\ref{lem:pair} at an ordinary
site. There the two core centers are at distance $r_i|D|$, with $D$
determined by the local equations. At the center use
\eqref{eq:circlefield} with $C_+$ and $r_0=\delta$. In either case,
\[
    F\dd Z=r_iF_i\dd\zeta,\qquad F^2\dd Z=r_i C_s F_i^2\dd\zeta .
\]

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
  \begin{scope}[shift={(2.72,0)}]
    \node at (0,2.14) {pair coordinates $\zeta$};
    \draw[gray!60,->] (-2.65,0)--(2.63,0);
    \draw[gray!60,->] (0,-1.59)--(0,1.57);
    \begin{scope}[rotate=12]
      \draw[flow,thick,->] (-1.55,0)--(1.55,0);
      \node[above,fill=white,inner sep=1pt] at (.22,.08) {$D$};
      \foreach \x/\n in {-1.55/-,1.55/+}{
        \draw[dashed] (\x,0) circle[radius=.62];
        \draw[fill=flow!10] (\x,0) circle[radius=.36];
        \fill (\x,0) circle[radius=1pt];
        \node[below] at (\x,-.63) {$c_{\n}$};
      }
      \draw[->,flow,line width=.75pt] (-1.55,.244) arc[start angle=90,end angle=-165,radius=.244];
      \draw[->,flow,line width=.75pt] (1.55,.244) arc[start angle=90,end angle=345,radius=.244];
      \draw[thin] (1.55,0)--(1.91,0)--(2.31,.46) node[above] {$\eps$};
      \draw[thin] (-1.55,.62)--(-1.38,1.33) node[above] {$1/5$};
    \end{scope}
  \end{scope}
  \begin{scope}[shift={(8.42,0)}]
    \node at (.35,2.14) {row coordinates $z$};
    \fill[flow!8] (0,0) circle[radius=1.68];
    \draw (0,0) circle[radius=1.68];
    \draw[fill=white] (0,0) circle[radius=.78];
    \foreach \x in {-.082,.082}{\fill[flow] (\x,0) circle[radius=1.55pt];}
    \draw[flow,->] (0,.06)--(0,.78);
    \draw (0,.78)--(.35,1.02)--(1.88,1.02) node[right] {$R_0\delta$};
    \draw (1.68,0)--(1.88,0) node[right] {$1/32$};
    \draw[->,flow,semithick] (70:1.27) arc[start angle=70,end angle=207,radius=1.27];
    \draw[->,flow,semithick] (250:1.27) arc[start angle=250,end angle=387,radius=1.27];
  \end{scope}
\end{tikzpicture}
\caption{Two views of a single pair, with the scales exaggerated.
On the left we integrate the squared velocity on the dashed circles
to find its residue about each disk. On the right the two boundaries
of the shaded annulus yield the same velocity residue for the pair.
The local and exterior velocities agree on the inner circle.}
\label{fig:pair}
\end{figure}

For $l\geq2$ let $a_{l,i}$ be the coefficient of $\zeta^{-l}$ in
\eqref{eq:localseries}. At the center prescribe in addition
$[F_0^2]_{-1}=2\delta^3\lambda/C_+$. In physical coordinates we take
\begin{equation}\label{eq:exterior}
\begin{aligned}
 F^2&=C_+^2+2\delta^2\mathcal U,\\
 \mathcal U(Z)&=\delta^2 \left(-\tfrac{\kappa}{2}+\ii d+\lambda K_1(Z-Z_0)\right)
      +\sum_i\sum_{l\geq2}\ell_i^l B_{l,i} K_l(Z-Z_i),\\
 K_1(Z)&=\pi\cot(\pi Z),\qquad B_{l,i}=\tfrac12\delta^{l-2} C_s^{2-l}a_{l,i}.
\end{aligned}
\end{equation}
We use $B_{l,i}$ in the coordinates of the site and conjugate it
for upper sites in the physical sum. Indeed the singular terms
transform according to
\[
    C_s^2 a_{l,i}\zeta^{-l}=2\delta^2 B_{l,i}z^{-l},\qquad
    r_0 C_+[F_0^2]_{-1}=2\delta^4\lambda .
\]
Hence for a curve $\Gamma$ surrounding the circular wall alone,
\eqref{eq:complexcurrents} yields the required change of momentum,
\[
    \int_\Gamma\mathbf{T}n\dd S=(-2\pi\delta^4\lambda,0)=(f_--f_+,0).
\]

All $K_l$, $l\geq2$, have zero horizontal mean away from the
pole line. Thus by \eqref{eq:cotwaves} on every cut at end $s$,
in physical coordinates,
\[
    \int_\T K_1(Z-Z_0)\dd x=\ii s\pi,\qquad \int_\T\mathcal U\dd x=\delta^2\left(-\tfrac{\kappa}2+\ii(d+s\pi\lambda)\right)
        =\delta^2\left(-\tfrac{\kappa}2+\ii d_s\right).
\]
In the coordinates of the upper end we conjugate these means.

We again denote the regular part of $\mathcal U$ in row units
by $Y_i$. Matching the regular parts in \eqref{eq:rotation} yields
\begin{equation}\label{eq:incident}
    E_i(\zeta)=1+2\delta^2 C_s^{-2} Y_i\big(\delta\,C_s^{-1}\zeta\big).
\end{equation}
The $Y_i$ in turn depend on all the $E_j$ through the coefficients
in \eqref{eq:exterior}. We solve these equations with the same
modification of the small frequencies as in \eqref{eq:replace}.

\subsection{Convergence of the coupled series}
As in \eqref{eq:moments} let $R_k$ be the incoming coefficient at
frequency $k\geq1$, now for $\mathcal U$, divided by $-4\pi^2$.
By $K_{l+1}=-K_l'/l$ the multiplier of $K_l$ below its pole is
$(2\pi\ii)^l k^{l-1}/(l-1)!$. Hence row $m$ contributes
\begin{equation}\label{eq:fullmoment}
 e^{-a q_m} e^{2\pi\ii b q_m} \sum_{l\geq2}\frac{(2\pi\ii)^{l-2}q_m^{l-1}}{(l-1)!}
    \wh{B_{l,m}\exp(2\pi\ii q_m z_m)}(q_m).
\end{equation}
Here $B_{l,m}$ is the array of coefficients on row $m$. Above the
row we replace $\ii$ by $-\ii$ in the phases and multiplier and
evaluate the Fourier coefficient at $-q_m$, keeping $B_{l,m}$
unchanged. For an opposite row we reflect the data and use
$2k-q_m$ in the attenuation. The center contributes in addition
\[
    -\frac{\ii\delta^2\lambda}{2\pi} e^{-ak}e^{2\pi\ii k b}
\]
from $K_1$. We include this term in \eqref{eq:replace}, preserving
the cut means. At the center the regular part uses $K_1(z)-1/z$.

\subsubsection*{Smooth functions of the site data}
We apply Lemma~\ref{lem:pair} at all ordinary sites and the
construction of Section~\ref{sec:circular} at the center.
For a single row $u$ with values in a Banach space write
$|u|_*=\sum_q\norm{\wh u(q)}$. For real spaces we sum the norms
of the cosine and sine coefficients separately. For complex data
this convention changes $|u|_*$ by at most a factor two by pairing
$q,-q$. Thus the convolution estimate applies also to real multilinear
maps, with constants depending only on their order.

Why does smooth dependence suffice in the norm \eqref{eq:arraynorm}?
Let $P$ be a smooth map with bounded derivatives on a ball containing
the values of the site array $h$. We work on bounded subsets of $\X$.
Since row $n$ has $2^n$ sites,
\[
    |P(h_n)|_*\lesssim 2^n\sup\norm P .
\]
We reduce the exponent by $\alpha$ at each step. Suppose
$|P(h_n)|_*\lesssim_P 2^{\rho n}$ holds for all such maps and some
$\rho\geq0$. Apply it to $DP$ on the row $h_{n-1}+tD_nh$,
$0\leq t\leq1$. This row comes from truncating the array at $n$
and multiplying its last increment by $t$. Thus
\[
\begin{aligned}
   D_n(P(h))&=\int_0^1 DP(h_{n-1}+tD_n h)[D_n h]\dd t,\qquad
          |D_n(P(h))|_*\lesssim_P 2^{\rho n}|D_nh|_*,\\
   |P(h_n)|_*&\lesssim_P 1+\sum_{j=1}^n 2^{(\rho-\alpha)j}2^{\alpha j}|D_jh|_*
               \lesssim_P 2^{(\rho-\alpha)_+n}.
\end{aligned}
\]
Estimate the first occupied row directly. On subsequent rows,
$\lceil1/\alpha\rceil$ iterations reduce $\rho=1$ to zero. Summing the first inequality with weight
$2^{\alpha n}$ then yields $\norm{P(h)}_\X\lesssim_P1$. Apply this
argument to the derivatives of $P$ and use Taylor's formula with
integral remainder. For $C^k$ dependence in $\X$ it suffices to
bound the site derivatives through order $k+\lceil1/\alpha\rceil+3$,
allowing one derivative for the weighted sum and two for the
remainder.

We check these bounds for \eqref{eq:dirichlet}. On smaller balls
$M_\sigma,|\gamma_\sigma|$ stay bounded away from zero. The product, trace
and projection estimates bound all derivatives of the defining
map. Its linearization in the unknown has uniformly bounded
inverse by the Neumann series. Differentiating $k$ times leaves
this same operator on the $k$-th variation, with only lower
variations on the right. Thus induction and \eqref{eq:coremoments}
yield, for derivatives in the disk data,
\[
    \norm{D^k m_{\sigma,j+1}}\leq C_k(3/4)^j,\qquad j\geq0 ,
\]
since the normalized vorticity and its variations are supported
in $|z|\leq3/4$.

For \eqref{eq:localIFT} keep $|D|\geq3/4$, $|c_\sigma|\leq1$
and $|\eps|\leq1/32$. The inverse linear factors in the two
series norms above \eqref{eq:pointbalance} are then bounded by
$1/15$ and $8/5$. The evaluation of $f$ is inside radius
$1+4|\eps|<R_0$. For fixed $k$, derivatives through order $k$
of the $j$-th summand in \eqref{eq:pairF} on either of these
circles or disks are bounded in the corresponding norm by
\[
 C_k(1+j)^{2k}(8/5)^j(1/32)^{(j-1-k)_+}.
\]
Here the second norm is that of the \emph{opposite} field in
$A_\sigma$. Differentiation of low powers at zero is polynomial.
The force sum in \eqref{eq:coreforce} has the extra factor
$4^{-j}$ from $A_\sigma$. Restriction from Taylor radius four
to the unit circle is bounded into $C^{1,1/2}$, and the outer
Laurent product and projection are bounded. Thus the same implicit
differentiation yields bounds for the pair, including the whole
negative Laurent part. At the center \eqref{eq:circlefield} is a
bounded real-linear operation before squaring, so the argument
applies there too. These estimates use no analyticity of $g$.

\subsubsection*{Bounds for the series}
Take provisional $Y$ in a fixed ball containing the regular parts
of Lemma~\ref{lem:raw}, with a separate series for the center.
Write $Y_i(z)=\sum_jY_{i,j}z^j$. Choose
$0<\delta_0<\delta_1$ with $R_0\delta_1<1/16$, allowing a further
decrease below. For $|\delta|\leq\delta_0$, at each end separately
and at the center, \eqref{eq:incident} yields
\[
    \norm{E-1}_\X\leq2\delta^2\sum_{j\geq0}(R_0|\delta|)^j
       \norm{(Y_{i,j})_i}_\X\leq2\delta^2\norm Y_\X .
\]
Projecting the local solutions onto each negative power we find
\[
    \norm{a_l}_{\X}\lesssim R_0^l,\qquad \norm{B_l}_{\X}\leq C^l|\delta|^{l-2},\quad l\geq2.
\]
At individual sites we retain \eqref{eq:localseries} at radius $R_0$.
For the same row, expansion about each $j\ne0$ in \eqref{eq:self}
now costs $C^l|j|^{-l}$. For different rows we use \eqref{eq:fullmoment}.
The respective majorants, before the displacement factors in the
second sum, are
\[
    \sum_{l\geq2}\sum_{j\ne0}\frac{C^l|\delta|^{l-2}}{|j|^l}\lesssim1,\qquad
    \sum_{l\geq2}\frac{C^l|\delta|^{l-2}q_m^{l-1}}{(l-1)!} \lesssim q_m e^{C|\delta|q_m}.
\]
The exponential is absorbed in Lemma~\ref{lem:raw}. The retained
cotangent waves satisfy $2^n\leq ak$. Since $k-r\geq k/2$ at
ordinary sites and $k-3r/4\geq k/4$ on all cuts, their contribution
is bounded by
\[
    C\sum_{k\geq1}(ak)^\alpha e^{-ak/4+Ck}<\infty .
\]
They are absent from the replacement, and $K_1(z)-1/z$ is analytic
near the center for $|z|<1$.

Fix $a$ and differentiate in the trial arrays and real parameters,
including the angles. For every fixed $k$,
\[
    \sup_{m\geq0}(1+m)^{2k}\delta_0^{(m-k)_+}\delta_1^{-m}<\infty
    \qquad\text{since }\delta_0<\delta_1 .
\]
With $m=j+2$ in \eqref{eq:incident} this bounds the differentiated
Taylor factor by $C_k(R_0\delta_1)^j$. With $m=l-2$ in
\eqref{eq:exterior}, projection onto $\zeta^{-l}$ costs $R_0^l$,
so the site estimates yield
\[
    \norm{D^k B_l}_\X\leq C_k C^l\delta_1^{l-2},\qquad l\geq2 ,
\]
where $C_k$ may depend on both radii and $C$ is independent of $k$.
Differentiating the translates in the same row costs only powers
of $l$, and differentiating the transfer factors costs powers of
the source and receiving frequencies (Lemma~\ref{lem:raw}).
Choose $\delta_1$ small enough for the same-row sums, for
$\sum_{l\geq2}32^l C^l\delta_1^{l-2}<\infty$ and to absorb
$e^{C\delta_1 q_m}$ in \eqref{eq:highwaves} with exponential
decay to spare. This decay and the cotangent bound above absorb
all fixed powers. Thus the series depend smoothly on the data,
including at zero sizes.

\subsection{The equations at positive sizes}
Let $\widetilde Y$ and $\mathcal U_n^\circ$ be the modified regular
parts and cut fields computed from the trial data $(x,Y)$, where
$x=(W,V,L)$. We must impose $Y=\widetilde Y$. To solve this equation
together with the row equations, we measure the mass flux directly
in the field produced by all the sites.

On the circle $|z|=1/32$ about an ordinary site $i$ let
\[
    A=A_i(z)=\widetilde Y_i(z)+\sum_{l\geq2}B_{l,i}z^{-l}.
\]
On cut $n$ take $A=\mathcal U_n^\circ$. In the first case
$\sum_{l\geq2}32^l\norm{B_l}_\X\lesssim1$. Thus both fields are
bounded in their respective algebras. In each case take
$F=C_s(1+2\delta^2 A/C_s^2)^{1/2}$ with the root near one.
At a site write $[F]_{-1}$ for the coefficient of $z^{-1}$ in row
units. By \eqref{eq:complexcurrents} the outward mass flux in strip
units is $2\pi\ell_i\Im[F]_{-1}$. As in \eqref{eq:originaloutputs}
let
\begin{equation}\label{eq:realforces}
    \mathcal V_i=-\frac{\Im[F]_{-1}}{\delta^4},\qquad \mathcal P_n=-\frac{2}{\delta^4}\left(\Re\int_\T F\dd x-c\right).
\end{equation}
We use the \emph{computed} field $\widetilde Y_i$ on the circle.
Thus the measurements depend only on the exterior square, even
before matching. Writing $\mathcal V_n(j)=\mathcal V_i$ for
site $j$ of row $n$ at the chosen end, we impose as in
Section~\ref{sec:model}
\[
   \mathcal V_n(j)-\av{\mathcal V_n}=0,\quad n\geq1,\qquad \mathcal P_n=0,\quad n\geq0.
\]
The first condition makes the sources equal within each row.
The second will force their sum to vanish.

Why are both quotients regular at $\delta=0$?
Since $(F-C_s)(F+C_s)=2\delta^2 A$, we obtain
\begin{equation}\label{eq:quadraticroot}
\begin{aligned}
    F&=C_s+\delta^2 C_s^{-1}A-\tfrac12\delta^4\Phi_s(A),\\
    \Phi_s(A)&=\frac{(F-C_s)^2}{\delta^4 C_s}=\frac{4A^2}{C_s(F+C_s)^2}.
\end{aligned}
\end{equation}
The linear term has no residue at a site. On a cut we have
\[
    \Re\int_\T C_s^{-1}\mathcal U_n^\circ\dd x =\delta^2\Re\big((c-\ii s w)(-\kappa/2+\ii s d_s)\big)
    =\delta^2(-c\kappa/2+w d_s).
\]
Thus
\begin{equation}\label{eq:gapexp}
    \mathcal V_i=\tfrac12\Im[\Phi_s(A_i)]_{-1},\qquad \mathcal P_n=c\kappa-2w d_s+\Re\int_\T\Phi_s(\mathcal U_n^\circ)\dd x .
\end{equation}
These expressions are smooth through zero sizes, with
$\Phi_s(A)=\xi_s A^2$ at $\delta=0$.

In \eqref{eq:normalized} use the new $R_k$ and replace
$G_n^\circ(j),P_n^\circ$ by $\mathcal V_i,\mathcal P_n$,
respectively. We therefore solve
\begin{equation}\label{eq:joint}
    \mathcal G(x,Y):=\big(\mathcal H,\mathcal R,\mathcal L+\mathcal M,Y-\widetilde Y\big)=0 .
\end{equation}
At $\delta=\eps=d_+=d_-=\kappa=0$, each site contributes exactly
one double pole, independently of the trial $Y$. Indeed
\[
    B_{2,i}=1,\qquad B_{l,i}=0,\; l>2,\qquad [A_i^2]_{-1}=[(z^{-2}+\widetilde Y_i)^2]_{-1}=2\widetilde Y_i'(0).
\]
Hence $\mathcal V_i=G_n^\circ(j)$ and $\mathcal P_n=P_n^\circ$.
With the model map $\mathcal F$ of Section~\ref{sec:inverse},
\[
    \mathcal G(x,Y)=(\mathcal F(x),Y-\widetilde Y(x)),\qquad
    D\mathcal G(x,Y)=\begin{pmatrix} D\mathcal F(x)&0\\ -D_x\widetilde Y(x)&I\end{pmatrix}.
\]
The zero block follows from using the computed $\widetilde Y$
even before matching. At a model solution,
\[
    (D\mathcal G)^{-1}=
    \begin{pmatrix}
       (D\mathcal F)^{-1}&0\\
       D_x\widetilde Y\,(D\mathcal F)^{-1}&I
    \end{pmatrix}.
\]

Fix $\alpha$, then $a$ sufficiently large. For $C_+=e^{\ii\vartheta}$,
$|\vartheta|\leq\pi/2$, the contraction of
Section~\ref{sec:inverse} with \eqref{eq:phasecondition} is uniform.
Starting at \eqref{eq:reference}, its iterates converge uniformly in
$\vartheta$. Hence the model solutions $U_\vartheta=(x,\widetilde Y(x))$
form a compact family. Their inverses $J_\vartheta=(D\mathcal G)^{-1}$
are uniformly bounded by Proposition~\ref{prop:equilibrium} and
Lemma~\ref{lem:raw}.

Write $U=(x,Y)$ and $\eta=(\delta,\eps,d_+,d_-,\kappa)$. By
compactness and the preceding derivative bounds, including
\eqref{eq:gapexp}, we can choose $r>0$ and a neighborhood of
$\eta=0$ independent of the angle such that
\[
    \sup_{\norm{U-U_\vartheta}\leq r}
       \norm{I-J_\vartheta D_U\mathcal G(U;\eta)}\leq\tfrac12,
    \qquad \norm{J_\vartheta\mathcal G(U_\vartheta;\eta)}\leq r/2 .
\]
Thus $U\mapsto U-J_\vartheta\mathcal G(U;\eta)$ contracts each
closed ball into itself. Its unique fixed point satisfies
\[
    \norm{U-U_\vartheta}\leq2\norm{J_\vartheta\mathcal G(U_\vartheta;\eta)}
    \to0\qquad\text{uniformly in }\vartheta\text{ as }\eta\to0 .
\]
We first shrink this neighborhood for the estimates below, then
fix $\delta,\eps>0$ and choose $d_*>0$ so that
$|d_+|+|d_-|+|\kappa|\leq d_*$ stays in the neighborhood. Since
\[
    |f_+|+|f_-|+|\beta|=\delta^4\big(|d_+|+|d_-|+|\kappa|\big),
\]
we can take $\epsilon_*=\delta^4d_*$ even as $c\to0$.

\subsection{The square root up to the accumulating rows}
Now $R_k=0$, so \eqref{eq:replace} is exact. We know the square
on the cuts. To control it between two cuts we first remove the
singular field of the row they enclose. This also yields the
approximation needed to locate the streamlines in Section~\ref{sec:bends}.

Outside the matching disks $|Z-Z_i|\leq R_0r_i$ the series for
$\mathcal U$ converges locally normally. Indeed on a compact subset
the distance to all sufficiently fine rows is bounded below and
the sum over such a row is $O(N_n\ell_n^2)=O(2^{-n})$.
For the remaining sites we use the convergent Laurent series.
Take $a$ large and then $\delta$ small so that
\[
    |z_n(j)|<1/256,\qquad R_0r_i<\ell_n/256 .
\]
The disk of radius $\ell_n/64$ about an undisplaced site contains
the matching circle $|\zeta|=R_0$. We call this larger disk a
\emph{nominal disk}.

In the coordinates of either end write $t_n=H\ell_n$.
Let $T_n$ be the contribution of row $n$ to $\mathcal U$ in
\eqref{eq:exterior}, including the cotangent for $n=0$.
The undisplaced row of double poles produces
$U_n^0(Z)=K_2(Z/\ell_n-b-\ii H)$. Outside the nominal disks,
numbering from the nearest site in units of $\ell_n$, we obtain
\[
    |T_n-U_n^0|\lesssim
    \norm z_\X\sum_{j\in\Z}(1+|j|)^{-3}
      +\sup_i|B_{2,i}-1|+\sum_{l\geq3}C^l|\delta|^{l-2}
      +\delta^2|\lambda|.
\]
The first term comes from differentiating the double pole under
displacement. For order $l\geq3$ we used
$\sum_j(1+|j|)^{-l}\lesssim1$.

For the sign in \eqref{eq:positive} the error must be $O(\tau)$
uniformly in large $a$. On the fixed ball about \eqref{eq:reference},
$\norm z_\X\lesssim\tau$ by \eqref{eq:ansatz}.
Let $U_n^\circ$ denote the model cut field at the same angle.
For each fixed $a$, \eqref{eq:localseries} and convergence to
the model allow us to decrease the neighborhood until
\[
\begin{aligned}
    \delta^2+\sup_i|B_{2,i}-1|+\sum_{l\geq3}C^l|\delta|^{l-2}
       +\delta^2|\lambda|&\leq\tau,\\
    \norm{(\mathcal U_n^\circ-U_n^\circ)_n}_\X&\leq\tau .
\end{aligned}
\]
Thus $T_n=U_n^0+O(\tau)$ outside the nominal disks. On
$\Im Z=3t_n/4$ the first harmonic of $U_n^0$ agrees with
\eqref{eq:wavematch}, so
\[
    \mathcal U(Z)=-4\pi^2\sqrt\tau\,e^{2\pi\ii(b-x/\ell_n)}
    +O(\tau)=U_n^0(Z)+O(\tau).
\]
Both error constants are independent of large $a$ and the angle.

In the band $3t_n/4\leq\Im Z\leq3t_{n-1}/4$, $n\geq1$, the function
$\mathcal U-T_n-U_{n-1}^0$ extends holomorphically through the
entire row. The other rows lie outside. At the lower cut
$U_{n-1}^0=O(e^{-5a/8})$ and at the upper cut $U_n^0=O(e^{-a/2})$
by the sine formula for $K_2$. Thus the difference is $O(\tau)$
on both cuts and hence throughout the periodic band by the
maximum modulus principle. In the central band the same argument
applies to $\mathcal U-T_0$ since reflection and conjugation
preserve $U_0^0$.

Consequently, outside the nominal disks, in the gap between
rows $n$ and $n+1$ we have
\begin{equation}\label{eq:separated}
    \mathcal U=U_n^0+U_{n+1}^0+O(\tau),\qquad |\mathcal U|\lesssim1,
          \quad t_{n+1}\leq\Im Z\leq t_n.
\end{equation}
Indeed below the cut $3t_n/4$ we use the band of row $n+1$.
Above it, both $U_{n+1}^0$ and $U_{n-1}^0$ (if present) are
$O(\tau)$.

Inside each nominal disk, down to the matching circle $|z|=R_0\delta$,
the Taylor bound and \eqref{eq:localseries} yield
\[
    |2\delta^2\mathcal U|\leq C_a\delta^2+\sum_{l\geq2}|a_{l,i}|R_0^{-l}
                       +\frac{2\delta^3|\lambda|}{R_0}<1/2 .
\]
Only the center needs the last term. We can therefore take the
same root throughout the exterior,
\[
    F=C_+\big(1+2\delta^2\mathcal U/C_+^2\big)^{1/2}.
\]
On each matching circle $Y=\widetilde Y$ matches the regular parts
by \eqref{eq:incident}. The principal parts agree by
\eqref{eq:exterior}, including the additional term $\delta^2\lambda/z$
at the center. Thus in the coordinates of the end
\[
    F^2=C_s^2 F_i^2,\qquad F=C_s F_i\quad\text{on }|\zeta|=R_0,
\]
since both velocities are close to $C_s$. They are continuous up
to the circle and hence define a single holomorphic function
across it by Morera's theorem. Inside we use the local velocity
even at zeros of its square.

\subsection{Reality of the circulations}
We can now shrink the site circle to the matching circle
in Figure~\ref{fig:pair}. By \eqref{eq:rotation} at each ordinary
pair,
\[
    [F]_{-1}=\frac1{2\pi\ii}\oint_{|z|=1/32}F\dd z =\frac{\delta}{2\pi\ii}\oint_{|\zeta|=R_0}F_i\dd\zeta=\delta\nu_i,\qquad
    \mathcal V_i=-\frac{\Im\nu_i}{\delta^3}.
\]
Why is the total mass flux of a pair sufficient? In the coordinates
of the end the two disks have identical outward fluxes,
\[
    2\pi r_i\Im\gamma_\sigma=2\pi r_i\Im(\sigma+\nu_i/2)=\pi r_i\Im\nu_i,\qquad \sigma=\pm1.
\]
By \eqref{eq:realforces} the mean $M_n=\Re\int_\T F\dd x$ on
cut $n$ is $c$. On a counterclockwise period rectangle between
successive cuts we traverse cut $n$ to the right. Thus
\begin{equation}\label{eq:masscontour}
    0=M_n-M_{n-1} =-2\pi\sum_{i\ \mathrm{in\ row}\ n} r_i\Im\nu_i
      =2\pi\delta^4\av{\mathcal V_n}.
\end{equation}
Since $\mathcal H=\mathcal L=0$, $\mathcal V_n$ is constant on
each row. Thus $\mathcal V_n=\av{\mathcal V_n}=0$. The two cuts
adjoining the center have the same
real mean as well, so $-2\pi\delta\Im\nu_0=c-c=0$. Thus all
residues are real. In particular, on the circle $|Z-Z_0|=\delta$
we have by \eqref{eq:circlefield}
\[
   v\cdot\frac{Z-Z_0}{\delta}=\Im\left(\frac{Z-Z_0}{\delta}F(Z)\right)=\Im(\zeta F_0(\zeta))=\Im\nu_0=0 .
\]
Here we identify the complex unit normal with its two real components.
Thus this fixed circle is a wall with pressure $p=B_0-|F|^2/2$.

We fill each ordinary core by \eqref{eq:diskB}. In the coordinates
of the end the local stream and Bernoulli functions $\psi_i,B_i$
transform as
\[
    \psi(Z)=r_i\psi_i(\zeta),\qquad B(Z)=B_i(\zeta),\qquad
    \Delta_Z\psi=r_i^{-1}\Delta_\zeta\psi_i .
\]
Thus $\nabla B=(\Delta\psi)\nabla\psi$ and $\diver(Bv)=0$ are
preserved. At the upper end we return to physical coordinates by
the same reflection and velocity reversal as in Section~\ref{sec:model}.
The stream and Bernoulli functions are simply reflected.

\subsection{The uniform bounds and the limiting fluxes}
Fix the two positive sizes. On the unit disks we have
\[
    \norm{\Psi_\sigma}_{C^{j+1}(\{|z|\leq7/8\})}\lesssim_j1,\qquad
    |m_{\sigma,k}|\leq (3/4)^{k-1},\quad k\geq1
\]
by the interior estimates in Lemma~\ref{lem:pair} and
\eqref{eq:coremoments}. Thus \eqref{eq:pairF} is uniformly bounded outside
the disks. From $|z|=7/8$ outwards we can use Cauchy's estimates
on disks of physical radius comparable to $\eps r_i\sim\ell_n$,
since the collar starts at $|z|=3/4$. At the center \eqref{eq:circlefield}
extends holomorphically across the wall down to $|\zeta|=1/2$.
Hence, for $f=v,p$ and $s_0$ the distance to the nearer end,
\[
    \norm f_\infty\lesssim1,\qquad |\nabla^j f|\lesssim_j\ell_n^{-j}
        \lesssim_j s_0^{-j},\quad j\geq1
\]
on row $n$ and the neighboring gaps. The $r$-neighborhood of the circular
wall has area $O(r)$ for $0<r<1$. Thus \eqref{eq:layerestimate} applies, and
for $|h|\geq1$ we use $\norm{\delta_h f^0}_q\leq2\norm f_q$.

At either end let $f_n$ denote the restriction of $f$ to cut $n$
in physical coordinates. Since $\norm{(\mathcal U_n)}_\X\lesssim_a1$,
the binomial series for $F$ converges in the algebra of cuts.
By \eqref{eq:arraynorm} for $f=\mathcal U,F,F^2$ we obtain
\begin{equation}\label{eq:gapweighted}
    \sup_n\sum_{k\in\Z}2^{\alpha J(k\ell_n)}\left|\int_\T f_n(x)e^{2\pi\ii kx}\dd x\right|\leq\norm{(f_n)}_\X\lesssim_a1 .
\end{equation}
Take $\varphi\in C^1(\T)$. For $k\ne0$ the number
$2^{J(k\ell_n)}|k|\ell_n$ is a positive integer. Hence
\[
    \left|\int_\T e^{-2\pi\ii kx}\varphi\dd x\right| \leq\frac{\norm{\varphi'}_1}{2\pi|k|}
        \leq \ell_n^{\min(1,\alpha)} 2^{\alpha J(k\ell_n)}\norm{\varphi'}_1 .
\]
Summing the nonconstant modes and inserting the means on cut $n$
at end $s$ yields
\[
    \int_\T\varphi\,(\Re F_n,F_n^2)\dd x =\big(c,C_+^2-\beta+2\ii f_s\big)\int_\T\varphi\dd x
          +O_a\big(\ell_n^{\min(1,\alpha)}\norm{\varphi'}_1\big) .
\]
Since $B=B_0$ on the cuts, \eqref{eq:holoflux} yields
\eqref{eq:angleflux}. In particular,
\[
    B_0+\tfrac12\Re(C_+^2-\beta+2\ii f_s)=\tfrac12(1+c^2-w^2)=c^2 .
\]
Integrate the smooth equations between the two cuts and let
$n\to\infty$. Bounded convergence in the strip and the preceding
limits on its ends yield \eqref{eq:boundary} for all three currents.
\end{proof}

\subsubsection*{Tangential velocity on the cuts}
At vertical incidence, $C_+=1$, we can also read off the correlation
in Figure~\ref{fig:gapdrift}. Take $\kappa=d_-=0$. The two displays
preceding \eqref{eq:gapresult} and Proposition~\ref{prop:equilibrium}
yield at the model solution, uniformly in $n$,
\[
    \frac{\av{(U_n^\circ)^2}}{16\pi^4\tau^2}=4e^{2\pi\ii b}
       +e^{\pi\ii b}\left(-8-\frac{6\ii}{\sin(\pi b)}\right)+O(a^{-1})
       =4\sqrt3\,\ii+O(a^{-1}) .
\]
On the lower cuts $(F-1)/\delta^2=2\mathcal U/(F+1)$ tends to
$U_n^\circ$ in the cut norm as $(\delta,\eps,d_+)\to0$ for fixed $a$.
Taking the parameters small enough that the change of the normalized
mean square is at most $1/a$, we obtain
\begin{equation}\label{eq:gapdrift}
   \av{v_1(v_2-1)}=\tfrac12\Im\av{(F-1)^2}=32\pi^4\delta^4\tau^2\big(\sqrt3+O(a^{-1})\big).
\end{equation}
For fixed sizes and $d_+>0$ small enough, $\av{v_1}=f_+-\av{v_1(v_2-1)}$
is uniformly negative. Write $w_n=\av{v_1(\cdot,y_n)}$ on the cut
$y_n=3H\ell_n/4$. By \eqref{eq:arraynorm} the means converge.
Indeed for $\omega=\partial_xv_2-\partial_yv_1$ we have
\[
   \sum_{n\geq0}\left|\int_{y_{n+1}}^{y_n}\int_\T\omega\dd x\dd y\right|
       =\sum_{n\geq0}|w_{n+1}-w_n|\leq\norm{(F_n)}_\X<\infty .
\]
Thus the net circulations of the rows are absolutely summable,
although each sign of vorticity has infinite integral by
\eqref{eq:vortexsigns} and the estimate following it.
By \eqref{eq:gapweighted} the weak limit of $v_1$ along the cuts
is the negative constant $\lim_n w_n$.

\section{A symmetric stress with prescribed boundary forces}\label{sec:stress}

We turn to Proposition~\ref{prop:pressure}. For the domain $D$
and the wall pressure $g$ in \eqref{eq:loads} we seek a stationary
flow with zero mass and energy fluxes through the wall and
\begin{equation}\label{eq:wallaction}
    \int_D (V\otimes V+p\Id):\nabla w\dd\mathbf{x} =\int_{\partial D} g n\cdot w\dd S
\end{equation}
for every smooth test field $w$. First replace $V\otimes V+p\Id$
by a symmetric tensor $S$. Interior tests imply $\diver S=0$.
We call such a tensor a stress.

Near a wall the available space for constructing the fluid shrinks.
We want $S$ close to $g\Id$ there, so small velocities suffice.
Since we must repeat the construction along new walls, the estimate
must hold even across edges where the normal jumps.

\subsection{Rigid motions and the compatibility conditions}
For a rigid motion $w(\mathbf{x})=a+\omega\times \mathbf{x}$ in a Euclidean chart
we have $S:\nabla w=0$. Its action on a finite vector measure
$\mu$ reads
\[
    \mu(w):=\int w\cdot\dd\mu =a\cdot\int\dd\mu+\omega\cdot\int \mathbf{x}\times\dd\mu .
\]
Thus the two moments are total force and total torque. On a periodic
domain a rigid motion must be single valued. A closed path whose lift has
displacement $v$ imposes $\omega\times v=0$. In $\T_L^3$ the paths
in the directions $\e_1,\e_2$ force $\omega=0$, leaving only
the force condition in \eqref{eq:loads}. In $\T\times\R^2$ we
can also test with $\e_1\times \mathbf{x}=(0,-z,y)$, so we require
\begin{equation}\label{eq:torque}
    \int_{\partial D} g n\dd S=0,\qquad \int_{\partial D} g n\cdot(0,-z,y)\dd S=0 .
\end{equation}
Below we use pairs of opposite forces one period apart to
cancel the remaining torques.

\subsection{A local average preserving rigid motions}
We move a force from $\mathbf{x}$ to $\mathbf{x}+v$ along the segment joining the
two points (Figure~\ref{fig:average}). A force parallel to $v$
produces no change in torque. We decompose each force into such
components and add up the stresses along the segments. Near a wall
we choose the displacements to point into the fluid.

In a boundary chart write $\mathbf{x}=(x',x_3)$ with $x'=(x_1,x_2)$.
The fluid lies above the graph $x_3=b(x')$. Take a small
ball of displacements $v=(v',v_3)$ with
$v_3-\Lip(b)|v'|\geq c_0>0$. Restrict the origins $\mathbf{x}\in\overline D$
to a small neighborhood of a boundary point. We may arrange that
all endpoints $\mathbf{x}+v$ lie in a ball whose concentric double is compactly
contained in $D$. Along each segment,
\begin{equation}\label{eq:cone}
    \dist(\mathbf{x}+tv,D^c)\geq c t,\qquad 0<t\leq1.
\end{equation}
Indeed the height $x_3+tv_3-b(x'+tv')$ is at least $c_0t$.
Dividing by $\sqrt{1+\Lip(b)^2}$ bounds the distance to the graph
from below. We leave a fixed margin to the edge of the chart.
At interior points away from the boundary we use short displacements.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex]
  \fill[flow!5] (0,.62)--(1.5,.25)--(3,1)--(5.7,.2)--(5.7,3.9)--(0,3.9)--cycle;
  \draw[thick] (0,.62)--(1.5,.25)--(3,1)--(5.7,.2);
  \draw[flow,fill=flow!12] (2.7,3.07) circle[radius=.54];
  \draw[flow,dashed] (2,.50)--(2.16,3.1);
  \draw[flow,dashed] (2,.50)--(3.18,2.82);
  \draw[flow,->,thick] (2,.50)--(2.7,3.07);
  \fill[loss] (2,.5) circle[radius=1.8pt] node[below=3pt] {$\mathbf{x}$};
  \fill[flow] (2.336,1.734) circle[radius=1.6pt];
  \node[anchor=west] at (2.71,1.73) {$\mathbf{x}+tv$};
  \node[anchor=west] at (3.29,3.07) {$\mathbf{x}+v$};
  \node at (.68,3.3) {$D$};
  \begin{scope}[shift={(6.85,0)}]
    \fill[flow!5] (0,.23)--(2.85,1.37)--(5.7,.23)--(5.7,3.9)--(0,3.9)--cycle;
    \draw[thick] (0,.23)--(2.85,1.37)--(5.7,.23);
    \draw[flow,->,thick] (2.85,3)--(1.95,1.01);
    \draw[flow,->,thick] (2.85,3)--(3.75,1.01);
    \draw[flow,densely dashed] (2.85,3)--(2.85,1.37);
    \fill[flow] (2.85,3) circle[radius=1.6pt] node[above] {$\mathbf{y}$};
    \fill[loss] (1.95,1.01) circle[radius=1.8pt] node[below=4pt] {$\mathbf{x}_1$};
    \fill[loss] (3.75,1.01) circle[radius=1.8pt] node[below=4pt] {$\mathbf{x}_2$};
    \node at (1.78,2.12) {$-v_1$};
    \node at (3.92,2.12) {$-v_2$};
    \node at (.68,3.3) {$D$};
  \end{scope}
\end{tikzpicture}
\caption{On the left the segments issuing from a wall point $\mathbf{x}$
end in an interior ball. On the right we fix the observation point
$\mathbf{y}$ and follow two admissible directions backwards. Each ray meets
the graph once, although the points $\mathbf{x}_1$ and $\mathbf{x}_2$ can lie on
different faces.}
\label{fig:average}
\end{figure}

For each origin $\mathbf{x}$ take a smooth vector weight $K_{\mathbf{x}}(v)$ supported
in the chosen displacements. To send a force $F$ along the segment
with displacement $v$ we use the component $v(K_{\mathbf{x}}(v)\cdot F)$.
To recover $F$ upon integration we require the normalization
\begin{equation}\label{eq:average}
    \int v\otimes K_{\mathbf{x}}(v)\dd v=\Id,\qquad \mathcal T w(\mathbf{x}):=\int K_{\mathbf{x}}(v)\big(v\cdot w(\mathbf{x}+v)\big)\dd v .
\end{equation}
Here $\mathcal T$ averages the test field at the endpoints.
For a rigid motion $v\cdot w(\mathbf{x}+v)=v\cdot w(\mathbf{x})$, so
$\mathcal T w=w$.

For a wall force $g n$ we want the scalar weight $K_{\mathbf{x}}(v)\cdot n$
to contain $v\cdot n$. This is the normal speed at which a segment
crosses the wall. It cancels the factor from the surface measure
even at an edge. We therefore take $K_{\mathbf{x}}(v)$ parallel to $v$.
For a smooth
probability density $\psi$ compactly supported in the displacement
ball, take
\[
    K_{\mathbf{x}}(v)=\kappa(v)v,\qquad \kappa=\tfrac12\Delta\psi,\qquad
    \int\kappa(v)v\otimes v\dd v=\tfrac12\int\psi(v)\Delta(v\otimes v)\dd v=\Id .
\]
We use this choice also on short interior segments and combine
the local weights by a smooth partition of unity in $\mathbf{x}$.

For any finite vector measure $\mu$ on $\overline D$ we have
\begin{equation}\label{eq:splitmeasure}
    \mu(w)=\mu(\mathcal T w)+\mu(w-\mathcal T w)=\int_D f\cdot w\dd\mathbf{y}+\int_D S_\mu:\nabla w\dd\mathbf{y} .
\end{equation}
Indeed, with $\mathbf{y}=\mathbf{x}+v$ we obtain the smooth interior force
\[
    f(\mathbf{y})=\int (\mathbf{y}-\mathbf{x})\big(K_{\mathbf{x}}(\mathbf{y}-\mathbf{x})\cdot\dd\mu(\mathbf{x})\big),\qquad
    \norm f_{C^j}\lesssim_j|\mu|(\overline D).
\]
For the second term we integrate along each segment,
\[
    \mu(w-\mathcal T w)=-\int_0^1\iint (v\otimes v):\nabla w(\mathbf{x}+tv)
                         \big(K_{\mathbf{x}}(v)\cdot\dd\mu(\mathbf{x})\big)\dd v\dd t .
\]
Changing variables to $\mathbf{y}=\mathbf{x}+tv$ yields the symmetric tensor
\begin{equation}\label{eq:segments}
    S_\mu(\mathbf{y})=-\int_0^1\int_{\overline D} (v\otimes v) \big(K_{\mathbf{x}}(v)\cdot\dd\mu(\mathbf{x})\big)\frac{\dd t}{t^3},
        \qquad v=\frac{\mathbf{y}-\mathbf{x}}{t}.
\end{equation}
We read $\mathbf{y}-\mathbf{x}$ in the local lifts and sum over charts. In particular
\[
    \norm{S_\mu}_{L^1}\leq|\mu|(\overline D)\sup_{\mathbf{x}}\int |v|^2|K_{\mathbf{x}}(v)|\dd v .
\]

\subsection{Estimates for the segment integrals}
We work in units of a fixed chart and include its cutoff in the
force. Write $S_F,S_G$ for \eqref{eq:segments} with
$\dd\mu=F\dd\mathbf{x},Gn\dd S$, respectively. For $\mathbf{y}\in D$ let
$r=\min\{1,\dist(\mathbf{y},D^c)\}$.

\goodbreak
\begin{samepage}
\begin{lemma}\label{lem:segments}
For bounded $F,G$ with $F$ smooth in $D$, the tensors $S_F,S_G$
are smooth in $D$ and satisfy the following estimates.
\begin{enumerate}
\item If $|F|+|\nabla F|\leq A$, then
\[
    |S_F|+r|\nabla S_F|\lesssim Ar .
\]
\item If $|G|\leq A$, then
$|S_G|+r|\nabla S_G|\lesssim A$. For $r$ small and a nearest
boundary point $\mathbf{x}_0$ in the chart,
\begin{equation}\label{eq:freeze}
    |S_G(\mathbf{y})-G(\mathbf{x}_0)\Id|+r|\nabla S_G(\mathbf{y})| \lesssim \sup_{|\mathbf{x}-\mathbf{x}_0|\leq C r}|G(\mathbf{x})-G(\mathbf{x}_0)|.
\end{equation}
Here the supremum is over the graph, with the localized datum
extended by zero within the larger chart.
\end{enumerate}
\end{lemma}
\end{samepage}

\begin{proof}
For volume forces, substitute $\mathbf{x}=\mathbf{y}-tv$ in \eqref{eq:segments}.
By \eqref{eq:cone},
\[
    S_F(\mathbf{y})=-\int_0^1\int\kappa(v)(v\otimes v)\big(v\cdot F^0(\mathbf{y}-tv)\big)\dd v\dd t,
    \qquad |S_F|\lesssim A\int_0^{Cr}\dd t\lesssim Ar .
\]
For $0<t<cr$ with $c$ small, $\mathbf{y}-tv$ is interior and we may
differentiate $F$ directly. For $t\geq cr$ differentiate the
kernel in \eqref{eq:segments}. Since $|\mathbf{y}-\mathbf{x}|\lesssim t$ and
$|\partial_{\mathbf{y}} v|\lesssim t^{-1}$, we have
\[
    |\nabla S_F(\mathbf{y})|\lesssim A\left(\int_0^{cr}\dd t+ \int_{cr}^{Cr}t^{-4}|B_{Ct}(\mathbf{y})|\dd t\right)\lesssim A .
\]
The split in $t$ stays fixed in a neighborhood of $\mathbf{y}$. Further
derivatives in the same formulas yield interior smoothness.

For a wall force we also have $t\gtrsim r$ since $\mathbf{x}\in\partial D$.
Using the area bound for a Lipschitz graph, we obtain
\[
    |\nabla^j S_G(\mathbf{y})|\lesssim_j A\,\mathcal H^2(\partial D\cap B_{Cr}(\mathbf{y}))
       \int_{cr}^{Cr}t^{-3-j}\dd t\lesssim_j Ar^{-j},\qquad j\geq0.
\]
Fix the displacement weight and absorb the chart cutoff in $G$.
Extend $b$ with its Lipschitz constant unchanged by taking
$b(x')=\inf_\xi(b(\xi)+\Lip(b)|x'-\xi|)$ over the original base.
Let $D'$ be its epigraph. For $r$ small and $\mathbf{z}\in B_{r/2}(\mathbf{y})$,
only wall points within $Cr$ of $\mathbf{x}_0$ contribute, by \eqref{eq:cone}
on both the original and extended graphs. For the unit load on
the latter, use $-\nabla\one_{D'}$ in \eqref{eq:segments}. Since
$\partial_t\one_{D'}(\mathbf{z}-tv)=-v\cdot\nabla\one_{D'}(\mathbf{z}-tv)$ in
distributions, integration in $t$ yields
\[
 S_1(\mathbf{z})=\int\kappa(v)v\otimes v
       \big(\one_{D'}(\mathbf{z})-\one_{D'}(\mathbf{z}-v)\big)\dd v .
\]
For $\mathbf{z}=(z',z_3)\in B_{r/2}(\mathbf{y})$ and $v\in\supp\kappa$ the first indicator
equals one and the second vanishes, since
$z_3-v_3-b(z'-v')\leq Cr-c_0<0$.
Thus $S_1=\Id$ throughout the ball by \eqref{eq:average}. Subtract
the constant $G(\mathbf{x}_0)$ before
applying the estimate for $j=0,1$. Since $|\mathbf{x}-\mathbf{x}_0|\lesssim r$ on
the support, we obtain \eqref{eq:freeze} without any regularity
assumption on the normal.
\end{proof}

\subsection{Removing the interior forces}
It remains to represent the smooth force $f$ in
\eqref{eq:splitmeasure} by a stress supported in the interior.
For the symmetric divergence problem see Isett and Oh
\cite[Theorem~10.1]{IO16} on balls and Enciso, Pe\~nafiel-Tom\'as
and Peralta-Salas \cite[Lemma~2.9]{EPP25} on smooth bounded
domains. We use \eqref{eq:segments} again, now to move a force
from one ball to the next.

Let $f$ be any smooth vector density compactly supported in a ball
$B$. To send $f$ to a smaller ball in $B$, take a smooth probability
density $\chi$ compactly supported in the smaller ball. Here there
is no boundary term. To retain only the zeroth and first moments
of $f$ at the new location we use a weight depending on $\mathbf{y}=\mathbf{x}+v$
alone,
\[
    K_{\mathbf{x}}(v)=-\nabla\chi(\mathbf{x}+v),\qquad -\int (\mathbf{y}-\mathbf{x})\otimes\nabla\chi(\mathbf{y})\dd\mathbf{y}=\Id .
\]
Let $F=\int_B f\dd\mathbf{x}$ and $M=\int_B \mathbf{x}\otimes f\dd\mathbf{x}$.
Applying \eqref{eq:splitmeasure} to $f\dd\mathbf{x}$ yields
\begin{align*}
    \int_B f\cdot w\dd\mathbf{x}&=\int_B S_f:\nabla w\dd\mathbf{y}+\int_B f_1\cdot w\dd\mathbf{y},\\
    f_1(\mathbf{y})&=-\int_B (\mathbf{y}-\mathbf{x})\big(\nabla\chi(\mathbf{y})\cdot f(\mathbf{x})\big)\dd\mathbf{x}
             =(M-\mathbf{y}\otimes F)\nabla\chi(\mathbf{y}).
\end{align*}
Since $S_f$ is symmetric, $f_1$ has the same force and torque as $f$.
Moreover, $f_1$ is supported in the smaller ball.

If $f$ annihilates rigid motions, then
\begin{equation}\label{eq:rigid}
    F=0,\qquad M=M^t ,
\end{equation}
since the three skew entries of $M$ are the components of the torque
up to sign. Hence $f_1=M\nabla\chi$. Integrating by parts, we obtain
a symmetric stress $R_f$ in $B$,
\begin{equation}\label{eq:interiorstress}
    R_f=S_f-\chi M,\qquad \int_B R_f:\nabla w\dd\mathbf{x}=\int_B f\cdot w\dd\mathbf{x} .
\end{equation}

To check smoothness, take $\mathbf{x}=\mathbf{z}-tv$ in \eqref{eq:segments} and
extend $f,\chi$ by zero. We have
\[
    S_f(\mathbf{z})=\int_0^1\int_{\R^3}(v\otimes v)\big(\nabla\chi(\mathbf{z}+(1-t)v)\cdot f(\mathbf{z}-tv)\big)\dd v\dd t .
\]
Its support lies in the convex hull of $\supp f\cup\supp\chi$.
On the unit ball $|v|\leq2$ in the integral, so direct
differentiation yields $\norm{S_f}_{C^j}+\norm{f_1}_{C^j}
\lesssim_j\norm f_{C^j}$. On a ball of radius $l$ we thus have
\[
    \norm{\nabla^j S_f}_\infty+l\norm{\nabla^j f_1}_\infty
          \lesssim_j l^{1-j}\sum_{i=0}^j l^i\norm{\nabla^i f}_\infty .
\]
The same bound holds for $R_f$ in \eqref{eq:interiorstress}, since
$|M|\lesssim l^4\norm f_\infty$ when $F=0$.

\subsubsection*{Canceling torque on the covering space}
Lift the finitely many interior densities in \eqref{eq:splitmeasure},
one ball at a time, to the same connected component of the inverse
image of $D$. By lifting paths, this component covers $D$ and is
invariant under each period $v$ specified in Section~\ref{sec:channels}.
The lifted sum has zero force by \eqref{eq:loads}. Let $T$ be its
torque. A pair of opposite forces one period apart does no work on
periodic tests. For a smooth probability density $\chi$ supported
in an interior ball we may therefore add
\[
    f_v(\mathbf{x})=\big(\chi(\mathbf{x})-\chi(\mathbf{x}-v)\big)F,\qquad F=-\frac{v\times T}{|v|^2}.
\]
The total force stays zero and the new torque is
\[
    T+\int \mathbf{x}\times f_v\dd\mathbf{x}=T-v\times F=\frac{v\cdot T}{|v|^2}v .
\]
In $\T\times\R^2$ this projection is zero by \eqref{eq:torque}
since $(0,-z,y)$ is single valued. In $\T_L^3$ we apply the
formula successively with $L\e_1,L\e_2$, two perpendicular periods.

\subsubsection*{Joining the balls}
Connect the balls by finite chains of overlapping interior balls
in the lift and choose a spanning tree. At a leaf take $\chi$ in
the overlap with its parent. Keep $S_f$ in the leaf and add $f_1$
to the density in the parent. Continue to the root, where
\eqref{eq:rigid} holds since each transfer preserves force and
torque. Apply \eqref{eq:interiorstress} there and sum the stresses
over the lifts. The bounds are uniform for a bounded number of
balls of comparable radii when each overlap contains a ball of a
fixed fraction of that radius.

\subsection{The initial stress}
Let $\rho_0(\mathbf{x})=\min\{1,L,\dist_\infty(\mathbf{x},D^c)\}$, with $L=1$ in
the singly periodic case.
Let $s(S)=\tr S/3$ denote the scalar part of a symmetric matrix.
Applying \eqref{eq:splitmeasure} to $g n\dd S$ in finitely many
boundary charts, and representing the interior densities as above, we
obtain a bounded smooth symmetric tensor $S_0$ in $D$ satisfying
\begin{equation}\label{eq:firststress}
   \int_D S_0:\nabla w\dd\mathbf{x}=\int_{\partial D}g n\cdot w\dd S .
\end{equation}
For $r=\dist(\mathbf{x},D^c)\ll R(\mathbf{x})$ take a nearest boundary point $\mathbf{x}_0$.
The interior corrections vanish there. For each partition function
$\chi$ we have $R(\mathbf{x}_0)\sim R(\mathbf{x})$ and, by \eqref{eq:loads},
\[
    \sup_{|\mathbf{y}-\mathbf{x}_0|\leq Cr}|(\chi g)(\mathbf{y})-(\chi g)(\mathbf{x}_0)| 
        \lesssim r+\frac r{R(\mathbf{x}_0)}\lesssim\frac r{R(\mathbf{x})} .
\]
Summing \eqref{eq:freeze} and using $\sum\chi(\mathbf{x}_0)=1$ yields
\begin{equation}\label{eq:initialtrace}
   |S_0(\mathbf{x})-g(\mathbf{x}_0)\Id|+r|\nabla S_0(\mathbf{x})|\lesssim r/R(\mathbf{x}).
\end{equation}
The absolute bounds of Lemma~\ref{lem:segments} suffice when
$r\gtrsim R(\mathbf{x})$. Increasing the constant on the compact interior, we
obtain a number $N_0>0$ such that
\begin{equation}\label{eq:initialbound}
   |S_0-s(S_0)\Id|+\rho_0|\nabla S_0|\leq N_0\rho_0/R .
\end{equation}
In Section~\ref{sec:affine} the cylinders have fixed cross sections.
When their end heights vary slightly, the cone and support margins
can be decreased once so that the cutoffs, interior balls and
connecting chains work for all nearby heights. Thus we can take
$N_0$ uniform for the same bounds on the wall data.

\section{Replacing a stress by stationary flows}\label{sec:iterate}

At each step we fill disjoint closed regions, called \emph{rods}
(Figure~\ref{fig:balls}),
with stationary Euler flows. Each rod is a solid of revolution
with finitely many open cylindrical cavities removed. We keep the
flow on the rod and work in its cavities and outside it at the next
step. We prove Proposition~\ref{prop:pressure} assuming
one such step, which we construct in Sections~\ref{sec:swirl}
and~\ref{sec:replace}.

\subsection{The scale at a point}
Let $O\subset D$ be the open region still to be filled. As for
$\rho_0$ in Section~\ref{sec:stress} we measure the space available
at each point by
\[
    \rho(\mathbf{x})=\min\{1,L,\dist_\infty(\mathbf{x},O^c)\}.
\]
Thus $\rho$ is $1$-Lipschitz in the maximum norm, vanishes outside
$O$ and satisfies $\rho\leq R$ since $\Gamma\subset O^c$.
Let $S$ be a bounded smooth stress in $O$, so $S^t=S$ and
$\diver S=0$. Suppose that for some $N>0$ we have
\begin{equation}\label{eq:induction}
    |S-s(S)\Id|+\rho|\nabla S|\leq N\rho/R .
\end{equation}
Thus the stress is close to a constant scalar matrix on balls of
radius comparable to $\rho$. We start from \eqref{eq:initialbound}
and keep $R$ fixed. When $\Gamma$ consists of finitely many smooth
curves we have $|\{R\leq r\}|\lesssim r^2$ for $0<r<1$. Thus
\begin{equation}\label{eq:integrable}
    \int_D R^{-1}\dd\mathbf{x}\leq2|D|+ \sum_{j\geq1}2^{j+1}|D\cap\{R\leq2^{-j}\}|
    \lesssim |D|+\sum_{j\geq1}2^{-j}<\infty .
\end{equation}

We use the maximal cubes $Q$ in the dyadic grid of side lengths
$L2^{-j}$ which satisfy $100d_Q\leq\rho(c_Q)$, where $d_Q$ and
$c_Q$ denote the side length and center. The cubes have disjoint
interiors and cover $O$. Write $bQ$ for the concentric cube of side
$bd_Q$. The parent fails the defining inequality and its center
is at distance $d_Q/2$ in the maximum norm. Thus
\[
    100d_Q\leq\rho(c_Q)<201d_Q,\qquad 95d_Q\leq\rho<206d_Q,\quad R\sim R(c_Q)\quad\text{on }10Q.
\]
In particular $10Q\subset O$. If $10Q$ meets $10Q'$ then
$d_Q/d_{Q'}$ is a power of two between $95/206$ and $206/95$,
hence belongs to $\{1/2,1,2\}$. Disjointness of the interiors
implies bounded overlap of the enlargements.

Let $b_Q$ be the reference pressure and $m_Q$ the size of the
stress to be realized in addition to this pressure,
\[
    b_Q=s(S(c_Q)),\qquad m_Q=N d_Q/R(c_Q).
\]
By \eqref{eq:induction} and integration on segments from $c_Q$,
\begin{equation}\label{eq:cubebounds}
\begin{aligned}
    \sup_{10Q}\big(|S-b_Q\Id|+d_Q|\nabla S|\big)&\lesssim m_Q,\\
    \sum_Q d_Q^2m_Q=N\sum_Q\frac{|Q|}{R(c_Q)}&\lesssim N\int_D R^{-1}\dd\mathbf{x} .
\end{aligned}
\end{equation}
Thus for neighboring cubes $m_Q\sim m_{Q'}$ and
$|b_Q-b_{Q'}|\lesssim m_Q$.

\subsection{The iteration step}
Let $h$ be a small dyadic number. In each cube $Q$ take a lattice
of spacing $l_Q=hd_Q$. The rods assigned to $Q$ will lie in $3Q$.
All rods are pairwise disjoint and locally finite in $O$. Let
$O_+$ denote the open region left after their removal and $\rho_+$
the corresponding truncated distance. On each rod
$\Omega$ take a stationary Euler flow $(u_\Omega,p_\Omega)$ with
a wall of pressure $p_\Omega$ on its entire boundary, including
the cavity walls. We seek a
stress $S_+$ such that
\begin{equation}\label{eq:iterationaction}
 \int_O S:\nabla w\dd\mathbf{x} =\int_{O_+}S_+:\nabla w\dd\mathbf{x}
    +\sum_\Omega\int_\Omega (u_\Omega\otimes u_\Omega+p_\Omega\Id):\nabla w\dd\mathbf{x}
\end{equation}
for every smooth test field $w$. Thus the boundary action is
unchanged, including on any old wall. The identity involves volume
integrals only. The integrals of the absolute pressures on all new
walls need not be summable.

For $v\in BV$ write $|Dv|$ for the total variation of its
distributional derivative, counting one period in each periodic
direction. In $|Du_\Omega^0|$ this includes the jump at the rod
wall. We use
\[
    \norm{\delta_y v}_1\leq |y|\, |Dv| .
\]
Indeed, for smooth $v$ integrate
$\delta_yv=\int_0^1y\cdot\nabla v(\,\cdot\,+ty)\dd t$.
The general case follows by mollification.

\goodbreak
\begin{samepage}
\begin{proposition}\label{prop:step}
There are absolute constants $c,h_*>0$ and $C_0\geq1$ such that for
$0<h\leq h_*$ as above we can realize \eqref{eq:iterationaction}
with the following estimates.
\begin{enumerate}
\item The remaining region satisfies $\rho_+\leq h\rho$ and
$|O_+|\leq(1-c)|O|$.
\item The smooth stress $S_+$ satisfies \eqref{eq:induction} with
$C_0N$ and $\rho_+$ in place of $N$ and $\rho$.
We have $|S_+-S|\lesssim m_Q$ on $Q\cap O_+$ and $S_+\to p_\Omega\Id$
at each new wall.
\item On each rod of $Q$ the pressure is continuous up to the wall.
For its size and weak gradient we have
\[
    |p_\Omega-b_Q|+l_Q|\nabla p_\Omega|\lesssim m_Q .
\]
\item For the velocities on the rods of $Q$ we have
\begin{equation}\label{eq:rodincrements}
    \norm{u_\Omega}_\infty\lesssim\sqrt{m_Q},\qquad \sum_{\Omega\ \mathrm{of}\ Q}|Du_\Omega^0|\lesssim h^{-1}d_Q^2\sqrt{m_Q}.
\end{equation}
\end{enumerate}
\end{proposition}
\end{samepage}

\begin{proof}[Proof of Proposition~\ref{prop:pressure} assuming Proposition~\ref{prop:step}]
Decrease $h_*$ to a dyadic value with $C_0h_*\leq1/2$.
Starting with $O_0=D$, let $O_n,\rho_n,S_n$ be the data before
step $n\geq0$. Take $h_n=h_*2^{-n}$ and $N_n=C_0^n N_0$.
At each point of $D$, Proposition~\ref{prop:step} yields
\[
    N_{n+1}\rho_{n+1}\leq C_0 h_n N_n\rho_n\leq2^{-n-1}N_n\rho_n .
\]
Thus $\rho_0\leq R$ and the bounds on $10Q$ imply
\begin{equation}\label{eq:lambda}
    m_Q\lesssim N_n\frac{\rho_n}{R}\leq m_n:=N_0\,2^{-n(n+1)/2},\qquad \text{on }10Q
\end{equation}
for each cube $Q$ of step $n$. This choice of $h_n$ makes every
positive power of $m_n$ summable even with an exponential weight.

\subsubsection*{The limiting flow and its wall values}
Let $(V,p)$ agree with the flow on each rod. On $\bigcap_n O_n$
take $V=0$. This region has volume zero since $|O_n|\leq(1-c)^n|D|$.
For the pressure after $n$ steps take
\[
    p_n=\begin{cases} s(S_n)&\text{in }O_n,\\
        p&\text{on the rods already inserted},\\
        g&\text{on }\partial D\setminus\Gamma.
    \end{cases}
\]
Fix $\mathbf{x}\in O_n$. If a new rod contains $\mathbf{x}$, use its cube $Q$.
Otherwise take any cube of this step containing $\mathbf{x}$. In both
cases $\mathbf{x}\in3Q$. By Proposition~\ref{prop:step} and
\eqref{eq:cubebounds},
\[
    |p_{n+1}-p_n|+\one_{O_n\setminus O_{n+1}}|V|^2\lesssim m_Q\lesssim N_n\frac{\rho_n}R .
\]
Thus $p_n$ converges uniformly. We take its limit for $p$ also
at points left unfilled. Since $N_n\rho_n$ decreases at least
geometrically, summation over $n\geq j$ yields
\begin{equation}\label{eq:remaining}
    |V|^2+|p-p_j|\lesssim N_j\frac{\rho_j}R\leq m_j\qquad\text{in }O_j .
\end{equation}
In particular $V,p$ are bounded. For $\mathbf{x}\in D$ near
$\mathbf{y}\in\partial D\setminus\Gamma$ let $\mathbf{x}_0$ be a nearest boundary
point. If $|\mathbf{x}-\mathbf{y}|\ll R(\mathbf{y})$, then $R(\mathbf{x})\sim R(\mathbf{y})\sim R(\mathbf{x}_0)$.
By \eqref{eq:remaining} at $j=0$, \eqref{eq:initialtrace} and
\eqref{eq:loads},
\[
    |V(\mathbf{x})|^2+|p(\mathbf{x})-g(\mathbf{y})|
        \lesssim\frac{|\mathbf{x}-\mathbf{x}_0|}{R(\mathbf{x})}+|g(\mathbf{x}_0)-g(\mathbf{y})|\lesssim\frac{|\mathbf{x}-\mathbf{y}|}{R(\mathbf{y})} .
\]
For larger distances boundedness suffices.

By \eqref{eq:induction} and \eqref{eq:remaining},
$|V\otimes V+p\Id-S_j|\lesssim m_j$ in $O_j$. Thus
\eqref{eq:firststress} and \eqref{eq:iterationaction} yield
\[
    \left|\int_{\partial D}g n\cdot w\dd S-\int_D(V\otimes V+p\Id):\nabla w\dd\mathbf{x}\right|
        \lesssim m_j\norm{\nabla w}_{L^1(O_j)}\to0 .
\]
This yields \eqref{eq:wallaction}. For either the mass or the energy
current $J$ and any smooth test $\varphi$ we have
\[
    \int_D J\cdot\nabla\varphi\dd\mathbf{x} =\sum_\Omega\int_\Omega J\cdot\nabla\varphi\dd\mathbf{x}=0 .
\]
Testing the mass current with the coordinate $x_j$ on a lift of each rod $\Omega$
yields $\int_\Omega V_j\dd\mathbf{x}=0$, hence $\int_D V\dd\mathbf{x}=0$.

In fact we may reverse the velocity independently on each rod.
Both currents change sign there and still have zero normal flux.
The pressure and $V\otimes V$ are unchanged. Thus the transport
of momentum through the holes in \eqref{eq:holetransport} is
independent of the sense of circulation.

\subsubsection*{Velocity and momentum increments}
We keep one factor of the speed. For a velocity $v$ let
\[
   W_y(v)=\big(|v|+|v(\,\cdot+y)|\big)|\delta_yv|,\qquad |\delta_y v|^2,\ |\delta_y(v\otimes v)|\leq W_y(v).
\]
The first inequality follows from the triangle inequality, the
second by expanding the difference of the tensors. For $q\geq2$
and $v=\sum_j v_j$ with the $v_j$ supported on disjoint regions
we have almost everywhere
\begin{equation}\label{eq:weighted}
   W_y(v)^{q/2}\lesssim_q\sum_j W_y(v_j)^{q/2}\lesssim_q\sum_j\norm{v_j}_\infty^{q-1}|\delta_yv_j|.
\end{equation}
For the first bound we need only consider endpoints in different
regions, with speeds $a,b$. Then $W_y(v)^{q/2}\leq(a+b)^q\lesssim_q
a^q+b^q$. For the second keep one factor of $|\delta_yv_j|$.

On each rod take $v_j=u_\Omega^0$. Integration of the last sum
costs at most $|y|\sum_\Omega\norm{u_\Omega}_\infty^{q-1}|Du_\Omega^0|$.
By \eqref{eq:rodincrements}, \eqref{eq:cubebounds} and
\eqref{eq:lambda}, at step $n$ we obtain
\begin{equation}\label{eq:sumvel}
\begin{aligned}
    \sum_{\Omega\ \mathrm{at\ step}\ n}\norm{u_\Omega}_\infty^{q-1}|Du_\Omega^0|
       &\lesssim_q h_n^{-1}\sum_Q d_Q^2m_Q^{q/2}\\
       &\lesssim_q h_n^{-1}N_n m_n^{q/2-1}\int_D R^{-1}\dd\mathbf{x} .
\end{aligned}
\end{equation}
For $q>2$ this is summable in $n$. Thus
$\int W_y(V^0)^{q/2}\dd\mathbf{x}\lesssim_q |y|$, yielding both asserted
Besov bounds for $V^0$ and $V^0\otimes V^0$ with $r=q/2$.
The same estimate on the tails yields convergence in these norms
since disjointness also implies convergence in $L^q$ for the velocity.

For $q=2$ we stop after $k$ steps and use \eqref{eq:remaining}
for the entire tail in $O_k$. For its endpoint speeds $a,b$ we
use $(a+b)^2\leq2(a^2+b^2)$. Since $N_n/h_n=(N_0/h_*)(2C_0)^n$,
\eqref{eq:weighted} and \eqref{eq:sumvel} yield
\[
    \int W_y(V^0)\dd\mathbf{x}\lesssim |y|\sum_{n<k}(2C_0)^n+\int_{O_k}|V|^2\dd\mathbf{x}
            \lesssim |y|(2C_0)^k+m_k .
\]
For $0<t<1/2$ we choose the number of steps by requiring $m_k$
to be at most $N_0t$. We may take
\[
    k=\left\lceil\sqrt{2\log_2(1/t)}\right\rceil,\qquad
    m_k\leq N_0t,\qquad (2C_0)^k\lesssim\exp\big(C\sqrt{\log(1/t)}\big).
\]
For $t=|y|$ this yields
\begin{equation}\label{eq:l2almost}
    \int W_y(V^0)\dd\mathbf{x}\lesssim |y|\exp\big(C\sqrt{\log(1/|y|)}\big),\qquad 0<|y|<1/2.
\end{equation}

\subsubsection*{Pressure increments}
We use continuity across each new wall. For
$\mathbf{x},\mathbf{y}\in\overline D\setminus\Gamma$ we claim
\begin{equation}\label{eq:modulus}
    |p(\mathbf{x})-p(\mathbf{y})|\lesssim t\exp\big(C\sqrt{\log(1/t)}\big),
    \qquad t=\frac{|\mathbf{x}-\mathbf{y}|}{R(\mathbf{x})},\quad 0<t<c .
\end{equation}
Take $c$ small, so $R\sim R(\mathbf{x})$ along the segment $[\mathbf{x},\mathbf{y}]$.
If it meets $\partial D$ at $\mathbf{z}$, the wall estimate of
Proposition~\ref{prop:pressure} established above and \eqref{eq:loads}
yield
\[
    |p(\mathbf{x})-p(\mathbf{y})|\leq |p(\mathbf{x})-g(\mathbf{z})|+|p(\mathbf{y})-g(\mathbf{z})|
        \lesssim\frac{|\mathbf{x}-\mathbf{z}|+|\mathbf{y}-\mathbf{z}|}{R(\mathbf{z})}\lesssim t .
\]
Otherwise the segment lies in $D$. By \eqref{eq:initialbound},
$|p_0(\mathbf{x})-p_0(\mathbf{y})|\lesssim t$.

Extend $p_{n+1}-p_n$ by zero off $O_n$. On a cube $Q$ of step $n$,
Proposition~\ref{prop:step} and \eqref{eq:cubebounds} yield
\begin{equation}\label{eq:pchange}
    |\nabla(p_{n+1}-p_n)|\lesssim\frac{m_Q}{h_n d_Q}\sim\frac{N_n}{h_n R(\mathbf{x})} .
\end{equation}
Indeed on $O_{n+1}$ we use \eqref{eq:induction} and inside a rod
we use the pressure estimate on its own cube, comparable to $Q$.
The traces agree across the locally finite walls, so the gradient
bound holds weakly in $O_n$. The zero extension is continuous at $\partial O_n\setminus\Gamma$
by \eqref{eq:remaining}, since $\rho_n$ vanishes there.

Integrate \eqref{eq:pchange} along $[\mathbf{x},\mathbf{y}]$ if it lies in $O_n$.
Otherwise integrate from each endpoint in $O_n$ to the first exit,
where the change is zero.
Take $k$ as for \eqref{eq:l2almost}, now with $t=|\mathbf{x}-\mathbf{y}|/R(\mathbf{x})$.
By \eqref{eq:remaining},
\[
    |p(\mathbf{x})-p(\mathbf{y})|\lesssim t+t\sum_{n<k}\frac{N_n}{h_n}+m_k\lesssim t(2C_0)^k+m_k .
\]
This yields \eqref{eq:modulus}.

For $q>1$ we have $t^q\exp(Cq\sqrt{\log(1/t)})\lesssim_q t$
for $0<t<c$. For $t\geq c$ use boundedness. Since $R^{-1}$ is
integrable in $D$ and the boundary layer has volume $O(|y|)$,
\[
    \int|\delta_y p^0|^q\lesssim_q |y|\int_D R^{-1}\dd\mathbf{x} +|D\triangle(D-y)|\lesssim_q |y|.\qedhere
\]
\end{proof}

\begin{remark}\label{rem:globalpressure}
For the assembled flow in Section~\ref{sec:channels} let $\mathcal F$
be the union of the four closed terminal rectangles. On the
whole torus \eqref{eq:modulus} holds with $R(\mathbf{x})$ replaced by
$\min\{1,\dist_\infty(\mathbf{x},\mathcal F)\}$. In fact $p_0$ fits continuously to
the channel pressures off $\mathcal F$, with the same local gradient
bound by Proposition~\ref{prop:strip}. The changes in \eqref{eq:pchange}
vanish outside the exterior. Thus the preceding summation applies
across the walls and $p$ is locally $C^\alpha$ for every $\alpha<1$
off $\mathcal F$.
\end{remark}

\section{Changing the pressure profile of a rotating fluid}\label{sec:swirl}

We work in cylindrical coordinates $(z,r,\theta)$ about a straight
line. Here $z$ measures distance along the line, $r$ is distance to
the line and $\theta$ is the polar angle. In this section and the next,
the axis need not be parallel to $\e_3$. Let $\e_\theta$ be the unit
vector in the direction of increasing $\theta$.

For a circular motion of azimuthal speed $u_\theta(r)$ the acceleration
is radial. The momentum equations reduce to
\[
    \partial_z p=0,\qquad \partial_r p=u_\theta^2/r .
\]
Thus with $D_r=r\partial_r$ a radial profile $P$ yields the pure swirl
\begin{equation}\label{eq:swirl}
    u=\sqrt{D_rP}\,\e_\theta,\qquad p=P(r),\qquad D_rP\geq0 .
\end{equation}
The normal velocity vanishes on transverse disks and on surfaces
of revolution about the axis. By \eqref{eq:axial}, rotation reduces
the axial force on a disk by the kinetic energy per unit length.

To join profiles $P^0,P^1$ at the ends of a cylinder of radius
$a$ (Figure~\ref{fig:forceprofile}), we test momentum by the unit
axial vector. Since the lateral pressure has no axial component,
we need
\[
    \int_0^a r\big(P^1(r)-P^0(r)\big)\dd r=0 .
\]
Pure rotation would require $P^1=P^0$ since $\partial_z p=0$.
To change the pressure near a given radius we allow circulation
in the $(z,r)$ plane inside a solid torus. In
Section~\ref{sec:replace} we use one such torus per step
(Figure~\ref{fig:cavity}). The
part of the change near the axis can be left to the next step
of the iteration.

\subsection{A solid torus with prescribed pressure on its two sides}
Let $r_0>0$ be the distance of the central circle from the axis and
$\ell>0$ the approximate radius of a meridional section. Center this
section at $(z_0,r_0)$ and rescale by $\ell$. We write
\[
    x=\frac{z-z_0}{\ell},\qquad y=\frac{r-r_0}{\ell}, \qquad \gamma=\frac{\ell}{r_0},\qquad H(y)=1+\gamma y .
\]
Thus $H=r/r_0$ is the volume weight in the rescaled meridional plane.
For $\gamma=0$ the weight is constant, as in the planar example
of Figure~\ref{fig:ellipse}. We denote by $B_a$ the open disk of
radius $a$ centered at the origin in this plane.

Stationary flows in thin tori arise in the construction of smooth
compactly supported solutions by Gavrilov \cite{Gav19}. See also
Constantin, La and Vicol \cite{CLV19} for an approach using the
Grad--Shafranov equation, and Enciso and Fern\'andez
\cite[Theorem~1.1]{EF26} for smooth compactly supported flows with
pressure varying along streamlines. Our argument is closest to the
overdetermined problem of Dom\'inguez-V\'azquez, Enciso and
Peralta-Salas \cite[Theorem~7.1]{DEP21}. We need to prescribe two
pressure laws on the moving boundary, one on either side of a
meridional section. Their difference must exert zero net axial force.

\goodbreak
\begin{samepage}
\begin{lemma}\label{lem:torus}
Fix $\gamma>0$ sufficiently small. Let $p_\pm\in C^4([-2,2])$
satisfy $\norm{p_\pm-b}_{C^4}\leq M$ for a common constant $b$, with
\begin{equation}\label{eq:equalforce}
    \supp(p_+-p_-)\subset[-1/4,1/4],\qquad \int_{-2}^2 H(y)(p_+-p_-)(y)\dd y=0 .
\end{equation}
There is a strictly convex domain $B_{9/10}\subset U\subset B_{11/10}$
of class $C^{2,1/2}$ whose rotation supports a stationary Euler flow.
\begin{enumerate}
\item The velocity is tangent to the wall, where the pressure equals
$p_-$ for $x<0$ and $p_+$ for $x>0$.
\item Up to the wall, in units of length $\ell$, the flow satisfies
\[
    \norm{u}_{C^1}\lesssim_\gamma \sqrt M,\qquad \norm{p-b}_{C^1}\lesssim_\gamma M .
\]
\end{enumerate}
\end{lemma}
\end{samepage}

\begin{proof}
If $M=0$ take $U=B_1$ and the fluid at rest at pressure $b$.
Otherwise we seek an axisymmetric solution. Let $v=(v_1,v_2)$ denote the
meridional velocity in the order $(z,r)$, $w$ the azimuthal
speed and $P$ the pressure before rescaling to the boundary data.
The moving frame contributes $-w^2/r$ in the radial equation and
$v_2w/r$ in the angular equation. Since $\ell/r=\gamma/H$, in
the $(x,y)$ plane with $\e_y=(0,1)$ we obtain
\begin{equation}\label{eq:cylinder}
\begin{aligned}
    \diver(Hv)&=0,\qquad v\cdot\nabla(Hw)=0,\\
    (v\cdot\nabla)v+\nabla P&=\gamma H^{-1} w^2\e_y .
\end{aligned}
\end{equation}
\subsubsection*{The stream function and the swirl}
The first two equations suggest taking $Hv$ divergence free
and $Hw$ constant. Let $J(a,b)=(-b,a)$. On a domain $U$ close
to $B_1$ let the stream function $\psi$ solve
\begin{equation}\label{eq:toruspsi}
    H^{-1}\diver(H^{-1}\nabla\psi)=2\quad\text{in }U,\qquad
    \psi=0\quad\text{on }\partial U .
\end{equation}
Let $m>0$ be the square of the normalized angular momentum $Hw$.
Take
\begin{equation}\label{eq:torusflow}
    v=H^{-1}J\nabla\psi,\quad w=\frac{\sqrt m}{H},\quad
    P=\frac{1+m}{2}+2\psi-\frac{|\nabla\psi|^2+m}{2H^2}.
\end{equation}
To check the last equation in \eqref{eq:cylinder}, we use
$\partial_x v_2-\partial_y v_1=2H$ and compute
\begin{align*}
    (v\cdot\nabla)v&=\nabla(|v|^2/2)+2HJv=\nabla(|v|^2/2)-2\nabla\psi,\\
    (v\cdot\nabla)v+\nabla P&=-\nabla(w^2/2)=\gamma H^{-1}w^2\e_y .
\end{align*}
The Bernoulli function $(1+m)/2+2\psi$ is constant on streamlines.
For the outer unit normal $n=(n_x,n_y)$ we have $v\cdot n=0$.
Thus the mass and energy currents are divergence free with zero
normal trace. Moreover,
\[
    \diver\big(H(v\otimes v+P\Id)\big) =H\big((v\cdot\nabla)v+\nabla P\big)+P\nabla H
    =\gamma(P+w^2)\e_y .
\]
Integrating over $U$ we obtain
\begin{equation}\label{eq:torusint}
    \int_{\partial U} HPn\dd s =\gamma\e_y\int_U(P+m/H^2)\dd x\dd y .
\end{equation}

\subsubsection*{The two components of the force}
On a horizontal chord $I_y=(x_-(y),x_+(y))$ of $U$ write
$P_\pm(y)=P(x_\pm(y),y)$. Integrate the mass equation below the
chord and the axial momentum equation between two chords.
Since $v\cdot n=0$ and $n_x\dd s=\pm\dd y$ on the two sides
parametrized by increasing $y$, we obtain
\[
    \int_{I_y} Hv_2\dd x=0,\qquad \frac{\dd}{\dd y}\int_{I_y} Hv_1v_2\dd x=-H(y)(P_+(y)-P_-(y)) .
\]
These are the weighted versions of the identities for the ellipse.
The radial balance in \eqref{eq:torusint} also involves the azimuthal
speed, through the term $m/H^2$.

We measure pressure relative to $b$ in units of $CM/\gamma$, with $C$ large.
Take a smooth $\chi$ equal to zero for $x\leq-1/2$ and to one for
$x\geq1/2$. Our target for $P$ on the boundary is $\gamma G$, where
\[
    G(x,y)=\frac{(1-\chi(x))p_-(y)+\chi(x)p_+(y)-b}{CM},\qquad \norm G_{C^4}\lesssim C^{-1}.
\]
The profiles differ only for $|y|\leq1/4$. There the transition
$|x|<1/2$ lies strictly inside every trial domain $U$ containing
$B_{9/10}$. Thus $\gamma G$ equals the normalized data on the two sides.
Moreover, by \eqref{eq:equalforce} the axial force vanishes,
\[
    \int_{\partial U} HGn_x\dd s=\int_U H\partial_xG\dd x\dd y
           =\frac1{CM}\int_{-2}^2 H(y)(p_+-p_-)(y)\dd y=0 .
\]

For the radial force in \eqref{eq:torusint} we need
\[
    \int_U(P+m/H^2)\dd x\dd y=\int_{\partial U} HGn_y\dd s,\qquad
    \partial_m(P+m/H^2)=\tfrac12(1+H^{-2})>0 .
\]
We have canceled the common factor $\gamma$. Since $\psi$ is
independent of $m$, this linear equation determines $m$ for each
trial shape and extends to $\gamma=0$. In fact at
$\gamma=0$, $G=0$, $U=B_1$, we have
\[
    \psi=P=\tfrac12(x^2+y^2-1),\qquad \int_{B_1}(P+m)\dd x\dd y=\pi(m-1/4),\qquad m=1/4 .
\]
Thus in the limit the azimuthal speed $1/2$ compensates for the
mean pressure $-1/4$ of the circular flow in the meridional plane.

\subsubsection*{Solving for the shape}
Let $e(\phi)=(\cos\phi,\sin\phi)$ and parametrize the boundary by
\[
    X_\eta(\phi)=(1+\eta(\phi))e(\phi),\qquad \eta\in C^{2,1/2}(\R/2\pi\Z).
\]
Translations by a vector $a$ have normal component $a\cdot e$ on the
unit circle. Let $\Pi$ remove the modes $\cos\phi,\sin\phi$.
We fix the center by requiring $\Pi\eta=\eta$ and solve
\begin{equation}\label{eq:shape}
    \Pi\big((P-\gamma G)\circ X_\eta\big)=0 .
\end{equation}
We will recover the two missing harmonics from the force balances.

To work on a fixed domain take a smooth cutoff $\chi$ vanishing
near zero and equal to one near one. For small $\eta$ the map
\[
    \Phi_\eta(\rho e(\phi))=(\rho+\chi(\rho)\eta(\phi))e(\phi), \qquad 0\leq\rho\leq1 ,
\]
is a diffeomorphism from $\overline B_1$ to $\overline U$. With
$A=(D\Phi_\eta)^{-1}$, \eqref{eq:toruspsi} becomes
\[
    \diver\left(\frac{A A^t}{(\det A)(H\circ\Phi_\eta)} \nabla(\psi\circ\Phi_\eta)\right)
       =\frac{2(H\circ\Phi_\eta)}{\det A},\qquad \psi\circ\Phi_\eta=0\quad\text{on }\partial B_1 .
\]
At zero the Dirichlet Laplacian maps the zero trace subspace of
$C^{2,1/2}(\overline B_1)$ isomorphically onto $C^{0,1/2}(\overline B_1)$
by \cite[Theorem~6.14]{GT01}. The coefficients depend smoothly
on $\eta,\gamma$ in $C^{1,1/2}$. The Neumann series yields the same
dependence of $\psi\circ\Phi_\eta$ in $C^{2,1/2}$. Using
\[
    (\nabla\psi)\circ\Phi_\eta=A^t\nabla(\psi\circ\Phi_\eta),\qquad
    n\dd s=-J X_\eta'(\phi)\dd\phi ,
\]
we obtain $C^1$ dependence of $m$ on $\eta,\gamma,G$ by its
linear equation. Thus the left side of \eqref{eq:shape} is $C^1$
into $\Pi C^{1,1/2}$ for independent parameters $\gamma$ and
$G\in C^4([-2,2]^2)$ near zero.

To compute the shape derivative at $\gamma=0$, take $\eta=tk$
with $\Pi k=k$. The difference from the circular stream is harmonic
since $\Delta\psi_{tk}=2$. In the new domain write
\[
    \psi_{tk}=\tfrac12(x^2+y^2-1)-t h_t,\qquad \Delta h_t=0,\qquad h_t\circ X_{tk}=k+\tfrac12 t k^2 .
\]
Indeed $|X_{tk}|^2=(1+tk)^2$. Extend the boundary values by
$\chi(\rho)(k+tk^2/2)$. Applying the same Dirichlet inverse to
the difference yields $h_t\circ\Phi_{tk}\to h_0$ in $C^{2,1/2}$,
where $h_0$ is the harmonic extension of $k$ to the unit disk.
On the boundary the terms containing $m$ in \eqref{eq:torusflow}
cancel, so
\[
    P\circ X_{tk}=\tfrac12-\tfrac12\big|(1+tk)e-t(\nabla h_t)\circ X_{tk}\big|^2 .
\]
The mode $e^{\ii j\phi}$ extends as $\rho^{|j|}e^{\ii j\phi}$.
Thus the derivative is
\begin{equation}\label{eq:shapelinear}
    D_\eta(P\circ X_\eta)\big|_{\eta=0} k=\partial_\rho h_0|_{\rho=1}-k,\qquad
    \big(\partial_\rho h_0|_{\rho=1}-k\big)_j=(|j|-1)k_j .
\end{equation}
To invert \eqref{eq:shapelinear} on real $f\in\Pi C^{1,1/2}$, solve
\[
    k_0=-f_0,\qquad \partial_\phi\big(e^{-\ii\phi}\mathcal P_+ k\big)=\ii e^{-\ii\phi}\mathcal P_+ f .
\]
The right side has only positive modes since $f_1=0$.
Its mean-zero primitive yields precisely $k_j=f_j/(j-1)$ for
$j\geq2$ and $k_1=0$. By reality and \eqref{eq:projholder},
\[
    k=-f_0+2\Re\mathcal P_+ k,\qquad \norm k_{C^{2,1/2}}\lesssim\norm f_{C^{1,1/2}} .
\]
The implicit function theorem \cite[Theorem~3.5.4]{BT03} now yields
a small solution of \eqref{eq:shape} for $|\gamma|$ and
$\norm G_{C^4}$ small. By continuity and closeness to the disk
in $C^2$, we have $m>1/8$, strict convexity and the stated disk
inclusions.

For the prescribed profiles we take $C$ sufficiently large.
By \eqref{eq:shape}, $(P-\gamma G)\circ X_\eta=a\cdot e$ for some
$a\in\R^2$. The two force balances and \eqref{eq:torusint} imply
\[
    0=\int_{\partial U}H(P-\gamma G)n\dd s=\left(\int_{\partial U}H n\otimes e\dd s\right)a .
\]
The matrix is close to $\int_0^{2\pi}e\otimes e\dd\phi=\pi\Id$,
so $a=0$. The velocity $\sqrt{CM/\gamma}\,(v,w)$ and pressure
$b+(CM/\gamma)P$ therefore have the prescribed traces and bounds.
\end{proof}

\section{Construction of the rods and the new stress}\label{sec:replace}

To prove Proposition~\ref{prop:step} we subtract axial stresses
from a reference pressure. Each reduction in axial force comes
from the lower pressure inside a rotating fluid, as in
\eqref{eq:axial}. The disjoint cylinders in rational directions
recall the Mikado flows of Daneri and Sz\'ekelyhidi \cite{DS17}.
Here the cylinders have ends and the force varies along each axis.
We must balance the force and torque on pieces as short as the
lattice spacing $l_Q=hd_Q$.

\subsection{Decomposition into directions}
For the cubes of Section~\ref{sec:iterate} recall \eqref{eq:cubebounds},
with $b_Q=s(S(c_Q))$ and $m_Q=Nd_Q/R(c_Q)$.
Rescale a nonnegative smooth cutoff to equal one on $Q$ and vanish
outside a compact subset of $2Q$. Dividing by the sum of the cutoffs
yields a partition $\chi_Q$ with $|\nabla^k\chi_Q|\lesssim_k d_Q^{-k}$
by bounded overlap and comparability of neighboring cubes.

We use the six face diagonals of the cube. For each unit direction
$e$ let $j$ be its missing coordinate. For a symmetric matrix $B$ let
\[
    e=\frac{\e_i\pm\e_k}{\sqrt2},\quad i<k,\qquad r_e(B)=e\cdot Be-\tfrac12 B_{jj}.
\]
These coefficients are dual to the projections $e\otimes e$. Indeed
\[
    r_e(e'\otimes e')=(e\cdot e')^2-\tfrac12(e'_j)^2 =\begin{cases}1&e'=e,\\0&e'\ne e.\end{cases}
\]
In the same coordinate plane the two directions are orthogonal.
In different planes the two terms are both $1/4$. Since the space
of symmetric matrices has dimension six and $r_e(\Id)=1/2$,
\[
    B=\sum_e r_e(B)e\otimes e,\qquad \sum_e e\otimes e=2\Id .
\]

By \eqref{eq:cubebounds} we can
choose $b_*>0$ so that $|r_e(S-b_Q\Id)|\leq b_*m_Q/2$ on every
$2Q$. For $\nu=(Q,e)$ let $a_\nu$ be the reduction of axial stress
in direction $e$ assigned to $Q$. We choose the reference pressure
$P$, the reductions and their force densities $f_\nu$ by
\begin{equation}\label{eq:axialdec}
\begin{aligned}
    P&=\sum_Q\chi_Q(b_Q+2b_*m_Q),\\
    a_\nu&=\chi_Q\big(b_*m_Q-r_e(S-b_Q\Id)\big),\qquad f_\nu=e\partial_e a_\nu .
\end{aligned}
\end{equation}
Thus $a_\nu\geq b_*m_Q\chi_Q/2$. The two identities above and
$\diver S=0$ imply
\begin{equation}\label{eq:axialstress}
    S=P\Id-\sum_\nu a_\nu e\otimes e,\qquad \nabla P=\sum_\nu f_\nu .
\end{equation}
In $4Q$ we obtain
\begin{equation}\label{eq:scalarbound}
\begin{aligned}
    |a_\nu|+d_Q|\nabla a_\nu|&\lesssim m_Q,\\
    |P-b_Q|+d_Q|\nabla P|+d_Q^2|\nabla^2 P|&\lesssim m_Q.
\end{aligned}
\end{equation}
Indeed by \eqref{eq:axialdec} we have
\[
    P-b_Q=\sum_{Q':\,2Q'\cap4Q\ne\emptyset}\chi_{Q'}(b_{Q'}-b_Q+2b_*m_{Q'}) .
\]
Only the cutoffs are differentiated, so we need no second
derivatives of $S$. Moreover, by \eqref{eq:cubebounds},
\[
    \sum_\nu\norm{f_\nu}_{L^1(O)}\lesssim\sum_Q d_Q^2m_Q<\infty .
\]
Integrating each compactly supported axial stress by parts, we obtain
for every smooth $w$
\begin{equation}\label{eq:oldaction}
    \int_O S:\nabla w\dd\mathbf{x} =\int_O P\diver w\dd\mathbf{x}+\int_O\nabla P\cdot w\dd\mathbf{x} .
\end{equation}
This identity requires no regularity of $\partial O$.

\subsection{Locating the axes}
Color the cubes successively so that intersecting fourfold enlargements have
different colors. Bounded overlap and comparability bound the
number of neighbors, so finitely many colors suffice. Number the
pairs of a color and a direction by $1\leq j\leq J$. In a fixed
lift of $Q$ take the lines parallel to $e$ through the points of
\[
    l(\Z^3+\xi_j),\qquad \xi_j=\frac{2j-1}{16J}(1,1,1),\qquad l=l_Q .
\]
Since $L/l$ is integral this lattice is periodic. Its projection
onto $e^\perp$ has a rectangular cell of sides $l$ and $l/\sqrt2$,
in the missing coordinate and the orthogonal diagonal, respectively.
Thus axes in one family are at least $l/\sqrt2$ apart.

Consider two different families in the same cube or in cubes with
intersecting $4Q$. Write their spacings as $l,ml$, $m=1$ or $2$.
For diagonals in the same coordinate plane take its unit
coordinate normal $v$. In different planes take the cross product
of the unnormalized diagonals, so $v\in\{\pm1\}^3$. Thus $v$ is
perpendicular to both axes and $|v\cdot(1,1,1)|\in\{1,3\}$.
For points $\mathbf{x},\mathbf{x}'$ on the two axes,
\[
    \frac{(\mathbf{x}-\mathbf{x}')\cdot v}{l}\in\Z+\frac{(2j-1)-m(2j'-1)}{16J}\,v\cdot(1,1,1).
\]
The numerator of the fraction is nonzero by $j\ne j'$ for $m=1$
and by parity for $m=2$. The shift has magnitude in $[1/(16J),3/4]$.
Consequently $|\mathbf{x}-\mathbf{x}'|\geq l/(16\sqrt3 J)$.

\subsection{Allocating the forces to the axes}
Write $\mathbf{x}=y+te$ in the lift, with $y\in e^\perp$ and $t$ the
axial coordinate. Split each transverse lattice rectangle along a
diagonal. At each vertex $y_i$ let $\phi_i$ be
continuous, affine on each triangle, one at $y_i$ and zero at the
other vertices. These functions are nonnegative and satisfy
\begin{equation}\label{eq:affineweights}
    \sum_i\phi_i(y)=1,\qquad \sum_i y_i\phi_i(y)=y .
\end{equation}
Thus the weighted average of the positions of the three axes
is $y$ (Figure~\ref{fig:step}). This is essential for the torque.
For a force $F$ at $\mathbf{x}=y+te$ we have
\[
    \sum_i\phi_i(y)F=F,\qquad \sum_i(y_i+te)\times\phi_i(y)F=\mathbf{x}\times F .
\]

Extend $a_\nu$ by zero outside its lifted patch. At height $t$
the reduction in axial force assigned to axis $i$ is
\begin{equation}\label{eq:assigned}
    A_i(t)=\int_{e^\perp}\phi_i(y)a_\nu(y,t)\dd y\geq0,\qquad
    |A_i|+d_Q|A_i'|\lesssim l^2m_Q .
\end{equation}
The estimate follows from \eqref{eq:scalarbound} and the area
$O(l^2)$ of the support of $\phi_i$. In the chosen lift divide
the axes at $t_k=kl$, $k\in\Z$. Retain the interval $[t_k,t_{k+1}]$
on axis $i$ whenever
\[
    \big(\supp\phi_i\times[t_k,t_{k+1}]\big)\cap\supp a_\nu\ne\emptyset .
\]
We call the piece over this interval a \emph{step}.
A rod will consist of consecutive steps on one axis with one open
cavity removed from each step. Since $A_i$ vanishes on the omitted
intervals, it vanishes at both ends of each rod.
For a step starting at $\mathbf{x}_{ik}=(y_i,t_k)$ let
\[
    p_k=P(\mathbf{x}_{ik}),\qquad \Delta A_{ik}=A_i(t_{k+1})-A_i(t_k).
\]
By \eqref{eq:scalarbound} and \eqref{eq:assigned},
\begin{equation}\label{eq:stepchange}
    |p_{k+1}-p_k|+l^{-2}|\Delta A_{ik}|\lesssim h m_Q .
\end{equation}

Take radius $\alpha l$ on the first and last quarters of each step
and $2\alpha l$ on the middle half. The two annular faces at the
changes of radius are the \emph{shoulders}. Consecutive steps share
an interior disk. Enclose each rod in a cylinder of radius $4\alpha l$
extending $2\alpha l$ beyond both ends. Take $\alpha>0$ so small
that
\[
    10\alpha<1/2,\qquad 4\alpha(l+2l)<\frac{l}{32\sqrt3 J}.
\]
The enclosures are separated by a fixed multiple of the smaller
spacing. On the same axis consecutive rods have a gap of at least
$l$ before the enlargement.

For $h_*$ small enough, the enclosures lie in
$3Q$ with room for any fixed margin $Cl$ used below inside $4Q$.
Counting the transverse lattice points and the intervals on each
axis, and using bounded overlap of neighboring cubes, we have
\[
    \#\{\text{steps of }Q\}\lesssim h^{-2}h^{-1},\qquad
    \#\{\text{steps meeting }B_{Cl_Q}(\mathbf{x})\}\lesssim_C1,\quad \mathbf{x}\in Q.
\]

\subsubsection*{How much space remains}
Fix one direction $e$ of $Q$. For $\mathbf{x}=(y,t)\in Q$ choose
$\phi_i(y)>0$ and $t\in[t_k,t_{k+1}]$. Since $\chi_Q(\mathbf{x})>0$,
\eqref{eq:axialdec} implies $a_\nu(\mathbf{x})>0$, so this step is retained.
Its first quarter contains no cavity. At the midpoint of this
quarter on the axis, $\mathbf{z}=y_i+(t_k+l/8)e$, we have
\[
    B_{\alpha l}(\mathbf{z})\subset O\setminus O_+,\qquad |\mathbf{x}-\mathbf{z}|^2\leq\big(1+\tfrac12+(\tfrac78)^2\big)l^2<4l^2 .
\]
Here $|y-y_i|$ is at most the diagonal of the transverse rectangle.
Thus $\rho_+\leq2l\leq h\rho$. For $\mathbf{x}\in\frac12 Q$ these
small balls lie in $Q$ for $h\leq1/16$. They are disjoint for
distinct steps and the balls $B_{2l}(\mathbf{z})$ cover $\frac12 Q$. Hence
\[
    |Q\setminus O_+|\geq(\alpha/2)^3|\tfrac12 Q|,\qquad |O_+|\leq(1-\alpha^3/64)|O| .
\]

\subsection{A step with the assigned forces}
Let $r=|y-y_i|$ and measure the radius in units of the wide
radius $2\alpha l$. Thus $s=r/(2\alpha l)$ equals $1/2$ on
the narrow rim. Our aim on each narrow disk at $t_j$, $j=k,k+1$,
is to reduce the pressure integral by $A_i(t_j)$ relative to
$p_j=P(\mathbf{x}_{ij})$. The two wide disks must have equal pressure
integrals. The shoulders will compensate for the difference on
the narrow disks (Figure~\ref{fig:step}).

Fix $0<\gamma<1/32$ as in Lemma~\ref{lem:torus} and let
$s_*=1/2-\gamma/16$. Choose a nonnegative smooth nonincreasing
function $\varphi$ constant on $[0,s_*]$ and vanishing near and
above $1/2$. Normalize it so that
\[
    \int_{r\leq\alpha l}\varphi(s)\dd y=8\pi\alpha^2l^2\int_0^{1/2}s\varphi(s)\dd s=l^2 .
\]
For a constant $b_1>0$ to be chosen below let
\begin{equation}\label{eq:cutlaw}
    B_j(s)=p_j+b_1 h m_Q(s^2-1/8)-\frac{A_i(t_j)}{l^2}\varphi(s).
\end{equation}
The quadratic term keeps $B_j'$ positive for $s>0$ even when
$A_i(t_j)=0$. Since the mean of $s^2$ on this disk is $1/8$,
\begin{equation}\label{eq:cutintegral}
    \int_{r\leq\alpha l}\big(p_j-B_j(s)\big)\dd y=A_i(t_j).
\end{equation}
Use the pure swirls of $B_k$ and $B_{k+1}$ on the first and
last quarters. By \eqref{eq:axial} their kinetic energies per
unit length are
\[
    \int_{r\leq\alpha l}\frac{|u|^2}{2}\dd y=A_i(t_j)+\pi\alpha^2l^2\big(B_j(1/2)-p_j\big)
       =A_i(t_j)+\tfrac18\pi\alpha^2l^2 b_1h m_Q .
\]
The change in kinetic energy per unit length is exactly $\Delta A_{ik}$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex]
  \fill[flow!8] (0,-.6)--(1.6,-.6)--(1.6,-1.2)--(4.8,-1.2)
      --(4.8,-.6)--(6.4,-.6)--(6.4,.6)--(4.8,.6)--(4.8,1.2)
      --(1.6,1.2)--(1.6,.6)--(0,.6)--cycle;
  \foreach \s in {-1,1}{
    \draw[thick] (0,{\s*.6})--(1.6,{\s*.6})--(1.6,{\s*1.2})
       --(4.8,{\s*1.2})--(4.8,{\s*.6})--(6.4,{\s*.6});
    \draw[loss,->] (1.6,{\s*.9})--(.95,{\s*.9});
    \draw[loss,->] (4.8,{\s*.9})--(5.45,{\s*.9});
  }
  \foreach \x in {0,1.6,4.8,6.4}{\draw[densely dashed] (\x,-.6)--(\x,.6);}
  \draw[flow,dashed,->] (-.38,0)--(6.92,0) node[right] {$e$};
  \node at (.8,.31) {$B_k$};
  \node at (5.6,.31) {$B_{k+1}$};
  \node at (3.2,.54) {equal forces};
  \node at (3.2,-.55) {on wide disks};
  \node[below] at (0,-.6) {$t_k$};
  \node[below] at (6.4,-.6) {$t_{k+1}$};
  \draw[thin,<->] (1.6,-1.47)--(4.8,-1.47) node[midway,below] {$l/2$};
  \coordinate (A) at (8.1,-.98);
  \coordinate (B) at (11.9,-.98);
  \coordinate (C) at (10.45,1.35);
  \coordinate (Y) at (10.1,-.05);
  \fill[flow!9] (A)--(B)--(C)--cycle;
  \draw (A)--(B)--(C)--cycle;
  \foreach \P in {A,B,C}{\draw[flow,dashed] (Y)--(\P);
       \fill[flow] (\P) circle[radius=1.6pt];}
  \fill[loss] (Y) circle[radius=1.75pt];
  \node[left] at (Y) {$y$};
  \node[below] at (A) {$y_1$};
  \node[below] at (B) {$y_2$};
  \node[above] at (C) {$y_3$};
  \node[below] at (10,-1.53) {$y=\sum_{i=1}^3\phi_i(y)y_i$};
\end{tikzpicture}
\caption{A meridional section of one step and a transverse triangle.
The arrows at the shoulders indicate the two outward normals.
The pressure integrated on the annuli accounts for the change of
axial force. The three vertices receive the force at $y$ in the
proportions $\phi_i(y)$.}
\label{fig:step}
\end{figure}

\subsubsection*{Two changes of pressure}
The term containing $\varphi$ varies only for $s_*<s<1/2$.
We use one torus there (Figure~\ref{fig:cavity}). On $0\leq s\leq s_*$ the variation of
each profile is only $O(hm_Q)$. We leave a cylindrical cavity here
and use the initial stress of Section~\ref{sec:stress} inside it.
For this to work the change on each region must have zero
resultant. Cutting off the pressure difference directly would
destroy this cancellation.

Take smooth cutoffs $\chi_-,\chi_+$ decreasing from one to zero
strictly inside the respective intervals
\[
    (1/2-\gamma/8,s_*),\qquad (1/2,1/2+\gamma/8).
\]
We cut off the primitive of the force. Starting from $B_k$, take
the successive profiles
\begin{equation}\label{eq:widelaw}
    P^\pm(s)=B_k(s)+\frac1s\frac{\dd}{\dd s}\left(\chi_\pm(s)
           \int_0^s r\big(B_{k+1}(r)-B_k(r)\big)\dd r\right).
\end{equation}
We have $P^+=B_{k+1}$ for $s\leq1/2$ and
\begin{equation}\label{eq:twochanges}
\begin{aligned}
    \supp(P^--B_k)&\subset[0,s_*),& \int_0^{s_*}s(P^--B_k)\dd s&=0,\\
    \supp(P^+-P^-)&\subset\{|s-1/2|<\gamma/8\},& \int_0^1s(P^+-P^-)\dd s&=0 .
\end{aligned}
\end{equation}
The quadratic terms cancel in $B_{k+1}-B_k$. The difference is
constant near zero and $O(hm_Q)$ in $C^4$, independently of $b_1$,
by \eqref{eq:stepchange}.
Hence
\[
    \norm{P^\pm-B_k}_{C^4}\lesssim hm_Q,\qquad (P^\pm)'(s)\geq(2b_1-C)hm_Q s\geq b_1 hm_Q s
\]
for $b_1$ sufficiently large. Here $\varphi'\leq0$ and the derivative
of the change vanishes near zero. We fix such a $b_1$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,line width=.55pt]
  \fill[flow!5] (-.9,0)--(-.9,1.65)--(0,1.65)--(0,3.30)--(11.5,3.30)
       --(11.5,1.65)--(12.4,1.65)--(12.4,0)--cycle;
  \draw[thick] (-.9,1.65)--(0,1.65)--(0,3.30)--(11.5,3.30)
       --(11.5,1.65)--(12.4,1.65);
  \draw[densely dashed] (0,0)--(0,1.65) (11.5,0)--(11.5,1.65);
  \draw[gray,dotted] (0,1.65)--(11.5,1.65);
  \draw[->] (-1.25,0)--(-1.25,3.62) node[above] {$s$};
  \draw (-1.33,3.30)--(-1.17,3.30) node[left=.13cm] {$1$};
  \draw (-1.33,1.65)--(-1.17,1.65) node[left=.13cm] {$\tfrac12$};
  \draw (-1.33,0)--(-1.17,0) node[left=.13cm] {$0$};
  \fill[loss!9] (1.65,0) rectangle (4.45,1.29);
  \draw[thick,loss] (1.65,0)--(1.65,1.29)--(4.45,1.29)--(4.45,0);
  \node at (3.05,.83) {cavity $C_B$};
  \node[font=\scriptsize] at (3.05,.39) {next iteration};
  \node at (.83,.74) {$B_k$};
  \node at (5.45,.74) {$P^-$};
  \draw[<->,thin] (1.65,-.38)--(4.45,-.38) node[midway,fill=white,inner sep=1pt] {$1$};
  \draw[->,thin] (5.04,1.92) node[above] {$s=s_*$} --(4.25,1.29);
  \draw[gray,dashed] (8.15,0)--(8.15,3.30);
  \draw[flow,line width=1.1pt,fill=flow!10] (8.15,1.65) circle[radius=1.08];
  \foreach \a in {0,180}{
    \draw[flow,->,thick] (8.15,1.65)+(\a:.73) arc[start angle=\a,delta angle=144,radius=.73];
  }
  \draw[loss,line width=1.6pt] (8.15,1.38)--(8.15,1.92);
  \node[text=flow,fill=flow!5,inner sep=1pt] at (8.15,3.00) {torus};
  \node at (6.56,1.94) {$P^-$};
  \node at (9.75,1.94) {$P^+$};
  \node at (10.30,.74) {$P^+=B_{k+1}$};
  \draw[densely dashed,->] (-.9,0)--(12.73,0) node[right] {$e$};
\end{tikzpicture}
\caption{The wide part of a step in a half-plane through the axis.
The first change in pressure is across the ends of the cavity.
The second is across the torus. On the dashed section through its
center the two profiles differ only on the thick vertical segment.
The arrows show the circulation in the meridional plane. The axial
length is compressed and the torus enlarged.}
\label{fig:cavity}
\end{figure}

\begin{samepage}
\subsubsection*{The cavity and the torus}
In units of $2\alpha l$ the wide part has length $1/(4\alpha)>5$.
Leave an open coaxial cylinder $C_B$ of length one and radius
$s_*$ strictly inside it. Use the swirls of $B_k$ before the
cavity and $P^-$ after it. For $s\geq s_*$ they coincide, so we
use the common swirl there throughout the length of the cavity.
\par
\end{samepage}

Subtract the constant side pressure $B_k(s_*)$ from the load on
$\partial C_B$. The two remaining radial loads have equal integrals
by \eqref{eq:twochanges} and their lines of action are on the axis.
Thus the force and torque both vanish. Since $\varphi$ is constant
up to $s_*$, the two profiles have derivatives $O(hm_Q)$ there.
Hence the load after subtraction has Lipschitz norm $O(hm_Q)$
including at the rims.

Apply \eqref{eq:firststress} on this fixed cylinder without
exceptional curves. The last density already satisfies
\eqref{eq:rigid}, so we need no periodic paths. Restoring the
constant pressure, we obtain a stress $S_{C_B}$ with the prescribed
scalar boundary values. By linearity, \eqref{eq:initialtrace} and
\eqref{eq:initialbound}, in the present length units
\[
    |S_{C_B}-B_k(s_*)\Id|+|\nabla S_{C_B}|\lesssim hm_Q,\qquad
    |S_{C_B}-s(S_{C_B})\Id|\lesssim hm_Q\dist(\,\cdot\,,C_B^c).
\]

Farther along the wide cylinder place the torus of
Lemma~\ref{lem:torus} at radius $1/2$ with meridional scale
$\gamma/2$. Prescribe $p_\pm(y)=P^\pm((1+\gamma y)/2)$. Since
$H(y)=1+\gamma y=2s$, \eqref{eq:twochanges} yields
\[
    \supp(p_+-p_-)\subset[-1/4,1/4],\qquad \int_{-2}^2 H(p_+-p_-)\dd y=\frac4\gamma\int_0^1s(P^+-P^-)\dd s=0 .
\]
By \eqref{eq:scalarbound}, \eqref{eq:assigned} and \eqref{eq:cutlaw}
we can take $b=b_Q$ and $M=Cm_Q$ in the lemma.
Outside the torus change swirls from $P^-$ to $P^+$ on the plane
through its central circle. On this plane the support of the
change lies strictly inside the torus since $B_{9/10}\subset U$.
The two swirls therefore agree on the exposed part of the plane.
On the torus wall the normal velocities vanish and the pressures
agree. At the second shoulder $P^+$ matches $B_{k+1}$ on the
narrow disk.

\subsection{Estimates and balance on one step}
For $P^i\in\{B_k,B_{k+1},P^-,P^+\}$ the squared speed of the
pure swirl in \eqref{eq:swirl} is $U(s)=s(P^i)'(s)$. Extend
$P^i$ evenly at zero and by its quadratic formula beyond one.
Then $U\geq0$ and $\norm{U''}_\infty\lesssim m_Q$. Taylor's inequality
with $t=-U'(s)/\norm{U''}_\infty$ yields
\[
    0\leq U(s+t)\leq U(s)-\frac{|U'(s)|^2}{2\norm{U''}_\infty}.
\]
Thus $\sqrt U$ vanishes at zero and has Lipschitz constant
$O(\sqrt{m_Q})$. This controls both the radial derivative and the
angular term $\sqrt U/s$ in the gradient of the swirl.

Return to physical lengths. Let $(u_B,p_B)$ denote the flow
on $B\setminus C_B$. By Lemma~\ref{lem:torus} and the preceding
bounds, using also that the interfaces have total area $O(l^2)$,
\[
    |p_B-b_Q|+l|\nabla p_B|\lesssim m_Q,\qquad \norm{u_B}_\infty+l^{-2}|Du_B^0|(\R^3)\lesssim\sqrt{m_Q}.
\]
Since there are $O(h^{-3})$ steps in $Q$, we obtain
\eqref{eq:rodincrements} by summation,
\[
    \sum_{\Omega\ \mathrm{of}\ Q}|Du_\Omega^0|\leq\sum_{B\ \mathrm{of}\ Q}|Du_B^0|
              \lesssim h^{-3}l^2\sqrt{m_Q}=h^{-1}d_Q^2\sqrt{m_Q}.
\]

The swirl and the toroidal flow each have zero normal mass and
energy currents at their walls. Thus the rod has this property
also on its cavity walls. For momentum we include the cavity
stress and use the tensor on the full step
\begin{equation}\label{eq:fullstep}
    T_B=\begin{cases} u_B\otimes u_B+p_B\Id&\text{on }B\setminus C_B,\\
    S_{C_B}&\text{in }C_B.
    \end{cases}
    \qquad \int_B T_B:\nabla w\dd\mathbf{x}=\int_{\partial B}p_B n\cdot w\dd S .
\end{equation}
Here $n$ points out of $B$. Indeed the normal stresses agree
on the torus and cavity walls. The same holds on the common
disks of successive steps by \eqref{eq:cutlaw}.

The pressures on the shared disks can differ from $P$ by order
$m_Q$. Their contributions cancel when we add the steps of a rod.
To estimate each step separately we restore the reduction in
\eqref{eq:cutlaw}. On the entire boundary of the step let
\[
    g_B=p_B+l^{-2}A_i(t)\varphi(s),\qquad \mathbf{x}=y+te\in\partial B .
\]
On the exposed walls $W_B$, including terminal disks, $g_B=p_B$.
Indeed $s\geq1/2$ on the sides and shoulders, and $A_i$ vanishes
at both ends of a rod. On either narrow disk at $t_j$ we have
by \eqref{eq:cutlaw} and \eqref{eq:cutintegral}
\[
    g_B=p_j+b_1 h m_Q(s^2-1/8),\qquad \int_{r\leq\alpha l}(g_B-p_B)\dd y=A_i(t_j).
\]
Thus $g_B$ agrees for adjacent steps and is continuous also at
the rims. On each face we have $|g_B-p_k|+l\Lip g_B\lesssim hm_Q$
by \eqref{eq:stepchange} and \eqref{eq:widelaw}. The faces meet at
right angles or stay a distance $\gtrsim l$ apart. Hence by
\eqref{eq:scalarbound},
\begin{equation}\label{eq:wallerror}
    \norm{g_B-P}_{L^\infty(\partial B)}+l\Lip_{\partial B}(g_B-P)\lesssim h m_Q .
\end{equation}

For a rigid motion $w(\mathbf{x})=a+\omega\times \mathbf{x}$, symmetry in
\eqref{eq:fullstep} implies $\int_{\partial B}p_B n\cdot w\dd S=0$.
On each narrow disk $g_B-p_B$ is radial and $e\cdot w$ is affine.
Its value on the axis is independent of $t$, so
\[
    \int_{r\leq\alpha l}(g_B-p_B)e\cdot w\dd y=A_i(t_j)\,e\cdot w(\mathbf{x}_{ik}) .
\]
With normals $-e,e$ on the two disks, we obtain
\begin{equation}\label{eq:wallrigid}
    \int_{\partial B}g_B n\cdot w\dd S=\Delta A_{ik}\,e\cdot w(\mathbf{x}_{ik}).
\end{equation}

\subsection{Balancing the forces locally}
The new region is the disjoint union
\[
    O_+=E\cup\bigcup_B C_B,\qquad E=O\setminus\bigcup_B B .
\]
In $C_B$ take $S_+=S_{C_B}$. There $\rho_+=\dist_\infty(\,\cdot\,,C_B^c)$.
The cavity estimates in physical units yield
\[
    |S_+-b_Q\Id|\lesssim m_Q,\qquad |S_+-s(S_+)\Id|+\rho_+|\nabla S_+|
       \lesssim\frac{hm_Q}l\rho_+\lesssim\frac{N\rho_+}{R}.
\]
Thus $|S_+-S|\lesssim m_Q$ by \eqref{eq:cubebounds}, with the
required limit at the cavity wall.

It remains to construct $S_+$ in $E$. By \eqref{eq:fullstep},
\[
    \int_B(T_B-P\Id):\nabla w\dd\mathbf{x} =\int_B\nabla P\cdot w\dd\mathbf{x}+\int_{\partial B}(p_B-P)n\cdot w\dd S .
\]
Sum first on each rod, canceling shared cuts. Subtracting from
\eqref{eq:oldaction}, we see that \eqref{eq:iterationaction}
is equivalent to
\begin{equation}\label{eq:remainder}
    \int_E(S_+-P\Id):\nabla w\dd\mathbf{x}=\mu(w),\qquad \mu=\one_E\nabla P\dd\mathbf{x}+\sum_B(g_B-P)n_E\dd S\restr W_B ,
\end{equation}
where $n_E=-n$ points out of $E$. Only pressure differences occur.
By \eqref{eq:wallerror} and \eqref{eq:cubebounds},
\[
    \sum_B\int_{W_B}|g_B-P|\dd S\lesssim\sum_Q h^{-3}l_Q^2h m_Q =\sum_Q d_Q^2m_Q<\infty .
\]

We split $\mu$ into loads supported within $Cl$ of the individual
steps. Each load must have zero force and torque. At $\mathbf{x}=y+te$
the axial force density is $f_\nu=e\partial_t a_\nu$. The share
$\phi_i(y)f_\nu$ has the right magnitude for axis $i$, but acts
at distance $|y-y_i|$ from it. How do we correct its torque?

For a unit axial force at $\mathbf{x}$ add the transverse force $(y-y_i)/l$
at $\mathbf{x}+le$ and its opposite at $\mathbf{x}$. The resultant is unchanged
and the two torques about $\mathbf{x}_{ik}$ cancel,
\[
   (\mathbf{x}-\mathbf{x}_{ik})\times e+le\times\frac{y-y_i}{l}=0 .
\]
The work of the two additional forces on $w$ is
$(y-y_i)\cdot\delta_{le}w(\mathbf{x})/l$. Thus for the step $B$ on axis $i$
we take
\begin{equation}\label{eq:localmeasures}
\begin{aligned}
    \mu_B(w)={}&\int_{\partial B}(P-g_B)n\cdot w\dd S-\int_B\nabla P\cdot w\dd\mathbf{x}\\
        &+\int_{t_k}^{t_{k+1}}\int_{e^\perp}\phi_i(y)\partial_t a_\nu
        \left(e\cdot w+\frac{y-y_i}{l}\cdot\delta_{le}w\right)\dd y\dd t .
\end{aligned}
\end{equation}
For $w=a+\omega\times \mathbf{x}$ the expression in parentheses is
\[
   e\cdot w(\mathbf{x})+(y-y_i)\cdot(\omega\times e)=e\cdot w(\mathbf{x}_{ik}).
\]
Since $\diver w=0$, the divergence theorem, \eqref{eq:assigned}
and \eqref{eq:wallrigid} yield
\[
    \mu_B(w)=-\int_{\partial B}g_B n\cdot w\dd S+\Delta A_{ik}\,e\cdot w(\mathbf{x}_{ik})=0 .
\]

Both $\mathbf{x}$ and $\mathbf{x}+le$ are in $3Q$ since $\supp a_\nu\subset2Q$.
On $\supp\phi_i$ we have $|y-y_i|\lesssim l$ and
$|\delta_{le}w|\leq2\norm w_\infty$.
Thus \eqref{eq:scalarbound} and \eqref{eq:wallerror} imply
\[
    |\mu_B|(O)\lesssim l^2 h m_Q+l^3m_Q/d_Q\lesssim l^2h m_Q .
\]
The sum converges by \eqref{eq:cubebounds}. For arbitrary $w$
the extra forces cancel at both points, since
$\sum_i\phi_i(y)(y-y_i)=0$ by \eqref{eq:affineweights}.
The shared cuts cancel and the axial terms recover
$\sum_\nu f_\nu=\nabla P$ in $O$.
Recalling \eqref{eq:remainder}, we obtain
\begin{equation}\label{eq:canceled}
    \sum_B\mu_B(w)=\sum_B\int_{W_B}(P-g_B)n\cdot w\dd S+ \int_E\nabla P\cdot w\dd\mathbf{x}=\mu(w).
\end{equation}

\subsection{The geometry of the new exterior}
Each $\mu_B$ annihilates rigid motions. We know that
$\supp\mu\subset\overline E$ only after summing over all steps
in \eqref{eq:canceled}.
In fact $\sum_B|\mu_B|(O)\lesssim\sum_Qd_Q^2m_Q<\infty$,
so \eqref{eq:canceled} holds for bounded Borel tests on $O$.
We use a single average $\mathcal T$ and write
\[
 \mu(w)=\mu(w-\mathcal T w)+\sum_B\mu_B(\mathcal T w).
\]
Only the first term uses whole segments (Figure~\ref{fig:balls}).

\smallskip\noindent
\textbf{Uniform localization.}
Fix the separation and the rod profile. There are $c,C,h_*>0$
independent of $O$ with the following properties for $h\leq h_*$.
For $\mathbf{x}\in Q$, write $l=l_Q$. The kernel of \eqref{eq:average}
is supported on displacements satisfying
\[
 \begin{aligned}
 |v|&\leq Cl,\qquad \dist(\mathbf{x}+v,E^c)\geq cl, && \mathbf{x}\in O,\\
 \dist(\mathbf{x}+tv,E^c)&\geq ctl, && \mathbf{x}\in O\cap\overline E,\ 0<t\leq1.
 \end{aligned}
\]
Only $O(1)$ patches meet $\supp\mu_B$. We join their destination
balls inside $E$ by chains of $O(1)$ balls of radius $\sim l$,
with clearance $\gtrsim l$ and a ball of radius $\gtrsim l$ in
each successive overlap. The chains stay within $Cl$ of the
step and have bounded multiplicity over all steps.

To prove this, first work within a fixed multiple of $l$ of a step
of $Q$. All such neighborhoods used below fit in $4Q$ once $h_*$
is small enough, since the enclosures lie in $3Q$ and $l=hd_Q$.
Cubes with $3Q'$ meeting these neighborhoods have $10Q'$ meeting
$10Q$. Their scales differ by at most a factor of two and their
number is bounded. In these units the distance to $O^c$ is at least
$95/h$. In particular only the new walls enter the construction.

Use the solids with their cavities filled. Away from rims there
are plane and cylinder charts. At a rim the signed axial and radial
coordinates increasing into the fluid have a common increasing
direction, the bisector of their gradients at the rim. On a small
fixed ball both directional derivatives exceed $1/3$, since the
rim radius is bounded below in local units. The graph is a maximum
or minimum of two Lipschitz graphs in that direction. This covers
both angles. At a common cut the outer collars form one cylinder.
Separation of the enclosures and of distinct rims yields a common
chart radius and Lipschitz bound.

In a thin collar on both sides of the wall take a small ball of
displacements strictly in the cone of \eqref{eq:cone}. By shrinking
the collar and the origin and displacement balls, all endpoints
of one patch lie in a ball whose double lies in $E$ with a fixed
margin. The segment estimate is required only on the exterior
side, including the wall. Off the collar use short displacements in
$E$. For a patch strictly inside a solid displace transversely to a
ball just outside its enclosure. Separation allows a fixed positive
margin there too. No segment condition is needed for that patch.

Cover each $Q$ by a grid of balls of radius $\eta l_Q/2$,
with $\eta$ below the preceding margins. Take smooth cutoffs
$\zeta_i$ equal to one on these balls and supported in the
doubled balls. For a ball from $Q_i$ let $l_i=l_{Q_i}=h d_{Q_i}$
be the lattice spacing. Normalize over all cubes. By bounded
overlap and comparability of neighboring scales,
\[
 \chi_i=\frac{\zeta_i}{\sum_j\zeta_j},\qquad
 \sum_i\chi_i=1\quad\text{in }O,\qquad l_i|\nabla\chi_i|\lesssim1 .
\]
For translates $\psi_i$ of smooth probability bumps in the scaled
displacement balls let $\kappa_i=\tfrac12\Delta\psi_i$.
In physical units, integration by parts yields
\[
 K_{\mathbf{x}}(v)=\sum_i\chi_i l_i^{-5}\kappa_i(v/l_i)v,\qquad
 \int v\otimes K_{\mathbf{x}}(v)\dd v=\sum_i\chi_i\Id=\Id .
\]
Thus \eqref{eq:average} holds and
\[
 \int |v|^j|K_{\mathbf{x}}(v)|\dd v\lesssim l^{j-1},\quad j=1,2,\qquad |K_{\mathbf{x}}|+l|\nabla_{\mathbf{x},v}K_{\mathbf{x}}|\lesssim l^{-4}.
\]
In particular $\mathcal T w$ is a bounded test in the measure
identity above. The support in \eqref{eq:localmeasures} lies within
$Cl$ of its step, so only boundedly many grid balls meet it.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.97cm,y=.97cm,>=Latex,font=\small]
  \fill[flow!4] (-.64,-2.06) rectangle (11.85,2.06);
  \draw[dashed,gray] (.45,-1.44) rectangle (10.05,1.44);
  \filldraw[fill=flow!16]
    (1.17,-.36)--(2.19,-.36)--(2.19,-.72)--(4.23,-.72)--(4.23,-.36)
    --(6.27,-.36)--(6.27,-.72)--(8.31,-.72)--(8.31,-.36)
    --(9.33,-.36)--(9.33,.36)--(8.31,.36)--(8.31,.72)
    --(6.27,.72)--(6.27,.36)--(4.23,.36)--(4.23,.72)--(2.19,.72)
    --(2.19,.36)--(1.17,.36)--cycle;
  \draw[densely dashed] (5.25,-.36)--(5.25,.36);
  \draw[flow!40,dash pattern=on 1pt off 2pt] (.7,0)--(9.72,0);
  \draw[flow,thick] (6.7,1.44)--(10.05,1.44)--(10.05,-1.44)--(7.98,-1.44);
  \foreach \a/\b in {6.7/1.44,7.98/-1.44}
     {\draw[flow,fill=flow!12] (\a,\b) circle[radius=.31];
      \fill[flow] (\a,\b) circle[radius=1.35pt];}
  \draw[->,loss,densely dashed,thick] (5.25,0)--(6.7,1.44);
  \fill[loss] (5.25,0) circle[radius=1.7pt] node[left=2pt,fill=flow!16,inner sep=1pt] {$\mathbf{x}_1$};
  \draw[flow,->,thick] (7.3,-.72)--(7.98,-1.44);
  \fill[flow] (7.3,-.72) circle[radius=1.6pt] node[above] {$\mathbf{x}_2$};
  \node[left] at (6.35,1.75) {$\mathbf{y}_1$};
  \node[left] at (7.52,-1.76) {$\mathbf{y}_2$};
  \node[fill=flow!16,inner sep=1pt] at (3.17,0) {rod};
  \node at (.13,1.79) {$E$};
  \node[above] at (2.21,1.44) {enclosure};
  \draw[->] (10.95,.4) node[above] {path}--(10.05,.02);
\end{tikzpicture}
\caption{A section through the axis. At an interior point $\mathbf{x}_1$
of the rod we use only the average near $\mathbf{y}_1$. At a wall point
$\mathbf{x}_2$ we use the full segment formula. A path around the enclosure
joins the two balls in $E$.}
\label{fig:balls}
\end{figure}

For each step join the centers of its destination balls to one
of them. First move any center inside an enclosure radially out
to its side. If $a(\tau)$ is the radius of the full solid at axial
coordinate $\tau$, the squared distance to it is
\[
 \inf_\tau\big\{(t-\tau)^2+\max(0,r-a(\tau))^2\big\},
\]
where $r,t$ are the coordinates of the center. Take the infimum
over the closed axial interval of the rod and the larger radius
at a shoulder. This distance cannot decrease
during the move. On the axis beyond an end choose any radial ray.
Separation protects the path from the other solids.

The straight join of the adjusted points has length $O(l)$. Every
enclosure it meets has a step within $Cl$ of the original step,
even if the join only meets a cap. The transverse spacings and
step lengths thus give a bounded count. Each enclosure is convex.
Replace its intercepted chord on the surface by at most two cap
segments, an axial segment and a shorter circular arc. On a cylinder
of radius $a$ the resulting length is at most the chord length
plus $(2+\pi)a$. Its surface is at distance at least $2\alpha l'$
from its solid, where $l'$ is the local step length. The same
clearance from that solid holds outside the enclosure. Consequently
the paths have length at most $Cl$ and clearance at least $cl$.
Subdivide at spacing smaller than a quarter of a fixed admissible
ball radius and join the resulting chains to the destination balls.
This yields the asserted overlaps. Conversely a point of a cube
$Q'$ can lie in such a chain only for a step of comparable scale
within $Cl_{Q'}$. The same count bounds the multiplicity.

All the distances used to choose the patches and paths are now
fixed multiples of $l$. Decrease $h_*$ once so the whole
neighborhood of each step lies in $4Q$ in one Euclidean lift.
This includes $\mathbf{x}$ and $\mathbf{x}+le$ in \eqref{eq:localmeasures}, all
endpoint displacements and the connecting balls. A rigid motion
on that lift can be cut off outside the neighborhood. Thus the
calculation $\mu_B(\mathcal T w)=\mu_B(w)=0$ uses a single origin
for torque, even if the step crosses a period cut.

\subsection{Construction and estimate of the correction}
Return to physical units. By \eqref{eq:splitmeasure} the averaged
force has a smooth density $F_B$ on the destination balls. The
factor $v\otimes v$ contributes $O(l^2)$, so
\[
    \mu_B(\mathcal T w)=\int_E F_B\cdot w\dd\mathbf{x},\qquad \norm{F_B}_\infty+l\norm{\nabla F_B}_\infty
        \lesssim l^{-3}|\mu_B|(O)\lesssim\frac{h m_Q}{l}.
\]
This density annihilates rigid motions in the lift since
$\mathcal T w=w$ for such $w$. Applying \eqref{eq:interiorstress}
along the chains, in units of $l$, we obtain smooth symmetric
tensors $R_B$ with
\[
    \int_E R_B:\nabla w\dd\mathbf{x}=\mu_B(\mathcal T w),\qquad |R_B|+l|\nabla R_B|\lesssim h m_Q .
\]
Their supports are within $Cl$ of $\supp\mu_B$ and at distance
at least $cl$ from $E^c$. In particular they have bounded overlap.

For the remaining term $\mu(w-\mathcal T w)$ apply \eqref{eq:segments}
to $\mu$ in \eqref{eq:remainder}. Here it is essential to sum
\eqref{eq:canceled} first. All segments now lie in $E$ except
possibly at their origins and the volume density $\nabla P$ is
smooth across the artificial cuts. With $S_\mu$ as in \eqref{eq:segments},
let
\[
    S_+=P\Id+S_\mu+\sum_B R_B .
\]
The sum is locally finite. By Lemma~\ref{lem:segments},
\eqref{eq:wallerror} and \eqref{eq:cubebounds},
\[
    \norm{S_\mu}_{L^1(E)}+\sum_B\norm{R_B}_{L^1(E)} \lesssim\sum_Q h^{-3}l_Q^3 h m_Q=h\sum_Q d_Q^3m_Q<\infty .
\]
We can therefore sum the actions to obtain
\[
    \int_E(S_+-P\Id):\nabla w\dd\mathbf{x}=\mu(w-\mathcal T w)+\sum_B\mu_B(\mathcal T w)=\mu(w).
\]
This yields \eqref{eq:iterationaction} and $\diver S_+=0$ in $E$.

Fix $\mathbf{x}\in Q\cap E$ and let $r=\rho_+(\mathbf{x})/l$. Since $\rho_+\leq2l$
and the cavities are enclosed by rods, $r\sim\min\{1,\dist(\mathbf{x},E^c)/l\}$.
By \eqref{eq:scalarbound} and \eqref{eq:wallerror} the data in
local units satisfy
\[
    l|\nabla P|+l^2|\nabla^2P|+\norm{g_B-P}_\infty+l\Lip_{\partial B}(g_B-P)\lesssim h m_Q .
\]
Apply Lemma~\ref{lem:segments} patch by patch, including $\chi_i$
in the datum. We obtain $|S_\mu|+rl|\nabla S_\mu|\lesssim hm_Q$.
For small $r$ take a nearest wall point $\mathbf{x}_0\in W_B$.
The interior corrections vanish near $\mathbf{x}$ and the volume term
costs $O(rhm_Q)$ in this estimate. The exposed values $g_B-P$
agree at consecutive steps, so \eqref{eq:wallerror} holds on the
joined collar as well. Each localized datum thus oscillates by at
most $Crhm_Q$ within $Crl$ of $\mathbf{x}_0$. Take the chart margins fixed
before choosing the small threshold for $r$. All contributing
patches, including those with $\chi_i(\mathbf{x}_0)\ne0$, then use the
same local wall. The constants in \eqref{eq:freeze} sum to
$(g_B-P)(\mathbf{x}_0)\Id$ since $\sum_i\chi_i(\mathbf{x}_0)=1$.
Using $|P(\mathbf{x})-P(\mathbf{x}_0)|\lesssim rhm_Q$ yields
\[
    |S_+(\mathbf{x})-g_B(\mathbf{x}_0)\Id|+rl|\nabla S_+(\mathbf{x})|\lesssim h m_Q r .
\]
Thus the wall limit holds even at rims. For $r\gtrsim1$ the same
estimate holds with $P(\mathbf{x})$ in place of $g_B(\mathbf{x}_0)$ by the bounds
on $S_\mu,R_B$. In either case $|S_+-S|\lesssim m_Q$ by
\eqref{eq:cubebounds} and \eqref{eq:scalarbound}. Thus
\[
    |S_+-s(S_+)\Id|+\rho_+|\nabla S_+|\lesssim h m_Q r
         =\frac{Nlr}{R(c_Q)}\lesssim \frac{N\rho_+}{R(\mathbf{x})} .
\]
All constants are independent of the old boundary charts. This
completes the proof of Proposition~\ref{prop:step} and hence of
Theorem~\ref{thm:rectangle}.\qed

\section{Sharpness of the estimates and location of the energy transfer}\label{sec:sharp}

We return to the solution of Theorem~\ref{thm:rectangle} constructed
in Section~\ref{sec:channels}. There are four rectangles at which we
join a strip to a shear (Figure~\ref{fig:channels}). As in
Remark~\ref{rem:globalpressure}, let $\mathcal F$ be their union,
including the edges, on the unit torus.
All four junctions have velocity and pressure increments of the same
order. Only the stationary pseudo-shock at $\Sigma$ dissipates energy.

In \eqref{eq:spatialflux}--\eqref{eq:locallaws} the constants and
the threshold scale may depend on the solution, kernel and
exponent. The bounds are uniform in time, in the indicated tests
and at all smaller scales. For the slab in Theorem~\ref{thm:energy}
we write $r$ for the averaging length and reserve $\ell$ for the
slab width.

\subsection{The signed energy flux at a fixed time}
Let $\mu=a_*\mathcal H^2\restr\Sigma$ be the dissipation per unit
time in \eqref{eq:rectangle}. We will show that, uniformly for
$0\leq t\leq T$ and all sufficiently small $\ell>0$,
\begin{equation}\label{eq:spatialflux}
 \sup_{\norm f_{C^1}\leq1}\left|\int_{\T^3} f\Pi_\ell(u(t))\dd\mathbf{x}-\int_{\T^3} f\dd\mu\right|\sim\ell .
\end{equation}
Since $\norm{\Pi_\ell(u(t))}_1\lesssim1$ by \eqref{eq:cet}, density
of smooth tests in $C(\T^3)$ then yields weak convergence of measures
at every time, uniformly in $t$.

For the lower bound, the flux cannot place a fixed mass in a layer
much thinner than $\ell$. Indeed
\[
    \norm{\Pi_\ell(u)}_\infty\leq\norm{\nabla u_\ell}_\infty\norm{R_\ell(u,u)}_\infty
                      \lesssim\ell^{-1}\norm u_\infty^3 .
\]
Take $0\leq\chi\leq1$ smooth, supported in $(-1,1)$, with $\chi(0)=1$.
For $0<\eta<1$ let $f=\eta\ell\,\chi(y/(\eta\ell))$ in the lift
$|y|<1/2$. Then $\norm f_{C^1}\lesssim1$ and
\[
    \int_\Sigma f\dd\mu=\eta\ell\,\mu(\Sigma),\qquad \left|\int_{\T^3}f\Pi_\ell\dd\mathbf{x}\right|\lesssim\eta^2\ell .
\]
Taking $\eta$ small and fixed yields the lower bound.

For the upper bound we use \eqref{eq:weighted}. Apply its first
inequality to the two channels, the constant slab and the exterior.
For each of the first three pieces $v$ we have
\[
    \int W_h(v)^q\dd\mathbf{x}\leq (2\norm v_\infty)^q\norm{\delta_h v}_q^q\lesssim_q|h|,\qquad q>1
\]
by Proposition~\ref{prop:strip} and the slab estimate in
Section~\ref{sec:channels}. For the exterior use \eqref{eq:sumvel}
at exponent $2q$. Hence
\begin{equation}\label{eq:energyscale}
    \int_{\T^3} W_h(u)^q\dd\mathbf{x}\lesssim_q |h|,\qquad e,\ u\otimes u+p\Id\in B^{1/q}_{q,\infty},\qquad q>1.
\end{equation}
In particular we have
\[
    \int_{\T^3}|u|\,|\delta_hu|^2\dd\mathbf{x}\leq\int_{\T^3}W_h(u)^{3/2}\dd\mathbf{x}\lesssim |h|,\qquad
    \norm{\delta_h\partial_tu}_1\lesssim |h| .
\]
Indeed $|\delta_h u|^2\leq W_h(u)$, and $\partial_tu$ consists of
smooth profiles on fixed slabs, hence has bounded variation.

To see how this weight enters, write $\av{F}=\int\phi_\ell(Y)F(Y)\dd Y$
at each $\mathbf{x}$. Let $w(Y)=u(\mathbf{x}-Y)-u_\ell(\mathbf{x})$ be the fluctuation and
$k_\ell=e_\ell-|u_\ell|^2/2=\av{|w|^2}/2$ the energy lost by
averaging. Expanding the square in the last term below, we have
\[
    (eu)_\ell=\tfrac12 |u_\ell|^2u_\ell+R_\ell(u,u)u_\ell +\tfrac12\av{|w|^2 u(\mathbf{x}-Y)} .
\]
Subtracting the averaged energy balance \eqref{eq:defect} from
\eqref{eq:energyell}, we obtain
\[
   \Pi_\ell(u)-\phi_\ell*\mu=\partial_t k_\ell+ \diver\left(\tfrac12\av{|w|^2 u(\mathbf{x}-Y)}+(pu)_\ell-p_\ell u_\ell\right).
\]
Time continuity in spatial distributions extends the identity to
every $t$, with one-sided derivatives at $0,T$. Since $\av w=0$,
\begin{align*}
    \norm{\partial_t k_\ell}_1&=\norm{\av{w\cdot\delta_{-Y}\partial_t u}}_1
             \leq2\norm u_\infty\sup_{|h|\leq\ell}\norm{\delta_h\partial_tu}_1\lesssim\ell,\\
    \norm{(pu)_\ell-p_\ell u_\ell}_1&=\norm{\av{w\,\delta_{-Y}p}}_1
             \leq 2m_\ell(u)\sup_{|h|\leq\ell}\norm{\delta_h p}_{3/2}\lesssim\ell
\end{align*}
by Theorem~\ref{thm:rectangle} at exponents $3$ and $3/2$.
Finally Jensen's inequality and translation invariance yield
\begin{align*}
    \norm{\av{|w|^2 u(\mathbf{x}-Y)}}_1 &\leq\iint\phi_\ell(Y)\phi_\ell(Z)\int_{\T^3}|u|\,|\delta_{Y-Z}u|^2\dd\mathbf{x}\dd Y\dd Z\\
    &\lesssim\iint\phi_\ell(Y)\phi_\ell(Z)|Y-Z|\dd Y\dd Z\lesssim\ell .
\end{align*}
Testing the difference of the balances against $f$ and using
\[
    \left|\int_{\T^3} f(\phi_\ell*\mu)\dd\mathbf{x}-\int_\Sigma f\dd\mu\right|
         \leq\ell\norm{\nabla f}_\infty\,\mu(\Sigma)
\]
yields \eqref{eq:spatialflux}.

For each solution constructed in Theorems~\ref{thm:energy}
and~\ref{thm:smooth}, \eqref{eq:spatialflux} and
\eqref{eq:energyscale} hold with $\mu$ the sum of the prescribed
area measures per unit time. For the finitely many strips and
bends use Proposition~\ref{prop:angled} and
Lemma~\ref{lem:bend} at $q>1$. The traveling profiles and their
time derivatives have bounded variation after extension by zero.
Center the preceding test on a dissipative rectangle of mass
$m>0$. For $\eta$ small and fixed we have
\[
 \int f\dd\mu\geq m\eta r,\qquad
 \left|\int f\Pi_r\dd\mathbf{x}\right|\leq C_\phi\norm u_\infty^3\eta^2r
 \leq\tfrac12 m\eta r .
\]
Normalizing in $C^1$ yields the lower bound.

For the slab in Section~\ref{sec:affine} before adding the
stationary boxes, take $f=1$. For small $r$ the side wall calculation
in Section~\ref{sec:signed} yields the respective
absolute errors in \eqref{eq:spatialflux} and \eqref{eq:locallaws},
\[
 D_* \gamma_\phi\,r/\ell,\qquad D_* r/(2\ell),\qquad D_* r/(4\ell),
 \qquad
 \gamma_\phi=\iint\phi(Y)\phi(Z)|Y_3-Z_3|\dd Y\dd Z>0 .
\]
For $Y=\rho\e_2$ the pairs crossing the first inlet occupy volume
$\ell\rho$. One speed is comparable to $A$ and the other is
$O(v)$. Thus $\int W_Y(u)^q\dd\mathbf{x}/|Y|\gtrsim_q
\ell A^{2q}$ by \eqref{eq:thinrates}. The constants cannot
be made uniform in the slab parameters by decreasing the range
of averaging lengths.

\subsection{The local \texorpdfstring{$4/3$ and $4/5$}{4/3 and 4/5} laws}\label{sec:local-laws}
Which junction contributes to the signed moment in
Section~\ref{sec:channels}? We weight the first point of each pair
by a function $f\in C^1(\T^3)$. For $0<r<1/2$, $\omega\in\mathbb S^2$
let $w=\delta_{r\omega}u(t)$ and write
$\av{F}=(4\pi)^{-1}\int_{\mathbb S^2} F(\omega)\dd S(\omega)$.
The mixed and longitudinal moments are
\[
    M_f(t,r)=\av{\int_{\T^3} (\omega\cdot w)|w|^2 f\dd\mathbf{x}},\qquad
    N_f(t,r)=\av{\int_{\T^3} (\omega\cdot w)^3 f\dd\mathbf{x}}.
\]
Write
$\mu(f)=\int_{\T^3} f\dd\mu$ for the loss measured by $f$.
For the solutions constructed in Theorems~\ref{thm:rectangle}--\ref{thm:smooth},
uniformly in time as $r\to0$,
\begin{equation}\label{eq:locallaws}
    \sup_{\norm f_{C^1}\leq1}\left|\frac{M_f(t,r)}r+\frac43\mu(f)\right|\sim r,\qquad
    \sup_{\norm f_{C^1}\leq1}\left|\frac{N_f(t,r)}r+\frac45\mu(f)\right|\sim r .
\end{equation}
In particular a weight supported near any of the three conservative
junctions in Section~\ref{sec:channels} yields $M_f,N_f=O_f(r^2)$.
The same thin layer yields both lower bounds since
$|\delta_{r\omega}u|^3/r\leq8\norm u_\infty^3/r$ for every unit
vector $\omega$.

\subsubsection*{The energy balance at two points}
At independent points $\mathbf{x},\mathbf{z}$ let $a=u(t,\mathbf{x})$, $b=u(t,\mathbf{z})$,
$w=b-a$ and $p_{\mathbf{x}}=p(\mathbf{x})$, $p_{\mathbf{z}}=p(\mathbf{z})$. We have
\[
    \partial_t(a\cdot b)+\diver_{\mathbf{x}}\big((a\cdot b)a+p_{\mathbf{x}}b\big)
        +\diver_{\mathbf{z}}\big((a\cdot b)b+p_{\mathbf{z}}a\big)=0 .
\]
Indeed the two momentum equations act in different variables.
Subtract twice this identity from the balances for $|a|^2,|b|^2$
and use incompressibility. The currents for $|w|^2$ are
$|w|^2a-2p_{\mathbf{x}} w$ and $|w|^2b+2p_{\mathbf{z}} w$. Passing to coordinates
$\mathbf{x},Y=\mathbf{z}-\mathbf{x}$ changes the two gradients to $\nabla_{\mathbf{x}}-\nabla_Y,\nabla_Y$.
Since $\diver_Y(p_{\mathbf{x}} w)=0$ and $(\diver_{\mathbf{x}}-\diver_Y)(p_{\mathbf{z}} w)=0$,
\begin{equation}\label{eq:localbalance}
    \partial_t|w|^2+\diver_{\mathbf{x}}\big(|w|^2a+2(p_{\mathbf{z}}-p_{\mathbf{x}})w\big)
    +\diver_Y\big(|w|^2w\big)=-2\big(\mu(\mathbf{x})+\mu(\mathbf{x}+Y)\big).
\end{equation}
Here $\mu(\mathbf{x}+Y)$ acts on $f(\mathbf{x})$ as $\mu(f(\,\cdot-Y))$.
As for \eqref{eq:spatialflux} the identity holds in spatial
distributions at every time.

By the estimates for \eqref{eq:spatialflux} we have
\[
    \int_{\T^3}\big(\big|\partial_t(|w|^2)\big|+|a||w|^2+|p_{\mathbf{z}}-p_{\mathbf{x}}||w|\big)\dd\mathbf{x}\lesssim |Y| .
\]
Indeed use $2\norm w_\infty\norm{\delta_Y\partial_tu}_1$ for the first
term, \eqref{eq:energyscale} for the second and H\"older's inequality
with exponents $3/2,3$ for the third. Testing \eqref{eq:localbalance}
with $f(\mathbf{x})$ and a radial function of $Y$ yields, with $t$ fixed,
\[
    (r^2M_f)'=-4r^2\mu(f)+O(r^3\norm f_{C^1}) .
\]
Here the prime denotes the distributional derivative in $r$, and
we used $|\mu(f(\,\cdot-Y)-f)|\leq |Y|\norm{\nabla f}_\infty\mu(1)$.
Integration from zero yields the first upper bound in
\eqref{eq:locallaws}. Both moments are bounded and continuous in
$r$ by continuity of translations in $L^3$.

\subsubsection*{From the mixed moment to the longitudinal one}
We need one cancellation between opposite displacements. Let
$G=u^{\otimes3}$. We claim
\begin{equation}\label{eq:opposite}
    \norm{\delta_Y G+\delta_{-Y}G}_1\lesssim|Y| .
\end{equation}
On the rods even the first difference suffices, since
\[
    \sum_\Omega\norm{\delta_Y (u_\Omega^0)^{\otimes3}}_1
        \leq3|Y|\sum_\Omega\norm{u_\Omega}_\infty^2|Du_\Omega^0|\lesssim |Y|
\]
by \eqref{eq:sumvel}. Divide the remaining fluid at all strip
ends, including the cuts in the bends of Section~\ref{sec:bends}.
For these finitely many pieces the layer within $2|Y|$ of their
boundaries costs $O(|Y|)$. At distances between $s$ and $2s$,
$s\geq2|Y|$, we have $|\nabla^2G|\lesssim s^{-2}$ by
Propositions~\ref{prop:strip}, \ref{prop:angled}. For a passive
component in a bend use also $|\nabla\Psi|+s|\nabla^2\Psi|\lesssim1$
for the stream function. Taylor's formula yields
$O(|Y|^2s^{-2})$ on a layer of volume $O(s)$. Summing over dyadic
$s$ yields \eqref{eq:opposite}. The first difference alone would
cost $O(|Y|)$ on each layer.

For a smooth radial test $\psi(Y)$ supported in $|Y|<1/2$ let
$\partial_v=v\cdot\nabla_Y$, differentiating only the test.
Write $\iint$ for integration in $\mathbf{x},\mathbf{z}$ or equivalently in $\mathbf{x},Y$.
We have
\begin{equation}\label{eq:cubiclocal}
    \iint f(\mathbf{x})\partial_w^3\psi=\iint\nabla f(\mathbf{x})\cdot\big(b\,\partial_b^2\psi-3a\,\partial_w^2\psi\big).
\end{equation}
Indeed expand $(\partial_b-\partial_a)^3$. At fixed $\mathbf{x}$ the terms
with zero or one factor $b$ integrate to zero in $\mathbf{z}$ by periodicity
and $\diver_{\mathbf{z}} b=0$. For the other two integrate once in $\mathbf{x}$ at
fixed $\mathbf{z}$, using $\nabla_Y\psi=-\nabla_{\mathbf{x}}\psi$ and $\diver_{\mathbf{x}} a=0$.
In the term multiplying $a$ we may replace $\partial_b^2\psi$
by $\partial_w^2\psi$ since
$\int\partial_a\partial_b\psi\dd\mathbf{z}=\int\partial_a^2\psi\dd\mathbf{z}=0$.

The Hessian of $\psi$ is even with integral zero. Thus in the
first term on the right we may replace $b^{\otimes3}=G(\mathbf{x}+Y)$
by half the second difference in \eqref{eq:opposite}. For the
second use $\int |a||w|^2\dd\mathbf{x}\lesssim |Y|$. Hence
\[
    \left|\iint f(\mathbf{x})\partial_w^3\psi\right|\lesssim\norm{\nabla f}_\infty
             \int |Y|\,|\nabla^2\psi(Y)|\dd Y .
\]

For $g\in C_c^\infty(0,1/2)$ take
\[
    \phi(r)=-\int_r^{1/2}s g(s)\dd s,\qquad \psi(r)=-\int_r^{1/2}s\phi(s)\dd s .
\]
Near zero $\psi$ is a polynomial in $r^2$. For $r=|Y|>0$,
\[
    \nabla^2\psi=\phi\Id+gY\otimes Y,\qquad \partial_w^3\psi=3|w|^2(w\cdot Y)g+(w\cdot Y)^3g'/r .
\]
Since $\int r^3|\phi|\dd r\leq\tfrac14\int r^5|g|\dd r$, spherical
integration yields
\[
    \left|\int\big(3r^3M_f g+r^4N_f g'\big)\dd r\right|\lesssim
           \norm{\nabla f}_\infty\int r^5|g|\dd r .
\]
Thus $(r^4N_f)'=3r^3M_f+O(r^5\norm{\nabla f}_\infty)$.
Integration from zero yields the second upper bound in
\eqref{eq:locallaws}.

For $f=1$ write $M=M_1$, $N=N_1$ and $D=\mu(1)=-E'(t)$.
By \eqref{eq:localbalance} and \eqref{eq:cubiclocal}, we have exactly
\begin{equation}\label{eq:twopoint}
    (r^2M)'=-r^2\big(4D+\partial_t\av{\norm{\delta_{r\omega}u}_2^2}\big),\qquad
    (r^4N)'=3r^3M .
\end{equation}
The first identity is the KHM relation averaged over space and
directions (see Eyink \cite[Section~3.1.2]{Ey24}). The second
follows from incompressibility. Thus only the change of the mean
squared increment can affect the two signed laws at positive separation.

\goodbreak
\begin{samepage}
\subsection{The oscillations at an end of the strip}
Let $\mathbf{x}_0$ lie in the relative interior of any of the four rectangles.
We take $R>0$ small enough that $B_{2R}(\mathbf{x}_0)$ meets only the stationary
strip near that end and the constant part of the adjacent shear. For
a displacement $h=(h_1,h_2,h_3)$ write $r=(h_1^2+h_2^2)^{1/2}$.

\begin{proposition}\label{prop:lower}
Let $f=a_1 u_1+a_2 u_2+c p$ with $a=(a_1,a_2)\in\R^2$,
$c\in\R$ and $|a|^2+c^2=1$. There is a constant $\kappa>0$ such
that for $|h|\leq R$ and $0<r\leq\kappa R$ we have
\begin{equation}\label{eq:lower}
    \int_{B_R(\mathbf{x}_0)}|\delta_h f|^q\dd\mathbf{x}\sim_q
    \begin{cases}
          R^2r & 1<q<\infty,\\
          R^2r(1+\log(R/r)) & q=1 .
    \end{cases}
\end{equation}
The bounds are uniform in $(a,c)$, the direction of $h$ and time.
For $r=0$ the increments vanish. None of these functions admits a
one-sided approximate limit from the strip at $\mathbf{x}_0$.
\end{proposition}
\end{samepage}

\begin{proof}
We work before the fixed rescaling \eqref{eq:rescale}. Since $f$ is
independent of $z$ in $B_{2R}(\mathbf{x}_0)$, we may discard $h_3$. Within
distance $2r$ of the junction we use boundedness. In a layer at
distance between $b$ and $2b$, $b\geq2r$, the gradient bound of
Proposition~\ref{prop:strip} yields $|\delta_h f|\lesssim r/b$.
Summing over dyadic $b$, we obtain
\[
    \int_{B_R(\mathbf{x}_0)}|\delta_h f|^q\dd\mathbf{x} \lesssim_q R^2\left(r+\sum_{2r\leq b\leq2R} b(r/b)^q\right).
\]
For $q>1$ the first layer dominates. At $q=1$ each layer costs $R^2r$.

We show that every row with $Cr\leq\ell_n\leq c_0R$ contributes
the corresponding lower bound. We use only the flow around one
vortex. Its circulation detects the vorticity inside. In the
surrounding annulus the pressure gradient has angular frequency
one and the strain has frequency two.

In pair coordinates \eqref{eq:rotation} write $v,p$ for the velocity
and pressure. Around the positive core use the disk coordinates
and rescaled fields
\[
    \zeta=c_++\eps z,\qquad U(z)=\eps v(\zeta),\qquad P(z)=\eps^2(p(\zeta)-B_0).
\]
Write $z=\rho e_r$, $e_r=(\cos\theta,\sin\theta)$, $e_\theta=Je_r$
with $J(x,y)=(-y,x)$. Recall the incident velocity $A_+$ of
Section~\ref{sec:cores}. By \eqref{eq:pairF}, on $2\leq\rho\leq3$
we have as $\delta,\eps\to0$,
\[
    U_2+\ii U_1=\eps A_+(z)+\gamma_+\sum_{j\geq1}m_{+,j}z^{-j}\to z^{-1},\qquad
    P=-\tfrac12|U|^2\to-\frac1{2\rho^2}.
\]
Here $a$ is fixed and $(d_+,d_-,\kappa)$ stays in the common
small bounded neighborhood of \eqref{eq:datapair}. In particular
the physical loads scale with $\delta^4$. The convergence holds
in $C^1$ uniformly over the sites and these scaled data. Indeed
$E_i\to1$ by \eqref{eq:incident}, so $\gamma_+\to1$ and the
moments in \eqref{eq:coremoments} converge to those of a circular
vortex. The series and its derivatives converge normally for
$\rho>3/2$, also for the patches of Appendix~\ref{app:patches}.
For the increment estimates we now fix sufficiently small
\emph{positive} sizes and use the resulting physical load range.

Take a trace-free matrix $M=S+dJ$, $S=S^t$, and $b\in\R^2$.
Since $U\to e_\theta/\rho$, on the annulus we have
\[
    M:\nabla U+b\cdot\nabla P\to\frac{b_1\cos\theta+b_2\sin\theta}{\rho^3}
              -2\frac{S_{12}\cos2\theta-S_{11}\sin2\theta}{\rho^2}.
\]
On the whole disk the divergence theorem yields
\[
    \int_{\rho<3}(M:\nabla U+b\cdot\nabla P)\dd A=\int_{\rho=3}(U\cdot M n+P b\cdot n)\dd S
      \to\int_0^{2\pi}e_\theta\cdot M e_r\dd\theta=2\pi d .
\]

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,line width=.57pt,
    rim/.style={draw=flow!58!black,line width=.62pt}]
  \foreach \x/\title in {0/{Circulation},5.2/{Pressure gradient},10.4/{Strain}}{
    \node[font=\small\bfseries] at (\x,2.22) {\title};
  }
  \fill[flow!6] (0,0) circle[radius=1.5];
  \draw[rim] (0,0) circle[radius=1.5];
  \foreach \ang in {0,60,...,300}{
    \draw[flow,line width=1.32pt,-{Latex[length=2.1mm]}]
      (\ang:1.50) arc[start angle=\ang,delta angle=38,radius=1.50];
  }
  \draw[black!55,densely dashed] (0,0) circle[radius=1];
  \node at (0,.19) {$\rho<3$};
  \node[flow] at (0,-.27) {disk};
  \foreach \x/\m in {5.2/1,10.4/2}{
    \begin{scope}[shift={(\x,0)}]
      \pgfmathtruncatemacro{\last}{2*\m-1}
      \foreach \j in {0,...,\last}{
        \pgfmathsetmacro{\th}{180*\j/\m}
        \pgfmathtruncatemacro{\parity}{mod(\j,2)}
        \ifnum\parity=0\def\ink{flow}\def\sgnlabel{+}\else
                         \def\ink{loss}\def\sgnlabel{-}\fi
        \foreach \i in {-16,...,15}{
          \pgfmathsetmacro{\startangle}{\th+\i*5.625/\m}
          \pgfmathsetmacro{\stopangle}{\th+(\i+1)*5.625/\m}
          \pgfmathtruncatemacro{\strength}{8+52*cos((\i+.5)*5.625)}
          \path[draw=\ink!\strength,fill=\ink!\strength,line width=.28pt]
             (\startangle:1) -- (\startangle:1.50)
             arc[start angle=\startangle,end angle=\stopangle,radius=1.50]
             -- (\stopangle:1)
             arc[start angle=\stopangle,end angle=\startangle,radius=1] -- cycle;
        }
        \node[font=\normalsize\bfseries] at (\th:1.26) {$\sgnlabel$};
      }
      \draw[rim] (0,0) circle[radius=1] (0,0) circle[radius=1.5];
      \node at (0,0) {$2\leq\rho\leq3$};
    \end{scope}
  }
  \node[flow] at (0,-2.12) {disk integral $\to 2\pi d$};
  \node at (5.2,-2.12) {$\displaystyle\frac{\cos\theta}{\rho^3}$};
  \node at (10.4,-2.12) {$\displaystyle\frac{\cos 2\theta}{\rho^2}$};
\end{tikzpicture}
\caption{The five tests near a positive vortex. The disk integral
detects $d$ in $M=S+dJ$. On the annulus the first angular harmonics
detect $b$ and the second detect $S$. We show the two cosine modes.
Rotating the patterns counterclockwise by $\pi/2$ and $\pi/4$,
respectively, yields the sine modes.}
\label{fig:angularmodes}
\end{figure}

By orthogonality, the four sine and cosine tests on the annulus
recover $b_1,b_2,S_{12},S_{11}$ in the limit. The disk integral
recovers $d$ (Figure~\ref{fig:angularmodes}). By uniform convergence
for $|M|+|b|=1$, returning to pair coordinates on
$D_+=\{|\zeta-c_+|\leq3\eps\}$ we obtain for small sizes
\begin{equation}\label{eq:strain}
    \int_{D_+}|M:\nabla v+b\cdot\nabla p|\dd A\gtrsim |M|+\eps^{-1}|b| .
\end{equation}

For a unit vector $e$ in the plane write
\[
    \partial_e(a\cdot v+cp)=M:\nabla v+b\cdot\nabla p,\qquad
    M=a\otimes e-\tfrac12(a\cdot e)\Id,\quad b=ce .
\]
Since $|S|^2=|a|^2/2$, the annulus alone suffices in \eqref{eq:strain}
for these derivatives. Rotations and reflections preserve the bound.
The fixed rescaling \eqref{eq:rescale} multiplies $a,c$ by
$\sigma,\sigma^2$ and changes only the constants.

Now fix the two small sizes. Write $f_i$ for the linear combination
in pair coordinates. For $|k|$ sufficiently small the annulus
$2\eps\leq|\zeta-c_+|\leq3\eps$ and its translate stay
away from the core. Taylor's formula there yields
\[
    \int_{D_+}|\delta_k f_i|\dd A\geq |k|\int_{2\eps\leq|\zeta-c_+|\leq3\eps}|\partial_{k/|k|} f_i|\dd A-C|k|^2\gtrsim |k| .
\]
Hence $\int_{D_+}|\delta_k f_i|^q\dd A\gtrsim_q|k|^q$ by H\"older's
inequality.

Row $n$ lies at distance comparable to $H\ell_n$ from the end.
Its horizontal spacing is comparable to $\ell_n$ and the pair
length is $r_i\sim\delta\ell_n$. For $\ell_n\leq c_0 R$ with $c_0$
small, we can fit at least $c'R/\ell_n$ disjoint copies of $D_+$
times a vertical interval of length $c'R$ inside $B_R(\mathbf{x}_0)$.
For $\ell_n\geq Cr$ with $C$ large, the displacement in each
copy has length $r/r_i\ll1$. Thus
\begin{align*}
    \int_{B_R(\mathbf{x}_0)}|\delta_h f|^q\dd\mathbf{x} &\gtrsim_q\sum_{Cr\leq\ell_n\leq c_0R}\frac R{\ell_n}\,R\,(\delta\ell_n)^2
                             \left(\frac r{\delta\ell_n}\right)^q\\
    &\gtrsim_q R^2\sum_{Cr\leq\ell_n\leq c_0R}\ell_n(r/\ell_n)^q .
\end{align*}
For $\kappa$ small the smallest length is comparable to $r$,
and there are $\sim1+\log(R/r)$ lengths. This yields \eqref{eq:lower}.

All the disks used for the lower bound lie on the strip side.
Write $B_R^+$ for this half-ball, $\mathbf{y}$ for projection onto the
junction plane and $s$ for distance into the strip. Take
$h=(\kappa R/4)n$, where $n$ points normally into the strip.
This translation preserves $\mathbf{y}$. Thus for every measurable function
$g$ of $\mathbf{y}$ the same disks at radius $R/2$ yield
\begin{equation}\label{eq:againstconstant}
    R^3\lesssim\int_{B_{R/2}^+}|\delta_h f|\dd\mathbf{x}\leq2\int_{B_R^+}|f(\mathbf{y},s)-g(\mathbf{y})|\dd\mathbf{x} .
\end{equation}
Taking $g$ constant excludes a one-sided approximate limit since
$f$ is bounded.
\end{proof}

\subsubsection*{Measuring the loss in a small ball}
Take a weight $\eta$ supported in $B_R(\mathbf{x}_0)$ with
$\norm\eta_\infty+R\norm{\nabla\eta}_\infty\leq1$. For
$0<\ell\leq\kappa R$ the local laws yield
\[
   \left|\frac{M_\eta(t,\ell)}\ell+\frac43\mu(\eta)\right|+
   \left|\frac{N_\eta(t,\ell)}\ell+\frac45\mu(\eta)\right|\lesssim R\ell .
\]
Indeed $u$ is stationary in $B_{2R}(\mathbf{x}_0)$. For $|Y|\leq\ell$,
\eqref{eq:lower} at $q=2$ for velocity and pressure bounds the
integral of the absolute value of the spatial current in \eqref{eq:localbalance}
over $B_R(\mathbf{x}_0)$ by $CR^2|Y|$. The same bound holds in
\eqref{eq:opposite} since the layers now have volume $O(R^2s)$.
Finally $\mu(B_{2R}(\mathbf{x}_0))\lesssim R^2$. Multiplying these three
bounds by $\norm{\nabla\eta}_\infty$, with the additional $|Y|$
for translation of the measure, yields the claim as above.
For the normalized weight $f$ of Section~\ref{sec:channels}
the same bound holds up to a constant depending on the profile.
Then $\mu(f)=a_*R^2\one_\Sigma(\mathbf{x}_0)$, as claimed there.

\subsubsection*{Traces at the junction}
The rescaled field cannot approach a step across any other plane
through $\mathbf{x}_0$ either. Both half-balls would meet the constant shear
in positive volume, forcing both values to equal the same constant.

Even a profile depending on the thickness of the collar cannot
approximate $f$ there. Let $A$ be a rectangle compactly contained
in the interior of the junction. For small $R$ we can fit
$\gtrsim|A|/R^2$ disjoint half-balls of radius $R$ in
$A\times(0,R)$ with centers on the junction. Summing
\eqref{eq:againstconstant} yields
\[
    \inf_{g\in L^1(A)}\frac1{R|A|}\int_0^R\int_A|f(\mathbf{y},s)-g(\mathbf{y})|\dd\mathbf{y}\dd s\gtrsim1 .
\]
In particular $f$ has no strong trace in parallel collars.

For fixed $R$ and planar $h$, \eqref{eq:lower} also implies
\[
    \frac{\norm{\delta_h f}_{L^q(B_R)}}{|h|^{1/3}}\gtrsim_{q,R}|h|^{1/q-1/3},\quad q>1,\qquad
    \frac{\norm{\delta_h f}_{L^1(B_R)}}{|h|}\to\infty .
\]
Thus at every time $f$ lies outside $B^{1/3}_{q,\infty}$ for $q>3$
and outside the closure of smooth fields at $q=3$. The last limit
excludes bounded variation near the junction.

\subsubsection*{Strain and vorticity}
Which linear combinations of the first derivatives are measures?
Write $v=(u_1,u_2)$ and take planar derivatives. By incompressibility
we may discard the trace of any coefficient matrix. For a real
matrix $M$ of order two and $b\in\R^2$ let
\[
    g=M:\nabla v+b\cdot\nabla p,\qquad \tr M=0,\qquad |M|+|b|=1 .
\]
On the strip side of the ball we claim that
\begin{equation}\label{eq:derivativetail}
    |B_R^+\cap\{|g|>\lambda\}|\sim R^2/\lambda,\qquad \lambda\geq C/R.
\end{equation}
The upper bound follows from $|g|\lesssim1/s$ by
Proposition~\ref{prop:strip}. For the lower bound return to pair
coordinates. By \eqref{eq:strain} and the derivative bounds for
the fixed sizes,
\[
    \int_{D_+}|g|\dd A\gtrsim1,\qquad \norm g_{L^\infty(D_+)}\lesssim1 .
\]
In particular $|g|\geq c$ on an area at least $c$ for a
fixed $c>0$. Rotations, reflections and velocity reversal preserve
the bounds. The fixed rescaling \eqref{eq:rescale} changes only the
normalization of the coefficients.

In the strip each derivative acquires the factor $r_i^{-1}$.
Choose $\ell_n\sim c'/\lambda$ with $c'$ small enough that
$c/r_i>\lambda$. Counting disks as in \eqref{eq:lower} yields
\[
    |B_R^+\cap\{|g|>\lambda\}|\gtrsim\frac R{\ell_n}\,R\,(\delta\ell_n)^2
                         \gtrsim R^2/\lambda .
\]
For every $\Lambda>C/R$ we conclude that
\[
    \int_{B_R^+}|g|\dd\mathbf{x}\gtrsim R^2\int_{C/R}^{\Lambda}\frac{\dd\lambda}{\lambda}
       =R^2\log(\Lambda R/C)\to\infty .
\]
Since $g$ is classical inside the strip, no locally finite measure
across the junction can restrict to $g$ there.

\subsection{Where the pressure increments concentrate}
We first record an estimate that also applies to the energy
transfer. For a coordinate plane $P$ on the torus and $a>1$ we have
weakly as measures
\begin{equation}\label{eq:normalbound}
    \frac1r\left(1+\frac{\dist(\mathbf{x},P)}r\right)^{-a}\dd\mathbf{x} \to\frac2{a-1}\mathcal H^2\restr P .
\end{equation}
Indeed write $\mathbf{x}=\mathbf{y}+rt n$, with $\mathbf{y}\in P$, $n$ a unit normal and
$|rt|<1/2$. Use dominated convergence in $t$ and
$\int_\R(1+|t|)^{-a}\dd t=2/(a-1)$.
For a finite union of planes the density on the left is bounded
by the sum of the individual densities.

Fix $q>1$ and a unit direction $e$. Let $e_0$ be the length of
its projection on the $(x,y)$ plane. By Theorem~\ref{thm:rectangle},
the measures $\nu_r=r^{-1}|\delta_{re}p|^q\dd\mathbf{x}$ have uniformly
bounded mass. Every weak limit $\nu$ as $r\to0^+$ satisfies
\begin{equation}\label{eq:pressuremeasure}
    c_q e_0\,\mathcal H^2\restr\mathcal F \leq\nu\leq C_q e_0\,\mathcal H^2\restr\mathcal F .
\end{equation}
Take $\alpha=(1+1/q)/2$. Boundedness and Remark~\ref{rem:globalpressure} yield
\[
    \frac1r|\delta_{re}p|^q\lesssim_q\frac1r\left(1+\frac{\dist(\mathbf{x},\mathcal F)}r\right)^{-\alpha q}.
\]
Hence $\supp\nu\subset\mathcal F$. Enlarging $\mathcal F$ to the two
planes containing it and using \eqref{eq:normalbound} we obtain
$\nu\lesssim_q\mathcal H^2\restr\mathcal F$. In particular the
edges carry no mass.

To recover the factor $e_0$, take $f\geq0$ continuous on $\mathcal F$
with support in the relative interior of one rectangle. For small $R$ and $\mathbf{x}_0\in\supp f$,
\eqref{eq:lower} with planar displacement of length $re_0$ yields
\[
   \nu_r(B_R(\mathbf{x}_0))\sim_q e_0 R^2,\qquad 0<r<\kappa R.
\]
Both sides vanish for $e_0=0$. By Fubini's theorem,
\[
   \int_{\mathcal F} f(\mathbf{y})\frac{\nu_r(B_R(\mathbf{y}))}{\pi R^2}\dd\mathcal H^2(\mathbf{y})
       =\int_{\T^3}\frac1{\pi R^2}\int_{\mathcal F\cap B_R(\mathbf{x})}f(\mathbf{y})\dd\mathcal H^2(\mathbf{y})\dd\nu_r(\mathbf{x}).
\]
The inner average is continuous in $\mathbf{x}$ since spheres meet the
planes in zero area. As $R\to0$ it tends uniformly to $f$ on
$\mathcal F$ by the support condition. Passing first to the chosen
limit $\nu$ and then taking $R\to0$ yields \eqref{eq:pressuremeasure}.

\subsection{Velocity jumps away from the ends}
By Proposition~\ref{prop:step} the rods fill almost all of $D$ in
the stationary region,
\[
    \left|D\setminus\bigcup_\Omega\Omega\right|\leq|O_n|\leq(1-c)^n|D|\to0 .
\]
In each rod the pure swirls are smooth through the axis by
\eqref{eq:cutlaw} and \eqref{eq:widelaw}. There are only finitely
many torus and cavity walls per rod. Interior regularity in
\eqref{eq:toruspsi} yields smoothness inside the tori. By
Proposition~\ref{prop:strip} the channels are smooth off the
junctions. Thus $u,p$ are jointly smooth on a fixed open
region of full spatial measure.

Let $\mathcal J$ consist of the faces of the channels and the constant
slab away from $\mathcal F$, the outer and cavity walls of each
rod and its internal torus walls. Count each interface once and
omit the edges. Orient each face by a unit normal $n$ from its minus side to its
plus side and denote the velocity difference by $[u]=u^+-u^-$.

At a channel or slab wall the exterior fluid is either at rest
or its velocity tends to zero by Proposition~\ref{prop:pressure}. The same holds on the unfilled
side of each new wall, including a cavity wall. Indeed if a rod
is inserted at step $j-1$ and $\mathbf{y}$ lies on such a wall, then
$\mathbf{y}\in\partial O_j$ and \eqref{eq:remaining} yields
\[
    |V|^2\lesssim N_j\frac{\rho_j}{R}\leq N_j\frac{|\mathbf{x}-\mathbf{y}|}{R}\to0\quad\text{as }\mathbf{x}\to \mathbf{y},\quad \mathbf{x}\in O_j .
\]
On internal torus walls we use both traces from
Section~\ref{sec:swirl}. In all cases $[u]\cdot n=0$.

\goodbreak
\begin{samepage}
\begin{proposition}\label{prop:jumps}
Let $u$ be the velocity constructed in Section~\ref{sec:channels}.
\begin{enumerate}
\item Let $q>2$, $|e|=1$ and let $f$ be continuous with support
disjoint from $\mathcal F$. At every time we have the absolutely
convergent formula
\begin{equation}\label{eq:jumpmeasure}
    \lim_{r\to0^+}\frac1r\int_{\T^3} f|\delta_{re}u|^q\dd\mathbf{x} =\sum_{S\in\mathcal J}
         \int_S f|[u]|^q|e\cdot n|\dd\mathcal H^2.
\end{equation}
\item For $\ell_j\to0^+$ and $t_j\in[0,T]$, every weak limit $\nu$
of $|\Pi_{\ell_j}(u(t_j))|\dd\mathbf{x}$ satisfies
\begin{equation}\label{eq:absflux}
    \mu\leq\nu\leq C\mathcal H^2\restr\mathcal F .
\end{equation}
\end{enumerate}
\end{proposition}
\end{samepage}

\begin{proof}
Retain the channels, the constant slab and finitely many whole
rods, taking $v=u$ there and $v=0$ elsewhere. Away from $\mathcal F$
we have locally
\[
    Dv=\nabla v\dd\mathbf{x}+\sum_{S\in\mathcal J}([v]\otimes n)\,\mathcal H^2\restr S ,
\]
where $\nabla v$ is the classical gradient on the open pieces.
Indeed each retained rod has finitely many pieces with Lipschitz
velocity up to the walls. Integration by parts on each piece
yields the formula and locally bounded variation. On each retained
face $[v]=[u]$ by the vanishing exterior trace. On every omitted
face $[v]=0$.

\subsubsection*{Directional increments}
Fix $t$ and write $D_ev=(Dv)e$. For any bounded Borel field $g$
supported in a fixed compact subset of $\T^3\setminus\mathcal F$
and $r$ small enough,
\begin{equation}\label{eq:jumpdiff}
    \frac1r\int g\cdot\delta_{re}v\dd\mathbf{x} =\int_0^1\int g(\mathbf{y}-\theta re)\cdot\dd D_ev(\mathbf{y})\dd\theta .
\end{equation}
For smooth $g$ both sides equal
$-\int_0^1\int v(\mathbf{y})\cdot\partial_e g(\mathbf{y}-\theta re)\dd\mathbf{y}\dd\theta$.
Equality of the finite measures allows Borel tests. Take
$g=f|\delta_{re}v|^{q-2}\delta_{re}v$. For $0<\theta<1$ we have
\[
    \delta_{re}v(\mathbf{y}-\theta re)\to
    \begin{cases}
       0&\text{at interior points},\\
       \sgn(e\cdot n)[v](\mathbf{y})&\text{on a regular face with }e\cdot n\ne0 .
    \end{cases}
\]
The surface part of $D_ev$ has density $(e\cdot n)[v]$. Thus
dominated convergence in \eqref{eq:jumpdiff} yields \eqref{eq:jumpmeasure}
for $v$, including the factor $|e\cdot n|$.

\subsubsection*{Absolute energy flux}
At a wall it is the fluctuation of the normal velocity that
enters the energy flux (compare Figure~\ref{fig:sheetinlet}).
Indeed let $K$ be compact away from
$\mathcal F$ and write $R=R_\ell(v,v)$. Convolving the two
parts of $Dv$ separately, for $\mathbf{x}\in K$ and $\ell$ small we obtain
\begin{equation}\label{eq:wallflux}
    |\Pi_\ell(v)|\leq |R|(\phi_\ell*|\nabla v|)
       +\sum_{S\in\mathcal J}\int_S\phi_\ell(\mathbf{x}-\mathbf{y})
        |[v](\mathbf{y})|\,|R(\mathbf{x})n(\mathbf{y})|\dd\mathcal H^2(\mathbf{y}).
\end{equation}
For $\mathbf{x}=\mathbf{y}+\ell Z$, $|Z|\leq1$, we have $R(\mathbf{x})\to0$ at each
interior point $\mathbf{y}$. At a regular face point $\mathbf{y}$ take $n=n(\mathbf{y})$.
Since $v^+(\mathbf{y})\cdot n=v^-(\mathbf{y})\cdot n$, the covariance satisfies
\[
    |R(\mathbf{x})n|\leq2\norm v_\infty\operatorname*{ess\,sup}_{\mathbf{w}\in B_{2\ell}(\mathbf{y})}|(v(\mathbf{w})-v^-(\mathbf{y}))\cdot n|\to0 .
\]
Integrating \eqref{eq:wallflux}
on $K$ and changing variables $\mathbf{x}=\mathbf{y}+\ell Z$, we use
$|R|\leq2\norm v_\infty^2$ and dominated convergence against
$\phi(Z)\dd Z\dd|Dv|(\mathbf{y})$ on a compact neighborhood of $K$.
Thus $\int_K|\Pi_\ell(v)|\dd\mathbf{x}\to0$.

Every weak limit of $|\Pi_\ell(v)|\dd\mathbf{x}$ is thus supported on
$\mathcal F$. Each closed terminal rectangle has a neighborhood disjoint
from the retained rods. For $\mathbf{x}$ in this neighborhood let $s$ be its distance
to the union of its plane and the two lateral planes. If $s>2\ell$,
then $|\nabla v|\lesssim1/s$ on $B_\ell(\mathbf{x})$ by
Proposition~\ref{prop:strip}. By the increment formulas preceding
\eqref{eq:cet} and boundedness for $s\leq2\ell$,
\[
    |\Pi_\ell(v)|\lesssim
     \begin{cases}\ell^2/s^3 & s>2\ell,\\ \ell^{-1} & s\leq2\ell\end{cases}
          \ \lesssim\frac1\ell(1+s/\ell)^{-3}.
\]
By \eqref{eq:normalbound} the limit is bounded by a constant
times area on the rectangle. The lateral planes meet it only
along edges of zero area. The neighborhood can depend on the
retained rods, while the constant is independent of them.

\subsubsection*{Passing to all rods}
By \eqref{eq:sumvel}, $v\to u$ in $B^{1/q}_{q,\infty}$ for every
$q>2$, uniformly in time since the omitted part is stationary.
For \eqref{eq:jumpmeasure}, H\"older's inequality yields
\begin{align*}
    \frac1r\int|f|\,\big||\delta_{re}u|^q-|\delta_{re}v|^q\big|\dd\mathbf{x}
    &\leq\frac{q\norm f_\infty}r\norm{\delta_{re}(u-v)}_q
           \big(\norm{\delta_{re}u}_q+\norm{\delta_{re}v}_q\big)^{q-1}\\
    &\lesssim_q\norm f_\infty\norm{u-v}_{B^{1/q}_{q,\infty}} .
\end{align*}
On the outer and internal walls of each rod,
$|[u]|^q\leq(2\norm{u_\Omega}_\infty)^{q-1}|[u]|$.
Thus the absolute contribution of all rod walls is bounded by
\[
    2^{q-1}\norm f_\infty\sum_\Omega\norm{u_\Omega}_\infty^{q-1}|Du_\Omega^0|<\infty
\]
by \eqref{eq:sumvel}. This yields \eqref{eq:jumpmeasure}.

Finally pass to a subsequence with $t_j\to t$ and take $v$ at
time $t$. For $B=B^{1/3}_{3,\infty}$, continuity and \eqref{eq:cet}
yield
\[
    \limsup_{j\to\infty}\norm{\Pi_{\ell_j}(u(t_j))-\Pi_{\ell_j}(v)}_1
       \lesssim\norm{u(t)-v}_B .
\]
Testing against nonnegative continuous functions and then including
all rods yields the upper bound in \eqref{eq:absflux}. The lower
bound follows from the signed limit \eqref{eq:spatialflux}.
\end{proof}

\section{Prescribing the kinetic energy in a thin slab}\label{sec:affine}

In Theorem~\ref{thm:energy} the prescribed loss per unit time is
$D_*=(E_0-E_1)/T$. We want to keep this loss fixed as the width
$0<\ell\leq\ell_0$ of the rectangle and the speed $v$ in the
stationary region decrease independently.

Consider an incoming shear with normal speed $b>0$ and a large
tangential speed of order $A$. The stationary strip can transmit
tangential momentum of order $v^2$ per unit area. To match this
flux and lose energy at rate $D_*$ we want
\[
    bA\sim v^2,\qquad \ell b A^2\sim D_*\quad\implies\quad A\sim\frac1{\ell v^2},\qquad b\sim\ell v^4 .
\]
How can such a fast shear have bounded energy? Only a length $bT$
enters the strip during $[0,T]$, with energy of order
$\ell bTA^2\sim E_0-E_1$ (see Figure~\ref{fig:energyprofile} for
$b=1$). We start with a slightly longer portion and let the excess
pass through the inlet before starting the clock.

We use this choice of time interval also in
Sections~\ref{sec:limits} and~\ref{sec:returns}. Suppose
$\widetilde E(\tau)=\widetilde E(0)-D_*\tau$ for $0\leq\tau\leq T'$
with $\widetilde E(0)\geq E_0$ and $\widetilde E(T')\leq E_1$.
Then
\begin{equation}\label{eq:window}
    t_*=\frac{\widetilde E(0)-E_0}{D_*}\in[0,T'-T],\qquad
    \widetilde E(t_*+t)=E_0-D_*t,\quad 0\leq t\leq T.
\end{equation}
For $T'=E_0/D_*$ we need only check the final energy, since
$\widetilde E(0)=E_0+\widetilde E(T')$.

\subsection{A stationary region with two open ends}
We use the stationary region of Section~\ref{sec:channels} here
and in Section~\ref{sec:limits}. Let $B=2H$ and let $J\subset\R$
be a bounded open interval. In $\T\times(0,B)\times J$ take the
two strips over intervals $J_1,J_2$ with disjoint closures in $J$.
Use Proposition~\ref{prop:angled}, allowing reflections, half turns
and constant rescalings $(u,p)\mapsto(\lambda u,\lambda^2 p)$.

In strip $i$ let mass and momentum match $(w_{i,+},c_i,0)$ at
$y=0$ and $(w_{i,-},c_i,0)$ at $y=B$, at pressure zero. Here
$c_i$ may have either sign. In \eqref{eq:holetransport} and
\eqref{eq:boxmoment} we now have
\[
    f(z)=\sum_{i=1}^2 c_i(w_{i,+}-w_{i,-})\one_{J_i}(z),\qquad J_y=c_i^2\quad\text{at both ends of strip }i .
\]
Thus the torque still vanishes and we need only require
$\int_J f\dd z=0$. The remaining faces have pressure zero as
before. We use Proposition~\ref{prop:pressure} and extend by zero
outside the box.

The circular walls are fixed by Proposition~\ref{prop:angled}.
For widths and gaps in a compact subinterval of $(0,\infty)$,
the observation after \eqref{eq:initialbound} and a finite cover
yield a common initial bound $N_0$. The exceptional curves in
\eqref{eq:integrable} have bounded length. Thus before velocity
rescaling, for $q>2$ and $r>1$,
\[
    \norm u_\infty+\norm p_\infty\lesssim1,\qquad \int\big(|\delta_Yu^0|^q+|\delta_Yp^0|^r\big)\dd\mathbf{x}\lesssim_{q,r}\min\{1,|Y|\}.
\]
Here extension by zero across the open ends costs only a boundary
layer of volume $O(|Y|)$.

\subsection{What a small pressure requires at the inlet}
Suppose a constant velocity $u_{\rm in}=(U,a)$ at zero pressure,
$a\geq0$, enters a stationary planar strip at $y=0$. Let $V=(W,N)$ denote
the velocity in a collar $\T\times(0,\rho)$ without holes and
$\av{\cdot}$ the volume average there. Assume that the three
currents are divergence free in the collar and that across the
inlet mass and momentum match while the energy flux drops by $d$
per unit area. Testing \eqref{eq:boundary} with functions of $y$
alone, the fluxes integrated in $x$ are constant for almost every
height. Thus on every such collar and also on almost every
horizontal section, with brackets denoting the respective average,
\begin{equation}\label{eq:inletlaws}
\begin{aligned}
    \av N&=a,\qquad \av{NW}=aU,\qquad \av{N^2+p}=a^2,\\
    2d&=a(U^2+a^2)-\av{N(W^2+N^2+2p)} .
\end{aligned}
\end{equation}
By the normal momentum balance and \eqref{eq:pressurework},
\[
    \sigma^2:=\av{(N-a)^2}=-\av p,\qquad 2d=-\av{N|V-u_{\rm in}|^2}-2\av{(N-a)p} .
\]
Let $P$ bound $|p|$ and let $m>0$ bound $|V|$. The tangential
momentum flux forces motion in both directions when $|U|>m$
and $a>0$. Indeed $a|U|\leq m\av{|N|}$, so that
\[
    2\av{(\pm N)_+}=\av{|N|}\pm a\geq a(|U|/m\pm1),\qquad
    \sigma^2\geq\av{|N|}^2-a^2\geq a^2(U^2/m^2-1).
\]
At the fast inlet used below and in Section~\ref{sec:returns}
we have $a=o(m)$, $aU\sim m^2$ and $P\lesssim m^2$. Thus $U/m\to\infty$ and
\begin{equation}\label{eq:opposed}
    \av{(\pm N)_+}\sim m,\qquad -\av p=\sigma^2\sim m^2,\qquad
    \av{p(W-U)}=U\sigma^2+O(m^3)\sim Um^2 .
\end{equation}
Indeed $|\av{pW}|\leq mP$. Since $|N|\leq m$, each sign occurs
at speeds $\gtrsim m$ on a fixed fraction of every collar.

How is energy lost when the pressure is so small? The last average
in \eqref{eq:opposed} involves the \emph{tangential} velocity.
The pressure work in the incoming frame is only
$|\av{(N-a)p}|\lesssim m^3$. The two streams carry relative
kinetic energy in opposite directions. By \eqref{eq:inletlaws},
\[
\begin{aligned}
   \av{(\pm N)_+|V-u_{\rm in}|^2}&\sim mU^2,\\
   \av{N|V-u_{\rm in}|^2}&=aU^2-2U\av{NW}+O(m^3)=-aU^2+O(m^3).
\end{aligned}
\]
Thus the net transport of relative kinetic energy is towards
the inlet even though $\av N=a>0$. By \eqref{eq:pressurework},
$d=aU^2/2+O(m^3)$ and $aU^2\sim Um^2\gg m^3$.

\subsubsection*{If all the fluid crosses in one direction}
Assume only \eqref{eq:inletlaws} and $N\geq0$. How much can we lose
with a given pressure variation $\Delta=\operatorname*{ess\,sup} p-\operatorname*{ess\,inf} p$
on the strip side? Let $j$ be the excess mass flux carried by
the faster fluid and $\lambda$ its area fraction. Thus
\[
    j=\av{(N-a)_+}=\av{(a-N)_+}\leq a(1-\lambda),\qquad \lambda=\av{\one_{\{N>a\}}}.
\]
By \eqref{eq:pressurework} we have
\[
    d+\tfrac12\av{N(N-a)^2}\leq\av{(a-N)p}\leq j\Delta .
\]
If $j=0$ then $d\leq0$. Otherwise Jensen's inequality on $\{N>a\}$
yields
\[
    \av{N(N-a)^2}\geq\frac{aj^2}\lambda+\frac{j^3}{\lambda^2}
       \geq\frac{j^3}{\lambda^2(1-\lambda)}\geq\frac{27}4j^3 .
\]
Consequently, regardless of $U$,
\[
    d\leq j\Delta-\tfrac{27}8j^3\leq\tfrac{4\sqrt2}{27}\Delta^{3/2}.
\]
The constant is optimal for the flux balances alone. For $\Delta>0$
take $W=U$, $a=2\sqrt{2\Delta}/3$ and
\[
   (N,p)=(0,2\Delta/9),\quad (\sqrt{2\Delta},-7\Delta/9)
     \quad\text{with weights }1/3,\;2/3.
\]
Then $\av p=-4\Delta/9=a^2-\av{N^2}$. Both states have Bernoulli
value $U^2/2+2\Delta/9$, so $d=a(a^2/2-2\Delta/9)$ attains the
bound. Thus at fixed $d>0$, a sufficiently small pressure variation
forces some fluid to move back towards the inlet.

\subsubsection*{The cost in tangential speed}
How large must $U$ be? We remove one power of $U$ from
\eqref{eq:pressurework} by centering at $\bar V=\av V$.
Indeed by \eqref{eq:inletlaws},
\[
    \bar V-u_{\rm in}=(\av W-U,0),\qquad \av{N(V-u_{\rm in})}=(0,\sigma^2).
\]
Their scalar product vanishes. Hence
\begin{align*}
    2d&=\av{N(u_{\rm in}-V)\cdot(V-\bar V)}-2\av{(N-a)p}\\
       &=-a\av{|V-\bar V|^2}+\av{(N-a)\big((u_{\rm in}-V)\cdot(V-\bar V)-2p\big)} .
\end{align*}
Since $\av{|V-\bar V|^2}\leq m^2$ and $\sigma^2\leq P$, Cauchy's inequality yields
\begin{equation}\label{eq:pressurecost}
    2d+a\av{|V-\bar V|^2}\leq\sigma\big((|u_{\rm in}|+m)m+2P\big)\leq\sqrt P\big((|U|+2m)m+2P\big).
\end{equation}
In particular, for $d=D_*/\ell$, $m\lesssim v$, $P\lesssim v^2$
and $v$ small, \eqref{eq:pressurecost} and tangential momentum yield
\[
    D_*/\ell\lesssim v^2|U|+v^3,\qquad a|U|\leq m^2\quad\implies\quad
    |U|\gtrsim\frac1{\ell v^2},\qquad a\lesssim\ell v^4 .
\]
The following construction attains both orders.

\subsection{The two speeds in the return flows}
\begin{proof}[Proof of Theorem~\ref{thm:energy}]
Translate the $z$ coordinate so that $z_0=0$. Besides the channel
of width $\ell$ we use a second channel of width $\alpha\ell$
to balance the horizontal force. Take $0<\alpha\leq1$ so small that
\[
    K=[-\alpha\ell_0,(1+5\alpha)\ell_0]\subset I
\]
in the lift of $I$ containing $[0,\ell_0]$. We keep $\alpha$ fixed.

We use \eqref{eq:physical} at exit speed $S=v$ in each channel.
The first strip will absorb tangential momentum $fv^2$ per unit
area and the second must supply $fv^2/\alpha$. By \eqref{eq:throughwork}
the second can do this without loss by reversing the tangential
velocity. Thus we first choose $w_0>0$ small and let
\[
    c_0=\sqrt{1-w_0^2},\qquad f=2\alpha c_0w_0,\qquad f/\alpha<\epsilon_* .
\]
Here $\epsilon_*$ is from Proposition~\ref{prop:angled}.

Let $c>0$ be the normal component of the first exit direction and
$w=\sqrt{1-c^2}$. Denote the two normal speeds by $b,b_0$ and the
extra tangential speed at the first inlet by $A$. We need
\begin{equation}\label{eq:plugspeeds}
    b=vc,\qquad b_0=vc_0,\qquad bA=fv^2,\qquad A=vf/c .
\end{equation}
The data in \eqref{eq:physical} are therefore
\[
\begin{array}{c|ccc|c}
 &\text{normal speed }a&\text{inlet }U&\text{outlet }\gamma& f_+\\ \hline
 \text{first}&b&vw+A&vw&f\\
 \text{second}&b_0&-vw_0&vw_0&-f/\alpha .
\end{array}
\]
The total force vanishes since $\ell bA=2\alpha\ell b_0vw_0$.
By \eqref{eq:throughwork} the only loss is at the first inlet.
Per unit area we require
\begin{equation}\label{eq:ploss}
    \frac{D_*}{\ell}=bA\left(vw+\frac A2\right)=fv^3\left(w+\frac f{2c}\right).
\end{equation}
On $0<c<1/2$ the right hand side decreases strictly from infinity
to a fixed multiple of $v^3$. This determines $c$ uniquely for
$v$ small, uniformly in $\ell$. Since
$2c(D_*-\ell fv^3w)=\ell f^2v^3$, we have
\begin{equation}\label{eq:thinrates}
    c\sim\ell v^3,\qquad b\sim\ell v^4,\qquad A\sim\frac1{\ell v^2},\qquad \ell b A^2\sim 1 .
\end{equation}

We next choose the number $L$ of periods in $x$ so that the
width $h=L\ell$ in the stationary construction stays comparable
to its length $B=2H$. Let
\[
    L=\lceil(4B+1)/\ell\rceil,\qquad B/L<1/4,\qquad 4B+1\leq h<4B+2 .
\]
Use the intervals
\[
    J=(-\alpha h,(1+3\alpha)h),\qquad J_1=(0,h),\qquad J_2=((1+\alpha)h,(1+2\alpha)h).
\]
Since the widths and gaps range over a compact subinterval of
$(0,\infty)$, the preceding bounds yield $|u|\lesssim v$ and
$|p|\lesssim v^2$ throughout the stationary region.

Divide all lengths by $L$ and repeat the period in $x$ exactly
$L$ times. On the unit torus the stationary region now occupies
\[
    0<y<B/L,\qquad -\alpha\ell<z<(1+3\alpha)\ell ,
\]
with volume $O(\ell^2)$ and first channel width $h/L=\ell$.
The fluxes per unit area are unchanged. Figure~\ref{fig:box} shows
the two returns and the flux $Q(z)$ of horizontal momentum through
a section of the stationary region at height $z$, as in
\eqref{eq:holetransport}.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1.04cm,font=\small,>=Latex]
  \fill[flow!12] (-3.85,.55)--(-1.96,1.45)--(-1.96,2.22)--(-3.85,2.98)--cycle;
  \foreach \q in {.55,1.45,2.22,2.98}{
    \draw[gray!75,densely dotted] (-3.85,\q)--(-.06,\q);
  }
  \draw[gray,densely dashed] (-1.96,0)--(-1.96,1.45);
  \draw[->] (-3.85,0)--(-1.04,0);
  \draw[->] (-3.85,0)--(-3.85,3.64) node[above] {$z$};
  \draw[flow,line width=1.12pt] (-3.85,0)--(-3.85,.55)--(-1.96,1.45)--(-1.96,2.22)
    --(-3.85,2.98)--(-3.85,3.53);
  \node[above] at (-2.36,3.64) {$Q(z)$};
  \node[below] at (-3.85,-.04) {$0$};
  \node[below] at (-1.96,-.04) {$bA\ell$};
  \fill[flow!8] (0,0) rectangle (2.3,3.6);
  \draw (0,0) rectangle (2.3,3.6);
  \foreach \a/\d in {.55/1.45,2.22/2.98}{
    \fill[flow!18] (0,\a) rectangle (2.3,\d);
    \fill[flow!4] (2.3,\a) rectangle (11,\d);
    \fill[flow!8] (.94,\a) rectangle (1.36,\d);
    \draw (.94,\a)--(0,\a)--(0,\d)--(.94,\d)--cycle;
    \draw (1.36,\a)--(11,\a)--(11,\d)--(1.36,\d)--cycle;
    \draw[flow,dashed] (2.3,\a)--(2.3,\d);
  }
  \fill[loss!12] (8.91,.57) rectangle (10.98,1.43);
  \draw[loss,densely dashed] (8.91,.55)--(8.91,1.45);
  \draw[loss,line width=1.5pt] (0,.55)--(0,1.45);
  \draw[loss,line width=1.5pt] (11,.55)--(11,1.45);
  \draw[flow,->] (4.27,.90)--(6.42,.90) node[midway,above] {$b$};
  \draw[flow,->] (4.27,2.48)--(6.42,2.48) node[midway,above] {$b_0$};
  \node at (3.29,1) {$vw$};
  \node at (9.95,1) {$vw+A$};
  \node at (3.29,2.60) {$vw_0$};
  \node at (9.95,2.60) {$-vw_0$};
  \node[left] at (0,1) {$\ell$};
  \node[left] at (0,2.60) {$\alpha\ell$};
  \draw[flow,densely dashed,thick,->] (1.15,.63)--(1.15,2.90);
  \node[above] at (1.15,3.64) {stationary};
  \node[above] at (6.65,3.64) {transport of the shears};
  \node[below] at (0,-.04) {$0$};
  \node[below] at (2.3,-.04) {$B/L$};
  \node[below] at (11,-.04) {$1$};
  \draw[<->] (8.91,.21)--(11,.21) node[midway,below] {$b(s-\tau)$};
  \draw[->] (5.25,-.32)--(6.79,-.32) node[right] {$y$};
\end{tikzpicture}
\caption{The dashed arrow follows the upward flux $Q(z)$ of $x$
momentum through the holes. The solid arrows indicate normal
speeds. The other velocities are tangential. The shaded portion
has length $b(s-\tau)$ at time $\tau$ and clears the inlet at time
$s$. The two thick segments coincide on the torus.}
\label{fig:box}
\end{figure}

\subsubsection*{The length of the fast portion}
On the unit torus we write the return interval as $-1+B/L<y<0$.
Take a smooth nondecreasing cutoff $\chi$ equal to zero on
$(-\infty,-1]$ and to one on $[0,\infty)$. Fix a transition time
$\eta>0$ with $4D_*\eta<E_1$. We take
\[
    T'=E_0/D_*,\qquad s=T'+\eta,\qquad 0\leq\tau\leq T' .
\]
Thus a fast portion of initial length $bs$ will still have
length $b\eta$ at time $T'$. In the first and second
returns take, respectively,
\begin{equation}\label{eq:longreturns}
\begin{aligned}
    u&=\big(vw+A\chi((y/b+s-\tau)/\eta),b,0\big),\\
    u&=\big(vw_0(1-2\chi(4(y-b_0\tau)+1)),b_0,0\big).
\end{aligned}
\end{equation}
The pressure vanishes throughout the return interval, with the
fluid at rest outside the channels. The two transitions lie in
\[
    [-b(s-\tau+\eta),-b(s-\tau)],\qquad [b_0\tau-1/2,b_0\tau-1/4] .
\]
By \eqref{eq:thinrates}, for $v$ small we have $b(s+\eta)<1-B/L$
and $b_0T'<1/8$. Thus the prescribed end velocities persist on
collars of positive width throughout $[0,T']$.
On each return $(\partial_\tau+u_2\partial_y)u=0$. Summing the weak
equations as in Section~\ref{sec:channels} and using \eqref{eq:ploss},
we obtain the dissipation in \eqref{eq:energy}.

Let $G$ be the first cutoff in \eqref{eq:longreturns}, extended
by zero outside the first return, including the restriction to
$0<z<\ell$. For any integer $j\geq2$ the transition contributes
a time $I_j$ to the integral of $G^j$ in units of $\ell b$,
\[
    I_j=\eta\int_{-1}^0\chi(r)^j\dd r,\qquad \int_{\T^3}G^j\dd\mathbf{x}=\ell b(s-\tau+I_j),\qquad 0\leq I_j\leq\eta .
\]
Apart from $AG\e_1$ the velocity is $O(v)$ on volume $O(\ell)$.
The mean $m=\int_{\T^3}u\dd\mathbf{x}$ is constant in time by the momentum
equation and satisfies
\[
    m\cdot\e_3=0,\qquad |m|\lesssim\ell v+\ell b A\lesssim\ell v .
\]
Here the exterior flow has zero mean. To cancel $m$ take a smooth
probability density $\varphi$ compactly supported in $(0,1)$ and
add the stationary shear
\[
    -\frac m{\alpha\ell}\,\varphi\left(\frac{z-(1+4\alpha)\ell}{\alpha\ell}\right)
\]
extended periodically. Its support is in a free slab inside
$\T^2\times K$, its pressure is zero and its energy is
$|m|^2\norm\varphi_2^2/(2\alpha\ell)\lesssim\ell v^2$.

Denote by $u_{\rm slow}=u-AG\e_1$ the
velocity left after removing the fast part from the flow of zero
mean. For each integer $k\geq0$, \eqref{eq:longreturns} yields
\[
\begin{array}{ll}
    \norm{\partial_\tau^k u_{\rm slow}}_\infty\lesssim_k v, &|\supp\partial_\tau^k u_{\rm slow}|\lesssim\ell,\\
    \norm{\partial_\tau^k G}_\infty\lesssim_k 1, &|\supp\partial_\tau^k G|\lesssim\ell b .
\end{array}
\]
The energy of $u_{\rm slow}$ is $O(\ell v^2)$, and the mixed term is
$O(\ell b A v)=O(\ell v^3)$. Since $\ell b A^2/2=D_*-\ell f w v^3$
by \eqref{eq:ploss}, we obtain
\begin{equation}\label{eq:plugenergy}
    \widetilde E(\tau)=\tfrac12\ell b A^2(s-\tau+I_2)+O(\ell v^2)=D_*(s-\tau+I_2)+O(\ell v^2).
\end{equation}
The local energy balance fixes the slope at $-D_*$. Since
\[
    \widetilde E(T')=D_*(\eta+I_2)+O(\ell v^2)\leq2D_*\eta+O(\ell v^2)<E_1
\]
for $v$ small, we obtain \eqref{eq:energy} by \eqref{eq:window}.
Henceforth we evaluate both returns at
\begin{equation}\label{eq:duration}
    \tau=t_*+t,\qquad t_*=\widetilde E(T')/D_*,\qquad s-t_*=E_0/D_*-I_2+O(\ell v^2).
\end{equation}

\subsubsection*{Upper bounds for pressure and velocity}
Only the stationary region contributes to the pressure. Summing
the $L$ periods after dilation costs $L\cdot L^{-3}=L^{-2}\sim\ell^2$.
The original displacement is $LY$. Thus for $1<r<\infty$,
\begin{equation}\label{eq:pincrement}
    \int_{\T^3}|\delta_Yp|^r\dd\mathbf{x}\lesssim_r v^{2r}\ell^2\min\{1,|Y|/\ell\}.
\end{equation}
Together with $|p|\lesssim v^2$ on volume $O(\ell^2)$ this yields
$\norm p_{B^{1/r}_{r,\infty}}\lesssim_r v^2\ell^{1/r}$.

For $q>2$ we claim that uniformly in time
\begin{equation}\label{eq:thinvelocity}
    \norm{u(t)}_\infty\sim A,\qquad \norm{u(t)}_{B^{1/q}_{q,\infty}}\sim_q A\ell^{1/q}
             \sim\frac{\ell^{1/q-1}}{v^2}.
\end{equation}
For the velocity in the stationary region extended by zero we use
\eqref{eq:pincrement} at $r=q$ with $v^q$ in place of $v^{2r}$. The cutoff $G$ has
variation two in $y$ for $0<z<\ell$, including the jump at the
inlet. Its support in $y$ has length $O(b)$ and the interval
indicator in $z$ has variation two. Since $b\lesssim\ell$,
\[
    \int_{\T^3}|\delta_Y(AG)|^q\dd\mathbf{x}\lesssim_q A^q(\ell|Y_2|+b|Y_3|)
       \lesssim_q A^q\ell |Y| .
\]
The sum $R$ of the remaining shears has size $O(v)$ in $L^\infty$
and in total variation. Hence
\[
    \norm{\delta_Y R}_q^q\leq(2\norm R_\infty)^{q-1}|Y|\,|DR|(\T^3)\lesssim_q v^q |Y| .
\]
Since $v^q\lesssim A^q\ell$ and $\norm u_q^q\lesssim_q\ell(v^q+bA^q)$,
the upper bounds follow.

\subsubsection*{Translations across the inlet}
Let $0<\rho<\min\{b\eta,H/(2L)\}$ and $Y=\rho\e_2$. Translation by $Y$
takes $\Omega_\rho=\T\times(-\rho,0)\times(0,\ell)$ from the
constant shear $(U,b,0)$ at zero pressure to the first strip.
Here $U=vw+A\sim A$ and $bU=bvw+fv^2\sim v^2$. We apply
\eqref{eq:opposed} with $a=b$ and $m=Cv$. By Jensen's inequality
and the speed bound in the strip, for $r>1$ we have
\[
    \frac1{\rho\ell}\int_{\Omega_\rho}|\delta_Yp|^r\dd\mathbf{x}\geq|\av p|^r\gtrsim_r v^{2r},\qquad
    |\delta_Yu|\geq U-m\gtrsim A\quad\text{on }\Omega_\rho .
\]
This completes \eqref{eq:thinvelocity} and the pressure estimates
of Theorem~\ref{thm:energy}. Moreover, for $r=q/(q-1)$,
\begin{equation}\label{eq:crossproduct}
\begin{aligned}
 D_* &\sim \ell A v^2\sim \ell\av{p(W-U)} =\frac1\rho\int_{\Omega_\rho}\delta_Yp\,\delta_Yu_1\dd\mathbf{x}\\
     &\leq \frac1\rho\int_{\T^3}|\delta_Yp|\,|\delta_Yu|\dd\mathbf{x}
      \leq \norm p_{B^{1/r}_{r,\infty}}\norm{u(t)}_{B^{1/q}_{q,\infty}} \lesssim_q D_* .
\end{aligned}
\end{equation}
At $q=3$ the decay of the critical pressure norm is thus exactly
offset by the growth of the critical velocity norm.

\subsubsection*{Translations inside the strip}
Do we see pressure differences of the same size without crossing
the inlet? Let $Y=\rho\e_2$ with $0<\rho<\min\{\ell,H/(32L)\}$.
Choose the nominal height
$h=H2^{-n}/L$ of a row with $16\rho\leq h<32\rho$. Between this
row and the next one, $5h/8\leq y\leq7h/8$ lies outside the cores.
By \eqref{eq:opposed} on each section and \eqref{eq:curvature},
the horizontal mean $\bar p(y)=\int_\T p\dd x$ satisfies
\[
    -\bar p''(y)\gtrsim v^2/h^2,\qquad 0<z<\ell .
\]
For $|y-3h/4|\leq\rho$ it follows that
\[
    2\bar p(y)-\bar p(y+\rho)-\bar p(y-\rho)=-\int_{-\rho}^\rho(\rho-|s|)\bar p''(y+s)\dd s\gtrsim v^2 .
\]
Integrating and applying Jensen's inequality, we obtain
\begin{equation}\label{eq:insidepressure}
    \int_0^\ell\int_{3h/4-2\rho}^{3h/4+\rho}\int_\T|\delta_Yp|^r\dd x\dd y\dd z\gtrsim_r \rho\ell v^{2r}.
\end{equation}
Thus the upper bound in \eqref{eq:pincrement} is attained in order
even by comparing two points in the same irrotational gap.

For fixed $\ell,v$ the transitions stay away from the junctions,
so smooth dependence on time in the stated norms follows as in
Section~\ref{sec:channels}. For $j\geq1$ we also have, uniformly
in $\ell,v$,
\[
    \sup_{0\leq t\leq T}\norm{\partial_t^j u(t)}_2^2 \lesssim_j A^2\ell b+\ell v^2\lesssim1 .
\]
Here we used the support and derivative bounds for $u_{\rm slow}$ and $G$.
\end{proof}

\subsubsection*{A remark on the pressure exponent}
Why does the exponent $2/3$ appear in \eqref{eq:crossproduct} for
$q=3$? Taking the divergence of \eqref{eq:euler} and using
$\diver u=0$, we obtain for any constant velocity $a\in\R^3$
\[
    -\Delta p=\sum_{i,j=1}^3\partial_i\partial_j\big((u_i-a_i)(u_j-a_j)\big).
\]
The freedom to subtract $a$ suggests that two velocity increments
should enter the estimate of a pressure increment. For pressure
of zero spatial mean, the double regularity theorem of
Colombo, De Rosa and Forcella \cite[Theorem~1.1(i)]{CDF20} implies
\[
    u\in L^3_t B^{1/3}_{3,\infty}\quad\implies\quad p\in L^{3/2}_t B^{2/3}_{3/2,\infty}.
\]
Subtracting the spatial mean of $p$ leaves the pressure increments
in \eqref{eq:crossproduct} unchanged.

\subsection{Pressure and kinetic energy in long holes}
What if we used more periods $L$ with the same planar strips,
width $\ell$ and momentum change $bA$? The holes would be longer
relative to their diameter. We show that this forces a larger
pressure and a higher energy cost inside the holes.

At height $z$ the entire stationary region has section
$C=\T\times(0,B/L)$. Apply \eqref{eq:holetransport} after dilation
and repetition in $x$. The horizontal momentum flux $Q$ starts at
zero and has slope $bA$ in the first channel and $-bA/\alpha$
in the second. Thus for almost every $0<z<\ell$,
\[
    Q(z)=\int_C u_1u_3\dd x\dd y=bAz,\qquad \int_C(u_3^2+p)\dd x\dd y=0 .
\]

In $D_\ell=C\times(0,\ell)$ let $\Omega$ be the union of the
cylinders inside the holes. Since $u_3=0$ outside $\Omega$ in
$D_\ell$, the holes carry all of $Q$ with zero net mass and energy
flux. In particular
\[
    \int_\Omega |u|^2\dd\mathbf{x}\geq2\int_0^\ell Q(z)\dd z=bA\ell^2 .
\]
For long holes we gain a factor $L\ell$ by taking a first moment.
Let $\xi(x,y)$ be smooth, vanish near $y=0,B/L$ and satisfy
\[
    |\xi|\lesssim1/L,\qquad \nabla_{x,y}\xi=(1,0)\quad\text{on the cross sections of }\Omega .
\]
In each lift subtract from $x$ its mean over the section and
multiply by a cutoff supported in a slightly larger neighborhood,
keeping the supports disjoint.

Let $M$ be the first moment of the vertical stress on a section.
Testing momentum by $\xi\phi(z)\e_3$ for $\phi\in C_c^\infty(0,\ell)$
yields
\[
    M(z)=\int_C\xi(u_3^2+p)\dd x\dd y,\qquad M'(z)=\int_C (u_1\xi_x+u_2\xi_y)u_3\dd x\dd y=Q(z)=bAz .
\]
Since the vertical stress has mean zero, with $p_-=\max\{-p,0\}$
we obtain
\[
    L|M(z)|\lesssim\int_C|u_3^2+p|\dd x\dd y =2\int_C(u_3^2+p)_-\dd x\dd y\leq2\int_C p_-\dd x\dd y .
\]
For $0<z<\ell/2$ we have $M(z+\ell/2)-M(z)\geq bA\ell^2/8$.
Thus on at least half the sections $\int_C p_-\dd x\dd y\gtrsim bA L\ell^2$.
Since $|C|=B/L$ and translation by $(B/L)\e_2$ takes $D_\ell$
out of the pressure support, H\"older's inequality yields
\[
    \norm{p_-}_r\gtrsim_r bA(L\ell)^2(\ell/L)^{1/r},\qquad
    \norm{p_-}_{B^{1/r}_{r,\infty}}\gtrsim_r bA(L\ell)^2\ell^{1/r},\quad 1<r<\infty.
\]
The first estimate also holds at $r=1,\infty$.

To estimate the kinetic energy, test momentum by
$\xi\phi\e_3-\tfrac12\xi^2\phi'\e_1$. This field is divergence free
in $\Omega$. Outside the holes $u_3=0$ and the remaining terms
integrate to zero in $z$. Take $\phi(z)=\varphi(z/\ell)$ with the
probability density from the mean correction. For $L\ell\geq1$,
\[
\begin{aligned}
   bA\ell^2\sim\int_0^\ell Q\phi\dd z &=\int_\Omega\left(\xi(u_1^2-u_3^2)\phi'+\tfrac12\xi^2 u_1u_3\phi''\right)\dd\mathbf{x}\\
       &\lesssim\left(\frac1{L\ell}+\frac1{(L\ell)^2}\right)\int_\Omega |u|^2\dd\mathbf{x} .
\end{aligned}
\]
Since $bA=fv^2$, our choice $L\ell\sim1$ attains both pressure
bounds and costs energy comparable to $v^2\ell^2$ in the holes.

\begin{remark}\label{rem:concentration}
Let $\Lambda_\ell$ be the uniform probability measure on
$\Sigma_\ell$, or on its limiting line when $\ell=0$. Thus
\[
    \int_{\T^3}\varphi\dd\Lambda_\ell=\int_\T\int_0^1\varphi(x,0,z_0+\ell r)\dd r\dd x,
       \qquad 0\leq\ell\leq\ell_0.
\]
Suppose $\ell\to\ell_*$ and $\ell v^2\to0$, allowing also $\ell_*>0$.
Then $u\to0$ weakly in $L^2$ and strongly in $L^q$ for
$1\leq q<2$, uniformly in time. In fact, for $G$ as in the proof,
$u-AG\e_1$ is $O(v)$ on volume $O(\ell)$, and $AG$ is bounded in
$L^2$ on volume $O(\ell b)\to0$.

The energy and its dissipation both concentrate on the indicated
rectangle or line. To see also the direction of transport, for
each integer $j\geq2$ let $u^{\otimes j}$ be the tensor product
of $j$ copies of $u$. We have the weak convergence of measures
\begin{equation}\label{eq:momentlimit}
    \tfrac12 A^{2-j}u^{\otimes j}\dd\mathbf{x} \to \big(E_0-D_*t-D_*(I_2-I_j)\big)\e_1^{\otimes j}\Lambda_{\ell_*}.
\end{equation}
Indeed expand $u=u_{\rm slow}+AG\e_1$ as in \eqref{eq:plugenergy}. Every
mixed product is supported on volume $O(\ell b)$, also after
differentiation. Thus for every $k\geq0$,
\[
    \sup_{0\leq t\leq T}\norm{\partial_t^k\big(A^{2-j}u^{\otimes j}-A^2G^j\e_1^{\otimes j}\big)}_1
       \lesssim_{j,k}\ell A^{2-j}v^j+\ell b A v\lesssim\ell v^2 .
\]
By \eqref{eq:ploss} and \eqref{eq:duration},
\[
    \int_{\T^3}\tfrac12 A^2 G^j\dd\mathbf{x}=\tfrac12\ell b A^2(s-t_*-t+I_j)
       =E_0-D_*t-D_*(I_2-I_j)+O_j(\ell v^2).
\]
The density is uniform in $x$ and on the prescribed $z$ interval.
It and its time derivatives have bounded $L^1$ norms and vanish
outside $-Cb<y<0$. Replacing a spatial test by its value at $y=0$
yields \eqref{eq:momentlimit} uniformly in time, also after any
fixed number of time derivatives. For tests of $C^1$ norm at most
one the error is $O_{j,k}(\ell v^2+|\ell-\ell_*|)$ since
$b\lesssim\ell v^4$.

For $j=2$ the trace yields the limiting energy. For $j=3$
contraction in two indices yields the limit of $(e+p)u/A$ since
$\norm{pu/A}_1\lesssim\ell^2v^3/A\to0$. Its scalar coefficient
is at least $E_1-D_*\eta>0$. Thus the mean energy current parallel
to the rectangle diverges as the transverse speed tends to zero.
\end{remark}

\section{The limit of small pressure}\label{sec:limits}

In Remark~\ref{rem:concentration} the speed grows as the energy
concentrates. We can keep the speed bounded by distributing the
loss over many channels. Each occupies a separate interval in $z$
and can be translated freely in $y$. This suggests the following
condition on the limiting distribution of the loss.

Let $T,E_0,E_1,D_*$ be as in Theorem~\ref{thm:energy} and let $\mu$
be a probability measure on the two-torus with coordinates $(y,z)$.
Assume that its $z$-marginal $\nu$ satisfies
\[
    \nu(J):=\mu(\T\times J)\leq C|J|\qquad\text{for every interval }J\subset\T .
\]

\goodbreak
\begin{samepage}
\begin{theorem}\label{thm:limits}
For all sufficiently large integers $L$ there are weak solutions
$(u_L,p_L)$ with properties \textup{(1)} and \textup{(2)} of
Theorem~\ref{thm:rectangle}, uniformly bounded in $L^\infty$ and
with $E(t)=E_0-D_*t$.
\begin{enumerate}
\item The dissipation is nonnegative and
\[
    \defect[u_L]\to D_*\dd t\dd x\,\mu(\dd y,\dd z)
\]
weakly as measures. If $\supp\nu$ lies in a compact subinterval of
an open arc, both fields can be supported in that arc in $z$.
\item For $1\leq r<\infty$, $0<\theta<1$, $\theta\leq1/r$ we have
\begin{equation}\label{eq:pressurescale}
    \norm{p_L}_{L^r}\sim_r L^{-1/r},\qquad \norm{p_L}_{B^\theta_{r,\infty}}\sim_{r,\theta} L^{\theta-1/r}.
\end{equation}
Moreover $L|p_L|^r\dd\mathbf{x}$ converges weakly to a positive multiple of
$\dd x\,\mu(\dd y,\dd z)$.
\item For $2<q<\infty$ we have
$\norm{u_L(t)}_{B^{1/q}_{q,\infty}}\sim_q L^{1/q}$ uniformly in
$t$. If $\mu=\dd y\dd z$, then, weakly star in $L^\infty(\T^3)$
and uniformly in time,
\[
    u_L(t)\to0,\qquad \tfrac12|u_L(t)|^2\to E_0-D_*t .
\]
\end{enumerate}
\end{theorem}
\end{samepage}

For $r>1$ the pressure tends to zero in $L^r$ while its norm in
$B^{1/r}_{r,\infty}$ stays bounded from below. In
Section~\ref{sec:returns} we make this last norm tend to zero as well.
When does the weak limit of the velocities solve Euler?
In Remark~\ref{rem:weakbalance} we show that this holds precisely
when the inlets are uniformly distributed in $y$ at $\nu$-almost every
height, that is, $\mu=\dd y\,\nu(\dd z)$.

\begin{proof}
We pair two oppositely directed channels to cancel their momenta.
We then distribute scaled copies of the pair according to $\mu$.

\subsection{Two oppositely directed channels}
For the strip of \eqref{eq:fast} the squared speed at the inlet
is $A=1+w_+^2$. The loss per unit area is $F/2$, where
$F=w_+^2-w_-^2$. A pair of channels of width $1/L$ with normal
speeds $\pm s_0$ has initial energy close to $s_0^2 A/L$ if
almost the entire return moves at the inlet speed. Its rate of
loss is $s_0^3 F/L$. For $\lambda L$ pairs we thus want
\begin{equation}\label{eq:rates}
    \lambda s_0^2 A=E_0,\qquad \lambda s_0^3 F=D_*\qquad\Longleftrightarrow\qquad
    s_0=\frac{D_* A}{E_0 F},\quad \lambda=\frac{D_*}{s_0^3 F}.
\end{equation}
For fixed $f>0$, as $c\to0$ we have $F\to\infty$, $A/F\to1$
and $s_0 T\to1-E_1/E_0<1$. We fix $c$ small enough that
\begin{equation}\label{eq:weakmargin}
    s_0 T<1,\qquad 6C\lambda<1 .
\end{equation}
The first inequality leaves time for the traveling fronts.
The second leaves room for the channels in $z$.

Use the stationary region of Section~\ref{sec:affine}, of length
$B=2H$, with
\[
    J=(-5/2,5/2),\qquad J_1=(-3/2,-1/2),\qquad J_2=(1/2,3/2).
\]
In the first channel use \eqref{eq:fast} at unit normal speed.
For the second apply a half turn and a translation,
\[
    (x,y,z,u,p)\longmapsto(-x,B-y,z+2,-u,p).
\]
The total horizontal force is $(w_--w_+)+(w_+-w_-)=0$ and
\eqref{eq:boxmoment} holds. Fix the
stationary region, including the exterior flow of zero mean.

On the circle of length $L$ in $y$ complete the first channel by
the return shear
\[
    u=(w(y-\tau),1,0),\qquad p=0,\qquad B<y<L ,
\]
where $w$ is smooth and equals $w_-$ for $y\leq B+1/2$ and $w_+$
for $y\geq B+1$. Use the same half turn for the second return
and rest elsewhere. The end values persist for
$0\leq\tau\leq L-B-2$. The velocities of the two channels have
opposite integrals. Let $(U,P)$ be the fields of the pair,
extended by zero outside $J$. Per unit period in $x$ we have
\begin{equation}\label{eq:pairenergy}
    \tfrac12\int_{\T\times\T_L\times J}|U(\tau)|^2\dd\mathbf{x}=A L+C_0-F\tau .
\end{equation}
Indeed the initial squared speed is $A$ except on a fixed length
of each return. Both inlets have area one and lose $F/2$ each.
Thus $C_0$ is independent of $L$.

\subsection{The number and positions of the pairs}
We use $m$ pairs, with $L$ periods in $x$ after division of
all lengths by $L$. Each of the $2m$ inlets has area $1/L$.
By \eqref{eq:pairenergy}, to obtain the exact loss we must take
the speed factor $s_L$ satisfying
\begin{equation}\label{eq:paircount}
    \frac mL s_L^3 F=D_*,\qquad \widetilde E_L(0)=\frac{s_L^2m}{L^2}(AL+C_0)
      =\left(\frac{D_*}F\right)^{2/3}\left(\frac mL\right)^{1/3}(A+C_0/L).
\end{equation}
Here $\widetilde E_L(0)$ is the initial energy before translating
in time. Take the least integer $m$ for which it is at least $E_0$.
Solving \eqref{eq:paircount} and using \eqref{eq:rates}, we obtain
\[
    m=\left\lceil\lambda L\left(\frac A{A+C_0/L}\right)^3\right\rceil=\lambda L+O(1),
    \qquad s_L=s_0+O(L^{-1}) .
\]
Thus $t_L=(\widetilde E_L(0)-E_0)/D_*\geq0$ is $O(L^{-1})$.
As in \eqref{eq:window}, we start the flow at time $t_L$.

We need $m$ points $(Y_j,Z_j)$
whose empirical measure approximates $\mu$ and whose $z$ coordinates
are separated. Cut the $z$ circle outside the prescribed compact
subinterval if there is one. In the resulting coordinates let
\[
    Z(s)=\inf\{z:\nu([0,z])\geq s\},\qquad Z_j=Z((j-1/2)/m),\qquad 1\leq j\leq m.
\]
Since $\nu$ has no atoms, $Z_j\in\supp\nu$ and consecutive points,
including across the cut, enclose mass $1/m$. In particular
\[
    \dist_{\T}(Z_i,Z_j)\geq\frac1{Cm}>\frac6L,\qquad i\ne j
\]
for all large $L$ by \eqref{eq:weakmargin}.

Divide the circle at $Z(j/m)$, $1\leq j<m$, into $m$ consecutive
intervals of mass $1/m$. Group $\lceil\sqrt m\rceil$ successive
intervals at a time, allowing a shorter last group. Let $J'$ be
the union of the $k$ intervals in one group. We have already
placed $k$ heights $Z_j$ in $J'$.

In order of increasing $y$ split the restriction of $\mu$ to
$\T\times J'$ into $k$ parts of mass $1/m$. At a dividing line
with positive mass, share this mass in the required proportions.
The parts lie in rectangles $I_j\times J'$ with
$\sum_j|I_j|\leq1$, allowing intervals of length zero.
Assign each part to a different height $Z_j$ in the group and
take $Y_j\in I_j$. For every Lipschitz test $f$,
\[
    \left|\frac1m\sum_{Z_j\in J'} f(Y_j,Z_j)-\int_{\T\times J'}f\dd\mu\right|
       \leq\frac{\Lip(f)}m\sum_{Z_j\in J'}(|I_j|+|J'|)\leq\frac{1+k|J'|}{m}\Lip(f).
\]
Summing over the $O(\sqrt m)$ groups yields
\begin{equation}\label{eq:quantile}
    \left|\frac1m\sum_{j=1}^m f(Y_j,Z_j)-\int f\dd\mu\right|\lesssim m^{-1/2}\Lip(f).
\end{equation}

\subsection{Scaling the pairs}
At $(Y_j,Z_j)$ use \eqref{eq:rescale} with speed factor $s_L$.
Thus on copy $j$, with $Z_j$ lifted to the real line, take
\[
    u_L=s_L U\big(s_LL(t_L+t),Lx,L(y-Y_j),L(z-Z_j)\big),\qquad
    p_L=s_L^2 P(Lx,L(y-Y_j),L(z-Z_j)).
\]
The intervals $|z-Z_j|\leq3/L$ are disjoint and respect any
prescribed support arc for large $L$. By \eqref{eq:weakmargin},
\[
    s_LL(t_L+T)=s_0LT+O(1)<L-B-2 .
\]
Thus the end values persist throughout $[0,T]$ and
$E(t)=\widetilde E_L(0)-D_*(t_L+t)=E_0-D_*t$.
The regularity follows as in Section~\ref{sec:channels}, with
uniform amplitude bounds since the strips and the exterior flow are fixed.

On pair $j$ the loss and pressure are confined to $0\leq y-Y_j\leq B/L$
modulo periods. Since $F>0$, \eqref{eq:pressurecost} excludes
$P=0$ almost everywhere. Extend $P$ by zero to $\T\times\R^2$.
With two inlets of area $1/L$ and $L$ periods in $x$, each pair
contributes to the loss rate and to $\norm{p_L}_r^r$, respectively,
\begin{equation}\label{eq:pressureLp}
    2\cdot\frac1L\cdot\frac{s_L^3F}2=\frac{D_*}m,\qquad
    \frac{\norm{p_L}_r^r}m=\frac{s_L^{2r}}{L^2}\int_{\T\times\R^2}|P|^r\dd\mathbf{x}\sim_r L^{-2}.
\end{equation}
On each period replace a test $\varphi$ by the average
of $\varphi(t,x,Y_j,Z_j)$ over that $x$ interval. The pointwise
error on both supports is $O(L^{-1}\Lip(\varphi))$. Since the
periods carry equal masses, \eqref{eq:quantile} yields
\begin{equation}\label{eq:pressurelim}
    \big(\defect[u_L],\,L|p_L|^r\dd t\dd\mathbf{x}\big)\to \big(D_*,\,s_0^{2r}\lambda\norm P_r^r\big)\dd t\dd x\,\mu(\dd y,\dd z)
\end{equation}
with error $O_r(L^{-1/2})$ on bounded Lipschitz tests. By uniform
approximation \eqref{eq:pressurelim} holds weakly as measures.

\subsection{Sizes of the increments}
The pressure increment has support of volume $O(L^{-1})$.
At most two copies contribute at any point. By H\"older's
inequality and Section~\ref{sec:affine} at exponent $1/\theta>1$,
\[
    \norm{\delta_h p_L}_r\lesssim L^{\theta-1/r}\norm{\delta_h p_L}_{1/\theta}
       \lesssim_\theta L^{\theta-1/r}\left(\frac m{L^2}\min\{1,L|h|\}\right)^\theta
       \lesssim_\theta L^{\theta-1/r}|h|^\theta .
\]
For $h=(B+1)\e_2/L$ the pressure support and its translate are
disjoint, so $\norm{\delta_h p_L}_r^r=2\norm{p_L}_r^r$.
Now \eqref{eq:besov} and \eqref{eq:pressureLp} yield \eqref{eq:pressurescale}.

For $q>2$ the stationary velocities extended by zero satisfy the
same upper bound with $r=q$, $\theta=1/q$. The returns have bounded
speed, gradients of order at most $L$ and jumps on area $O(L)$.
By the translation estimate for functions of bounded variation,
\[
    \int_{\T^3}|\delta_hu_L|^q\dd\mathbf{x}\lesssim_q |h|+L|h|\lesssim L|h| .
\]
A shift by $\e_3/L$ takes each first return into the gap at rest between the returns. Therefore
\[
    \int_{\T^3}|\delta_h u_L|^q\dd\mathbf{x}\geq s_L^q\,\frac mL(1-B/L)\gtrsim_q 1,
                  \qquad h=\e_3/L.
\]
This yields the claimed velocity bounds uniformly in time.

\subsection{The limit of functions of the velocity}
The initial mixture consists of resting fluid and two streams with
opposite velocities. As each front advances it replaces incoming
fluid by fluid that has left the strip. Let
\[
    v_{\rm in}=s_0(w_+,1,0),\qquad v_{\rm out}=s_0(w_-,1,0)
\]
be the limiting velocities in the first return. For a continuous
function $\Phi$ of velocity the changes in the two streams are
\[
    [\Phi]_\pm=\Phi(\pm v_{\rm out})-\Phi(\pm v_{\rm in}) .
\]
Let $\tau_r\mu$ be the image of $\mu$ under $(Y,z)\mapsto(Y+r,z)$.
We claim that $\Phi(u_L(t))$ converges weakly star in $L^\infty$,
uniformly in time, to a density $\overline\Phi(t,y,z)$ with
initial values
\begin{equation}\label{eq:stepfront}
    \overline\Phi(0)\dd y\dd z=\Phi(0)\dd y\dd z+\lambda\sum_\pm\big(\Phi(\pm v_{\rm in})-\Phi(0)\big)\dd y\,\nu(\dd z)
\end{equation}
and change at time $t$ given by
\begin{equation}\label{eq:weaklaw}
    \big(\overline\Phi(t)-\overline\Phi(0)\big)\dd y\dd z=\lambda\sum_\pm[\Phi]_\pm\int_0^{s_0t}\tau_{\pm r}\mu\dd r .
\end{equation}
Indeed the resting fraction in \eqref{eq:stepfront} is
$1-2\lambda\,\dd\nu/\dd z>0$. Since $s_0t<1$,
\[
    \int_0^{s_0t}\tau_{\pm r}\mu\dd r\leq\int_0^1\tau_{\pm r}\mu\dd r=\dd y\,\nu(\dd z)\leq C\dd y\dd z .
\]

First take $\Phi$ and a spatial test $\varphi$ Lipschitz. Measure
$0<r<1$ from each inlet in the direction of flow. On pair $j$
the two positions in $y$ are $Y_j+r$ and $Y_j+B/L-r$. In the test
we can drop $B/L$ and replace $z$ by $Z_j$ at cost $O(L^{-1})$.
Since $s_L(t_L+t)=s_0t+O(L^{-1})$, the velocity in each return is
within $O(L^{-1})$ of $\pm v_{\rm out}$ for $r<s_0t$ and of
$\pm v_{\rm in}$ for $r>s_0t$, apart from intervals of length
$O(L^{-1})$. The stationary regions have total volume $O(L^{-1})$.
Integrating over the channel widths we obtain
\begin{align*}
    \int_{\T^3}\varphi\big(\Phi(u_L(t))-\Phi(0)\big)\dd\mathbf{x}
       &=\frac1L\sum_{j=1}^m\sum_\pm\int_{\T^2}\varphi(x,Y_j\pm r,Z_j)\\
       &\quad\times\big(\Phi(\pm v_{\rm in})-\Phi(0)+[\Phi]_\pm\one_{(0,s_0t)}(r)\big)\dd x\dd r+O(L^{-1}).
\end{align*}
Apply \eqref{eq:quantile} for each $x,r$ and use
$m/L=\lambda+O(L^{-1})$. Integrating in $r$ yields
\eqref{eq:stepfront} and \eqref{eq:weaklaw} with error
$O(L^{-1/2})$. Uniform boundedness allows approximation of
$\Phi$ uniformly on the common velocity ball and of $\varphi$
in $L^1$.

For $\mu=\dd y\dd z$ the limiting densities are constant in space.
The limiting velocity vanishes since the returns have opposite
means. By \eqref{eq:rates} the limiting energy density is
\[
    \lambda s_0^2(A-Fs_0t)=E_0-D_*t .\qedhere
\]
\end{proof}

\begin{remark}\label{rem:weakbalance}
Where does the stored kinetic energy decrease? We compute at
once the change of each moment and the divergence of its flux.
We identify a density in $(y,z)$ with the corresponding measure.
The normal velocity in each stream is $\pm s_0$. The initial
flux is independent of $y$, all moments are independent of $x$
and there is no velocity in $z$. Since
$\partial_r\tau_{\pm r}\mu=\mp\partial_y\tau_{\pm r}\mu$,
differentiating \eqref{eq:weaklaw} yields
\begin{equation}\label{eq:momentbalance}
\begin{aligned}
    \partial_t\overline\Phi&=\lambda s_0\sum_\pm [\Phi]_\pm\tau_{\pm s_0t}\mu,\\
    \diver\overline{\Phi v}&=\lambda s_0\sum_\pm [\Phi]_\pm(\mu-\tau_{\pm s_0t}\mu).
\end{aligned}
\end{equation}
On adding, the moving fronts cancel in each stream. Only the
fixed inlets remain. For velocity and kinetic energy $e(v)=|v|^2/2$
the jumps are
\[
    [v]_\pm=\mp s_0(w_+-w_-)\e_1,\qquad [e]_\pm=-\tfrac12s_0^2F .
\]
As in Section~\ref{sec:toy}, the forces cancel and the losses add.
By \eqref{eq:momentbalance} and $\lambda s_0^3F=D_*$,
\[
\begin{aligned}
    \diver\overline v&=0,\qquad \partial_t\overline v+\diver\overline{v\otimes v}=0,\\
    \partial_t\overline e&=-\tfrac12D_*\big(\tau_{s_0t}\mu+\tau_{-s_0t}\mu\big),\qquad
    \partial_t\overline e+\diver\overline{ev}=-D_*\mu .
\end{aligned}
\]
Thus the decrease of $\overline e$ follows the fronts, while the
dissipation stays at the inlets (Figure~\ref{fig:frontbalance}).
The pressure contributes nothing in the limit since $\norm{p_L}_1+\norm{p_Lu_L}_1\lesssim L^{-1}$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,
    front/.style={line width=1.27pt},
    inlet/.style={draw=valvegold!46!black,line width=.85pt,
                  preaction={draw=valvegold,line width=3.6pt}},
    guide/.style={black!32,densely dotted,line width=.6pt}]
  \foreach \x/\term in {0/{\partial_t\overline e},
       5.47/{\diver\overline{ev}},10.94/{-D_*\,\delta_0(\dd y)\dd z}}{
    \begin{scope}[shift={(\x,0)}]
      \node[font=\normalsize] at (0,3.85) {$\term$};
      \fill[flow!4] (-2,0) rectangle (2,3.12);
      \draw[-Latex,black!74] (-2,0)--(-2,3.34) node[right,black] {$t$};
      \draw[-Latex,black!74] (-2,0)--(2.16,0) node[below,black] {$y$};
      \node[below] at (0,0) {$0$};
      \draw[guide] (-1.55,3.10)--(0,0)--(1.55,3.10) (0,0)--(0,3.10);
    \end{scope}
  }
  \foreach \x/\sign in {2.73/+,8.20/=}{
    \node[font=\normalsize] at (\x,1.62) {$\sign$};
  }
  \foreach \s in {-1,1}{
    \draw[loss,front] (0,0)--({1.55*\s},3.10);
    \node[loss] at ({1.40*\s},1.97) {$-1$};
    \draw[flow,front] (5.47,0)--({5.47+1.55*\s},3.10);
    \node[flow] at ({5.47+1.40*\s},1.97) {$+1$};
  }
  \foreach \x in {5.47,10.94}{
    \draw[inlet] (\x,0)--(\x,3.10);
    \node[text=valvegold!35!black,anchor=west] at (\x,2.36) {$-2$};
  }
  \node[loss] at (0,-.72) {fronts $y=\pm s_0t$};
  \node[flow] at (5.47,-.72) {inlet and fronts};
  \node[text=valvegold!35!black] at (10.94,-.72) {inlet $y=0$};
\end{tikzpicture}
\caption{The energy balance for $\mu=\delta_0(\dd y)\dd z$, with
$0<s_0t<1/2$. At each time the numbers are the weights in units of
$D_*/2$. Stored energy decreases at the two moving fronts. At each
front the flux divergence cancels this decrease. The entire loss
occurs at the fixed inlet.}
\label{fig:frontbalance}
\end{figure}

Does $\overline v$ itself solve Euler? The normal velocities cancel
in \eqref{eq:stepfront} and remain unchanged in \eqref{eq:weaklaw},
so $\overline v=\overline{v_1}(t,y,z)\e_1$.
For a shear $\diver(\overline v\otimes\overline v)=0$. Averaging
the first Euler equation in $x$ eliminates any periodic pressure
and requires
\[
    0=\partial_t\overline{v_1}=-\lambda s_0^2(w_+-w_-)\big(\tau_{s_0t}\mu-\tau_{-s_0t}\mu\big).
\]
By weak continuity of translations this is equivalent to $\tau_{2s_0t}\mu=\mu$ for all
$0<t<T$. These translations generate the circle. Averaging over
the circle yields $\mu=\dd y\,\nu(\dd z)$. Conversely, in this
case \eqref{eq:weaklaw} yields $\overline v=0$.

For example, if $\mu=\delta_0(\dd Y)\dd z$, the two fronts start
at the same point and move apart. Hence
\begin{align*}
    \overline{v_1}&=\lambda s_0(w_+-w_-)\big(\one_{(1-s_0t,1)}(y)-\one_{(0,s_0t)}(y)\big),\\
    \tfrac12\int_{\T^3}|\overline v|^2\dd\mathbf{x}&=\lambda^2s_0^2(w_+-w_-)^2\min\{s_0t,1-s_0t\} .
\end{align*}
Thus the energy of the limiting shear initially increases while
$\int_{\T^3}\overline e(t)\dd\mathbf{x}=E_0-D_*t$ decreases. The difference
$\overline e-|\overline v|^2/2$ is the kinetic energy of the
fluctuations, as in Section~\ref{sec:toy}.
\end{remark}

\section{A passage between two streamlines}\label{sec:bends}

For Theorem~\ref{thm:smooth} we want the change of tangential
velocity in a return to vanish smoothly at the sides. We continue
the shear into two adjacent streams traveling at the same normal
speed. In the stationary region we have to move these streams
apart to admit the fluid that exerts the pressure on the walls
(Figure~\ref{fig:returns}).

We work in the $(y,z)$ plane, with $z$ increasing outwards from
one side of the main channel. To displace the stream by a distance
$d>0$ we turn it through a small angle $2\theta$, continue along
a straight line and turn it back (Figure~\ref{fig:bend}). We call
the wall nearer the channel the inner wall. We allow finitely
many vertices and denote the distance to the nearest one,
capped at one, by $r_*$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.1cm,y=1.1cm,>=Latex,font=\small]
  \coordinate (A) at (2.1,0);
  \coordinate (B) at (3.9,.3);
  \coordinate (C) at (7.4,1.5);
  \coordinate (D) at (9.2,1.8);
  \foreach \q in {A,B,C,D}\coordinate (\q') at ([shift={({-1/6},1)}]\q);
  \fill[flow!5] (0,-.66) rectangle (11.35,0);
  \fill[loss!10] (A)--(B)--(C)--(D)--(11.35,1.8)--(11.35,0)--cycle;
  \draw (0,0)--(11.35,0);
  \fill[flow!7] (0,0)--(A)--(B)--(C)--(D)--(11.35,1.8)
    --(11.35,2.8)--(D')--(C')--(B')--(A')--(0,1)--cycle;
  \fill[flow!18] (A)--(B)--(B')--(A')--cycle (C)--(D)--(D')--(C')--cycle;
  \draw (0,0)--(A)--(B)--(C)--(D)--(11.35,1.8)
    --(11.35,2.8)--(D')--(C')--(B')--(A')--(0,1)--cycle;
  \foreach \q in {A,B,C,D}\draw[dashed] (\q)--(\q');
  \draw[flow,thick,->] (.2,.5)--(1.76,.5);
  \draw[flow,thick,->] (4.35,1.22)--(6.8,2.06);
  \draw[flow,thick,->] (9.43,2.3)--(11.08,2.3);
  \draw[densely dotted] (4.35,1.22)--(6.28,1.22);
  \draw (5.35,1.22) arc[start angle=0,end angle=18.925,radius=1cm];
  \node at (5.93,1.47) {$2\theta$};
  \node[above] at (2.76,1.40) {first bend};
  \node[above] at (8.13,2.88) {second bend};
  \node[below] at (A) {$y=0$};
  \node at (5.6,-.33) {main channel};
  \node at (8.94,.66) {exterior fluid};
  \draw[<->] (11.64,.03)--(11.64,1.77) node[midway,right] {$d$};
  \draw[->] (-.3,-.02)--(-.3,1.38) node[above] {$z$};
  \draw[->] (9.08,-.33)--(10.77,-.33) node[right] {$y$};
  \definecolor{impRed}{RGB}{221,74,46}
  \definecolor{impGold}{RGB}{246,175,71}
  \definecolor{impBrown}{RGB}{91,40,31}
  \colorlet{impBody}{impRed}
  \colorlet{impLine}{impBrown}
  \tikzset{imp/.style={draw=impLine,fill=impBody,line width=.66pt},
    imp pose/.style={x=1pt,y=1pt,line cap=round,line join=round}}
  \def\ImpHead{%
    \foreach \sign in {-1,1}{
      \begin{scope}[xscale=\sign]
        \draw[imp,fill=impGold!48!white] (6,11)
          .. controls (10,15) and (14,16) .. (14.4,23)
          .. controls (18,19) and (18,10) .. (13,6) -- cycle;
        \draw[imp] (12,2) .. controls (16,2) and (19,3) .. (21,5)
          .. controls (21,-1) and (19,-4) .. (13,-5) -- cycle;
        \fill[impLine!70!impBody] (14,-3)
          .. controls (17,-3) and (19,0) .. (19,1) -- (14,0) -- cycle;
      \end{scope}
    }
    \draw[imp,line width=.77pt]
      (-15.6,-1) .. controls (-16.6,8) and (-10,14) .. (-4,14)
      .. controls (-5,15) and (-5,16) .. (-4,17.7)
      .. controls (-2,15) and (2,16.7) .. (4,14)
      .. controls (13,13) and (17,6) .. (15.8,-2)
      .. controls (15,-10) and (8,-14) .. (-1,-14)
      .. controls (-10,-14) and (-15,-9) .. (-15.6,-1);}
  \begin{scope}[shift={(5.25,1.82)},rotate=18.925,imp pose,scale=.61]
    \draw[imp,fill=impGold!78] (-40,9)
      .. controls (-13,5.3) and (17,5.3) .. (41,11.5)
      .. controls (37,1) and (-24,-.2) .. (-40,9);
    \draw[impBrown,line width=.58pt] (-55,6.6)--(-44,6.6) (-48,2.6)--(-32,2.6);
    \draw[impLine,line width=1.92pt] (-10,25)
      .. controls (-29,14.2) and (-31,37) .. (-44,28);
    \draw[impBody,line width=.84pt] (-10,25)
      .. controls (-29,14.2) and (-31,37) .. (-44,28);
    \draw[imp] (-40.4,24.3)--(-52,23.7)--(-45.7,34.5)--(-43.8,28.3)--cycle;
    \draw[imp,fill=impBody!87!impLine] (-11,28)
      .. controls (-20,25) and (-14,21) .. (-21,11)
      -- (-14.9,10) .. controls (-9,13.2) and (-9.2,17.5) .. (-4,18.7)
      .. controls (3,20.5) and (6.4,24.2) .. (5.5,28) --cycle;
    \draw[imp,fill=impLine] (-21,13)--(-14.3,12.1)
      .. controls (-10,11.8) and (-9,9.6) .. (-9,6.9)
      -- (-12.4,7)--(-14.6,8.6)--(-13.8,7)--(-22,7.2)--cycle;
    \draw[imp] (-3.4,25.4)
      .. controls (7.4,31) and (16.7,32.4) .. (18.6,26.6)
      .. controls (20,21.3) and (15.8,16) .. (16.8,11.6)
      -- (10,11) .. controls (8,14) and (9.5,19) .. (10.9,22)
      .. controls (6,19.5) and (1,16.6) .. (-4.3,20) --cycle;
    \draw[imp,fill=impLine] (9.2,12.3)--(16.7,13)
      .. controls (20,13.6) and (23.7,11) .. (24.6,8.7)
      --(21.7,8.2)--(19.3,10)--(20,8.1)--(10,7)--cycle;
    \draw[imp] (5,40)
      .. controls (14.6,35.4) and (24.9,37.4) .. (31.6,43.4)
      --(35.1,39.7) .. controls (28,30.2) and (14.7,28) .. (6,32.4) --cycle;
    \begin{scope}[shift={(33.5,41.3)},rotate=-39]
      \draw[imp] (-2.9,0)
        .. controls (-4.8,1.3) and (-6.9,4.5) .. (-5.5,5.6)
        .. controls (-4.6,6.4) and (-3.7,4.4) .. (-2.2,3.7)
        .. controls (-3.6,9.1) and (-.2,10.3) .. (.2,5.9)
        .. controls (.9,11.7) and (3.8,10) .. (3,5)
        .. controls (7.2,9.6) and (7.8,5.5) .. (5.6,2.1)
        .. controls (4.7,.1) and (4,-1) .. (2.7,-1);
      \draw[impLine,line width=.53pt] (-2.2,3.7) .. controls (-1,4.2) and (.1,3) .. (.3,2);
    \end{scope}
    \draw[imp] (-9,42)
      .. controls (-14,37) and (-18,24) .. (-11,19.4)
      .. controls (-6,16.1) and (4,19.7) .. (7.4,26.6)
      .. controls (10.4,31.8) and (9,39.3) .. (6.4,42) --cycle;
    \fill[impGold!48!white] (3,36) .. controls (-3.8,34) and (-9,22) .. (-2,22)
      .. controls (5.6,22) and (10.3,36.2) .. (3,36);
    \draw[imp] (-7.1,32.2) .. controls (-17,30.1) and (-26.9,37) .. (-30,42)
      -- (-26.5,45.5) .. controls (-20,39.4) and (-12,38) .. (-7.1,39.3);
    \begin{scope}[shift={(-28.6,43.8)},rotate=43]
      \draw[imp] (-2.5,-1.3)
        .. controls (-4,.1) and (-6.6,4.7) .. (-4.7,5.5)
        .. controls (-3.8,6) and (-2.7,4.9) .. (-2.2,3.7)
        .. controls (-3.8,9.4) and (.5,10) .. (.1,5.4)
        .. controls (.6,10.5) and (3.8,10.2) .. (2.9,4.6)
        .. controls (6.1,8.5) and (6.5,5.8) .. (5.7,3.7)
        .. controls (5.2,1.3) and (4,-.4) .. (2.3,-1.3);
      \draw[impLine,line width=.51pt] (-2.2,3.7) .. controls (-.9,4.2) and (.3,2.9) .. (.3,2);
    \end{scope}
    \begin{scope}[shift={(1.8,50)},rotate=-9,scale=1.09]
      \ImpHead
      \foreach \sign in {-1,1}{
        \begin{scope}[shift={(1,.4)},xscale=\sign]
          \draw[impLine,line width=.91pt] (2.7,8.7) .. controls (4.1,10.6) and (7.4,10.7) .. (9,9);
          \draw[impLine,line width=1.31pt] (2.6,1.5) .. controls (3.6,5.6) and (7.8,6.2) .. (9.2,2.4);
          \fill[red!45!white] (10.75,-1.05) ellipse (2.3 and 1.26);
        \end{scope}
      }
      \draw[imp,fill=impLine] (-7.8,-.9)
        .. controls (-3.3,-2.5) and (5,-2.7) .. (9.7,-.5)
        .. controls (7.4,-15.5) and (-5.5,-15.3) .. (-7.8,-.9);
      \fill[white] (-6.35,-2.35)--(-2.8,-2.83)--(-4.3,-5.8) -- cycle
        (8.2,-2.04)--(4.4,-2.78)--(6.4,-5.5) -- cycle;
      \fill[red!45!white] (-3.4,-8.9)
        .. controls (-1.2,-6.4) and (3.1,-6.3) .. (5.45,-8.7)
        .. controls (3.4,-11.8) and (-1,-11.9) .. (-3.4,-8.9);
    \end{scope}
    \draw[impBrown,line width=1pt] (26,63)--(30,66.7)
       (28,58.3)--(35.5,60) (27.3,53.7)--(31.5,53.2);
  \end{scope}
\end{tikzpicture}
\caption{Two bends connected by an oblique stream, with the
angle enlarged. The dashed segments are the four end cuts.
Near the first vertex the gap has width comparable to $y$.\newline
The surfboard imposes no additional boundary conditions.}
\label{fig:bend}
\end{figure}

\goodbreak
\begin{samepage}
\begin{lemma}\label{lem:bend}
There are $y_-<0<y_+$ and a stationary Euler flow in a passage
between two disjoint Lipschitz graphs over $y_-<y<y_+$, straight
near its two end sections. All zero extensions below are taken
after cutting at $y=y_-,y_+$. The flow has the following properties.
\begin{enumerate}
\item The entrance is $0<z<1$ and the exit is $d<z<d+1$ for
some $d>0$. The inner wall $z=g(y)$ satisfies
\[
    g(y)=0,\quad y\leq0,\qquad g(y)>0,\quad y>0,\qquad g(y)\sim y\quad\text{as }y\to0^+.
\]
\item At both straight ends $(v_y,v_z,p)=(1,0,0)$. The two sides
are walls. There is no energy dissipation and the zero extensions
satisfy the increment bounds of Proposition~\ref{prop:strip}.
\item On either wall $z=g(y)$ the height and pressure are smooth
away from the vertices, with
\[
    |g^{(j)}(y)|\lesssim_j r_*^{1-j},\qquad \left|\frac{\dd^j}{\dd y^j}p(y,g(y))\right|\lesssim_j r_*^{-j},\qquad j\geq1.
\]
\end{enumerate}
After extrusion in $x$ we can add a passive component in direction
$\e_1$ with the same prescribed smooth profile on both straight
ends, as a function of distance from the inner wall.
\end{lemma}
\end{samepage}

\begin{proof}
We cut a strip flow along two streamlines. Their separation
in the stream function fixes the flux through the passage.
The position of the inner streamline determines whether the gap
between the passage and the main channel stays open.

\subsection{Choice of the strip}
Let $s,r$ be the tangential and normal coordinates in the strip,
$Z=s+\ii r$, $0<r<2H$, and $F=v_r+\ii v_s$. In
Proposition~\ref{prop:angled} take $(w,c)=(0,1)$, with the
offset $b=-1/3$ of \eqref{eq:phasecondition}.
We turn the flow through an angle $2\theta$ while keeping normal
speed one. Take $0<\theta<\pi/4$ with $\tan\theta/\delta^4$ small.
The constant velocities $(\mp\tan\theta,1)$ at pressure zero
match all four fluxes in \eqref{eq:angleflux} for
\begin{equation}\label{eq:turndata}
    f_\pm=\mp\tan\theta,\qquad \beta=\tan^2\theta,\qquad J_E=\frac{1+\tan^2\theta}{2}.
\end{equation}

The flow is symmetric in the sense that
\begin{equation}\label{eq:reflection}
    v_r(s,2H-r)=v_r(s,r),\qquad v_s(s,2H-r)=-v_s(s,r).
\end{equation}
Indeed in \eqref{eq:datapair} we have
\[
    d_+=-d_-=-\frac{\tan\theta}{\delta^4},\qquad \lambda=-\frac{\tan\theta}{\pi\delta^4}.
\]
With $Z_0=b+\ii H$, the reflection
$F(Z)\mapsto\overline{F(2\ii H+\overline Z)}$ exchanges the two
ordinary families in their respective end coordinates. Both have
$C_s=1$ and the same $b$. The loads $s d_s$ agree, $d=(d_++d_-)/2=0$, and $\kappa,\lambda$ are real.
Thus the constant and cotangent terms of \eqref{eq:exterior}
are preserved, since $2\ii H+\overline Z-Z_0=\overline{Z-Z_0}$.
The incoming coefficients and their low-frequency replacements
\eqref{eq:replace} are exchanged in the respective end coordinates.

At the center the boundary is $|\zeta|=1$, with reference field
$1+\zeta^{-2}$. Let $Jf(\zeta)=\overline{f(\bar\zeta)}$ and
write $F_0(f,\nu)$ for \eqref{eq:circlefield}. Term by term,
\[
 JF_0(f,\nu)=F_0(Jf,\bar\nu),\qquad
 [(JF_0)^2]_{\geq0}=J[F_0^2]_{\geq0},\qquad
 [(JF_0)^2]_{-1}=\overline{[F_0^2]_{-1}} .
\]
The central regular datum is conjugated and the prescribed
residue $2\delta^3\lambda$ is real. This implies invariance of
the central equations even before the velocity residue is known
to be real.

The reference arrays in \eqref{eq:reference} agree, so uniqueness
preserves this symmetry in the model. The exchange together with
$J$ at the center preserves the ball in \eqref{eq:joint}. By
uniqueness the coupled solution has the same symmetry. The
branch near one and the disk solutions match under reflection.
Thus \eqref{eq:reflection} holds and the pressure is even.

To make the incoming flow horizontal at unit speed, multiply
velocity by $\cos\theta$ and pressure by $\cos^2\theta$ and
rotate the $(r,s)$ coordinates and the velocity by $\theta$,
\begin{equation}\label{eq:rotatebend}
    y=r\cos\theta-s\sin\theta,\qquad z=r\sin\theta+s\cos\theta .
\end{equation}
The two constant velocities then become $(1,0)$ and
$(\cos(2\theta),\sin(2\theta))$. Since $z-y\tan\theta=s/\cos\theta$,
it suffices that the streamline starting at $(0,0)$ stay in
$s>0$ until it reaches the other end.

\subsection{The two streamlines}
The circular hole is centered at $s=2/3$ modulo one. On the rectangle
$-1/16<s<1/2+1/16$, $0<r<2H$, take the stream function
\[
    \psi(s,r)=\int_0^s v_r(t,r)\dd t-\int_0^r v_s(0,u)\dd u,\qquad
    \partial_s\psi=v_r,\qquad \partial_r\psi=-v_s .
\]
The last identity follows from incompressibility. Since $v$ is
bounded, $\psi$ is Lipschitz up to the ends. Testing the weak
mass flux on intervals at $r=0$ and using \eqref{eq:reflection}
we obtain
\[
    \psi(s,0)=s,\qquad \psi(s,2H-r)=\psi(s,r).
\]

Recall the nominal heights $t_n=H\ell_n$. We use the levels
$s_*=0,1/2$ in Figure~\ref{fig:streamcorridors}. For either choice
$2^m s_*$ is an integer when $m\geq1$. Since $b=-1/3$, for every $m\geq0$,
\[
    \dist(2^m s_*-b,\Z)\geq1/6,\qquad \norm{z_m}_\infty\lesssim\tau
\]
by \eqref{eq:ansatz}. Thus for $t_{n+1}\leq r\leq t_n$ the
lines are separated from rows $n,n+1$ horizontally and from the
other rows vertically. In particular
\[
    \inf_i|s+\ii r-Z_i|\gtrsim\ell_n,\qquad |s-s_*|\leq c_0\ell_n
\]
for some $c_0>0$. These neighborhoods avoid the nominal disks,
so \eqref{eq:separated} yields $|\mathcal U|\lesssim_a1$ there.
By $F^2=1+2\delta^2\mathcal U$ and Cauchy's inequalities on disks
of radius comparable to $\ell_n$, on a smaller neighborhood we have
\begin{equation}\label{eq:corridor}
    |\nabla^j(F-1)|\lesssim_{a,j}\delta^2\ell_n^{-j},\quad j\geq0,\qquad v_r>1/2 .
\end{equation}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line width=.55pt,>=Latex,
  edge/.style={flow,thin},nominal/.style={fill=black!65,draw=white,line width=.25pt},
  clear/.style={draw=flow!90,{Latex[length=1.4mm]}-{Latex[length=1.4mm]}}]
  \node[font=\small\bfseries] at (4.15,4.53) {From the end to the middle of the strip};
  \node[font=\small\bfseries] at (12.16,4.53) {In units of the row spacing};
  \foreach \x in {2,6.20}{
    \fill[flow!14] (\x,0)--++(-.70,3.84)--++(1.40,0)--cycle;
    \draw[edge] ({\x-.70},3.84)--(\x,0)--({\x+.70},3.84);
    \draw[flow,densely dashed] (\x,0)--(\x,3.84);
  }
  \foreach \m/\N/\rad in {1/2/2.65,2/4/2.15,3/8/1.70,4/16/1.28,5/32/.94}{
    \pgfmathsetmacro{\yy}{3.84/\N}
    \draw[black!26] (0,\yy)--(8.47,\yy);
    \begin{scope}
      \clip (0,0) rectangle (8.47,4);
      \foreach \j in {-8,...,\N}
        \path[nominal] ({2+8.40*(\j-1/3)/\N},\yy) circle[radius=\rad pt];
    \end{scope}
  }
  \draw[black!36] (0,3.84)--(8.47,3.84);
  \draw[thick,fill=white] (7.60,3.84) circle[radius=.14];
  \node[below] at (7.60,3.65) {hole};
  \draw[->] (0,0)--(0,4.18) node[above] {$r$};
  \draw[->] (0,0)--(8.68,0) node[right] {$s$};
  \foreach \y/\tick in {3.84/H,1.92/{H/2},.96/{H/4},.48/{H/8}}
    \node[anchor=east] at (0,\y) {$\tick$};
  \node[below,flow] at (2,0) {$0$};
  \node[below,flow] at (6.2,0) {$1/2$};
  \begin{scope}[shift={(11.43,0)}]
    \node at (.73,3.78) {$m\geq1,\quad s_*=0,\tfrac12$};
    \node at (.73,1.38) {$m=0,\quad s_*=\tfrac12$};
    \foreach \y in {2.61,.25}{
      \fill[flow!14] (-.375,\y-.41) rectangle (.375,\y+.72);
      \draw[black!45] (-1.96,\y)--(3.42,\y);
      \draw[flow,densely dashed] (0,\y)--(0,\y+.72);
      \node[below,flow] at (0,\y) {$0$};
    }
    \foreach \x/\q in {-1.50/{-1/3},3/{2/3}}{
      \path[nominal] (\x,2.61) circle[radius=2.8pt] node[below=2pt,black] {$\q$};
    }
    \draw[clear] (-1.50,3.01)--(0,3.01) node[midway,above=-1pt] {$1/3$};
    \draw[thick,fill=white] (.75,.25) circle[radius=.12];
    \node[anchor=west] at (1.01,.50) {hole};
    \draw[clear] (0,.64)--(.75,.64) node[midway,above=-1pt] {$1/6$};
    \node at (.73,-.52) {horizontal coordinate $(s-s_*)/\ell_m$};
  \end{scope}
\end{tikzpicture}
\caption{The dots mark nominal pair centers for $b=-1/3$.
For $m\geq1$ the distance from either dashed line to the nearest
center is $\ell_m/3$. At height $H$ the hole is centered at
$s=2/3$. The shaded regions $|s-s_*|\leq r/(12H)$ leave room for
the streamlines $\psi=s_*$. The vertical scale is compressed.}
\label{fig:streamcorridors}
\end{figure}

At $s_*$ we have
\[
    |\psi(s_*,r)-s_*|=\left|\int_0^r v_s(s_*,u)\dd u\right|\lesssim_a\delta^2\ell_n .
\]
Since $\partial_s\psi>1/2$ throughout the neighborhood of width
$c_0\ell_n$, for small $\delta$ there is a unique nearby solution
$s=S_{s_*}(r)$ of $\psi(s,r)=s_*$. Writing $S=S_{s_*}$ we have
\[
    |S(r)-s_*|\lesssim_a\delta^2\ell_n,\qquad S(2H-r)=S(r),\qquad
    S'(r)=\frac{v_s(S(r),r)}{v_r(S(r),r)} .
\]
At $t_n$, $n\geq1$, both displacements are bounded by
$C_a\delta^2\ell_{n-1}=2C_a\delta^2\ell_n<c_0\ell_n/2$ for small
$\delta$. Since $\partial_s\psi>1/2$ there, the two graphs agree
and continue smoothly across the cut. Thus $S(0)=S(2H)=s_*$.

\subsection{The sign of the transverse displacement}
We have $|S_0(r)|\lesssim_a\delta^2 r$, whereas the rotation
has $\tan\theta=O(\delta^4)$. Thus the size estimate alone would
allow the inner wall to cross the main channel. Since
$\partial_s\psi>1/2$ near this wall, it suffices to show that
$\psi(0,r)<0$.

The choice $b=-1/3$ makes the two neighboring rows displace
the wall in the same direction. Indeed on $s=0$ the real part
of the primitive $-\pi\ell_m\cot(\pi(Z/\ell_m+1/3-\ii H))$ of
$U_m^0$ is $-D_m(r)$, where
\[
    D_m(r)=\frac{\pi\sqrt3\,\ell_m}{2\cosh(2\pi(r/\ell_m-H))+1},\qquad D_m'(r)=\Im U_m^0(\ii r).
\]
For $\delta^2\leq\tau$, \eqref{eq:quadraticroot} and
\eqref{eq:separated} yield on $t_{n+1}<r<t_n$
\[
    \delta^{-2}v_s(0,r)=\Im\mathcal U(\ii r)+O(\delta^2) =D_n'(r)+D_{n+1}'(r)+O(\tau).
\]
The primitive $D_n+D_{n+1}$ tends to zero at $r=0$. At $t_m$
its jump is $D_{m-1}(t_m)-D_{m+1}(t_m)=O(\tau\ell_m)$ since the
common term $D_m(t_m)$ cancels. Subtracting these jumps and
using $r\leq H\ell_n$, we obtain
\[
\begin{aligned}
 -\delta^{-2}\psi(0,r)&=\delta^{-2}\int_0^r v_s(0,u)\dd u\\
 &=D_n(r)+D_{n+1}(r)
 -\sum_{m>n}\big(D_{m-1}(t_m)-D_{m+1}(t_m)\big)+O(a\tau\ell_n).
\end{aligned}
\]
The sum costs $O(\tau\ell_n)$ since $\sum_{m>n}\ell_m=\ell_n$.
All error constants are independent of large $a$ by \eqref{eq:separated}.
For $x=r/t_n\in[1/2,1]$ we use $2\cosh u+1\leq3e^{|u|}$ to obtain
\[
 D_n(r)+D_{n+1}(r)\geq\frac{\pi\sqrt3}6\ell_n e^{-a\min(1-x,2x-1)}
 \geq\frac{\pi\sqrt3}6\ell_n e^{-a/3}.
\]
Choose $a$ before the sizes and the turning angle so that the
relative error, bounded by $Ca e^{-a/6}$, is below $1/2$. Thus,
including the row heights by continuity,
\begin{equation}\label{eq:positive}
 -\delta^{-2}\psi(0,r)\geq\tfrac12\big(D_n(r)+D_{n+1}(r)\big)
 \gtrsim e^{-a/3}\ell_n .
\end{equation}
By \eqref{eq:corridor} and \eqref{eq:positive},
$S_0(r)\gtrsim_a\delta^2\ell_n$ throughout the gap. By reflection
$S_0(r)>0$ for $0<r<2H$.

\subsection{From the strip to a passage}
Both streamlines stay outside the cores. Thus
$p=(1+\beta-|F|^2)/2$ there and by \eqref{eq:corridor},
\[
    |S'|\lesssim_a\delta^2,\qquad |S^{(j)}(r)|\lesssim_{a,j}\min\{r,2H-r\}^{1-j},\qquad
    \left|\frac{\dd^j}{\dd r^j}p(S(r),r)\right|\lesssim_{a,j}\min\{r,2H-r\}^{-j}
\]
for $j\geq1$.

Keep $S_0(r)<s<S_{1/2}(r)$ in this lift. On each gap cut of height
$r$ and index $n$, any of the four bounded currents $J$ satisfies
\[
   \left|\int_{S_0(r)}^{S_{1/2}(r)}J\phi\dd s -\int_0^{1/2}J\phi\dd s\right|\lesssim_a\delta^2\ell_n\norm\phi_\infty\to0 .
\]
The weak limits apply to $\one_{(0,1/2)}\phi$ by $L^1$ approximation.
Integrating between cuts and passing to both ends, we can therefore
attach the two constant flows in \eqref{eq:turndata} with no energy
loss.

After the rescaling and rotation in \eqref{eq:rotatebend} we have
on either wall
\[
    \frac{\dd y}{\dd r}=\cos\theta-S'\sin\theta>1/2,\qquad
    z-y\tan\theta=\frac{S(r)}{\cos\theta}.
\]
Thus the walls are graphs with the asserted derivative bounds.
On the inner wall $S_0(0)=0$, $S_0(r)>0$ for $0<r<2H$, and
$|S_0'|\lesssim_a\delta^2$. Consequently $y\tan\theta\leq z\lesssim y$
along the first bend. The incoming cut has $y=-s\sin\theta\leq0$,
so the inner wall is $z=0$ up to $y=0$.

The flux between the two streamlines was $1/2$. After multiplying
velocities by $\cos\theta$ it is $\cos\theta/2$. Since the speeds
at both ends are now one, this is also the width perpendicular
to either stream. We dilate lengths by $2/\cos\theta$.

After a straight oblique segment we attach a copy of this bend,
rotated by $\pi$ and traversed in reverse. Its entering velocity is
$(\cos(2\theta),\sin(2\theta))$ and its leaving velocity is $(1,0)$.
We join the straight portions on a common normal section. Since
$\sin(2\theta)>0$, we may take the segment long enough that the two
bends have disjoint projections on the $y$ axis and the second lies
above $z=0$. The vertices are the intersections of the walls with
the original strip cuts.

\subsection{Adding the third component}
Choose finite cuts $y_-,y_+$ in the two straight portions
beyond all the vertices. The strips within distance $|h|$ of
these cuts have area $O(|h|)$, so the additional jumps cost
$O_q(|h|)$ in the $q$-th powers of the increments of the bounded
zero extensions. Let $\Omega$ be this finite passage and
$v=(v_y,v_z)$ its velocity. We normalize the stream function
$\Psi$ on $\Omega$ to be zero on the inner wall and one
on the outer wall. In the original coordinates of each bend take
\[
    \Psi=2\psi\quad\text{on the first bend},\qquad \Psi=1-2\psi\quad\text{on the second}.
\]
Indeed the product of the speed and length factors is two.
The half turn interchanges the walls and we reverse the velocity.
On each straight portion take the perpendicular distance from the
inner wall. The values agree on the cuts since $\psi(s,0)=\psi(s,2H)=s$.
Thus $\Psi$ is Lipschitz and
\[
    (\partial_z\Psi,-\partial_y\Psi)=(v_y,v_z)\quad\text{a.e. in }\Omega .
\]

Let $f$ be smooth on $\R$. Since $v\cdot\nabla\Psi=0$ almost
everywhere, for $q=f,f^2/2$ and any smooth test $\phi$ we have
\[
    \int_\Omega q(\Psi)v\cdot\nabla\phi\dd y\dd z =\int_\Omega v\cdot\nabla(q(\Psi)\phi)\dd y\dd z
      =\int_{\partial\Omega}q(\Psi)\phi\,v\cdot n\dd S .
\]
We may use the Lipschitz test by smoothing, with uniform convergence
and convergence of gradients in $L^1$. These two identities account
for the additional momentum and energy currents of $(f(\Psi),v_y,v_z)$.
All $x$ derivatives vanish.

Finally let $G$ be any one of the curved or straight pieces.
For a component $a$ of the strip flow in a lift or its pressure,
\[
    \int|\delta_h(\one_G a)|^q\leq\int_{G\cap(G-h)}|\delta_h a|^q
       +\norm a_\infty^q|G\triangle(G-h)|\lesssim_q |h|,\qquad q>1
\]
by Proposition~\ref{prop:strip} and the Lipschitz walls. The same
bound holds for the constant flows and the Lipschitz component
$f(\Psi)$. We sum over the finitely many pieces.
\end{proof}

\subsection{Pressure between the straight and the curved wall}
Where the inner wall leaves the channel the exterior fluid occupies
\begin{equation}\label{eq:wedge}
    x\in\T,\qquad 0<y<y_0,\qquad 0<z<g(y),\qquad c y\leq g(y)\leq C y .
\end{equation}
The pressure vanishes on $z=0$ and equals $p(y)$ on $z=g(y)$.
By Lemma~\ref{lem:bend}, $p,g$ are smooth for $0<y<y_0$ and
\begin{equation}\label{eq:wedgebounds}
    |p^{(j)}(y)|\lesssim_j y^{-j},\qquad |g^{(j)}(y)|\lesssim_j y^{1-j},\qquad 0\leq j\leq3.
\end{equation}
To use \eqref{eq:cone} at the tip we would need a fixed direction
$(v_y,v_z)$ with $0<v_z<g'(y)v_y$ for all small $y>0$. The bounds
on $g$ allow $g'$ to change sign. We instead balance the part of
the wall force near the tip by a stress supported in \eqref{eq:wedge}.

The force on the upper wall per unit length in $x$ is
$p(y)(-g'(y),1)\dd y$. Take $q=p$ near zero and $q=0$ near $y_0$,
smooth in between, with zero total force and torque,
\[
    \int_0^{y_0}q(y)\big(1,g'(y),y+g(y)g'(y)\big)\dd y=0 .
\]
Indeed these three moments are continuous on $L^1(0,y_0)$. Their
joint image on $C_c^\infty(0,y_0)$ is closed in $\R^3$, so by
density we can subtract a compactly supported smooth correction
from a cutoff of $p$. For fixed $g$ we choose preimages of a
basis once, keeping \eqref{eq:wedgebounds} for $q$.

We use an Airy stress function $G$ in the $(y,z)$ plane,
\begin{equation}\label{eq:airystress}
    S=\begin{pmatrix} G_{zz}&0&0\\
         0&G_{zz}&-G_{yz}\\
         0&-G_{yz}&G_{yy}
       \end{pmatrix},\qquad
    \diver S=\begin{pmatrix}0\\G_{yzz}-G_{zyz}\\G_{zyy}-G_{yyz}\end{pmatrix}=0 .
\end{equation}
For $S=q\Id$ on the upper wall we need
$\frac{\dd}{\dd y}\nabla G(y,g(y))=q(y)(1,g'(y))$ and $G_{zz}=q$
there. Integrating along the wall, we take
\[
    G(y,z)=\chi\left(\frac z{g(y)}\right)\left[ \int_0^y q(s)\big(y-s+(z-g(s))g'(s)\big)\dd s
       +\frac{q(y)}2(z-g(y))^2\right],
\]
where $\chi$ is smooth, zero below $1/3$ and one above $2/3$.
Near $y_0$ the three moments make the affine term in brackets
vanish, so $G=0$ there. Near the upper wall the endpoint terms
cancel in $G_y$ and
\[
\begin{aligned}
    G_y&=\int_0^y q(s)\dd s+\tfrac12 q'(y)(z-g(y))^2,\\
    G_z&=\int_0^y q(s)g'(s)\dd s+q(y)(z-g(y)).
\end{aligned}
\]
Thus $(G_{yy},G_{yz},G_{zz})(y,g(y))=(q,0,q)$. By
\eqref{eq:wedge}--\eqref{eq:wedgebounds} each derivative of the
cutoff costs a factor $O(y^{-1})$, so
\[
    |\nabla^j G|\lesssim y^{2-j},\quad 0\leq j\leq3,\qquad |S|+y|\nabla S|\lesssim1 .
\]
Include the edge circle in $\Gamma$, so $R\sim y$ near it. For
$\rho_0(\mathbf{x})\ll y$, integrate along a segment to a nearest wall point
$\mathbf{x}_0$, where $S$ is scalar. Thus
\[
   |S(\mathbf{x})-S(\mathbf{x}_0)|+\rho_0|\nabla S(\mathbf{x})|\lesssim\rho_0/y .
\]
This yields \eqref{eq:initialtrace} at both walls. For
$\rho_0\gtrsim y$ boundedness and $|\nabla S|\lesssim1/y$
suffice for \eqref{eq:initialbound}.
The edge carries no force since for any smooth test field $w$,
\[
    \left|\int_\T\int_0^{g(\eps)} w(x,\eps,z)\cdot S(x,\eps,z)\e_2\dd z\dd x\right|
    \lesssim \norm w_\infty g(\eps)\to0 .
\]

Extend $S$ by zero to the rest of $D$. The remaining wall pressure
is $p-q$ on this graph and unchanged elsewhere. It satisfies
\eqref{eq:torque} whenever the original data do. We repeat this
at every opening. The remaining loads vanish near all tips, so
the charts and connecting chains of Section~\ref{sec:stress} stay
away from them. Adding the stresses yields \eqref{eq:firststress}
and \eqref{eq:initialbound}. At a closing tip make the same
construction in reflected coordinates. For an orthogonal map
$\mathbf{x}\mapsto O\mathbf{x}+b$ use $O S(\mathbf{x})O^t$ at the image point. This
preserves the divergence equation and the scalar boundary
values. The transformed load annihilates rigid motions because
the pullback of a rigid test is rigid. In particular the translation
of the origin introduces no torque for a load of zero resultant.
Choose disjoint tip neighborhoods before fixing the finitely
many remaining charts.

Since $g(y)\gtrsim y$ and $R\sim y$, a ball of radius $cR$
near the tip meets at most one wall for $c$ small. Thus
\eqref{eq:wedgebounds} yields the local pressure bound in
\eqref{eq:loads}. The two walls need no common Lipschitz chart.
For \eqref{eq:modulus} we compare both endpoint pressures to
the same wall value whenever the segment meets a wall. Finally
\[
    \int_D R^{-1}\dd\mathbf{x}<\infty,\qquad |D\triangle(D-Y)|\lesssim |Y|
\]
by \eqref{eq:integrable} and the boundary layer bound for each
graph. The subsequent steps use only the geometry of
the newly inserted rods.

\section{Smooth changes in time and space}\label{sec:returns}

Theorem~\ref{thm:smooth} requires $u(t)-u(0)$ to be smooth across
all walls. Such a change preserves the limiting energy transfer.
Indeed for $u\in B^{1/3}_{3,\infty}$ and $w$ Lipschitz, the
trilinear estimate in \eqref{eq:cet} yields
\[
   \norm{\Pi_\ell(u+w)-\Pi_\ell(u)}_1 \lesssim\ell^{-1}m_\ell(w)\big(m_\ell(u)+m_\ell(w)\big)^2
   \lesssim_{u,w}\ell^{2/3}.
\]
We arrange for the time dependence to agree across the two sides
of the main channel and to vanish near the outer walls.

\subsection{The three channels}
Use time $\tau$, unit period in $x$ and period $L$ in $y$. Divide
the $y$ circle into four consecutive intervals
$J_1,R_1,J_2,R_2$, where
\[
    |J_i|=B,\qquad |R_i|=L/2-B,\qquad i=1,2 .
\]
In each $J_i$ the three channels are stationary. In the returns
$R_i$ the normal velocity is one inside those channels.
Choose a common strip height $2H$ in Propositions~\ref{prop:strip}
and~\ref{prop:angled} and a straight collar length $\lambda>0$.
With the end sections of Lemma~\ref{lem:bend} take
\[
    B=2(y_+-y_-)+2\lambda+2H
\]
independently of $L$. The main channel occupies $0<z<h$.
We measure distance outwards from its sides by $s=-z$ below and
$s=z-h$ above (Figure~\ref{fig:returns}).

In each $J_i$ we place a strip with one circular hole in the main
channel. The adjoining flows have pressure zero and velocities
$(b_i,1,0)$ at the inlet and $(a_i,1,0)$ at the exit. We match
the energy flux at the exit, so the only loss is at the inlet,
\[
    J_E=\tfrac12(1+a_i^2),\qquad \tfrac12(1+b_i^2)-J_E=\tfrac12(b_i^2-a_i^2).
\]
The stream leaving the first strip must reach the second with
horizontal velocity $b_2$, and conversely. We let the horizontal
velocity decrease by $k>0$ in $R_1$ and increase by $k$ in $R_2$,
so that
\begin{equation}\label{eq:tworeturns}
    b_2-a_1=-k,\qquad b_1-a_2=k .
\end{equation}

On either side use Lemma~\ref{lem:bend} in the $(y,s)$ plane to
move a unit stream from $0<s<1$ to $d<s<d+1$. After a straight
portion opposite the main strip we bring it back by reflection in
the midpoint of $J_i$ followed by velocity reversal in the plane.
At both ends the planar velocity is $(1,0)$.

The change $-k$ from $J_1$ to $J_2$ should persist across each
main wall and vanish near the outer walls. Let $0\leq A\leq1$ be
smooth on $\R$, equal to one near $(-\infty,0]$ and zero near
$[1,\infty)$. To obtain a change of $-kA(s)$ on both sides we carry
$kA(\Psi)$ in the lower passage of $J_1$ and $-kA(\Psi)$ in the
upper passage of $J_2$, with $\Psi$ as in Lemma~\ref{lem:bend}.
The wall pressure is unchanged and even about the midpoint of $J_i$.

In the other passage start with zero horizontal velocity. We can
then open this side by inserting a strip in $(x,y)$ across the
straight middle portion with $w_+=w_-=\beta=0$ in
Proposition~\ref{prop:strip}. Its ends match $(0,1,0)$ without
energy loss. Its hole joins the adjacent gap to the exterior.

Center each strip of length $2H$ in $J_i$. On each side use the
two end intervals of length $y_+-y_-$ for the outward passage
and its reflection. This leaves a straight collar of length
$\lambda$ at each end of the perforated insert. Continue the main
strip by its constant end streams to the ends of $J_i$.
Where the passages touch, both wall pressures vanish. In the
open gaps the strips are a positive distance apart. Translate
each strip in $x$ to center its hole at $x=0$ modulo one.
This preserves the weak end data and aligns the holes over a
common interval in $x$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.98cm,y=1.04cm,>=Latex,font=\small]
  \foreach \x/\i/\s in {0/1/1,6.8/2/-1}{
    \begin{scope}[shift={(\x,0)}]
      \fill[flow!4] (0,-1.98) rectangle (4.5,1.98);
      \fill[flow!8] (0,-.62) rectangle (6.8,.62);
      \fill[flow!18] (1.49,-.62) rectangle (3.01,.62);
      \fill[flow!4] (2.08,-.62) rectangle (2.42,.62);
      \draw (0,.62)--(2.08,.62)--(2.08,-.62)--(0,-.62);
      \draw (6.8,.62)--(2.42,.62)--(2.42,-.62)--(6.8,-.62);
      \foreach \q in {-1,1}{
        \begin{scope}[yscale=\q]
          \fill[flow!14] (0,.62)--(.4,.62)--(1.4,1.23)
            --(3.1,1.23)--(4.1,.62)--(6.8,.62)--(6.8,1.16)
            --(4.1,1.16)--(3.1,1.77)--(1.4,1.77)--(.4,1.16)--(0,1.16)--cycle;
          \foreach \t in {0,.54} \draw[shift={(0,\t)}] (0,.62)--(.4,.62)--(1.4,1.23)
            --(3.1,1.23)--(4.1,.62)--(6.8,.62);
          \draw[flow,->] (4.91,.89)--(6.34,.89);
        \end{scope}
      }
      \begin{scope}[yscale=\s]
        \fill[flow!4] (2.08,1.2) rectangle (2.42,1.8);
        \draw (2.08,1.23)--(2.08,1.77) (2.42,1.23)--(2.42,1.77);
        \draw[loss,<->,dashed] (2.25,-.97)--(2.25,1.95);
      \end{scope}
      \ifnum\i=1
         \node at (2.25,-1.5) {$k A(\Psi)$};
         \node at (5.65,-2.28) {$-k a(z)$};
      \else
         \node at (2.25,1.5) {$-k A(\Psi)$};
         \node at (5.65,-2.28) {$+k a(z)$};
      \fi
      \draw[flow,->] (4.91,0)--(6.34,0);
      \node at (2.25,2.27) {$J_{\i}$};
      \node at (5.65,2.27) {$R_{\i}$};
      \draw[densely dotted] (4.5,-1.98)--(4.5,1.98);
    \end{scope}
  }
  \node at (2.25,-2.28) {upper side open};
  \node at (9.05,-2.28) {lower side open};
\end{tikzpicture}
\caption{The three channels in the $(y,z)$ plane over one period.
Dashed arrows indicate the connections through the holes for a
range of $x$. The unbroken side carries the marked horizontal
velocity. Below each return we indicate the change of horizontal
velocity from one end to the other, with $a$ as in
\eqref{eq:sidepassive}.}
\label{fig:returns}
\end{figure}

\subsection{Matching the time dependence}
We transport a single profile $\varphi$ around the $y$ circle.
Let $y_1$ be the left endpoint of $R_1$ in a lift, $l>0$ a
length and $\psi$ a smooth nondecreasing function, zero up to
$1/2$ and one from $1$ onwards. On the first half of the period
and then by extension to the second let
\[
    \varphi(y)=\begin{cases}0 & y\in J_1,\\ -k\psi((y-y_1)/l)& y\in R_1,\end{cases}
    \qquad \varphi(y+L/2)=-k-\varphi(y).
\]
For $0\leq\tau$ and $\tau+l<L/2-B$ the first transition lies in
$[y_1+\tau+l/2,y_1+\tau+l]\subset R_1$. Hence $\varphi(y-\tau)$
equals $0$ near $J_1$ and $-k$ near $J_2$.

Let $a(z)$ measure the fraction of this change at height $z$ and
$w_i(z)$ the horizontal velocity in $R_i$ where $\varphi=0$.
Reading the values on the two sides of $J_1$ we obtain
\begin{equation}\label{eq:sidepassive}
\begin{array}{c|ccc}
     & -1<z<0 & 0<z<h & h<z<h+1\\ \hline
 a(z)& A(-z)&1&A(z-h)\\
 w_1(z)& k A(-z)&a_1&0\\
 w_2(z)& k A(-z)&b_1&0 .
\end{array}
\end{equation}
Take $a(0)=a(h)=1$ and extend all three functions by zero
outside $(-1,h+1)$. The values of $w_i$ on the two internal
faces are immaterial.
For $y\in R_i$ and $-1<z<h+1$ take velocity $(w,1,0)$ at
pressure zero, with the exterior prescribed separately. Here
\begin{equation}\label{eq:smoothtable}
    w(\tau,y,z)=w_i(z)+a(z)\varphi(y-\tau),\qquad (\partial_\tau+\partial_y)w=0 .
\end{equation}
At $J_2$ the lower and upper values are $0,-kA(s)$, as required.
In the main channel $w_1-k=b_2$ and $w_2-k=a_2$ by
\eqref{eq:tworeturns}.
Across the lateral walls in the returns all three normal currents
vanish since $u_3=p=0$.

Let $U$ denote the velocity in these coordinates, extended by
any stationary field outside the three channels. Since $a$ is
smooth across all four walls and the change vanishes near $J_i$,
\begin{equation}\label{eq:smoothdirect}
    U(\tau)-U(0) =a(z)\big(\varphi(y-\tau)-\varphi(y)\big)\e_1 .
\end{equation}
We fix a bounded representative of $U(0,\cdot)$ and use
\eqref{eq:smoothdirect} to define $U(\tau)$ at every point.
By periodicity $\int U\dd\mathbf{x}$ is constant. In the energy
the terms in $\varphi^2$ cancel and the cross terms remain,
\[
\begin{aligned}
   \frac{\dd}{\dd\tau}\sum_{i=1}^2\int_{R_i}\frac{w^2}2\dd y
     &=\frac12\sum_{i=1}^2(-1)^{i-1}\big(w_i^2-(w_i-ka)^2\big)\\
     &=-ka(w_2-w_1)=-k(b_1-a_1)\one_{(0,h)} .
\end{aligned}
\]
We will use the same cancellation for velocity increments.

\subsection{A single prescribed rectangle}
For the first assertion of Theorem~\ref{thm:smooth} take $k>0$
small and use Proposition~\ref{prop:strip} with $\beta=a_i^2$.
We choose the four velocities so that \eqref{eq:tworeturns} holds
and only the first inlet dissipates,
\begin{equation}\label{eq:smalltable}
   (b_1,a_1)=(2k,0),\qquad (b_2,a_2)=(-k,k),\qquad \frac{b_i^2-a_i^2}{2}=\begin{cases}2k^2,&i=1,\\0,&i=2.\end{cases}
\end{equation}
Take $l=1$, $0\leq\tau\leq1$ and $L$ a large integer.
Translate the $y$ coordinate so the midpoint of $J_1$ is $H$.
The first main strip then starts at $y=0$. Repeat the unit
$x$ period in $\T_L^3$ and translate the main interval to $LI$
in $z$. Its width is $h=L|I|$, so the available length
$L(1-|I|)$ accommodates the fixed side passages and both
corrections below.

\subsubsection*{Correction of the mean}
Let $\Omega$ denote the three channels in $\T_L^3$ and
$M=\int_\Omega U\dd\mathbf{x}$. By \eqref{eq:smoothdirect}, $M$ is constant.
In a lift of the $z$ interval containing $\Omega$, testing the mass
equation with $z$ yields
\[
    M\cdot\e_3=\int_\Omega U\cdot\nabla z\dd\mathbf{x}=\int_{\partial\Omega}z\,U\cdot n\dd S=0 .
\]
We cancel the other two components by straight flows at zero
pressure. For $j=1,2$ reserve a thin circular tube parallel to
$\e_j$ in a free horizontal slab, using disjoint slabs. Let
$\chi_j$ be a smooth probability density on its transverse disk,
compactly supported there and constant along the tube. Extend it
by zero and take
\[
    U_{\rm c}=-\frac1L\sum_{j=1}^2(M\cdot\e_j)\chi_j\e_j,\qquad
    \int_{\T_L^3}\chi_j\dd\mathbf{x}=L,\qquad \int_{\T_L^3}U_{\rm c}\dd\mathbf{x}=-M .
\]
Since $\partial_j\chi_j=0$ and the supports are disjoint, we have
$\diver U_{\rm c}=0$ and $(U_{\rm c}\cdot\nabla)U_{\rm c}=0$.

\subsubsection*{The exterior fluid}
Let $D$ be the exterior of the channels and the two tubes.
In each $J_i$ the hole in the main strip connects the two inner gaps,
and the perforated side in Figure~\ref{fig:returns} connects them
to the outside. The two outer sides communicate through the free
part of the $z$ circle. Each tube leaves room to pass around its
transverse disk. Thus $D$ is connected, and we leave a horizontal
slab free for the two periodic paths in $x,y$.
With $p$ the prescribed wall pressure and $n$ outward from $D$,
the momentum equation in the assigned fluid yields
\[
    \int_{\partial D} p n\dd S=\frac{\dd}{\dd\tau}\left(M+\int_{\T_L^3}U_{\rm c}\dd\mathbf{x}\right)=0 .
\]

Include in $\Gamma$ the circles over the vertices and the edges
of the strip terminals. At hole rims the pressures agree as in
Section~\ref{sec:channels}. Away from the tips of the inner gaps,
Proposition~\ref{prop:strip} and Lemma~\ref{lem:bend} yield
\eqref{eq:loads}. At each tip the main wall has pressure zero
and the opposite pressure satisfies \eqref{eq:wedgebounds}.
Thus Proposition~\ref{prop:pressure}, with the modification
\eqref{eq:airystress} at the tips, supplies a stationary exterior
of zero mean with all the stated increment bounds. The assigned fluid
satisfies the same bounds by the strip and passage estimates.

Finally take $\sigma=1/(LT)$ in \eqref{eq:rescale}. With $a,\varphi$
translated along with the channels, \eqref{eq:smalltable} and
\eqref{eq:smoothdirect} yield
\[
\begin{aligned}
    \defect[u]&=2\sigma^3 k^2\dd t\,(\mathcal H^2\restr\Sigma),\\
    u(t)-u(0)&=\sigma a(Lz)\big(\varphi(L(y-\sigma t))-\varphi(Ly)\big)\e_1 .
\end{aligned}
\]
With $L$ fixed, $k=(a_*/(2\sigma^3))^{1/2}$ is admissible for
all sufficiently small $a_*>0$. This yields \eqref{eq:change}
with $v=\sigma$.

\subsection{Prescribing the energy with smooth changes}
For the second assertion of Theorem~\ref{thm:smooth} we confine
the pressure to $J_1,J_2$. Thus we must balance the forces separately
in each stationary interval with zero load on the free parts of
the end faces. We pair two copies of the three channels.

In the first copy take opposite tangential velocities on $J_1$
and $J_2$, with a strict decrease in magnitude across each strip,
\begin{equation}\label{eq:largetable}
    b_1=-b_2>a_1=-a_2>0,\qquad k=b_1+a_1,\qquad \frac{b_i^2-a_i^2}{2}=\frac{k(b_1-a_1)}2 .
\end{equation}
Reflection in $x$ yields the second main strip. Reflect its
zero-data side insert in $x$ as well, placing it on the opposite
side. This preserves the zero-data
end currents and the common hole coordinate. The main velocities
satisfy \eqref{eq:tworeturns}. On $R_1,R_2$ their profiles are
$a_1+\varphi(y-\tau)$ and $b_1+\varphi(y-\tau)$, respectively.

Use periods $1,L,P$ in $x,y,z$, respectively. Take
$J_1=(0,B)$, $J_2=(L/2,L/2+B)$ and center the first main channel
at $z=P/4$. For the second copy apply the isometry
\begin{equation}\label{eq:pairing}
    (x,y,z)\longmapsto(-x,B-y,P-z)
\end{equation}
to the first, negating the velocity and keeping the pressure.
This map preserves each $J_i$ modulo periods and interchanges the
returns. The velocity integrals cancel and the losses add.
Recall that $s$ measures distance from the main wall. Take
$P>2h+C$ with $C=4(1+\sup_{\text{side passages}}s)$. Then
$P/4-h/2-s>1$ throughout both passages, leaving free
neighborhoods of $0$ and $P/2$ on the transverse circle.

\subsubsection*{The two exterior components}
Both perforated passages face $z=P/2$ in $J_1$ and $z=0$ in
$J_2$. All four inner gaps reach the middle of $J_i$, where the
holes in the main and side strips join them to this free interval.
The two unperforated passages span $J_i$ and separate the other
component. Both components contain an $x$ loop. Cutting each
in the opposite free interval, we use the following lifts in $z$.
\[
\begin{array}{c|cc}
    &\text{component through the holes}&\text{other component}\\ \hline
    J_1 &(0,P)&(-P/2,P/2)\\
    J_2 &(-P/2,P/2)&(0,P).
\end{array}
\]

\begin{center}
\begin{tikzpicture}[x=.88cm,y=.82cm,>=Latex,
                     every node/.style={font=\small,inner sep=1pt}]
 \foreach \a/\t in {0/0,4/{P/4},8/{P/2},12/{3P/4},16/P}{
   \node[above] at (\a,3.6) {$\t$};
   \draw[black!60] (\a,3.37)--(\a,3.56);
 }
 \foreach \y/\j in {1.95/1,0/2}{
  \begin{scope}[shift={(0,\y)}]
   \node[left] at (-.28,.68) {$J_{\j}$};
   \fill[loss!12] (0,0) rectangle (16,1.36);
   \ifnum\j=1
     \fill[flow!16] (2,0) rectangle (14,1.36);
     \def\walls{2,14}\def\openings{6,10}
     \node[text=flow] at (8,.68) {through holes};
     \foreach \a in {1,15} \node[text=loss] at (\a,.68) {other};
   \else
     \fill[flow!16] (0,0) rectangle (6,1.36);
     \fill[flow!16] (10,0) rectangle (16,1.36);
     \def\walls{6,10}\def\openings{2,14}
     \node[text=loss] at (8,.68) {other};
     \foreach \a in {1,15} \node[text=flow] at (\a,.68) {holes};
   \fi
   \foreach \a in \walls{\fill[black!80] (\a-.21,0) rectangle (\a+.21,1.36);}
   \foreach \b in {0,.98}{
    \foreach \a in \openings{\fill[black!80] (\a-.21,\b) rectangle (\a+.21,\b+.38);}
    \foreach \a in {4,12}{\fill[black!80] (\a-.79,\b) rectangle (\a+.79,\b+.38);}
   }
   \draw[black!65] (0,0) rectangle (16,1.36);
   \foreach \a in {0,8,16}{
     \draw[black!55,densely dashed] (\a,-.12)--(\a,.42) (\a,.94)--(\a,1.48);
   }
  \end{scope}
 }
 \node at (8,-.52) {One period in $z$, with $0$ and $P$ identified};
\end{tikzpicture}

\smallskip
\begin{minipage}{.95\linewidth}\small
Broad bars denote the main channels, narrow bars the side
passages and breaks the holes. The cuts lie in the free intervals.
\end{minipage}
\end{center}

The isometry \eqref{eq:pairing} preserves each component $D$
and the pressure and reverses the normal. Hence
\[
    \int_{\partial D} p n\dd S=-\int_{\partial D} p n\dd S=0 .
\]
Since both the lever arm and the normal reverse, we check the
torque separately. Let $y_c$ be the midpoint of $J_i$. On each
unperforated outer wall $S$, the functions $p,n_z,z$ are even
and $n_y$ is odd about $y_c$. Hence
\begin{equation}\label{eq:unperforated}
    \int_S p n_y\dd S=0,\qquad \int_S p\big((y-y_c)n_z-z n_y\big)\dd S=0 .
\end{equation}
We obtain the torque condition for the component between the
two outer graphs. Translating an individual graph by $mP$ in
$z$ changes its axial torque by $-mP\int_S p n_y\dd S=0$.
We may therefore use \eqref{eq:unperforated} in either lift.

In the lift of the component through the holes the assigned
channels also avoid the cut. Take $w=(0,-z,y-y_c)$. Inside the
stationary intervals $\mathbf T:\nabla w=0$. Let $A_-,A_+$
be the sections of all the assigned channels at the lower and
upper $y$ endpoints of $J_i$. On these sections $p=U_3=0$
and $U_2=1$ in one copy, $U_2=-1$ in the other. Hence
\[
 \mathbf T\e_2=(U_1U_2,1,0),\qquad w\cdot\mathbf T\e_2=-z .
\]
The geometric outward normals of $A_-,A_+$ are $-\e_2,\e_2$
in \emph{both} copies. Testing the stationary momentum balance
on the channels with $w$ and writing $n_S$ for their outward
side normals yields
\[
 \sum_S\int_S p\,w\cdot n_S\dd S
      =\int_{A_+} z\dd x\dd z-\int_{A_-} z\dd x\dd z=0,
\]
since the end sections coincide in this lift. Remove the
unperforated outer graphs by \eqref{eq:unperforated} and reverse
the remaining normals. This yields \eqref{eq:torque} for the
component through the holes. Fill each component by a stationary
fluid of zero mean with zero pressure on the free parts of the
end faces. The exterior in the returns stays at rest.

\subsubsection*{Choice of the speeds}
We repeat the cell $n$ times in $y$. A normal speed of order
$1/n$ then suffices for order one loss at bounded tangential
speed. The inlet momentum flux is of order $1/n$, which the strip
can carry at speed $1/\sqrt n$ and pressure $1/n$.

As in \eqref{eq:window}, we construct the flow up to physical
time $T'=E_0/D_*$. We need room in a return for the main
stream to travel until $T'$, with less than $E_1$ of energy
left at that time. Choose the fraction $\sigma$
of one $y$ period traversed per unit time and then the width $h$
so that
\begin{equation}\label{eq:finalmargin}
    E_0<\frac{D_*}{2\sigma},\qquad \frac{D_*}{2\sigma}(1+1/h)<E_0+E_1 .
\end{equation}
For instance, take $D_* /(2\sigma)=E_0+E_1/2$ and then $h$ large.
Fix an integer $P>2h+C$ and take $L$ a large multiple of $P$.
Repeat the cell in a cube of side $nL$ and use \eqref{eq:rescale}
with normal speed $v_n=\sigma/n$ and length factor $nL$.
At physical time $t$ before translation the time $\tau$ in
\eqref{eq:smoothtable} and the transition length $l$ are
\[
    \tau=v_n nLt=\sigma Lt,\qquad l=\eta L,\qquad 0<\eta<1/2-\sigma T' .
\]
The first inequality in \eqref{eq:finalmargin} allows this choice
of $\eta$. For large $L$ we have $\sigma LT'+l<L/2-B$.

In the final units let $U_n=v_n b_1$ and $\gamma_n=v_n a_1$ be
the tangential inlet and exit speeds. The four inlets have total
area $4h$ in the original cell of volume $LP$, hence area
$4hn/P$ per unit volume after rescaling. By \eqref{eq:largetable}
we require
\[
    -E'(t)=\frac{4hn}{P}\frac{v_n}{2}(U_n^2-\gamma_n^2)=D_* .
\]
For a constant $\gamma>0$ to be chosen, take
\begin{equation}\label{eq:smoothrates}
   \gamma_n=\frac{\gamma}{\sqrt n},\qquad U_n^2=\frac{D_*P}{2h\sigma}+\gamma_n^2,\qquad
   S_n=(v_n^2+\gamma_n^2)^{1/2}.
\end{equation}
We use \eqref{eq:physical} with exit speed $S_n$. In the first
strip the normal speed is $v_n$ and the tangential speed changes
from $U_n$ to $\gamma_n$. Hence
\[
    (w,c)=\frac{(\gamma_n,v_n)}{S_n},\qquad f_+=\frac{v_n(U_n-\gamma_n)}{S_n^2},\qquad f_-=\beta=0 .
\]
Since
\[
   (w,c)\to(1,0),\qquad f_+\to\frac{\sigma}{\gamma^2}\sqrt{\frac{D_*P}{2h\sigma}},
\]
we fix $\gamma$ large enough that the last limit is less than
$\epsilon_*/2$. We may use one local family of strips for all
large $n$.

\subsubsection*{Uniform estimates on the stationary intervals}
We use the original lengths and the final velocity units.
The scales of the velocity in the plane of each strip or passage
and of the pressure are
\[
\begin{array}{c|cc}
 &\text{planar speed}&\text{pressure magnitude}\\ \hline
 \text{main strip}&O(S_n)&O(S_n^2)\\
 \text{side passages, including their strips}&O(v_n)&O(v_n^2) .
\end{array}
\]
The passive components $v_n k A=(U_n+\gamma_n)A$ and the tangential
components of the straight flows may be of order one. Neither enters
the wall pressure.

Divide the prescribed pressures by $S_n^2$. The force and torque
conditions are homogeneous. All walls are fixed, including the circles in the main strips.
The normalized bounds in \eqref{eq:loads} and \eqref{eq:wedgebounds}
are uniform. Scaling back, the exterior velocity $V$ and pressure
$p$ on $J_i$, extended by zero, satisfy
\[
    \norm V_{L^\infty\cap B^{1/q}_{q,\infty}}\lesssim_q S_n,\qquad
    \norm p_{L^\infty\cap B^{1/r}_{r,\infty}}\lesssim_r S_n^2,\qquad q>2,\ r>1.
\]
Since $|J_i|=B$ is fixed, the constants are independent of $L$.

\subsubsection*{The energy budget}
The contribution of $J_1,J_2$ to the energy is $O(L^{-1})$.
In each return the squared speed in the main channel is at most $U_n^2+v_n^2$. By
\eqref{eq:sidepassive}--\eqref{eq:smoothtable} the two sides
together contribute per unit length in $y$ and per $x$ period,
with $-k\leq\varphi\leq0$,
\[
   v_n^2+\frac{v_n^2}2\big((k+\varphi)^2+\varphi^2\big)\int_0^1 A(s)^2\dd s
    \leq v_n^2+\frac{(U_n+\gamma_n)^2}2 .
\]
Summing over four returns of length $L/2-B$ and dividing by $LP$,
we obtain
\begin{align*}
   \widetilde E(0)&\leq \frac{h(U_n^2+v_n^2)+2v_n^2+(U_n+\gamma_n)^2}{P} +O(L^{-1})\\
       &=\frac{D_*}{2\sigma}(1+1/h) +O(n^{-1/2}+L^{-1})<E_0+E_1
\end{align*}
for all large $n,L$ by \eqref{eq:finalmargin}. Since the loss
rate is $D_*$, we have
\[
    0\leq\widetilde E(T')=\widetilde E(0)-E_0<E_1 .
\]
Thus \eqref{eq:window} yields $E(t)=E_0-D_*t$ on $[0,T]$.
We use $\tau=\sigma L(t_*+t)$ from now on.

\subsubsection*{The pressure and the change in time}
Write $u_{n,L},p_{n,L}$ for the fields on the unit torus. On each
$J_i$ of the original cell the zero extension of the pressure has
increments bounded in $L^r$ to the power $r$ by
$C_r S_n^{2r}\min\{1,|Y|\}$ at displacement $Y$. Replacing $Y$
by $nLY$ and dividing by $LP$ yields, for $1<r<\infty$,
\begin{equation}\label{eq:smallsmoothp}
   \norm{p_{n,L}}_\infty\lesssim n^{-1},\qquad \int_{\T^3}|\delta_Y p_{n,L}|^r\dd\mathbf{x}
       \lesssim_r \frac{n^{-r}}L\min\{1,nL|Y|\}.
\end{equation}
The pressure is supported on a volume fraction at most $2B/L$.

For the lower bounds take $Y=\rho\e_2/(nL)$ with $\rho>0$ small
and fixed. Let $\Omega_\rho$ denote the region taken by this
translation from the constant shear $(U_n,v_n,0)$ at zero
pressure into the first main strip of the first copy. Its volume
is $h\rho/(LP)$. Since $v_n=o(S_n)$ and $v_n U_n\sim S_n^2$, we
apply \eqref{eq:opposed} with $a=v_n$, $U=U_n\sim1$ and $m=C S_n$.
As in \eqref{eq:crossproduct},
\[
    -\av p\sim S_n^2,\qquad \frac1{|Y|}\int_{\Omega_\rho}\delta_Yp_{n,L}\,\delta_Y(u_{n,L})_1\dd\mathbf{x}
       =\frac{hn}P\av{p(W-U_n)}\sim nS_n^2\sim D_* .
\]
By Jensen's inequality $\int_{\Omega_\rho}|\delta_Yp_{n,L}|^r\dd\mathbf{x}
\geq|\Omega_\rho|\,|\av p|^r$. Together with \eqref{eq:smallsmoothp} this yields
\[
    \norm{p_{n,L}}_{L^r}\sim_r n^{-1}L^{-1/r},\qquad \norm{p_{n,L}}_{B^{1/r}_{r,\infty}}\sim_r n^{1/r-1}.
\]
In particular we can fix $L$ large and then let $n\to\infty$.

By \eqref{eq:smoothdirect} and \eqref{eq:pairing} the velocity
change is a sum of two terms of the form \eqref{eq:change}, with
speeds $\pm v_n$ and disjoint supports in $z$. The time shift
translates the two periodic profiles by $\pm v_n t_*$. Since $l=\eta L$
and $\partial_t\tau=\sigma L$, for every $j\geq1$,
\[
   \norm{\partial_t^j u_{n,L}}_\infty \leq (U_n+\gamma_n)(\sigma/\eta)^j\norm{\psi^{(j)}}_\infty\lesssim_j 1 .
\]
The bounds on $J_i$ and $R_i$ cover $j=0$.
This completes the proof of Theorem~\ref{thm:smooth}.\qed

\subsection{The exact \texorpdfstring{$4/3$ and $4/5$}{4/3 and 4/5} laws}\label{sec:signed}

The two averages in \eqref{eq:signedlaws} are the mixed and longitudinal
moments $M=M_1$ and $N=N_1$ of Section~\ref{sec:local-laws}.
We make no assumption of isotropy.

\begin{proof}[Proof of Proposition~\ref{prop:signedlaws}]
We first show that the joint distribution is independent of time.
As the fast portions of the main channel shrink, we compare the
increments entering the two returns with those leaving them.

\subsubsection*{Exchange between the two returns}
Work in the original lengths of \eqref{eq:smoothtable}.
Consider $\mathbf{x}+Y^j$, $0\leq j\leq m$, with $Y^0=0$. Take their
diameter smaller than the distances from the moving transitions
to the ends of the returns, the collar widths where $A=0,1$
and the separation of the copies if there are two. If any velocity
changes during the time interval, all points therefore lie in
one return of one copy, inside the three channels.

Let $\Delta f=(f(z+Y^j_3)-f(z))_{j=1}^m$.
For almost every $z$, \eqref{eq:sidepassive} yields
\[
   w_2-w_1=(b_1-a_1)\one_{(0,h)},\qquad \Delta a=0\quad\text{or}\quad \Delta w_1=\Delta w_2 .
\]
Indeed if any point lies in the main channel then $a=1$ at every
point. Otherwise $w_1=w_2$ at all of them.

Fix these transverse coordinates and let $I_i=\bigcap_{j=0}^m(R_i-Y^j_2)$.
For $y\in I_i$ the increments have only a first component. By \eqref{eq:smoothtable} the vector
$V=(\delta_{Y^j}U_1)_{j=1}^m$ satisfies
$(\partial_\tau+\partial_y)V=0$. Its values at the ends of
$I_1,I_2$ are
\[
    (\Delta w_1,\Delta w_2-k\Delta a)\quad\text{at entry},\qquad
    (\Delta w_1-k\Delta a,\Delta w_2)\quad\text{at exit}.
\]
If $\Delta a=0$, each entry equals its exit. Otherwise the two
vectors exchange places (Figure~\ref{fig:exchangeincrements}).
Thus for every continuous $\Phi$ on $\R^m$ translation in $y$ yields
\begin{equation}\label{eq:shortsecond}
    \partial_\tau\sum_{i=1}^2\int_{I_i}\Phi(V(\tau,y))\dd y
         =\sum_{i=1}^2(-1)^{i-1}\big[\Phi(\Delta w_i)-\Phi(\Delta w_i-k\Delta a)\big]=0 .
\end{equation}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line width=.52pt,>=Latex]
  \foreach \base/\tag/\leftink/\rightink in {2.55/1/flow/drive,0/2/drive/flow}{
    \begin{scope}[shift={(0,\base)}]
      \node[font=\normalsize] at (.36,.50) {$I_\tag$};
      \draw[black!54] (.97,-.30)--(.83,-.30)--(.83,1.31)--(.97,1.31);
      \node[anchor=east] at (2.46,1.01) {$\tau$};
      \node[anchor=east] at (2.46,0) {$\tau+\eta$};
      \foreach \y/\shiftx in {1.01/0,0/1.64}{
        \begin{scope}[shift={(2.71,\y)}]
          \fill[\leftink!15] (0,-.31) rectangle ({4.25+\shiftx},.31);
          \fill[black!8] ({4.25+\shiftx},-.31) rectangle ({6.24+\shiftx},.31);
          \fill[\rightink!15] ({6.24+\shiftx},-.31) rectangle (12.25,.31);
          \draw[black!64] (0,-.31) rectangle (12.25,.31);
          \draw[black!52] ({4.25+\shiftx},-.31)--++(0,.62)
                         ({6.24+\shiftx},-.31)--++(0,.62);
          \ifnum\tag=1
            \node[\leftink] at ({2.125+.5*\shiftx},0) {$\Delta w$};
            \node[\rightink] at ({9.245+.5*\shiftx},0) {$\Delta w-k\Delta a$};
          \else
            \node[\leftink] at ({2.125+.5*\shiftx},0) {$\Delta w-k\Delta a$};
            \node[\rightink] at ({9.245+.5*\shiftx},0) {$\Delta w$};
          \fi
          \draw[black!66,-Latex,line width=.80pt]
            ({4.69+\shiftx},0)--++(1.11,0);
        \end{scope}
      }
      \foreach \x in {6.96,8.95}
         \draw[black!57,densely dashed] (\x,.70)--++(1.64,-.39);
      \draw[thin,black!52,densely dotted] (6.96,1.32)--(6.96,1.69)
                                     (8.60,.31)--(8.60,1.69);
      \draw[{Latex[length=1.5mm]}-{Latex[length=1.5mm]}]
             (6.96,1.58)--(8.60,1.58) node[midway,above=-1pt] {$\eta$};
    \end{scope}
  }
  \node[anchor=west] at (2.71,4.19) {entry};
  \node[anchor=east] at (14.96,4.19) {exit};
  \draw[-Latex] (13.06,4.18)--(13.86,4.18) node[midway,above=-1pt] {$y$};
\end{tikzpicture}
\caption{When $\Delta a\ne0$, let $\Delta w=\Delta w_1=\Delta w_2$.
The colors mark the two end values of the increment vector $V$.
In time $\eta>0$ both transitions (grey) travel a distance $\eta$.
For each color the length gained in one return equals the length
lost in the other. Thus the integral of $\Phi(V)$ over both returns
stays constant.}
\label{fig:exchangeincrements}
\end{figure}

We integrate in $x,z$, reflect for the second copy and rescale.
Since the diameter is at most $2\max_j|Y^j|$, we may take $r_0$
independent of $m$.

Taking $m=1$ and $\Phi(v)=v^2$ in \eqref{eq:shortsecond}, we
obtain $\partial_t\norm{\delta_Yu}_2^2=0$
for $|Y|<r_0$. In particular, if $2\ell<r_0$, the energy removed
by filtering is constant in time,
\[
    E(t)-\tfrac12\norm{u_\ell(t)}_2^2=\tfrac14\iint\phi_\ell(Y)\phi_\ell(Z)\norm{\delta_{Y-Z}u(t)}_2^2\dd Y\dd Z .
\]
Thus \eqref{eq:energyell} yields the exact total flux
$\int_{\T^3}\Pi_\ell(u(t))\dd\mathbf{x}=D$. Even the local flux is
independent of time. Indeed, if the averaging ball ever meets a
moving transition, it lies in a return where only $u_1$ varies
and $\partial_1u=0$ for all time. Thus only the $11$ entry of
$R_\ell$ can be nonzero and $\Pi_\ell=0$. All other balls see
stationary fluid.

The time derivative in \eqref{eq:twopoint} vanishes. Integrating
the two identities in turn for $0<r<r_0$ yields
\[
    M(t,r)=-\frac{4D}{r^2}\int_0^r s^2\dd s=-\frac43 Dr,\qquad
    N(t,r)=\frac3{r^4}\int_0^r s^3 M(t,s)\dd s=-\frac45 Dr .
\]
\end{proof}

\subsubsection*{The effect of a side wall}
Consider a straight return as in Sections~\ref{sec:channels},
\ref{sec:affine} and~\ref{sec:limits}. Measure $y$ along the flow,
let $b>0$ be the transport speed and let the tangential velocity
go from $\gamma$ to $U$. Suppose the two sides of the moving
transition border a constant shear $C\e_1$, with $C=0$ in these
three constructions.

We integrate in $y$ between two fixed sections in the plateaus
on either side of the moving transition. For small $|Y|$ only
pairs crossing a lateral face contribute to
$\partial_t\norm{\delta_Yu}_2^2$. Indeed, inside the return
the squared increment travels in $y$ and vanishes on both
plateaus. Across a side its two endpoint values are
$(\gamma-C)^2+b^2$ and $(U-C)^2+b^2$. Since the transverse
intervals of crossing have total length $2|Y_3|$, the contribution
of this return is
\[
    2b|Y_3|\big((\gamma-C)^2-(U-C)^2\big).
\]
For $C=0$ this is $-4|Y_3|$ times the loss per unit area.
The returns carrying the loss have common width $h=|I|$, $\ell$
and $1/L$, respectively. Summing and using $\av{|\omega_3|}=1/2$,
we obtain with $D=-E'$
\[
    \partial_t\norm{\delta_Yu}_2^2=-4D|Y_3|/h,\qquad \partial_t\av{\norm{\delta_{r\omega}u}_2^2}=-2Dr/h .
\]
Thus for sufficiently small $r>0$ integration of \eqref{eq:twopoint} yields
\begin{align*}
    M(t,r)&=-\frac{4D}{r^2}\int_0^r s^2\left(1-\frac{s}{2h}\right)\dd s
        =-\frac43Dr+\frac{Dr^2}{2h},\\
    N(t,r)&=\frac3{r^4}\int_0^r s^3M(t,s)\dd s=-\frac45Dr+\frac{Dr^2}{4h}.
\end{align*}
For the total transfer the same correction is linear in the
averaging length. Indeed by the filtered energy identity above,
\[
   \gamma_\phi=\iint\phi(Y)\phi(Z)|Y_3-Z_3|\dd Y\dd Z,\qquad
   \int_{\T^3}\Pi_r\dd\mathbf{x}=D\left(1-\gamma_\phi\frac rh\right).
\]
Exactly half of this correction comes from the moving transitions.
For $\chi=\one_{(0,h)}$ the two edge profiles are complementary,
$\chi_r(z+h)=1-\chi_r(z)$ for $|z|<r$. Moreover the overlap
of the translates by $rY_3$ and $rZ_3$ has length $h-r|Y_3-Z_3|$
on the support of the two kernels. Thus
\[
   2\int\chi_r^2(1-\chi_r)\dd z=\int\chi_r(1-\chi_r)\dd z=h-\int\chi_r^2\dd z=r\gamma_\phi .
\]
By \eqref{eq:sideflux}, with $b(U^2-\gamma^2)/2$ in place of
$d^2/2$ in the integral over $y$, the transitions together
contribute $-D\gamma_\phi r/(2h)$.

\subsubsection*{Exact laws on a prescribed rectangle}
In Theorem~\ref{thm:energy} we can also obtain \eqref{eq:signedlaws}
and $\int_{\T^3}\Pi_r\dd\mathbf{x}=D_*$ for all sufficiently small $r$. It suffices
to take $C=(U+\gamma)/2$ beside each moving transition. Then
$(\gamma-C)^2=(U-C)^2$, so $\partial_t\norm{\delta_Yu}_2^2=0$.
The second return in \eqref{eq:longreturns} already has $C=0$
as required. For the first add the stationary shear
$(vw+A/2)\e_1$ at zero pressure on the two boxes
\[
    -b(s+2\eta)<y<-b\eta/2,\qquad z\in(-\ell/A,0)\cup(\ell,\ell+\ell/A).
\]
Here $x$ runs over $\T$. By \eqref{eq:thinrates}, for small $v$
we have $1/A<\alpha$ and $b(s+2\eta)<1-B/L$ uniformly in the
allowed widths. Thus the boxes fit in the free lateral margins,
away from the mean correction and the second return. They border
the moving transition for $0\leq\tau\leq T'$ and all wall fluxes
vanish.

Let $u_{\rm box}$ be the added shear and $\Delta m$ its momentum.
Since $|\supp u_{\rm box}|\lesssim b\ell/A$, we have
\[
 |\Delta m|\lesssim b\ell,\qquad
 A^{2-j}\int_{\T^3}|u_{\rm box}|^j\dd\mathbf{x}\lesssim_j bA\ell
 \lesssim\ell v^2,\qquad j\geq2 .
\]
Use $m+\Delta m$ in the mean correction since
$|m+\Delta m|\lesssim\ell v$. The resulting flow satisfies
\[
 u=AG\e_1+u_{\rm box}+u_{\rm slow},\qquad
 G u_{\rm box}=0\ \text{a.e.},\qquad \norm{u_{\rm slow}}_\infty\lesssim v .
\]
The boxes are stationary, so \eqref{eq:plugenergy},
\eqref{eq:window} and \eqref{eq:momentlimit} persist.
The pressure is unchanged and the perimeter bound yields
\[
 \norm{\delta_Y u_{\rm box}}_q^q
 \lesssim_q A^q(\ell/A+b)|Y|\lesssim_q A^q\ell |Y|.
\]
Cancellation for the constant test leaves the localized lower
bounds in \eqref{eq:spatialflux} and \eqref{eq:locallaws} intact.

Although $\norm{\delta_Yu}_2^2$ is constant, the distribution
of $\delta_Yu$ can vary. Take $Y=\rho\e_3$ with $0<\rho$ smaller
than the widths of the boxes, returns and free margins. For a
transition $w(y-bt)$ take fixed sections $y_-,y_+$ in the
plateaus $\gamma,U$. Both increments change sign on reversing
the crossing, so on either lateral face
$\delta_Yu_1\,\delta_Yu_2=b(w-C)$. The two faces contribute
\[
    2\rho b\,\partial_t\int_{y_-}^{y_+}\big(w(y-bt)-C\big)\dd y
    =2\rho b^2(\gamma-U)
\]
to the derivative of the mixed moment, independently of $C$.
Summing over the two returns in \eqref{eq:longreturns}, we obtain
\[
    \partial_t\int_{\T^3}\delta_Yu_1\,\delta_Yu_2\dd\mathbf{x}
    =2\rho(-b^2A+2b_0^2vw_0)
    =2\rho fv^2(b_0/\alpha-b)>0
\]
for small $v$ by \eqref{eq:plugspeeds} and \eqref{eq:thinrates}.

\subsection{Distance to shears}

The large velocities in the returns are all parallel to $\e_1$.
This suggests subtracting a shear to measure the size of the part
of the flow responsible for the loss of energy. We allow any direction
$\xi\in\mathbb S^2$. By a shear in this direction we mean a field
$w\xi$ with scalar profile $w$ satisfying $\xi\cdot\nabla w=0$ in
distributions. Such a field solves the stationary Euler equations
with constant pressure whenever $w\in L^2$.

\goodbreak
\begin{samepage}
\begin{proposition}[Distance to shears]\label{prop:nearshear}
Fix the large period $L$ in the second construction of
Theorem~\ref{thm:smooth} and denote the resulting velocities by $u_n$.
For $2<q<\infty$ write $B_q=B^{1/q}_{q,\infty}$. Uniformly in
$t\in[0,T]$ and $\xi\in\mathbb S^2$ we have
\begin{enumerate}
\item The velocity satisfies $\norm{u_n(t)}_{B_q}\sim_{L,q} n^{1/q}$.
\item The distance to shears in direction $\xi$ satisfies
\begin{equation}\label{eq:sheardistance}
    \inf_{\substack{w\in B_q\\ \xi\cdot\nabla w=0}}\norm{u_n(t)-w\xi}_{B_q}\sim_{L,q}
       \begin{cases}
           n^{1/q-1/2}&\xi=\pm\e_1,\\
           n^{1/q}&\xi\ne\pm\e_1.
       \end{cases}
\end{equation}
\end{enumerate}
\end{proposition}
\end{samepage}

By \eqref{eq:sheardistance} the distance to the family of all shears
in $B_3$ decreases like $n^{-1/6}$. The loss remains equal to $D_*$.
Even directions converging to $\e_1$ have errors of order $n^{1/3}$
as long as they differ from $\pm\e_1$.

\begin{proof}
Write $p_n=p_{n,L}$ and $u_n=w_n\e_1+R_n$. For $w_n$
take the first component on the returns and straight collars
and the passive components in the side passages, all extended
by zero. They are independent of $x$ and
by \eqref{eq:smoothdirect} the remainder $R_n$ is stationary.
In the original cell $w_n$ is uniformly bounded and piecewise
Lipschitz since $v_n k=U_n+\gamma_n$ is bounded and $\Psi$ in
Lemma~\ref{lem:bend} is fixed. A displacement of length $r$
crosses these boundaries on a volume $O_L(r)$. The remainder
has size $O(S_n)$ in $L^\infty\cap B_q$ on the main strips and
the exterior and $O(v_n)$ elsewhere, including zero extensions.
Consequently, in the final coordinates,
\[
    \norm{\delta_Yw_n}_q^q+S_n^{-q}\norm{\delta_Y R_n}_q^q \lesssim_{L,q}\min\{1,nL|Y|\}.
\]
Thus $\norm{w_n(t)}_{B_q}+S_n^{-1}\norm{R_n}_{B_q}\lesssim_{L,q} n^{1/q}$,
which yields both upper bounds since $S_n\sim n^{-1/2}$ by \eqref{eq:smoothrates}.

Subtracting $w\e_1$ preserves the normal component. For
$Y=\rho\e_2/(nL)$ take $\Omega_\rho$ as after \eqref{eq:smallsmoothp}
and write $N=(u_n)_2(\mathbf{x}+Y)$.
By \eqref{eq:inletlaws} and Jensen's inequality,
\[
    \frac{\norm{\delta_Y(u_n-w\e_1)}_q^q}{|Y|}\geq\frac{hn}P\av{|N-v_n|^q}
       \geq\frac{hn}P(-\av p)^{q/2}\gtrsim_q n S_n^q .
\]

For $\xi\ne\pm\e_1$ average in $x$, denoting this average by a
bar. Let $e=(0,e_2,e_3)$ be a unit vector parallel to
$(0,\xi_2,\xi_3)$. The shear condition yields
\[
    e_2\partial_y\bar w+e_3\partial_z\bar w=0,\qquad \delta_{se}\bar w=0,\quad s\in\R,
\]
where the second identity follows by smoothing. This holds even for an arbitrarily small projection
of $\xi$. Taking $Y=\rho e/(nL)$
we have
\[
    \norm{\delta_Y(u_n-w\xi)}_q\geq\norm{\delta_Y\overline{(u_n)_1}}_q .
\]

This displacement crosses either the end or the side of the fast
stream. Work in the original lengths, with displacement $\rho e$
and the first main channel at $0<z<h$. Take $\rho<\min\{1,h/4\}$.
If $|e_2|\geq1/2$, orient
$e$ so that $e_2>0$. The layer of thickness $\rho e_2$ just before
the first inlet with $h/4<z<3h/4$ moves into the main strip.
The first component changes from $U_n$ to $O(S_n)$.

Otherwise take $e_3>1/2$. Near the end of $R_2$ the plateau
$\varphi=0$ has length at least $L/2-B-\sigma LT'-l>3$ for
large $L$. Take a unit interval in its middle. For
$h-\rho e_3<z<h$ the displacement takes the main stream into the
upper side of the same return. By \eqref{eq:sidepassive} the first
component changes from $U_n$ to zero.

In both cases the first component decreases by at least $U_n/2$
uniformly in $x$ on a volume fraction $\gtrsim\rho/(LP)$. Hence
\[
    \frac{\norm{\delta_Y(u_n-w\xi)}_q^q}{|Y|}\gtrsim_q\frac{\rho}{LP}\frac{nL}{\rho}\gtrsim_q n .
\]
Taking $w=0$ yields the lower bound for $\norm{u_n(t)}_{B_q}$.
By the pressure estimate after \eqref{eq:smallsmoothp} we also have
$\norm{u_n(t)}_{B_q}\norm{p_n}_{B_{q/(q-1)}}\sim_{L,q} D_*$ as in \eqref{eq:crossproduct}.
\end{proof}

\subsection{How close can the time dependence be to analytic?}
Each difference $W=u(t)-u(s)$ in Theorem~\ref{thm:smooth} is a
smooth shear parallel to $\e_1$ and independent of $x$. Thus
\[
    \diver(W\otimes W)=\partial_x(W_1^2)\e_1=0.
\]
In particular, $W$ is a stationary Euler flow. We ask how fast
the time derivatives must grow if the energy decreases. For the
necessary bound we use only the stationary equation for $W$ and
the decay of its normalized increments.

Let $u\in C^\infty([0,T];L^2)$ solve \eqref{eq:euler} weakly.
For every $s,t\in[0,T]$ assume that
\begin{equation}\label{eq:steadydifferences}
    u(t)\in B^{1/3}_{3,\infty},\qquad m_\ell(W)=o(\ell^{1/3}),\qquad
    \int_{\T^3}(W\otimes W):\nabla v\dd\mathbf{x}=0
\end{equation}
for every smooth divergence-free $v$, with $m_\ell$ as in
\eqref{eq:cet}. We measure the growth of the time derivatives by
$d_j(t)=\norm{\partial_t^{j+1}u(t)}_2$. Let $M_0=1$, $M_j>0$
be prescribed growth bounds. We will see that at nonzero energy
slope a bound on $(d_k/d_0)^{1/k}$ also bounds every earlier root.
We therefore take
\[
    \mu_j=\inf_{k\geq j}M_k^{1/k},\qquad j\geq1,\qquad 1/0=+\infty .
\]
For instance $M_j=j!$ corresponds to analytic growth with $\mu_j\sim j$.

\goodbreak
\begin{samepage}
\begin{proposition}[Growth of the time derivatives]\label{prop:time}
Under \eqref{eq:steadydifferences}, $E'$ and all the $d_j$ are constant.
\begin{enumerate}
\item If $\alpha=E'\ne0$, then $d_j>0$ for all $j$, the roots
$(d_j/d_0)^{1/j}$ are nondecreasing and
\begin{equation}\label{eq:derivsum}
    \sum_{j\geq1}\left(\frac{d_0}{d_j}\right)^{1/j}\leq
    \frac{\exp(1)}{|\alpha|}\min_{t\in[0,T]}\sqrt{2E(t)\left(2E(t)-\frac{\alpha^2}{d_0^2}\right)} .
\end{equation}
\item If $\sum_{j\geq1}\mu_j^{-1}<\infty$, both constructions of
Theorem~\ref{thm:smooth} can be made to satisfy
\[
    \norm{\partial^j\partial_t u}_\infty\leq C R^j M_j,\qquad j\geq0
\]
for every space-time derivative $\partial^j$ of order $j$.
For pure time derivatives the constants can be uniform along the
sequence.
\end{enumerate}
\end{proposition}
\end{samepage}

Thus if $\sum_{j\geq1}\mu_j^{-1}=\infty$, the bound
$d_j(t_*)\leq C R^j M_j$ for every $j$ at a single time $t_*$ forces
conservation of energy. Otherwise for every $k\geq j\geq1$,
\[
    \left(\frac{d_j}{d_0}\right)^{1/j}\leq\left(\frac{d_k}{d_0}\right)^{1/k}
       \leq\max\{1,C/d_0\}\, R M_k^{1/k}.
\]
Taking the infimum over $k$ contradicts \eqref{eq:derivsum}.

\begin{proof}
We first compute the rate of change of the inner product
$(u(s),u(t))$ by considering the energy of the midpoint.
Write $D=\partial_s+\partial_t$ for simultaneous translation of the
two times. We claim that for each of the fields
\[
    Z=u(s),\qquad Z=u(t),\qquad Z=\tfrac12(u(s)+u(t)),
\]
we have, in the real $L^2$ inner product,
\[
   (DZ,v)=\int_{\T^3}(Z\otimes Z):\nabla v\dd\mathbf{x}
\]
for every smooth divergence-free $v$. Indeed the momentum equation
holds against $v$ at every time by continuity of $u'$ in $L^2$ and
of $u\otimes u$ in $L^1$. For the midpoint we average the two
equations and use \eqref{eq:steadydifferences} to drop the last term in
\[
   \tfrac12\big(u(s)\otimes u(s)+u(t)\otimes u(t)\big)=Z\otimes Z+\tfrac14 W\otimes W .
\]

All three fields have the same energy derivative along $D$. Indeed,
mollifying in space and testing with $Z_\ell$ yields
\[
    \tfrac12 D\norm{Z}_2^2=\lim_{\ell\to0}(DZ_\ell,Z_\ell)
      =-\lim_{\ell\to0}\int_{\T^3}\Pi_\ell(Z)\dd\mathbf{x} .
\]
For any two choices $Z,\widetilde Z$, by \eqref{eq:cet} we have
\[
    \norm{\Pi_\ell(Z)-\Pi_\ell(\widetilde Z)}_1\lesssim\ell^{-1}m_\ell(W)\big(m_\ell(u(t))+m_\ell(u(s))\big)^2=o(1) .
\]
It follows that $E'(s)=E'(t)=\alpha$ is constant. Taking
$Z=\tfrac12(u(s)+u(t))$ we obtain
\[
    D(u(s),u(t))=D\big(2\norm{Z}_2^2-E(s)-E(t)\big)=2\alpha .
\]
In particular $D\norm{W}_2^2=0$.

\subsubsection*{Orthogonalizing the time derivatives}
Apply $\partial_s^i\partial_t^j$ to the inner product identity
and take $s=t$. Since $D$ differentiates along the diagonal,
\[
    \frac{\dd}{\dd t}(\partial_t^i u(t),\partial_t^j u(t))=0,\qquad i+j\geq1.
\]
Thus for $v_j=\partial_t^{j+1}u$ the inner products
$(v_i,v_j)$ and $(u,v_j)$ are constant, as are $d_j=\norm{v_j}_2$.

Suppose $\alpha\ne0$. Thus $d_0>0$. To estimate how fast the
successive derivatives grow, let $P_j$ be the orthogonal projection
onto $\operatorname{span}\{v_0,\ldots,v_{j-1}\}$, with $P_0=0$.
Denote the length of the new component of $v_j$ by $r_j$ and,
as long as it is positive, write
\[
    r_j=\norm{v_j-P_jv_j}_2,\qquad g_j=(v_j-P_jv_j)/r_j,\qquad c_j=(u,g_j).
\]
The Gram matrix is constant, so $r_j,c_j$ and the coefficients
of $g_j$ in $v_0,\ldots,v_j$ are constant.

Consider the energy left after removing the first $j\geq1$ directions,
assuming $r_0,\ldots,r_{j-1}>0$. We have
\[
    P_ju=\sum_{i<j}c_i g_i,\qquad \tfrac12\norm{u-P_ju}_2^2=E(t)-\tfrac12\sum_{i<j}c_i^2 .
\]
Only the highest derivative in $P_j u$ can leave the span under
differentiation. Since $u'=v_0$ belongs to the span, it follows that
\begin{equation}\label{eq:gramproduct}
    \alpha=(u-P_j u,u'-(P_j u)')=-\frac{c_{j-1}}{r_{j-1}}(u-P_j u,v_j).
\end{equation}
Thus $v_j$ lies outside the span, so $r_j>0$ and
$(u-P_j u,v_j)=r_j c_j$. By induction $d_j\geq r_j>0$ for every $j$.
Differentiating $(v_{j-1},v_j)$ yields
\[
    d_j^2=-(v_{j-1},v_{j+1})\leq d_{j-1}d_{j+1}.
\]
Thus the ratios $d_j/d_{j-1}$ are nondecreasing, as are their
successive geometric means $(d_j/d_0)^{1/j}$.

The first coefficient is $c_0=\alpha/d_0$. The remaining ones
account for at most the squared length of $u$ perpendicular to
$u'$. By \eqref{eq:gramproduct}, Cauchy's and Bessel's inequalities,
\begin{align*}
    |\alpha|\sum_{j\geq1}\frac{r_{j-1}}{r_j}&=\sum_{j\geq1}|c_{j-1}c_j|
       \leq\left(\sum_{i\geq0}c_i^2\sum_{j\geq1}c_j^2\right)^{1/2}\\
    &\leq\sqrt{2E(t)\left(2E(t)-\frac{\alpha^2}{d_0^2}\right)} .
\end{align*}

We sum the geometric means of the ratios by Carleman's inequality.
Indeed $r_0=d_0$ and $\prod_{j=1}^n j(1+1/j)^j=(n+1)^n$, so
the arithmetic-geometric mean inequality yields
\begin{align*}
    \sum_{n\geq1}\left(\frac{d_0}{d_n}\right)^{1/n} &\leq\sum_{n\geq1}\left(\frac{r_0}{r_n}\right)^{1/n}\\
       &\leq\sum_{n\geq1}\frac1{n(n+1)}\sum_{j=1}^n j(1+1/j)^j\frac{r_{j-1}}{r_j}
        \leq\exp(1)\sum_{j\geq1}\frac{r_{j-1}}{r_j}.
\end{align*}
Taking the minimum over $t$ in the energy bound yields
\eqref{eq:derivsum}.

\subsubsection*{Choice of the smooth profiles}
Assume $\sum_j\mu_j^{-1}<\infty$. We can therefore fit intervals
of lengths proportional to $\mu_j^{-1}$ into any prescribed
transition region. Take $a_0=2c/\mu_1$, $a_j=c(1+2^{-j})/\mu_j$
for $j\geq1$, with $c>0$ small enough that $\sum_{j\geq0}a_j$
is less than the prescribed length. By \cite[Lemma~3.3]{Rai22}
the convolution of the uniform probability densities on $[0,a_j]$,
$j\geq0$, is a smooth probability density $f$. After translation
it is supported inside the region and satisfies
\[
    \norm{f^{(k)}}_\infty\leq\frac1{a_0}\prod_{j=1}^k\frac2{a_j}\leq\frac1{a_0}(2\mu_m/c)^k,
            \qquad 0\leq k\leq m,\ m\geq1.
\]
Each factor $2/a_j$ is the total variation of the derivative of
one interval density.

Use these densities for $\psi'$ and $-A'$ in
\eqref{eq:sidepassive}--\eqref{eq:smoothtable}, supported in
$(1/2,1)$ and $(0,1)$, respectively. The primitives satisfy bounds
of the same form since $\mu_m\geq\mu_1>0$. Each moving term in
$\partial_t u$ is $-v a(z)\varphi'(y-vt)\e_1$ by \eqref{eq:change}.
For $i+j+k=m\geq1$, affine rescaling and the bounds for the two factors yield
\[
    \norm{\partial_z^i\partial_y^j\partial_t^k\partial_t u}_\infty
       \leq C R^m \mu_m^i\mu_m^{j+k}\leq C R^m M_m .
\]
The $x$ derivatives vanish. In the sequence the transverse supports
are disjoint and the time slopes have magnitude $\sigma/\eta$.
In particular
\[
    \norm{\partial_t^{m+1}u_{n,L}}_\infty \leq (U_n+\gamma_n)(\sigma/\eta)^{m+1}\norm{(\psi')^{(m)}}_\infty
      \leq C R^m M_m
\]
uniformly in $n,L$.
\end{proof}

For example take $M_j=(j\log^2(e+j))^j$ for $j\geq1$. Then
$\mu_j=j\log^2(e+j)$ and $\sum_j\mu_j^{-1}<\infty$. By
Proposition~\ref{prop:time} and $j^j\leq e^j j!$, for $W(t)=u(t)-u(0)$
we obtain
\begin{equation}\label{eq:analyticbound}
   \norm{\partial^j W}_\infty\leq C^{j+1}j!\log(j+2)^{2j}.
\end{equation}
For derivatives in space only we integrate the corresponding
derivative of $\partial_t u$ in time. In particular the changes
belong simultaneously to every Gevrey class of order $\beta>1$,
since $\log(j+2)^{2j}\leq C_\beta^{j+1}(j!)^{\beta-1}$ by
$j!\geq(j/e)^j$.

Conversely, for nonzero slope even an unbounded subsequence of orders
with $d_j\leq C R^j j!$ is impossible. By monotonicity of the
roots and \eqref{eq:derivsum},
\[
   j\left(\frac{d_0}{d_j}\right)^{1/j}\leq2\sum_{k=\lceil j/2\rceil}^j
      \left(\frac{d_0}{d_k}\right)^{1/k}\to0 ,
\]
whereas the proposed bound and $j!\leq j^j$ would imply $j(d_0/d_j)^{1/j}\gtrsim1$
along the subsequence.

\appendix
\section{Constant vorticity patches}\label{app:patches}

In Lemma~\ref{lem:pair} we prescribed the disks and solved for
the vorticity. We can instead prescribe constant vorticity on each
core and solve for its boundary. We obtain real analytic boundaries.
The strip retains the same fluxes and increment bounds, with
Lipschitz continuity across the patch boundaries. For counter-rotating patches see Hmidi and Mateu
\cite{HM17}. We need the exterior velocity to depend smoothly on
the incident square $E$.

\subsection{The shape and the drift}
As in Lemma~\ref{lem:disk}, we prescribe the positive modes
$\varphi$ of the incident velocity per unit residue. Since the
boundary of the patch moves, we match on $|z|=2$. Write
$\varphi(z)=\sum_{j\geq1}\varphi_jz^j$ with small $C^{1,1/2}$ norm
on this circle.

We use a Fourier norm in the angular variable so that we can
invert the linearized equation one coefficient at a time. For
$g(\theta)=\sum_j g_j e^{\ii j\theta}$ let
\[
    |g|_\rho=\sum_{j\in\Z}\rho^{|j|}|g_j|,\qquad \rho=3/2 .
\]
This is a Banach algebra norm, invariant under translations and
conjugation. Its elements extend holomorphically to
$|\Im\theta|<\log\rho$. The choice $\rho<2$ leaves room to evaluate
the incident field inside the matching circle.

For a real function $r$ with $|r|_\rho+|r'|_\rho<1/16$ let
$\Omega$ have boundary
\[
    X(\theta)=(1+r(\theta))e^{\ii\theta},\qquad r_1=r_{-1}=0 .
\]
The vanishing first harmonics fix the center. With $\av{\cdot}$ the
average in $\theta$, area $\pi$ determines the mean analytically,
\[
    1+\av r=\sqrt{1-\av{(r-\av r)^2}} .
\]
The vorticity is two on $\Omega$ and zero outside. Its stream
function and complex velocity are
\begin{equation}\label{eq:patchF}
    U_\Omega(z)=\frac1\pi\int_\Omega\log|z-\xi|\dd A(\xi),\qquad
    T(z)=2\partial_z U_\Omega(z)=\frac1\pi\int_\Omega\frac{\dd A(\xi)}{z-\xi} .
\end{equation}
For the boundary to remain at rest it must be a streamline. We
choose the shape $r$ and the uniform drift $m_0\in\C$ so that
\begin{equation}\label{eq:patchtrace}
   \Psi(z)=U_\Omega(z)+\Re\left(m_0z+\int_0^z\varphi(w)\dd w\right),\qquad
   \Psi(X(\theta))=\Psi_\partial
\end{equation}
for some constant $\Psi_\partial$. At a circle a translation leaves
the self-induced stream constant along the translated boundary.
The drift supplies exactly the two missing first harmonics.

\subsection{Analytic dependence of the trace}
We need the derivative of the trace in the same Fourier algebra.
A boundary integral with a bounded kernel suffices. Indeed
$\partial_{\bar\xi}((\bar\xi-\bar z)/(\xi-z))=1/(\xi-z)$ away
from $z$. By Stokes' formula,
\begin{equation}\label{eq:tracegradient}
    T(z)=-\frac1{2\pi\ii}\oint_{\partial\Omega}\frac{\bar\xi-\bar z}{\xi-z}\dd\xi .
\end{equation}
This holds also at $z=X(\theta)$ since the integrand has modulus
one and excising a circle of radius $\eta$ costs $O(\eta)$.

For $0<|h|\leq\pi$ write $r_h=r(\theta+h)$ and divide the chord
by its value on the circle,
\[
   Q=\frac{X(\theta+h)-X(\theta)}{e^{\ii\theta}(e^{\ii h}-1)}
      =1+r_h+\frac{r_h-r}{e^{\ii h}-1},\qquad |Q-1|_\rho\leq |r|_\rho+|r'|_\rho .
\]
Here $|e^{\ii jh}-1|\leq|j||e^{\ii h}-1|$. At $z=X(\theta)$ and
$\xi=X(\theta+h)$ the quotient in \eqref{eq:tracegradient} is
$-e^{-\ii(2\theta+h)}\bar Q/Q$. The geometric series for $1/Q$
converges in the algebra uniformly in $h$. Since $|X'|_\rho<\infty$,
integration yields real analytic dependence of $T\circ X$ on $r$.
For the incident velocity we have
\[
    |X|_\rho\leq\rho(1+|r|_\rho)<7/4,\qquad |\varphi(X)|_\rho\leq\norm{\varphi}_{L^\infty(|z|=2)}\sum_{j\geq1}(|X|_\rho/2)^j .
\]
Hence $(\Psi\circ X)'=\Re((T(X)+m_0+\varphi(X))X')$ depends real
analytically on $(r,m_0,\varphi)$. Taking the mean-zero primitive
yields the trace modulo constants in the same norm
$|g|_\rho+|g'|_\rho$ as the shape.

\subsection{The velocity on the two sides of the boundary}
Subtract the unit disk. The remaining vorticity lies in
$15/16<|z|<17/16$, so we may take moments of either sign.
For $n\in\Z$ radial integration yields
\begin{equation}\label{eq:patchmoments}
    b_n=\frac1\pi\int_\C(\one_\Omega-\one_\D)\xi^n\dd A(\xi)
       =2\av{e^{\ii n\theta}r\int_0^1(1+tr)^{n+1}\dd t},\qquad b_0=0 .
\end{equation}
Since $1+tr$ and its inverse have norm at most
$(1-|r|_\rho)^{-1}$, taking the Fourier coefficient at $-n$ yields
\[
   |b_n|\leq\frac{2|r|_\rho}{1-|r|_\rho}\big(\rho(1-|r|_\rho)\big)^{-|n|} \leq(3/4)^{|n|}.
\]
The last integral in \eqref{eq:patchmoments} extends analytically
to complex $r$ with the same bound. The unit disk induces velocity
$\bar z$ inside and $1/z$ outside by radial symmetry and
$\Delta U_\D=2\one_\D$. Expanding the difference in \eqref{eq:patchF}
at infinity and at zero and adding back this velocity, we obtain
\[
    T(z)=\begin{cases} 1/z+\sum_{n\geq1} b_n z^{-n-1} &\text{outside }\overline\Omega,\\
       \bar z-\sum_{n\geq1} b_{-n}z^{n-1} &\text{inside }\Omega .
    \end{cases}
\]
Indeed $\partial_{\bar z}T=\one_\Omega$, so the identities extend
to the indicated regions by holomorphy of $T$ and $T-\bar z$,
respectively. The ratios for absolute convergence up to the wall are
at most $(3/4)/(15/16)$ outside and $(3/4)(17/16)$ inside.
In particular both series have uniformly bounded first derivatives.
As $1/z$ is locally integrable,
$T$ is continuous by \eqref{eq:patchF}, hence Lipschitz across
the boundary.

\subsection{The derivative at the disk}
We compute the derivative using the exterior series, which
converges even on the moving boundary. Integrating from infinity,
with $U_\Omega(z)-\log|z|\to0$, we have
\[
    U_\Omega(X)=\log|X|-\Re\sum_{n\geq1}\frac{b_n}{n X^n}.
\]
For a variation $k=\dot r$ at the disk, $k_0=k_{\pm1}=0$ and
$\dot b_n=2k_{-n}$ by \eqref{eq:patchmoments}. Let $\Omega_t$ have
boundary $X_t=(\sqrt{1-t^2\av{k^2}}+tk)e^{\ii\theta}$, so the
area stays equal to $\pi$ for real $t$. For complex $t$ near
zero use the analytic square root at one in $X_t$ and continue
$b_n$ by the last integral in \eqref{eq:patchmoments}. On a fixed
small parameter disk, $|X_t|\geq 7/8$ and $|b_n(t)|\leq(3/4)^n$.
The series \emph{before} taking the real part is therefore normally
convergent, with termwise derivative at zero by Cauchy's formula.
Taking the real part and differentiating $\log|X_t|$ along the
real axis yields
\[
    \left.\frac{\dd}{\dd t}U_{\Omega_t}(X_t)\right|_{t=0}
       =k-\Re\sum_{n\geq1}\frac{2k_{-n}}n e^{-\ii n\theta}.
\]
Thus at $r=m_0=\varphi=0$
the differential of the trace modulo constants is
\begin{equation}\label{eq:patchlinear}
    (k,\dot m_0)\longmapsto\Re(\dot m_0 e^{\ii\theta})+
                     \sum_{|j|\geq2}(1-1/|j|)k_j e^{\ii j\theta}.
\end{equation}
The first coefficient is $\dot m_0/2$. The remaining multipliers
lie in $[1/2,1]$, so the inverse is bounded in the chosen norm.

By the implicit function theorem \cite[Theorem~4.5.4]{BT03}
the shape $r$ and drift $m_0$ depend real analytically on
$\varphi$. On $|z|=2$ we have
$K(\Psi)=\varphi+\sum_{j\geq0}m_jz^{-j}$ with $m_1=1$ and
$m_{n+1}=b_n$ for $n\geq1$. By \eqref{eq:patchlinear}, the
$n$-th coefficient of the linearized condition \eqref{eq:patchtrace}
for $n\geq2$ reads
\[
    (1-1/n)\dot r_n+\frac{\dot\varphi_{n-1}}{2n}=0 .
\]
Thus the counterpart of \eqref{eq:diskmodes} is
\begin{equation}\label{eq:patchmodes}
    \dot m_0=\dot m_2=0,\qquad \dot m_{n+1}=2\dot r_{-n}=-\frac{\overline{\dot\varphi_{n-1}}}{n-1},\qquad n\geq2.
\end{equation}

\subsection{Matching the pair}
Here $M=1$ and $\dd\mu=\one_\Omega\dd A/\pi$. Since $\Psi=\Psi_\partial$
on $\partial\Omega$, in distributions we have
\[
    (\partial_x+\ii\partial_y)K(\Psi)^2=4\one_\Omega K(\Psi)
        =4(\partial_x-\ii\partial_y)\big((\Psi-\Psi_\partial)\one_\Omega\big).
\]
Thus \eqref{eq:corepressure} with $Q=1$ yields \eqref{eq:resdisk}
on $|z|=2$.
We can now use \eqref{eq:pairF}--\eqref{eq:localIFT} without changing
any of the equations. The bound $|m_{n+1}|\leq(3/4)^n$ is the
same as for the smooth disks. The matching circles now have
radius $2\eps$ in pair coordinates. At $\eps=0$
we recover \eqref{eq:pointbalance} and exactly the same derivative
in \eqref{eq:localIFT}. Thus we obtain
\eqref{eq:localres} and \eqref{eq:localseries}, also for complex
trial residues.

Once the residues are real, in $z=(\zeta-c_\sigma)/\eps$ coordinates
the patches are $\Omega_\sigma$ and we take
\[
    \psi=\gamma_\sigma\Psi_\sigma,\qquad B=B_0+\frac{2\gamma_\sigma^2}{\eps^2}
       (\Psi_\sigma-\Psi_{\partial,\sigma})\one_{\Omega_\sigma}.
\]
Since the trace of the correction vanishes, in pair coordinates
\[
    \Delta\psi=\frac{2\gamma_\sigma}{\eps^2}\one_{\Omega_\sigma}(z),\qquad
    \nabla B=(\Delta\psi)\nabla\psi,\qquad \diver(Bv)=0
\]
also hold across the boundary. The pressure $p=B-|v|^2/2$ is
Lipschitz. In \eqref{eq:rotation}, $\psi$ scales by
$r_i$ and $\omega$ by $r_i^{-1}$. At fixed sizes, writing $s_0$
for the distance to the nearer end, we obtain the wall estimate
\[
    |v|+|p|+s_0(|\nabla v|+|\nabla p|)\lesssim1\qquad\text{almost everywhere}.
\]

\section{Dependence on the two vortex length scales}\label{app:radii}

How much do the rows move when we resolve a double pole into a
pair, and then give each vortex a positive radius? Recall that
$\delta$ measures nominal separation in row units and $\eps$ measures core
radius in pair units. We treat the disks of Section~\ref{sec:cores}
and the patches of Appendix~\ref{app:patches} together.

Take $C_+=1$ and keep $b=-1/3$. Fix $a$ sufficiently large
and $d_+,d_-,\kappa$ in \eqref{eq:datapair} sufficiently small.
Let $x(\delta,\eps)=(W,V,L)$ denote the solution of the row
equations in the product norm of \eqref{eq:arraynorm}. At zero
sizes we use their smooth extension. The bounds below concern
the exterior data. The velocity inside a core can grow as its radius
decreases. On the first row of either end, $V_1=0$ and the other
two arrays have just one coefficient each. Write
\[
    x_1=\big(\wh W_1(1/2),\wh L_1(0)\big).
\]
These measure the two components of the alternating displacement
in \eqref{eq:ansatz}.

\goodbreak
\begin{samepage}
\begin{proposition}\label{prop:sizes}
Fix the weight $\alpha$ and the core model, including $\omega_0$
for smooth cores. For the lengths in \eqref{eq:rotation} compare
two sufficiently small pairs of sizes with the other data fixed.
Then
\begin{equation}\label{eq:sizes}
    \norm{x-\tilde x}\sim_a |x_1-\tilde x_1|\sim_a |\delta^2-\tilde\delta^2|+|\eps^4-\tilde\eps^4|.
\end{equation}
The constants may also depend on $\alpha$ and the core model.
\end{proposition}
\end{samepage}

In particular the first row alone determines the two sizes locally.
We first check that the solution is $C^1$ in $\delta^2,\eps^4$ up
to zero. The lower bound requires that these two parameters move
the first row in different directions.

\subsection{The order of the core correction}
Why does the core radius first enter to the fourth power?
Across a core of radius $\eps$ the incident velocity varies by
$O(\eps)$. Its size relative to the vortex speed is $O(\eps^2)$.
The response at the first order is a second angular harmonic.
Reaching a fixed distance from the center costs another $\eps^2$.

Indeed, fix $f,D,\nu$ near their base values and solve the middle
equation of \eqref{eq:localIFT} for the two incident fields. Its
derivative in the unknowns at $\eps=0$ is the identity. In the
Taylor norm $\norm\varphi_4=\sum_{j\geq1}4^j|\varphi_j|$ we have
\[
    \mathcal P_+ A_\sigma=O(\eps),\qquad \varphi_\sigma=\frac{\eps}{\gamma_\sigma}\mathcal P_+A_\sigma=O(\eps^2).
\]
This norm controls both boundary norms used for the cores. By
\eqref{eq:diskmodes} and \eqref{eq:patchmodes} the first moment
has zero derivative. Thus
\[
    m_{\sigma,1}=1,\qquad m_{\sigma,2}=O(\eps^4),\qquad
    |m_{\sigma,j+1}|\lesssim(3/4)^j \norm{\varphi_\sigma}_4,\quad j\geq2.
\]
Indeed, for smooth disks subtract the radial vorticity in the
moment integral \eqref{eq:coremoments}. The difference is
$O(\norm{\varphi_\sigma}_4)$ and supported in $|z|\leq3/4$.
For patches use \eqref{eq:patchmoments} with
$|r|_\rho\lesssim\norm{\varphi_\sigma}_4$. Hence for $|\zeta-c_\sigma|\geq1/5$,
\[
    \left|T_\sigma(\zeta)-\frac{\gamma_\sigma}{\zeta-c_\sigma}\right|
         \lesssim|\eps|^5+|\eps|^2\sum_{j\geq2}(4|\eps|)^j\lesssim|\eps|^4 .
\]
The same estimate holds in the Laurent norm at $R_0$.

At the zero radius values of $f,D,\nu$, replacing each $T_\sigma$
by its point pole therefore costs $O(\eps^4)$ both on $|\zeta|=R_0$
and in the two contour integrals \eqref{eq:coreforce}. The remaining
equations in \eqref{eq:localIFT} have residual $O(\eps^4)$. Their
invertible derivative transfers this bound to $f,D,\nu$ and
\eqref{eq:localseries}. In particular
\[
    \partial_\eps^j a_l(E,0)=0,\qquad 1\leq j\leq3,\ l\geq2
\]
for all nearby $E$, hence also after differentiation in $E$.
At fixed $(x,Y)$ the dependence of \eqref{eq:joint} on $\eps$
enters only through the $a_{l,i}$, with no division by a small
parameter in \eqref{eq:gapexp}. Implicit differentiation thus
yields $x(\delta,\eps)-x(\delta,0)=O_a(\eps^4)$.

\subsection{Parity and varying core radii}
Changing $\delta$ to $-\delta$ reflects the argument in
\eqref{eq:incident}. The corresponding local solution is
\[
   (E(\zeta),F(\zeta),D,\nu)\longmapsto(E(-\zeta),F(-\zeta),D,-\nu).
\]
Indeed the new residues are $-\gamma_{-\sigma}$. In either core
take $\Psi_{-\sigma}(-z)$, whose gradient changes sign.
At the center reflection in \eqref{eq:circlefield} commutes with
$\zeta\mapsto-\zeta$ if we reverse $\nu$, and the prescribed
coefficient $2\delta^3\lambda$ changes sign as required.
Consequently
\[
    a_l\longmapsto(-1)^l a_l,\qquad (-\delta)^{l-2}(-1)^l a_l=\delta^{l-2}a_l,\qquad
    \frac{-\nu}{(-\delta)^3}=\frac{\nu}{\delta^3}.
\]
Thus \eqref{eq:exterior} and \eqref{eq:gapexp} are unchanged.
By uniqueness $x$ is even in $\delta$. Since the first three
$\eps$ derivatives vanish at $\eps=0$, Taylor's formula yields
\[
    \partial_{\delta^2}x=\tfrac12\int_0^1\partial_\delta^2 x(t\delta,\eps)\dd t,\qquad
    \partial_{\eps^4}x=\tfrac18\int_0^1(1-t)^2\partial_\eps^4 x(\delta,t\eps)\dd t .
\]
Thus $x$ is $C^1$ in the two indicated powers, including their
one-sided derivatives at zero. This yields the upper bound in
\eqref{eq:sizes}.

\subsubsection*{The dipole coefficient}
To vary the core radii independently we first compute the strength
of one pair in a unit incident field. Let $E=1$ and write $F=f+P$
on the outer circle, with $P$ containing only negative powers.
For each small $P$ the equation $[(f+P)^2]_{\geq0}=1$ has solution
$f=1$, unique nearby by the Neumann series in Lemma~\ref{lem:pair}.
Thus $2\nu=[F^2]_{-1}=0$. We denote the leading coefficient of
the velocity perturbation by $M(\eps)$,
\[
    F=1+M(\eps)\zeta^{-2}+O(|\zeta|^{-3}),\qquad M(\eps)=a_2/2=1+O(\eps^4).
\]

For any nearby $E$ with real residues, let $\Omega$ be the union
of the two cores in pair coordinates. Apply \eqref{eq:corepressure}
on $|\zeta|=R_0$ with $Q=\zeta^{l-1}$. Since $B=B_0$ off $\Omega$,
\[
    a_l=\frac{2(l-1)}\pi\int_{\Omega}\zeta^{l-2}(B_0-B)\dd A,\qquad l\geq2.
\]
The identity holds also for patches since the boundary terms
cancel by continuity of $B$ and $F$.
For a smooth core $g\geq0$ implies $G\leq0$ in \eqref{eq:diskB}.
In a patch $B-B_0$ has zero boundary values and Laplacian
$\omega^2>0$. Thus $B_0-B\geq0$ and is positive in part of each
core. Summing the series on $|\zeta|=R_0$ yields
\[
    F(\zeta)^2-E(\zeta)=\frac2\pi\int_{\Omega}\frac{B_0-B(w)}{(\zeta-w)^2}\dd A(w),\qquad
    M(\eps)=\frac1\pi\int_{\Omega}(B_0-B)\dd A>0,\quad E=1.
\]

\subsubsection*{Independent radii}
Take a prescribed small array $(\eps_i)$ in $\X$, with
$\inf_i\eps_i>0$. Write $M_i=M(\eps_i)$ at ordinary sites and
$M_0=1$. To retain the unit coefficient of the double pole in
the model take the pair scale $r_i$ as below. By \eqref{eq:realforces}
the normalized source after matching is
\[
    r_i=\frac{\delta\ell_i}{\sqrt{M_i}},\qquad \mathcal V_i=-\frac{\Im\nu_i}{\delta^3\sqrt{M_i}}=-\frac{\Im[F]_{-1}}{\delta^4}.
\]
Here $[F]_{-1}$ is in row units. Use $r_i/\ell_i$ in place of
$\delta$ in the pair coordinate \eqref{eq:rotation} and in the
argument of the incident field in \eqref{eq:incident}. The prefactor
$2\delta^2$ in the exterior square stays fixed. Thus
\[
    B_{l,i}=\frac{(r_i/\ell_i)^l}{2\delta^2} C_s^{2-l}a_{l,i},\qquad
    B_{2,i}\big|_{\delta=0}=\frac{2M_i}{2M_i}=1,\qquad r_i\Im\nu_i=-\delta^4\ell_i\mathcal V_i .
\]
Thus the model at zero separation and both identities
\eqref{eq:gapexp} and \eqref{eq:masscontour} are unchanged.
Smooth dependence in the array algebra and the same inverse at zero separation
yield the solution. The positive lower bound on $\eps_i$ keeps
velocity and pressure uniformly bounded near the cores.

\subsection{The first two coefficients of the dipole}
We return to \eqref{eq:rotation} with a common core radius
parameter $\eps$. For angular order $n\geq2$ denote the response
to the incident field by
\begin{equation}\label{eq:chin}
    \chi_n=
    \begin{cases}
       -1/(n-1)&\text{for a patch},\\
       (\lambda_n-n)/(\lambda_n+n)&\text{for a smooth disk}.
    \end{cases}
\end{equation}
Here $\lambda_n$ is the normal derivative for unit boundary
amplitude in Lemma~\ref{lem:disk}. Since $-1<\lambda_n<n$, both
responses are negative. We claim that
\begin{equation}\label{eq:dipole}
    M(\eps)=1+2\chi_2\eps^4+2\chi_3\eps^6+O(\eps^8).
\end{equation}

Take $E=1$, so $f=1$ and $\gamma_\pm=\pm1$. By uniqueness
under conjugation and reflection $\zeta\mapsto-\zeta$, $D$ is
real and $F(-\zeta)=F(\zeta)$. In the contour integral for
$2M=a_2$ the two cores therefore contribute equally. Since
$\oint F^2\dd\zeta=0$ around each core by \eqref{eq:localres},
we can measure its moment from the center of that core. Thus
\[
    M=\frac1{4\pi\ii}\oint_{|\zeta|=R_0}\zeta F^2\dd\zeta
      =\frac1{2\pi\ii}\oint_{|\zeta-c_+|=1/5}(\zeta-c_+)F^2\dd\zeta .
\]

We compute this moment for a single core with arbitrary small
incident modes $\varphi$. Write $\av{\cdot}$ for the average against
its normalized vorticity and $m_{j+1}=\av{z^j}$. In core coordinates
we need the coefficient of $z^{-2}$ in
\[
    \left(m_0+\varphi(z)+\sum_{j\geq1}m_j z^{-j}\right)^2 .
\]
As $m_1=1$ and $m_0=-\av{\varphi}$ by \eqref{eq:resdisk}, the
coefficient is $1+2\mathcal C(\varphi)$, where
\begin{equation}\label{eq:localq}
    \mathcal C(\varphi)=\av{z\varphi}-\av z\av\varphi
        =\sum_{n\geq2}\varphi_{n-1}(m_{n+1}-m_2m_n).
\end{equation}
Thus only the variation of the incident velocity across the core
enters. By \eqref{eq:corepressure} with $Q=z$ this coefficient
measures the integrated Bernoulli deficit.

At $\varphi=0$ all nonconstant moments vanish by radial symmetry.
Since the moments depend smoothly on $\varphi$, \eqref{eq:diskmodes}
and \eqref{eq:patchmodes} yield
\[
    \mathcal C(\varphi)=\sum_{n\geq2}\chi_n|\varphi_{n-1}|^2+O(\norm\varphi_4^3).
\]
Indeed on either matching circle of radius at most two the
Taylor remainder in $m_{n+1}$ is $O(2^n\norm\varphi_4^2)$, while
$|\varphi_{n-1}|\leq4^{1-n}\norm\varphi_4$. The quadratic term
is negative in every nonzero direction. For a pure strain
$\varphi(z)=cz$ the cubic term vanishes. In fact the rotation
$z\mapsto\ii z$ replaces $\varphi$ by $\ii\varphi(\ii z)$ and
$m_{j+1}$ by $\ii^{-j}m_{j+1}$. Thus $\mathcal C$ is invariant
while $cz$ changes sign.

In the positive core of the pair the normalized square is
$\eps^2F(c_++\eps z)^2$ on the matching circle. Thus
\eqref{eq:localq} yields $M=1+2\mathcal C(\varphi_+)$. By the
estimate on $T_-$ and $D-1=O(\eps^4)$ we have
\[
    A_+(z)=1-\frac1{1+\eps z}+O(\eps^4),\qquad \varphi_+(z)=\eps\mathcal P_+ A_+(z)=\eps^2z-\eps^3z^2+\eps^4z^3+O(\eps^5)
\]
in the Taylor norm of radius four. Hence the cubic term is
$O(\eps^7)$ and the quadratic term yields
\[
    M-1=2\chi_2\eps^4+2\chi_3\eps^6+O(\eps^7).
\]
Changing $\eps$ to $-\eps$ rotates the core coordinates by $\pi$
without changing the exterior velocity. Since $M$ is smooth and even,
the remainder is $O(\eps^8)$, as in \eqref{eq:dipole}.

\subsection{How the two sizes move the first row}
For the differential at zero sizes take $d_+=d_-=\kappa=0$.
We reduce the variation in $\eps$ to a change of a single pole.
Indeed, at $\delta=0$ all ordinary sites have incident square one.
By \eqref{eq:dipole} and \eqref{eq:exterior}, with $M=M(\eps)$,
\[
    B_{2,0}=1,\qquad B_{2,i}=M,\quad i\ne0,\qquad B_{l,i}=0,\quad l>2.
\]
Divide the incoming equations by $M$ and the two equations
in \eqref{eq:gapexp} by $M^2$. Since $\Phi_s(A)=A^2$ at
$\delta=0$, this replaces $\mathcal U$ by $\mathcal U/M$. All ordinary double poles recover
their original coefficients. Only the central coefficient changes,
from $1$ to $1/M$. We may thus vary $M$ independently near one
at $\delta=0$. Taylor expansion yields
\begin{equation}\label{eq:corefirst}
    x(0,\eps)-x(0,0)=(2\chi_2\eps^4+2\chi_3\eps^6)\partial_M x+O_a(\eps^8),
\end{equation}
where we evaluate the derivative at $M=1$.

Let a dot denote the sum of the variations in $\delta^2$ at
$\eps=0$ and in $M$ at $\delta=0$, with respective coefficients
$h,g\in\R$, $|h|+|g|\leq1$. At zero sizes we claim that
\begin{equation}\label{eq:sepresponse}
    \dot x_1=\begin{pmatrix}-11\pi^2/3&8\\61\pi^2/12&-4\end{pmatrix}\binom{h}{g}+o(1)\quad\text{as }a\to\infty.
\end{equation}
We regard $x_1$ as a column. We first differentiate at fixed
arrays $x=x(0,0)$. To use Proposition~\ref{prop:equilibrium},
we check that the resulting right hand sides are bounded in
the array norm uniformly for large $a$.

\subsubsection*{Differentiating the exterior field}
At a given site write $U=z^{-2}+\sum_{j\geq0}Y_j z^j$ for the
model field in row units, with $Y_j$ the regular Taylor coefficients.
The same row at uniform spacing contributes $\pi^2/3,0$ to
$Y_0,Y_1$ since $K_2(z)=z^{-2}+\pi^2/3+O(z^2)$. On ordinary
rows only the coarser fundamental reaches order $\tau$, as in
\eqref{eq:highresult}. At the center the first uniform wave from
row $m\geq1$ has $k\geq2^m$ and attenuation at most $e^{-a}$.
Thus by \eqref{eq:gain} and the $O(\tau)$ change on displacing
the rows in Lemma~\ref{lem:raw},
\begin{equation}\label{eq:centerreg}
    \norm{Y_0-\pi^2/3}_{\X}+\norm{Y_1}_{\X}\lesssim\tau .
\end{equation}
Write $c_0$ for $Y_0$ at the center.

The top right block of the derivative in \eqref{eq:joint} vanishes
at zero sizes. We can therefore compute the variation of the row
equations with both $x$ and $Y$ fixed at the model solution.
The variation of $\mathcal U/M$ is
\begin{equation}\label{eq:Kfour}
    Z_*(Z)=(2h\Re c_0-g)K_2(Z-Z_0)+\tfrac h2K_4(Z-Z_0)+\tfrac34 h\sum_{i\ne0}\ell_i^4 K_4(Z-Z_i).
\end{equation}
For regular parts and cuts we
use \eqref{eq:replace} on these sources as before.

The term $-g$ comes from $1/M$. For the variation in $\delta^2$
take $\eps=0$. To this order the incident field is constant
across a pair. Indeed by \eqref{eq:incident}, on $|\zeta|=R_0$,
\[
    E_i(\zeta)=C_i^2+O_a(\delta^3),\qquad C_i=1+\delta^2Y_0 .
\]
For the constant square $C_i^2$ we have
\[
    F_i(\zeta)=\begin{cases} C_i+D/(\zeta^2-D^2/4),\quad D=1/C_i & i\ne0,\\
       C_i+\overline{C_i}/\zeta^2 & i=0 .
    \end{cases}
\]
Indeed the residues of the first square at $\pm D/2$ are
$\pm2(C_i-1/D)$ and must vanish separately in \eqref{eq:pointbalance}.
At the center we use \eqref{eq:circlefield}. The two coefficients
which enter to this order are
\[
 \begin{array}{c|cc}
  &a_2&a_4\\ \hline
  i\ne0&2C_i D=2&D^2+C_iD^3/2\to3/2\\
  i=0&2|C_i|^2=2+4\delta^2\Re c_0+O_a(\delta^4)&\overline{C_i}^2\to1 .
 \end{array}
\]
Since $a_3=0$ for both constant data, substitution in
\eqref{eq:exterior} yields \eqref{eq:Kfour}. By smooth dependence
replacing $E_i$ by $C_i^2$ costs $O_a(\delta^3)$ in the Laurent norm.

Denote the variation at fixed arrays by $\partial$. In the row
coordinate $z$ at an ordinary site $i$ we claim that
\begin{equation}\label{eq:sepforce}
    \partial(\mathcal V_i/M^2)=\Im\left(\left[Z_*-\tfrac h8\partial_z^2 U\right]_1-3hY_0Y_1\right).
\end{equation}
Indeed on both the cuts and the circles $|z|=1/32$,
\eqref{eq:quadraticroot} yields
\begin{equation}\label{eq:contourchange}
   \partial\big(\Phi_s(A)/M^2\big)=2U Z_*-hU^3,\qquad U=A|_{\delta=\eps=0} .
\end{equation}
On the circle $Z_*$ and $h\partial_z^2 U/8$ have the same
principal part $3h z^{-4}/4$. Since $[\partial_z^2 U]_1=6Y_3$,
\[
    [U Z_*]_{-1}=[Z_*]_1+\tfrac34 hY_3,\qquad [U^3]_{-1}=3Y_3+6Y_0Y_1 .
\]
Taking half the imaginary part of the residue as in
\eqref{eq:gapexp} yields \eqref{eq:sepforce}.

\subsubsection*{The incoming waves and the sources}
Since $K_4=K_2''/6$, passing from $U$ to $Z_*$ multiplies each wave
of \eqref{eq:source} by the real factor
\[
    -\tfrac{\pi^2}2 h q_m^2+\left(2h\Re c_0-g+\tfrac{\pi^2}6 h q_m^2\right)\one_{\{m=0\}},\qquad q_m=k\ell_m .
\]
The last term accounts for the circular wall. As all four
equations vanish at the solution, dividing by $M$ or $M^2$
leaves their derivatives unchanged.

For $\partial\mathcal R$ the central and uniform terms have
$q_m\geq1$. All other terms acquire $q_m^2$ in addition to
the phase derivative. On $p\leq a\max\{q_m,r\}<p+1$ in
\eqref{eq:highwaves} we have $q_m^2+r^2\leq2(p+1)^2/a^2$.
Thus \eqref{eq:gain} and the proof of \eqref{eq:momentresult} yield
\[
    \norm{\partial\mathcal R}_\X\lesssim a^{-2}+\sup_{1\leq ar<2}\frac{\tau a^{-3}}{\tau r}\lesssim a^{-2}.
\]

For the sources we use two cancellations in \eqref{eq:sepforce}.
First $Y_1$ is real at ordinary sites by the source equations and
\eqref{eq:residuediff}. By \eqref{eq:centerreg},
\[
    \norm{\Im(Y_0Y_1)}_{\X}=\norm{\Im((Y_0-\pi^2/3)Y_1)}_{\X}\lesssim\tau^2 .
\]
Second, for a source on an ordinary row $m$ and a receiver on row $n$,
$\partial_z=\ell_n\partial_Z$ yields
\[
    \tfrac34 h\ell_m^4 K_4-\tfrac h8\partial_z^2(\ell_m^2 K_2)
      =\tfrac h8(\ell_m^2-\ell_n^2)\ell_m^2 K_2'' .
\]
Thus the entire same row cancels, including its periodic copies.
For every source, including the circle, the subtraction of
$h\partial_z^2 U/8$ adds $\pi^2 h r^2/2$ to the multiplier above,
also after \eqref{eq:replace}. These polynomial weights preserve
the supports and are absorbed in \eqref{eq:highwaves} and
\eqref{eq:gain}.

On $ad\geq1$ the change on displacing the uniform waves costs
$O(\tau a^{-3})$ by \eqref{eq:highwaves} with $j=1$ and one
displacement derivative. After normalization the error is
$O(a^2(a^{-3}+\tau))$. The coarser fundamental in
\eqref{eq:highresult} has amplitude $8\omega$, $q_m=1$ and $r=1/2$.
Consequently in $\X$,
\[
    \partial\mathcal H_n=8\omega\left((5h\pi^2/6-g)\one_{\{n=1\}}-3\pi^2h/8\right)+O(a^{-1}).
\]
On $0<ad<1$ the source variation still vanishes for $ar<1$.
The two terms \eqref{eq:mixed} and \eqref{eq:twosigns} have bounded
weights, and \eqref{eq:gain} applies to the other constant and
linear terms. The quadratic remainder of the waves costs
$O(\tau^2a^{-4})$ before division. Thus $\norm{\partial\mathcal L}_\X\lesssim1$.

\subsubsection*{The means in the gaps}
Let $Z_{*,n}^\circ$ be the modified cut field of \eqref{eq:Kfour}.
By \eqref{eq:contourchange},
\begin{equation}\label{eq:sepgap}
    \partial\mathcal M_{n+1}=\frac{\Re\int_\T\big(2U_n^\circ Z_{*,n}^\circ -h(U_n^\circ)^3\big)\dd x}
         {16\pi^4\tau^2}.
\end{equation}
In the square of $U_n^\circ$ only opposite frequencies pair.
By \eqref{eq:wavematch} and \eqref{eq:gapresult} their leading
contributions to $\mathcal M_{n+1}$ at the model solution are
\[
 \begin{array}{c|c|c}
    \text{product}&(q_n,q_{n+1})&\text{contribution}\\ \hline
    E_n^2 E_n^{-2} &(2,1)&4\cos(2\pi b)=-2\\
    E_n E_n^{-1}   &(1,1/2)&L_*+W_*/2=2 .
 \end{array}
\]
To differentiate a product we add the two source multipliers.
The constant $2h\Re c_0-g$ occurs once in each product for $n=0$
and cancels in the sum. The weight $q_m^2$ preserves the errors
in \eqref{eq:wavematch} and in the coefficient at $-1$ computed
there. Thus in the cut norm
\begin{align*}
   \frac{\Re\int_\T 2U_n^\circ Z_{*,n}^\circ\dd x}{16\pi^4\tau^2}
      &=-\frac{\pi^2h}2\big(-2(4+1)+2(1+1/4)\big)\\
      &\quad+\frac{\pi^2h}6(-2\cdot4+2)\one_{\{n=0\}}+o(1)\\
      &=\pi^2 h\left(\frac{15}4-\one_{\{n=0\}}\right)+o(1).
\end{align*}
In the cube only the product of two first harmonics with the
opposite second harmonic enters at leading order. Hence
\[
    \frac{\Re\int_\T(U_n^\circ)^3\dd x}{16\pi^4\tau^2}
       =\frac{3(-4\pi^2)^3}{16\pi^4}\cos(2\pi b)+o(1)=6\pi^2+o(1).
\]
By \eqref{eq:sepgap} we obtain
$\partial\mathcal M_{n+1}=-\pi^2h(9/4+\one_{\{n=0\}})+o(1)$.

\subsubsection*{The first row}
All partial derivatives are bounded in $\X$, so
Proposition~\ref{prop:equilibrium} yields $\norm{\dot x}\lesssim1$.
The operator errors in \eqref{eq:highresult} and \eqref{eq:gapresult}
applied to $\dot x$ are therefore $o(1)$. Taking the alternating
mode on row one and the mean in gap zero yields
\[
    \begin{pmatrix}1&0\\1/2&1\end{pmatrix}\dot x_1
        =\binom{8g-11\pi^2 h/3}{13\pi^2 h/4}+o(1) .
\]
Thus the mean detects separation and the alternating mode then
determines the core correction. This yields \eqref{eq:sepresponse}.

\subsubsection*{Determination of the two sizes}
The determinant in \eqref{eq:sepresponse} tends to $-26\pi^2$.
By \eqref{eq:corefirst}, converting the second column to the
derivative in $\eps^4$ multiplies it by $2\chi_2$. Thus at the origin
\[
    \det\frac{\partial x_1}{\partial(\delta^2,\eps^4)}=-52\pi^2\chi_2+o(1)\ne0
\]
for sufficiently large $a$ by \eqref{eq:chin}. Fix such an $a$ and
denote this invertible differential by $J$. By continuity, for
small data and sizes the differential differs from $J$ in norm by
at most $1/(2\norm{J^{-1}})$. Integration on the segment joining
the two pairs of parameters in the $(\delta^2,\eps^4)$ plane yields
\[
    |x_1-\tilde x_1|\geq\frac{|(\delta^2-\tilde\delta^2,\eps^4-\tilde\eps^4)|}{2\norm{J^{-1}}}.
\]
This completes the proof of
Proposition~\ref{prop:sizes}.\qed

\subsubsection*{Dependence on the smooth profile}
For $0<\lambda\leq1$ the rescaling
\[
 \omega_0^\lambda(r)=\lambda^{-2}\omega_0(r/\lambda),\qquad
 h^\lambda(r)=\lambda^{-1}h(r/\lambda),\qquad
 V^\lambda(r)=\lambda^{-2}V(r/\lambda)
\]
preserves $\int r\omega_0\dd r=1$ and the support conditions.
Continue the regular solution of \eqref{eq:radial} outside the
support as $a_n(r)=A_nr^n+B_nr^{-n}$. For $n\geq2$ we have
$2nA_n=(\lambda_n+n)a_n(1)>0$. Thus
\[
 \chi_n=-B_n/A_n,\qquad a_n^\lambda(r)=\lambda^n a_n(r/\lambda),
 \qquad \chi_n^\lambda=\lambda^{2n}\chi_n .
\]
In \eqref{eq:corefirst} at zero data, $\partial_Mx$ is independent
of the profile since only the central strength $1/M$ varies.
The $\eps^4$ column at the origin therefore acquires a factor
$\lambda^4$. Even a lower estimate on an arbitrarily small
neighborhood cannot be uniform over these profiles.

\section{Approximation by finitely many rows}\label{app:finite}

Why do we need sources beyond the last cut? Suppose we keep only
the sources between the cuts. On either cut the nonconstant waves
in \eqref{eq:exterior} all have the same sign of frequency.
The binomial series for $F$ near $C_+$ preserves this property.
Thus \eqref{eq:angleflux} and \eqref{eq:holoflux} would require, in
physical coordinates,
\[
    \left(\int_\T F\dd x\right)^2=\int_\T F^2\dd x=C_+^2-\beta+2\ii f_s,\qquad
    \Re\int_\T F\dd x=c .
\]
Writing $\bar v_1=\int_\T v_1\dd x$, we would have
\[
    c\bar v_1=cw+f_s,\qquad \bar v_1^2=w^2+\beta .
\]
For instance, $w=\beta=0$ would force $f_s=0$ at both ends.

We repeat the last row beyond each cut to restore the opposite
frequencies. To adjust the mass flux on cut $N$, recall from
\eqref{eq:gapresult} that at zero sizes
\[
    \frac{\partial\mathcal M_{N+1}}{\partial\wh L_{N+1}(0)}=1+o(1) .
\]
We therefore keep this mean as an unknown at each end.

Fix the desired integer order $j\geq1$ in $\ell_N=2^{-N}$.
Let $\alpha=j+1$, take $a$ large for this weight and for weight
one, then fix sufficiently small positive sizes and admissible
scaled data. Construct the infinite strip in $\X_\alpha$ before
letting $N$ increase. This strip may depend on $j$.
We compare in $\X_1$, using $x=(W,V,L)$ and
the Taylor norm for $Y$ as in Section~\ref{sec:coupling}.

\goodbreak
\begin{samepage}
\begin{proposition}\label{prop:finite}
Choose $a$ sufficiently large depending on $j$ and then the sizes
and scaled data sufficiently small as in Section~\ref{sec:coupling}. For
every large integer $N$ there is a stationary Euler flow between the two
cuts of index $N$ with the following properties.
\begin{enumerate}
\item There are exactly $N$ ordinary rows on each side of the center,
with real circulations, and one fixed circular hole. We use $N$ auxiliary
rows beyond each terminal cut. The local energy equality holds. On
each terminal cut the integrals over one period of the three fluxes
are exactly \eqref{eq:angleflux}.
\item If $x^{(N)},Y^{(N)}$ denote its arrays and regular fields,
then on the retained rows and the center
\begin{equation}\label{eq:finiteerror}
    \norm{x^{(N)}-x}_{\X_1}+\norm{Y^{(N)}-Y}_{\X_1}\lesssim_{a,j}2^{-j N}.
\end{equation}
\end{enumerate}
Both types of cores are allowed.
\end{proposition}
\end{samepage}

\begin{proof}
We first repeat the last data indefinitely. This preserves the
form of the inverse. We then estimate the error of stopping the
repetitions at row $2N$.

\subsection{Restriction and extension}
We retain the center and rows $1,\ldots,N$ of $x,Y$, together
with $\wh L_{N+1}(0)$ at each end. Let $P_N$ repeat the last value
of each component $h$ at the same relative frequencies
(Figure~\ref{fig:rowfrequency}, left),
\[
    \wh{(P_N h)}_m(q)=\wh h_{\min(m,l)}(q),\qquad l=\begin{cases} N+1,&h=L,\ q=0,\\
          N,&\text{otherwise}.
       \end{cases}
\]
We leave the center unchanged. In row units all auxiliary rows at
an end thus use the same pattern, of period $2^N$ in the site
number. We evaluate the pair maps on this pattern once, use the
actual spacing $\ell_m$ in \eqref{eq:exterior} and omit sources
with $m>2N$. We impose no matching conditions beyond the cuts.

We impose $Y=\widetilde Y$ at the center and through row $N$.
For the other equations we retain, at each end,
\[
\begin{aligned}
   R_k&=0, && n(k)\leq N,\\
   \wh{\mathcal V_n}(q)&=0, && 1\leq n\leq N,\ d(q)>0,\ J(q)\leq n,\\
   \mathcal P_n&=0, && 0\leq n\leq N.
\end{aligned}
\]
The last line supplies $N+1$ equations for the $N+1$ means of $L$.
Every replacement in \eqref{eq:replace} on a retained row or cut is
then exact, since
\[
    ak\ell_n<1\quad\implies\quad n(k)=\lfloor\log_2(ak)\rfloor<n\leq N .
\]

Denote the resulting map by $\mathcal G_N$. We measure the finite
data and outputs by the norm of their extension. In
\eqref{eq:arraynorm} repetition simply discards increments,
\[
    \wh{D_m(P_N h)}(q)=\one_{\{m\leq l\}}\wh{D_m h}(q) .
\]
Thus $P_N$ is a contraction in every $\X_\gamma$. Since the last
retained increment has index at most $N+1$ and $\alpha=j+1$,
\begin{equation}\label{eq:extensionerror}
    \norm{h-P_Nh}_{\X_1}\leq2^{-jN}\norm h_{\X_\alpha},\qquad
    \norm{P_Nh}_{\X_\alpha}\leq 2^{j(N+1)}\norm{P_Nh}_{\X_1}.
\end{equation}
In fact for each fixed $h\in\X_\alpha$ the first bound is
$o(2^{-jN})$, since
\[
   2^{jN}\norm{h-P_Nh}_{\X_1}\leq\sum_{m>N}2^{\alpha m}\sum_q|\wh{D_m h}(q)|\to0 .
\]
The second estimate will allow us to solve only in $\X_1$.

\subsection{The inverse for repeated data}
First continue the repetitions indefinitely. This amounts to
restricting $P_N\mathcal G$ in \eqref{eq:joint} to the range of $P_N$.
At zero sizes and zero scaled data the derivative is lower
triangular with diagonal blocks $P_N D\mathcal F$ and $I$ on
this space. For the first block we use the inverse of
Section~\ref{sec:inverse}. At $x_*$ the leading diagonal blocks
are again $I,I,I-S$. Indeed $S$ preserves repeated data, since
for $n\geq N$ and $0<|q|<1/a$,
\[
    \wh{(S P_N h)}_n(q)=m(aq)\wh h_N(q/2),\qquad \wh{(S P_N h)}_n(0)=0 .
\]
As $J(q/2^N)=J(q)+N>N$, even with the additional mean we have
\[
    S^N=0,\qquad (I-S)^{-1}=\sum_{l=0}^{N-1}S^l,\qquad
    \norm{(I-S)^{-1}}_{\X_1\to\X_1}\lesssim1
\]
by \eqref{eq:slowinverse}.
The off-diagonal blocks stay bounded after projection.
The $O(a^{-1})$ estimate for $D\mathcal F-A_a$ on the fixed ball
survives projection since $\norm{P_N}=1$. Thus $P_N D\mathcal F$
has a uniformly bounded inverse there on the repeated space.
We take $a$ large and then the sizes and data small. By continuity
the derivative of $P_N\mathcal G$ remains invertible near the
restricted solution, uniformly in $N$, since $P_N x_*=x_*$
and $\norm{P_Nx-x_*}_{\X_1}\leq\norm{x-x_*}_{\X_1}$.

\subsection{The omitted sources}
How far does a fixed frequency reach into the auxiliary rows?
By periodicity, row $m>N$ contributes at frequency $k\geq1$ only if
\[
    q_m=k2^{-m}=p2^{-N},\qquad k=p2^{m-N},\qquad p\in\Z_{\geq1}.
\]
Thus each successive row requires one more factor of two in $k$.
For the omitted rows $m=2N+d$, $d\geq1$, and every retained
row or cut $n\leq N$ we have
\[
    r=k\ell_n=p2^{N-n+d}\geq2 .
\]
In particular deletion leaves \eqref{eq:assign} and
\eqref{eq:replace} unchanged.

Let $\mathcal E_N$ denote the contribution of the omitted rows to
the retained regular parts and cut fields. For repeated data
bounded in $\X_\gamma$, $\gamma=1,\alpha$, we claim
\begin{equation}\label{eq:deletion}
    \norm{\mathcal E_N}_{\X_1}\lesssim_{a,j}2^{-\gamma N},\qquad
    \norm{\mathcal E_N}_{\X_\gamma}\lesssim_{a,j}2^{-N}.
\end{equation}
Indeed $2^{J(q_m)}q_m$ is a positive integer. In \eqref{eq:fullmoment}
the coefficient at $\pm q_m$ therefore satisfies
\[
   \left|\wh{B_{l,m}\exp(\pm2\pi\ii q_m z_m)}(\pm q_m)\right|
   \leq C^l|\delta|^{l-2}e^{Cq_m}2^{-\gamma J(q_m)} \leq C^l|\delta|^{l-2}e^{Cq_m}q_m^\gamma .
\]
The sum in $l$ costs $q_m^{1+\gamma}e^{Cq_m}$ as in
Section~\ref{sec:coupling}. The distance in the exponential is
at least $3r/4-q_m\geq r/4$, also for reflected sources.
Including the receiver factors we bound the sum on row or cut $n$ by
\[
    \sum_{d,p\geq1}q_m^{1+\gamma}e^{-ar/4+Cr} \lesssim 2^{-(1+\gamma)N}\sum_{d,p\geq1}p^{1+\gamma}e^{-ap2^{N-n+d}/8}
       \lesssim_{a,j}2^{-(1+\gamma)N}.
\]
Estimating each increment by the two row sums costs $O(2^N)$
in $\X_1$, yielding the first bound in \eqref{eq:deletion}.
The second follows from \eqref{eq:extensionerror}. The composition
estimate of Section~\ref{sec:coupling} applies also after two
differentiations in the data. The extra factor $(1+r)^2$ from
the exponentials is absorbed by the same decay.
For fixed $a$ the normalizations in \eqref{eq:normalized} are bounded
on their respective bands and \eqref{eq:gapexp} is smooth through $\delta=0$.

\subsection{Solution and comparison}
Write $u=(x,Y)$ for the infinite solution. By \eqref{eq:deletion}
with $\gamma=1$ the change in the derivative on the repeated
data is $O_{a,j}(2^{-N})$ in $\X_1$. Hence $D\mathcal G_N(P_Nu)$
has an inverse bounded independently of $N$ for $N$ large.
For the residual at $P_Nu$ we can take $\gamma=\alpha$, since
$\norm{P_Nu}_{\X_\alpha}\leq\norm u_{\X_\alpha}$. Using
$\mathcal G(u)=0$ and \eqref{eq:extensionerror} we obtain
\begin{align*}
    \norm{\mathcal G_N(P_Nu)}_{\X_1} &\leq\norm{(\mathcal G_N-P_N\mathcal G)(P_Nu)}_{\X_1}
          +\norm{P_N(\mathcal G(P_Nu)-\mathcal G(u))}_{\X_1}\\
       &\lesssim_{a,j}2^{-\alpha N}+\norm{P_Nu-u}_{\X_1}=o(2^{-jN}).
\end{align*}
By the uniform second derivative bound the map
\[
    v\longmapsto v-D\mathcal G_N(P_Nu)^{-1}\mathcal G_N(v)
\]
contracts the ball of radius $2^{-jN}$ about $P_Nu$ into itself
with Lipschitz constant at most $1/2$ for large $N$. Hence its
fixed point $u^{(N)}$ satisfies \eqref{eq:finiteerror} and
\[
    \norm{u^{(N)}-P_Nu}_{\X_1}\lesssim_{a,j}\norm{\mathcal G_N(P_Nu)}_{\X_1}=o(2^{-jN}) .
\]
By \eqref{eq:extensionerror} we recover the stronger norm,
\[
    \norm{u^{(N)}-u}_{\X_\alpha}\leq 2^{j(N+1)}\norm{u^{(N)}-P_Nu}_{\X_1}
         +\norm{P_Nu-u}_{\X_\alpha}\to0 .
\]

All replacements on retained rows are exact as shown above,
and deletion preserves the assigned moments. Let $Q$ be the
exterior velocity square in physical coordinates. On both
terminal cuts $|Q-C_+^2|<1/2$ for large $N$ by \eqref{eq:deletion},
convergence in $\X_\alpha$ and the strict margin for the infinite
cut fields. On each matching circle \eqref{eq:localseries} yields
\[
 |Q-C_+^2|\leq C_a\delta^2+\sum_{l\geq2}|a_{l,i}|R_0^{-l}
     +\one_{\{i=0\}}\,2\delta^3|\lambda|/R_0<1/2 .
\]
By the maximum principle the bound holds throughout the periodic
cylinder with these disks removed. The root near $C_+$ agrees
with the local velocity on each circle by equality of the squares
and the choice of sign. We can therefore apply the contour
argument of Section~\ref{sec:coupling} through row $N$.
On every retained ordinary row \eqref{eq:masscontour} yields
\[
   2\pi\delta^4\mathcal V_n=2\pi\delta^4\av{\mathcal V_n}=M_n-M_{n-1}=c-c=0 .
\]
The two cuts in gap zero give $\Im\nu_0=0$. We fill the ordinary
cores and keep the central circle as a wall. On each terminal
cut \eqref{eq:exterior} and \eqref{eq:holoflux} give the three
prescribed integrals of mass, momentum and energy flux exactly.
The traces can still oscillate.
\end{proof}

\subsubsection*{Two polynomials in place of the auxiliary rows}
The auxiliary rows contain $\sum_{m=N+1}^{2N}2^m$ sites per end.
We can instead supply their part of the square of the complex
velocity by two polynomials of degree at most $N2^N$, one in
$e^{2\pi\ii Z}$ from below and one in $e^{-2\pi\ii Z}$ from above.
Both have zero constant term.

Indeed truncate these waves at $k=N2^N$ \emph{before} solving
the equations. The assigned coefficients and replacements use
$ak\ell_n<2$ with $n\leq N$, so they are unchanged. On a retained
row or cut write $r=k\ell_n$. Since $\sum_{m>N}q_m=k\ell_N\leq r$,
the discarded waves including two data derivatives cost at most
\[
    C\sum_{k>N2^N}r(1+r)^2e^{-ar/4+Cr}\lesssim_a2^n e^{-aN/8}\lesssim_{a,j}2^{-(1+\alpha)N}
\]
by \eqref{eq:fullmoment} for $a$ sufficiently large depending on
$\alpha$. Hence \eqref{eq:deletion} still holds. The same contraction
yields \eqref{eq:finiteerror} and the exact fluxes on both cuts.

\subsection{Averages along the junction}
Let $y$ be the distance from one end and $\Phi$ a Lipschitz function
on a ball containing the range of $(v,p)$. We measure the oscillation
along the horizontal line at distance $y$ by testing
\[
    f_y(x)=\begin{cases}\Phi(v,p)(x,y)&\text{at the lower end},\\
        \Phi(v,p)(x,2H-y)&\text{at the upper end},
    \end{cases}\qquad \bar f_y=\int_\T f_y\dd x .
\]
On every line sufficiently near the end, including lines through
the cores, we have for every integer $1\leq k\leq\alpha=j+1$
\begin{equation}\label{eq:parallel}
    \left|\int_\T(f_y-\bar f_y)\varphi\dd x\right|\lesssim_j\Lip(\Phi)y^k\norm{\varphi^{(k)}}_1,
                \qquad \varphi\in C^\infty(\T).
\end{equation}
This holds for the infinite strip and uniformly for the finite
strips down to the terminal cut. For the mass, momentum and energy
fluxes in the direction $\e_2$, integration between horizontal lines
in the region without holes yields precisely the means
\eqref{eq:angleflux}. Thus we can prescribe the order of weak
approximation even in the absence of a strong trace.

\subsubsection*{Approximate periods}
Consider the band of row $n$ between cuts $n-1$ and $n$, so
$y\sim\ell_n$. Translation by $h=2^{-s}$, $1\leq s\leq n$, shifts
the sites by $2^{n-s}$ places. Let $E_s$ be the largest change
under this translation of the site data $z_n,Y$ on row $n$
and of $\mathcal U$ on either cut. We use the Taylor norm for $Y$
and take the supremum over the sites and the cuts. We claim that
\[
    \sum_{s=1}^n2^{\alpha(n-s)} E_s\lesssim_j1,\qquad \norm{\delta_{2^{-s}} f_y}_\infty\lesssim_j\Lip(\Phi) E_s .
\]
The constants here may depend on the fixed positive sizes.

For the first bound take one of these arrays $g$ at $m=n$ or
$n-1$. The increment $D_i g$ repeated at level $m$ has period
$2^i\ell_m$. Thus $2^{-s}$ is a multiple of its period whenever
$i\leq m-s$. With $|D_i g|_*=\sum_q|\wh{D_i g}(q)|$ we obtain
\[
   \sum_{s=1}^n2^{\alpha(n-s)}\norm{\delta_{2^{-s}}g_m}_\infty
       \leq2\sum_{i=0}^m |D_i g|_* \sum_{\substack{1\leq s\leq n\\s>m-i}}2^{\alpha(n-s)}
       \lesssim_\alpha\norm g_{\X_\alpha}.
\]
We use \eqref{eq:gapweighted} on the cuts and also \eqref{eq:deletion}
in the finite strip.

\subsubsection*{Comparing the cores}\label{sec:corecompare}
Write a tilde for the translated flow. To bound the change in
$f_y$ we compare $F$ and $B=p+|F|^2/2$ on the cores and on the
two cuts. On the cuts both velocities are close to $C_+$, so
\eqref{eq:exterior} yields
\[
     |F-\widetilde F|\lesssim|\mathcal U-\widetilde{\mathcal U}|\leq E_s,\qquad B=\widetilde B=B_0 .
\]

In row units the centers, circulations and incident fields at
corresponding sites differ by $O(E_s)$ by Lemma~\ref{lem:pair}.
We compare points at the same angle and the same fraction of the
radius. In core coordinates these points are
\[
    tX(\theta),\qquad t\widetilde X(\theta),\qquad 0\leq t\leq1,
\]
where $X(\theta)=e^{\ii\theta}$ for a disk and
$X(\theta)=(1+r(\theta))e^{\ii\theta}$ for a patch. Their distance in
row units is $O(E_s)$. For smooth disks Lemma~\ref{lem:disk} and
\eqref{eq:diskB} yield the same bound for the differences of $F,B$
at these points.

For patches the interior series of Appendix~\ref{app:patches}
yields this bound for the velocity. Indeed the negative moments
in \eqref{eq:patchmoments} are analytic in $r$ and bounded by
$(3/4)^n$ for index $-n$. Their differences are $O((3/4)^n E_s)$
by Cauchy's estimate on a smaller ball. Since $|X|\leq17/16$,
the series and its first derivatives converge uniformly up to the
boundary. For the Bernoulli function use
\[
    \Psi(tX)-\Psi_\partial=-\Re\int_t^1 K(\Psi)(\lambda X) X\dd\lambda .
\]

The two flows are uniformly Lipschitz in row units at fixed
positive sizes. Moving back to the same point, we obtain
\[
     |F-\widetilde F|+|B-\widetilde B|\lesssim E_s
\]
on the \emph{union} of the two families of cores. On their common
exterior $B=\widetilde B=B_0$ and $F-\widetilde F$ is holomorphic.
The maximum principle between the cuts extends the estimate to
the entire band. Since $p=B-|F|^2/2$, this yields the second bound.

The comparison also applies to two rows after dilation to unit
spacing. We use their common longer period and include any
differences of the incident velocity and of $B_0$ in $E_s$.

\subsubsection*{Integration on short periods}
Average over the translates by multiples of $2^{-s}$,
\[
    \av{f}_s(x)=2^{-s}\sum_{l=0}^{2^s-1}f(x+l2^{-s}),\qquad
    \av{f}_{s-1}-\av{f}_s=-\tfrac12\av{\delta_{2^{-s}} f}_{s-1} .
\]
In the decomposition
\[
    f_y-\bar f_y=\av{f_y}_n-\bar f_y+\sum_{s=1}^n\big(\av{f_y}_{s-1}-\av{f_y}_s\big)
\]
the terms have mean zero and periods $2^{-n}$ and $2^{1-s}$,
respectively. A mean-zero primitive costs at most the period
in the supremum norm. Integrating by parts $k$ times we obtain
\[
    \left|\int_\T(f_y-\bar f_y)\varphi\dd x\right|\lesssim_j\Lip(\Phi)\norm{\varphi^{(k)}}_1 2^{-kn}
         \left(1+\sum_{s=1}^n2^{k(n-s)}E_s\right).
\]
Since $k\leq\alpha$ and $\ell_n\sim y$, this yields \eqref{eq:parallel}.

\subsubsection*{Pressure work at a fixed relative height}\label{sec:dyadicwork}
Take the strip with smooth cores in Section~\ref{sec:workcuts}.
To compare the cuts at $2^{-n}y$ and $2^{-n-1}y$, first take
$3H/4\leq y\leq3H/2$. In units of the row spacing we are then
in the same band about a single row. Let $g$ be any of the site
arrays $z,Y$ or the field $\mathcal U$ on the cuts bounding the band.
Comparing equal relative frequencies in \eqref{eq:arraynorm}, we obtain
\[
    \sum_q|\wh g_{j+1}(q)-\wh g_j(q)|\leq 2^{-\alpha(j+1)}\norm g_\X,\qquad j=n-1,n .
\]
The lower cut uses $j=n$ and the upper cut uses $j=n-1$.
At fixed positive sizes, the comparison of the cores and the
exterior above therefore yields, uniformly on the band,
\[
    \sup_x|v(2^{-n-1}x,2^{-n-1}y)-v(2^{-n}x,2^{-n}y)|\lesssim 2^{-\alpha n} .
\]
Both velocities have period $2^{n+1}$ in $x$. We average
$|v|^2v_2/2$ over this common period. Since the velocities are
bounded and $W=K-1/2$, we obtain
\[
    \sup_{3H/4\leq y\leq3H/2}|W(2^{-n-1}y)-W(2^{-n}y)|\lesssim 2^{-\alpha n} .
\]
Summing in $n$ yields uniform convergence on this band. Finitely
many dyadic dilations cover any compact interval in $(0,\infty)$.
Replacing $y$ by $2y$ shifts the index by one, so the continuous
limit satisfies $W_*(2y)=W_*(y)$.

For $W^{(N)}$ take the parameters of Proposition~\ref{prop:finite}.
The cut fields depend smoothly on the repeated site data in $\X_1$.
Comparing cores and exterior as above, we use \eqref{eq:finiteerror},
\eqref{eq:extensionerror} and \eqref{eq:deletion} with
$\gamma=\alpha=j+1$ to obtain, uniformly for $3H/4\leq y\leq3H/2$,
\[
 |W^{(N)}(2^{-N}y)-W(2^{-N}y)|
 \lesssim_{a,j}\norm{u^{(N)}-u}_{\X_1}+2^{-\alpha N}
 \lesssim_{a,j}2^{-jN}.
\]
Summing the dyadic differences yields
\[
 \sup_{3H/4\leq y\leq3H/2}|W^{(N)}(2^{-N}y)-W_*(y)|\lesssim_{a,j}2^{-jN}.
\]
This estimate does not cover the parameters of Figure~\ref{fig:workprofile}.

\section{A single junction without a strong trace}\label{app:one}

The construction in Section~\ref{sec:sharp} has oscillations of
the same order at all four junctions (see Figure~\ref{fig:box}, right).
Only the first inlet dissipates
energy. Could the other three carry large fluxes of opposite signs
at small scales? In Theorem~\ref{thm:energy} we can rule this out
by shrinking the pairs precisely where the energy fluxes agree.

Recall that $\Sigma_\ell=\T\times\{0\}\times(z_0,z_0+\ell)$.
For area on the rectangle and the two parts of the flux at length
$r$ we write
\[
    S_\ell=\mathcal H^2\restr\Sigma_\ell,\qquad \Pi_r^\pm(v)=\max\{\pm\Pi_r(v),0\},\qquad\Pi_r^\pm=\Pi_r^\pm(u).
\]

\goodbreak
\begin{samepage}
\begin{proposition}\label{prop:one}
Let $1<q_*<2$. In Theorem~\ref{thm:energy} we can require the following
properties.
\begin{enumerate}
\item On every sufficiently small ball $B$ centered at an interior point
of either outlet or of the second inlet, $u,p$ belong to $W^{1,1}(B)$ and
\[
   |B\cap\{|\nabla u|>\lambda\}|\sim |B\cap\{|\nabla p|>\lambda\}|\sim \lambda^{-q_*}
       \quad\text{as }\lambda\to\infty.
\]
The bounds are uniform in time at fixed $B$ and fixed solution.
\item For any $r_j\to0^+$ and $t_j\in[0,T]$ there is a subsequence
along which, weakly as measures,
\begin{equation}\label{eq:twosignsflux}
    \Pi^-_{r_j}(u(t_j))\dd\mathbf{x}\to\nu,\qquad \Pi^+_{r_j}(u(t_j))\dd\mathbf{x}\to (D_*/\ell) S_\ell+\nu,
    \qquad 0\leq\nu\leq C S_\ell .
\end{equation}
The constant may depend on the solution and the mollifier.
\end{enumerate}
\end{proposition}
\end{samepage}

For $g=|\nabla u|$ or $|\nabla p|$ on one of these balls and $q\geq1$,
\[
   \int_B g^q\dd\mathbf{x}=q\int_0^\infty \lambda^{q-1}|B\cap\{g>\lambda\}|\dd\lambda
        <\infty\quad\text{if and only if}\quad q<q_* .
\]
Furthermore, for every compact $K\subset
\T^3\setminus\overline{\Sigma_\ell}$, \eqref{eq:twosignsflux} implies
\[
    \sup_{0\leq t\leq T}\int_K|\Pi_r(u(t))|\dd\mathbf{x}\to0 .
\]
The measure $\nu$ records the cancellation on the rectangle itself.
We determine it in Proposition~\ref{prop:signs} below.

\begin{proof}
We first choose the pair lengths to obtain the exponent $q_*$,
then check the equations for the rows with these lengths.

\subsection{Choosing the sizes}
A row contains $2^n$ pairs. A pair of length $\bar r_n$ contributes
area of order $\bar r_n^2$ at gradient size $1/\bar r_n$. To keep
the contribution of each row to the $q_*$-th power of the gradient
norm constant, we ask for
\[
   2^n\bar r_n^{2-q_*}=\delta^{2-q_*},\qquad \bar r_n=\delta 2^{-n/(2-q_*)}=\delta\ell_n2^{-\sigma n},
   \qquad \sigma=\frac{q_*-1}{2-q_*}>0 .
\]
We therefore choose the pair scale $r_i$ in \eqref{eq:rotation}
according to the end $s$ and the row $n$ of site $i$,
\[
   r_i=\delta\ell_n\sqrt{h_n},\qquad h_n=\theta_s^n,\qquad
   \theta_s=\begin{cases}1&\text{at the first inlet},\\2^{-2\sigma}&\text{at the other three ends}.\end{cases}
\]
Both sides have $h_0=1$ at the center. At the three ends with
decreasing scales we have $r_i=\bar r_n$.

We use $\X_{\sigma/2}$ in \eqref{eq:arraynorm} so that
the increments of $\sqrt h$ are summable with the weight,
\[
    \norm{\sqrt h}_{\X_{\sigma/2}}\leq1+(1-2^{-\sigma})
       \sum_{n\geq1}2^{\sigma n/2-\sigma(n-1)}=2+2^{\sigma/2}.
\]
All constants may depend on $q_*$. We keep $b=-1/3$ on both strips.

\subsection{The inverse at zero sizes}
The coefficient of a double pole on row $m$ in \eqref{eq:modelU}
is now $\ell_m^2 h_m$. Since
$G_n^\circ$ is linear and $P_n^\circ$ quadratic in the field,
we use in \eqref{eq:normalized} the quantities
\[
    \frac{G_n^\circ}{h_n},\qquad \frac{R_k}{h_{n(k)}},\qquad \frac{P_n^\circ}{h_n^2}
      =\Re\left(\xi_s\int_\T (U_n^\circ/h_n)^2\dd x\right).
\]
Thus a wave from row $m$ to row or cut $n$ acquires the factor
$h_m/h_n$, with the weights taken at the respective ends.

On the same side $h_m/h_n=\theta_s^{m-n}$, unchanged under
simultaneous shifts. For $m\geq n$ this ratio is at most one,
also in \eqref{eq:replace}. For $j=n-m>0$ the retained waves and
assigned moments satisfy $ar\geq1$. On $p\leq aQ<p+1$ in
\eqref{eq:highwaves} we obtain
\[
    2^j\leq aq_m<p+1,\qquad 2^{\sigma j/2}\frac{h_m}{h_n}\leq 2^{5\sigma j/2},\qquad
    \sum_{j\geq1,\ 2^j<p+1}2^{5\sigma j/2}\lesssim_\sigma (p+1)^{5\sigma/2}.
\]
For reflected waves $2^{\sigma n/2}h_m/h_n\leq(ak)^{5\sigma/2}$.
Thus in the sums of Lemma~\ref{lem:raw} it suffices to replace
$\alpha$ by $5\sigma/2$. The powers of $a$ in the conclusions
are unchanged, and \eqref{eq:gain} still applies.

The fundamental from row $n-1$ in \eqref{eq:highresult} acquires
a factor $1/\theta_s$. In \eqref{eq:wavematch} the two waves
from row $n$ are unchanged. The waves of relative frequency
$-2,-1$ come to leading order from row $n+1$. Hence each product
in \eqref{eq:gapresult} acquires a factor $\theta_s$. Thus
\[
\begin{aligned}
   \mathcal H&=W+\frac{16}{\theta_s}\Re(\xi_s e^{\pi\ii b})\omega+o(1),\\
   \mathcal M_{n+1}&=\theta_s\left(4\Re(\xi_s e^{2\pi\ii b})+\wh L_{n+1}(0)+\tfrac12\wh W_{n+1}(1/2)\right)+o(1).
\end{aligned}
\]
The direct term \eqref{eq:directmoment} is unchanged. We take
$x_*=(W_*\omega,0,L_*)$ with
\[
   W_*=-\frac{16}{\theta_s}\Re(\xi_s e^{\pi\ii b}),\qquad L_*=-4\Re(\xi_s e^{2\pi\ii b})-\tfrac12 W_* .
\]
The receiver motion in \eqref{eq:mixed} acts on a wave from row
$n-1$, and \eqref{eq:twosigns} uses a source in row $n+1$.
Hence the last diagonal block is, up to $o(1)$,
\[
    \begin{cases}
        \theta_s^{-1}(I-\theta_s^2 S),&0<ad<1,\\
        \theta_s I,&d=0 .
    \end{cases}
\]
Since $\norm{(\theta_s^2 S)^j}\leq\mathrm e\,\theta_s^{2j}2^{-\sigma j/2}$
by \eqref{eq:slowinverse}, we can invert as in
Section~\ref{sec:inverse}. We take $a$ sufficiently large and
fix it from now on.

\subsection{The constant part of the square}
Let $\delta_n=\delta\sqrt{h_n}$ be the nominal separation in row units.
The mass equation involves division by $\delta_n^4$. At three ends
$\delta_n\to0$, so even a fixed error of order $\delta^4$ in the
mean of the square would be too large. We remove this mean exactly. Let $\alpha$ be
the ratio of widths in Section~\ref{sec:affine}. As in the table
after \eqref{eq:plugspeeds}, take $\beta=f_-=0$ in both strips and
\[
   f=\delta^4d_0,\qquad f_+=
   \begin{cases}f&\text{in the first strip},\\-f/\alpha&\text{in the second}.\end{cases}
\]
We vary the scaled inlet flux $d_0$ near zero, with
$|d_0|<\alpha d_*$ for the bound $d_*$ of Section~\ref{sec:coupling}.
In the first strip $c$ varies near zero. In the second we solve
$2\alpha w_0\sqrt{1-w_0^2}=f$ analytically near $w_0=0$ and write
$c_0=\sqrt{1-w_0^2}$.

In the coordinates of end $s$ let $\widetilde C_s$ be the root
of $C_s^2+2\ii s f_s$ near $C_s$. At each outlet
$\widetilde C_-=C_-$. At the second inlet
\[
    (c_0+\ii w_0)^2-4\ii c_0w_0=(c_0-\ii w_0)^2,\qquad \widetilde C_+=c_0-\ii w_0
\]
since $w_0$ is small. Thus at precisely the three ends with decreasing
weights $\widetilde C_s$ represents the adjoining constant velocity.

At an \emph{ordinary} site in row $n\geq1$ take the circle
$|z|=1/32$, or take the cut in gap $n\geq0$. Use the coordinates
of that end. In the next formulas $F^2$ denotes the prescribed
square, before choosing any global root. Write the trial field
after \eqref{eq:replace} as
\begin{equation}\label{eq:weightedroot}
    F^2=\widetilde C_s^2+2\delta_n^2 A .
\end{equation}
In the coordinates of either end the constant coefficient of
$K_1(Z-Z_0)$ below the center is $\ii\pi$. By \eqref{eq:datapair},
\[
 s d+\pi\lambda=s d_s,\qquad
 C_s^2+2\ii\delta^4(s d+\pi\lambda)=\widetilde C_s^2 .
\]
Thus on cuts and at sites the cotangent contributes
$\delta^2\lambda\big(K_1(Z-Z_0)-\ii\pi\big)/h_n$ to $A$, with
the nonzero waves modified as in \eqref{eq:replace}. In particular
$\int_\T A\dd x=0$ on each cut. At an ordinary site let $Y_i$
be the trial regular part and $\widetilde Y_i$ the regular part
of $A$, including periodic images of the site.
By \eqref{eq:exterior} and \eqref{eq:incident},
\[
\begin{aligned}
   [A]_{-l}&=\tfrac12\delta_n^{l-2}C_s^{2-l}a_{l,i},\quad l\geq2,\qquad [A]_{-1}=0,\\
   E_i(\zeta)&=C_s^{-2}\left(\widetilde C_s^2+ 2\delta_n^2 Y_i(\delta_n\,\zeta/C_s)\right).
\end{aligned}
\]
At the center use \eqref{eq:circlefield} with the original
central matching formula and $[F_0^2]_{-1}=2\delta^3\lambda/C_+$.
The zero-residue statement for $A$ and the site equation below
refer only to ordinary sites. The retained cotangent waves
satisfy $h_n^{-1}\leq(ak)^{2\sigma}$ by $2^n\leq ak$.
For the other terms
$\norm{(\sqrt h)^{l-2}}_{\X_{\sigma/2}}\leq C^l$ is absorbed
by the powers of $\delta$. The preceding transfer estimates
and the strict margins of Section~\ref{sec:coupling} therefore
give the same differentiated series bounds. At $\delta=0$
the computed fields are independent of $Y$.

Apply \eqref{eq:quadraticroot} with $\widetilde C_s,\delta_n$ in
place of $C_s,\delta$. With the branch near $\widetilde C_s$,
\begin{equation}\label{eq:rescaledPhi}
    F=\widetilde C_s+\frac{\delta_n^2 A}{\widetilde C_s}-\tfrac12\delta_n^4\Phi,\qquad
    \Phi=\frac{4A^2}{\widetilde C_s(F+\widetilde C_s)^2}.
\end{equation}
In \eqref{eq:rescaledPhi} the linear term has zero residue
on an ordinary site circle and zero mean on a gap cut. Use
$\widetilde Y_i$ in the field on the circle also before matching.
Thus in place of \eqref{eq:realforces} we obtain, respectively,
\[
\begin{aligned}
   \mathcal V_i&=-\frac{\Im[F]_{-1}}{\delta_n^4}=\tfrac12\Im[\Phi]_{-1},\\
   \mathcal P_n&=-\frac{2}{\delta_n^4}\left(\Re\int_\T F\dd x-c\right)
        =-\frac{2(\Re\widetilde C_s-c)}{\delta_n^4}+\Re\int_\T\Phi\dd x .
\end{aligned}
\]
Here $c$ denotes the normal speed in the strip in question.
By the choice of the root,
\[
    -\frac{2(\Re\widetilde C_s-c)}{\delta_n^4}=
    \begin{cases}
       -4\Re\big(\ii d_0/(\widetilde C_++C_+)\big)&\text{at the first inlet},\\
       0&\text{at the other three ends}.
    \end{cases}
\]
Hence the equations are smooth through zero sizes. At
$\delta=\eps=d_0=0$ they reduce to the model just solved.

Solve \eqref{eq:joint} near the two directions with common
small $\delta,\eps,d_0>0$, decreased as necessary below.
Now $Y=\widetilde Y$ and the incoming equations restore the
unmodified waves. Write $Q$ for the resulting exterior square
in physical coordinates and $Q_s$ for the same square in the
coordinates of an end, conjugating at the upper end.
The series is locally normally convergent away from the matching
disks as in Section~\ref{sec:coupling}, since $0<h_n\leq1$.

In the band between cuts $n-1,n$, $n\geq1$, remove the disks
$|Z-Z_i|<\ell_n/64$ about the displaced sites of row $n$.
They are disjoint and lie strictly inside the band by the
separation estimates. Take $R_0\delta<1/256$. In row units,
throughout $R_0\delta_n\leq|z|\leq1/64$,
\[
 \begin{aligned}
 |Q_s-\widetilde C_s^2|
 &\leq 2\delta_n^2|Y_i(z)|
   +\sum_{l\geq2}|a_{l,i}|R_0^{-l}
                    \left(\frac{R_0\delta_n}{|z|}\right)^l\\
 &\leq C_{a,q_*}\delta_n^2+
                    \tfrac14\left(\frac{R_0\delta_n}{|z|}\right)^2 .
 \end{aligned}
\]
On the outer circles this is $O_{a,q_*}(\delta_n^2)$.
The same holds on both cuts by \eqref{eq:weightedroot} and
$\delta_{n-1}^2=\delta_n^2/\theta_s$. The maximum modulus
principle on this periodic perforated band yields
\[
 |Q_s-\widetilde C_s^2|\lesssim_{a,q_*}\delta_n^2
 \quad\text{outside the disks of radius }\ell_n/64 .
\]
The constants are independent of $n$.

On the central matching circle and on the two adjacent cuts,
respectively, we have
\[
\begin{aligned}
 |Q-C_+^2|&\leq C_{a,q_*}\delta^2+2\delta^3|\lambda|/R_0+1/4<1/2,\\
 |Q_s-C_s^2|&\leq |Q_s-\widetilde C_s^2|+2|f_s|\lesssim_{a,q_*}\delta^2 .
\end{aligned}
\]
Returning to physical coordinates, the maximum principle in the
central band and the preceding annular bounds yield
$|Q-C_+^2|<1/2$ on the entire exterior for the same choice of sizes.

Consequently
\[
 F=C_+\left(1+\frac{Q-C_+^2}{C_+^2}\right)^{1/2}
\]
with the root near one is single valued even at grazing incidence.
On the measuring contours it agrees, in end coordinates, with
the root near $\widetilde C_s$ used in \eqref{eq:rescaledPhi}.
On each matching circle the local and exterior velocities have
equal squares and are both near $C_s$, using $C_+$ at the center.
They coincide there and glue by Morera's theorem. Inside the
circles use the local velocities. We may now shrink the ordinary
site contours to obtain
\[
 [F]_{-1}=\delta_n\nu_i,\qquad
 \mathcal V_i=-\frac{\Im\nu_i}{\delta_n^3}.
\]
Since $2^n\ell_n=1$, the counterpart of \eqref{eq:masscontour}
is
\[
    0=M_n-M_{n-1}=2\pi\delta_n^4\av{\mathcal V_n}.
\]
Indeed $M_n=M_{n-1}=c$. The high and low equations cancel all
nonzero modes, so $\mathcal V_n=\av{\mathcal V_n}=0$ since
$\delta_n>0$. At the center $-2\pi\delta\Im\nu_0=c-c=0$ in
physical coordinates, which yields tangency on the circle.
With all residues real we fill the ordinary disks by \eqref{eq:diskB}
as in Section~\ref{sec:coupling}, with $r_i=\ell_n\delta_n$.
At the first inlet \eqref{eq:gapweighted} yields the original weak
limits. On the three remaining sequences of cuts, $|\widetilde C_s|=1$
and $A$ is uniformly bounded, so
\[
   \norm{F-\widetilde C_s}_\infty+\norm p_\infty \lesssim_a \delta_n^2\to0 .
\]

\subsection{Integrability of the gradients}
Consider the band between cuts $n-1$ and $n$ at any of the four
ends, for $n$ large. Let $d$ be the distance to the nearest
pair midpoint $Z_i$ on row $n$, including the displacement in
\eqref{eq:sites}, and let
$r_i=\delta_n\ell_n$. For the planar velocity $V$ and
pressure $p$ before rescaling write $G=|\nabla V|+|\nabla p|$.
With the core radius parameter $\eps>0$ fixed, we claim
\begin{equation}\label{eq:bandbound}
   |F-\widetilde C_s|+(r_i+d)G\lesssim_{a,\eps}\frac{r_i^2}{(r_i+d)^2}.
\end{equation}
For $d\leq C r_i$ this is the bound in pair coordinates.
For $C r_i<d<\ell_n/32$ use the series in \eqref{eq:weightedroot}.
Since $\delta_n^2=r_i^2/\ell_n^2$, for $C>2C_1$ we have
\[
   |F^2-\widetilde C_s^2|+d|\nabla(F^2)|\lesssim_a \sum_{l\geq2}(l+1)(C_1r_i/d)^l+\delta_n^2\lesssim_a r_i^2/d^2 .
\]
For $n\geq2$ and $d\geq\ell_n/32$ we have $d\sim_a\ell_n$.
The disk of radius $\ell_n/128$ about the point misses the
deleted disks, whose radii are $\ell_n/64$. If it crosses a cut,
the adjacent row is still at distance $\gtrsim H\ell_n$ and
$\delta_{n\pm1}^2\leq\theta_s^{-1}\delta_n^2$. The band bounds
and Cauchy's inequality yield
\[
 |F^2-\widetilde C_s^2|+\ell_n|\nabla(F^2)|
       \lesssim_{a,q_*}\delta_n^2 .
\]
In both exterior regions $F$ is close to $\widetilde C_s$, so
$|F+\widetilde C_s|,|F|\gtrsim1$ and $p=(1-|F|^2)/2$. This yields
\eqref{eq:bandbound}.

At each of the three ends with decreasing scales $r_i=\bar r_n$.
Summing over the $2^n$ sites, we obtain
\[
    \sup_{\mathrm{band}\ n}G\lesssim\bar r_n^{-1},\qquad \int_{\mathrm{band}\ n}G\lesssim
    2^n\int_0^\infty\frac{\bar r_n^2 r\dd r}{(\bar r_n+r)^3}
       \lesssim 2^n\bar r_n=\delta^{2-q_*}\bar r_n^{q_*-1}.
\]
The last expression is summable. Integration by parts up to the
cuts and convergence to the adjoining constant states there yield
$W^{1,1}$ regularity across the junction. For large $\lambda$,
\[
   |\{G>\lambda\}|\lesssim\frac1\lambda\sum_{\bar r_n\leq C/\lambda}
                      2^n\bar r_n\lesssim\lambda^{-q_*}.
\]

For the reverse bound take any normalized combination
$g=M:\nabla V+b\cdot\nabla p$ from \eqref{eq:derivativetail}.
In pair coordinates the incident square satisfies
\[
    \norm{E_i-1}_{\mathcal A}\leq|\widetilde C_s^2-C_s^2|+2\delta_n^2\norm{Y}_\X
       \lesssim_a\delta^4+\delta^2 .
\]
Thus \eqref{eq:strain} applies uniformly in $n$ for $\delta$ small.
Together with the upper bound on $D_+$ it yields $|g|\geq c'/\bar r_n$
on area $\gtrsim\bar r_n^2$ at each site.
Choose the first $n$ with $\bar r_n<c'/\lambda$.
In any fixed ball $B$ as in the proposition we can use $\gtrsim_B 2^n$
entire pairs times a fixed interval in $z$ for all large $\lambda$.
Hence
\[
    |B\cap\{|g|>\lambda\}|\gtrsim_B 2^n\bar r_n^2
       =\delta^{2-q_*}\bar r_n^{q_*}\sim\lambda^{-q_*}.
\]
The fixed rescalings of Section~\ref{sec:affine} change only the
constants.

\subsection{The walls and the return shears}
We use the same pointwise estimate for the prescribed pressure
on both faces perpendicular to $\e_3$. Add to the edges in $\Gamma$
the midpoints $Z_i$ of the pairs of decreasing sizes on each face.
Their only accumulation points are on the edges. Midpoints with
$\ell_n<r$ lie within $CHr$ of an edge. For the others we count balls
of radius $r$, obtaining
\[
   |\{R<r\}|\lesssim r^2+r^3\sum_{\ell_n\geq r}2^n\lesssim r^2 .
\]
At the first inlet we retain the bound from Section~\ref{sec:channels}.
On either face at the other three ends, $0<R\leq d$ and
\eqref{eq:bandbound} imply
\[
   |\nabla_{x,y}p|\lesssim \frac{\bar r_n^2}{(\bar r_n+d)^3} \leq\frac1d\leq\frac1R .
\]
The argument at the rims in Section~\ref{sec:channels} yields the
second condition of \eqref{eq:loads}. The end fluxes are unchanged,
so the force and torque conditions follow as in \eqref{eq:boxmoment}.

The enlarged $\Gamma$ is compact and satisfies the volume bound
used in \eqref{eq:integrable}. All the bounds, including
\eqref{eq:initialbound}, are uniform as $c\to0$ in the first strip.
We fill the exterior by Proposition~\ref{prop:pressure} and take
$v_*$ small enough in \eqref{eq:ploss}. In the three collars
each component $g$ of velocity or pressure satisfies, for $q>1$,
\[
    \int|\delta_Yg|^q\leq(2\norm g_\infty)^{q-1}\int|\delta_Yg| \lesssim_q |Y| .
\]
Here we used the $L^1$ gradient bound and boundedness for the boundary
layer of the zero extension. We may therefore attach the shears
\eqref{eq:longreturns}, adjust the energy and the mean, and use
\eqref{eq:pincrement}--\eqref{eq:crossproduct} exactly as in
Section~\ref{sec:affine}. The lower bounds use only the first inlet.

\subsection{The positive and negative parts of the transfer}
The signed limit \eqref{eq:spatialflux} holds with
$\mu=(D_*/\ell)S_\ell$. Indeed boundedness and the $L^1$ gradient
estimate yield the required second moment at the three modified ends.
There even the first difference of $u^{\otimes3}$ suffices in
\eqref{eq:opposite}.

We apply the proof of Proposition~\ref{prop:jumps} with
$\mathcal F$ replaced by $\overline{\Sigma_\ell}$. For the field
with finitely many rods the traces now agree at the other three
junctions. The $L^1$ gradient bound extends up to the lateral
walls by independence of $z$ in the strips. Cutting off at distance
$\eta$ from the edges costs $O(\eta^{-1}\eta^2)$. Thus off
$\overline{\Sigma_\ell}$ the derivative still consists of an
integrable gradient and tangential jumps. At the first inlet
the gradient estimate used in \eqref{eq:absflux} is unchanged.

By \eqref{eq:cet} we may therefore pass to a subsequence with
\[
    |\Pi_{r_j}(u(t_j))|\dd\mathbf{x}\to\lambda,\qquad (D_*/\ell)S_\ell\leq\lambda\leq C S_\ell .
\]
Since $2\Pi_r^\pm=|\Pi_r|\pm\Pi_r$, we obtain \eqref{eq:twosignsflux}
with $2\nu=\lambda-(D_*/\ell)S_\ell$.
\end{proof}

\subsection{How much cancellation occurs on the rectangle}

To determine $\nu$ in \eqref{eq:twosignsflux}, fix $q_*$ as above
and choose one family with smooth cores before choosing the
averaging kernel $\phi$. The bound and the positive minimum in
Proposition~\ref{prop:signs} may depend on $\phi$.
Recall that $L$ counts periods in $x$ and $A=vf/c$ is the extra
tangential speed at the first inlet, with $f>0$ fixed. In strip
coordinates we compare the averaging length $Lr$ with the row
spacings $2^{-n}$.

\goodbreak
\begin{samepage}
\begin{proposition}\label{prop:signs}
In Proposition~\ref{prop:one} we can choose the solutions so that for
every averaging kernel $\phi$ of Section~1 there are nonnegative
continuous functions $\mathcal N_c$ of period one with the following
properties.
\begin{enumerate}
\item For fixed $\ell,v$, as $r\to0$ we have weakly as measures,
uniformly in time,
\begin{equation}\label{eq:bothparts}
\begin{aligned}
  \Pi_r^-\dd\mathbf{x}-v A^2 \mathcal N_c(\log_2(Lr)) S_\ell &\to0,\\
  \Pi_r^+\dd\mathbf{x}-\big(D_*/\ell+v A^2 \mathcal N_c(\log_2(Lr))\big) S_\ell &\to0 .
\end{aligned}
\end{equation}
\item As $c\to0$ we have
\[
    \norm{\mathcal N_c-\mathcal N_0}_\infty\lesssim_\phi c,\qquad \min\mathcal N_0>0 .
\]
For some radially decreasing kernel $\phi$ the function $\mathcal N_0$
is nonconstant.
\end{enumerate}
\end{proposition}
\end{samepage}

What fraction of the transfer survives cancellation? Fix $1\leq s<2$
and let $r=s/(L2^n)$ with $n\to\infty$. By \eqref{eq:ploss},
\[
   \frac{D_*}{\ell vA^2}=\frac c2+\frac{wc^2}f,\qquad
   \frac{D_*/\ell}{D_*/\ell+2v A^2\mathcal N_c(\log_2 s)}
        =\frac{c}{4\mathcal N_0(\log_2 s)}+O_\phi(c^2).
\]
The second ratio is the difference of the two limiting densities
divided by their sum. By \eqref{eq:thinrates}, each density grows
like $v^{-3}\ell^{-2}$ as $v\to0$ at fixed $\ell$, while their
difference stays equal to $D_*/\ell$.
For the radial kernel in the second assertion take
$s_1,s_2\in[1,2]$ where $\mathcal N_0(\log_2s_i)$ differ. For small
$c$ each sign has distinct limits along $r=s_i/(L2^n)$, $i=1,2$.

\begin{proof}
We magnify the first inlet by powers of two. The tangential jump
alone has zero transfer. The leading term involves two factors of
this jump and one of the limiting strip velocity. Its horizontal
mean vanishes at every height. We will show that at $c=0$ no
averaging kernel can make this term vanish identically.

\subsection{Magnifying the first inlet}
Let $V_c$ be the planar velocity at this inlet before multiplication
by $v$ and rescaling by $L$. Extend it to $y<0$ by $(w,c)$,
leaving the extra tangential jump for later. The mass identity
makes this extension solenoidal even for $c=0$. We claim
\begin{equation}\label{eq:magnify}
    V_c^{(n)}(x,y):=V_c(2^{-n}x,2^{-n}y)\to U_c(x,y),\qquad U_c(2x,2y)=U_c(x,y).
\end{equation}
We have uniform convergence in $x\in\R$ for $0<y\leq D<\infty$,
and convergence with every fixed number of derivatives on each
smaller band $0<d\leq y\leq D$.
We may also let the parameter on the left tend to $c$ in a small
interval $[0,c_*]$.

We first consider $3H/4\leq y\leq3H/2$. Row $n$ now has unit
spacing and nominal sites $Z_j=j-1/3+\ii H$, $j\in\Z$.
We compare the rows in these same coordinates. Let $g$ denote
the site data $z,Y$ or the field $\mathcal U$ on the cuts.
For $m>n$, \eqref{eq:arraynorm} and \eqref{eq:gapweighted} yield
\[
    \sum_q|\wh g_m(q)-\wh g_n(q)|\leq\sum_{j>n}\sum_q|\wh{D_j g}(q)|\lesssim 2^{-\sigma n/2}.
\]
Indeed the frequencies on the two cuts of band $n$ become $q$
and $q/2$ in the rescaled variable, independently of $n$.
The same bound holds for the upper cuts with indices $m-1,n-1$.
Since the arrays depend smoothly on $c$ in $\X_{\sigma/2}$,
the comparison of the exteriors and cores in Section~\ref{sec:corecompare}
yields, for $3H/4\leq y\leq3H/2$,
\[
    \sup_x|V_{c'}^{(m)}(x,y)-V_c^{(n)}(x,y)|\lesssim |c'-c|+2^{-\sigma n/2}.
\]
The same estimate holds for $0<y\leq3H/2$. Indeed take $j\geq0$
with $3H/4\leq2^j y\leq3H/2$ and use
\[
   V_c^{(n)}(x,y)=V_c^{(n+j)}(2^j x,2^j y),\qquad 2^{-\sigma(n+j)/2}\leq 2^{-\sigma n/2}.
\]
Finitely many dilations in the other direction suffice for any
fixed upper height. Below zero the extension is constant.
We use smooth cores with fixed positive sizes. By the derivative
bounds of Section~\ref{sec:coupling},
\[
    |\nabla^k V_c^{(n)}(x,y)|\lesssim_k 2^{-nk}(2^{-n}y)^{-k}=y^{-k},\qquad 2H/3<y<5H/3.
\]
The same bounds on neighboring bands and interpolation yield
uniform convergence of all derivatives on the given band.
Taking the limit in $V_c^{(n)}(2x,2y)=V_c^{(n-1)}(x,y)$ yields
the scaling in \eqref{eq:magnify}.

By bounded convergence $U_c$ is solenoidal on the plane.
For $y>0$ it satisfies the stationary vorticity equation and
$|\nabla U_c|\lesssim1/y$. On each band $U_c$ and its derivatives
are uniform limits of functions of horizontal period $2^n$. For
such limits the horizontal mean
\[
    M g=\lim_{R\to\infty}\frac1R\int_{x_0}^{x_0+R}g(x)\dd x
\]
exists uniformly in $x_0$, by periodic approximation. Products
have the same property. If $g\geq0$ is continuous and $g\geq b>0$
on an interval $I$, choose a periodic approximant with error less
than $b/4$ and period $P>|I|$. Then
\[
   g\geq b/2\quad\text{on }I+P\Z,\qquad M g\geq b|I|/(2P)>0 .
\]

\subsection{The term quadratic in the tangential jump}
For $s>0$ let a bar denote convolution by
$K_s(x,y)=\int_\R\phi_s(x,y,z)\dd z$. We use $\Pi_s,R_s$ for the
corresponding planar transfer and covariance. Write
\[
   g=\one_{\{y<0\}},\qquad h=\bar g,\qquad G=g\e_1,\qquad \lambda_c=c/f .
\]
Here $\e_1$ is the horizontal unit vector in the plane and
$\lambda_c=v/A$ for $c>0$. Since $U_c=(w,c)$ below the junction,
\[
    R_s(G,G)=h(1-h)\e_1\otimes\e_1,\qquad R_s(G,U_c)=h\e_1\otimes\big((w,c)-\overline U_c\big).
\]
Now $\nabla\overline G=h'\e_1\otimes\e_2$ annihilates both $R_s(G,G)$
and $R_s(U_c,G)$ under contraction. In particular $\Pi_s(G)=0$.
Dividing out the first power of $\lambda_c$ and using
$\diver\overline U_c=0$, we obtain for $c>0$
\begin{equation}\label{eq:leadterm}
\begin{aligned}
   T_s(c)&:=\lambda_c^{-1}\Pi_s(G+\lambda_c U_c)\\
         &=-\nabla\overline U_c:R_s(G,G)-\nabla\overline G:R_s(G,U_c)+O(\lambda_c)\\
         &=h\big((1-h)\partial_y\overline U_{c,2} +h'(\overline U_{c,2}-c)\big)+O(\lambda_c).
\end{aligned}
\end{equation}
The remaining terms are uniformly $O(\lambda_c)$ for $1\leq s\leq2$
since the velocities are bounded and $\norm{\nabla K_s}_1\lesssim1$.
At $c=0$ we define $T_s(0)$ by the last line without the error.

The fraction $h$ of the kernel below the inlet samples the constant
normal speed $c$. Where $0<h<1$ the remaining fraction samples
the mean normal speed $(\overline U_{c,2}-hc)/(1-h)$. Thus
\begin{equation}\label{eq:conditional}
    T_s(c)=h(1-h)^2\partial_y\left(\frac{\overline U_{c,2}-hc}{1-h}\right)+O(\lambda_c).
\end{equation}
At $c=0$ the error vanishes. An increase in this mean as the
kernel moves up corresponds to positive transfer, a decrease
to negative transfer.

The transfers depend continuously on $(s,c)$ in the uniform norm
on every bounded height interval and admit the same periodic
approximations as $U_c$. Indeed \eqref{eq:magnify} holds uniformly
down to the inlet for the velocities. For the filtered derivatives
we differentiate the smooth kernels in $L^1$. For $1\leq s\leq2$
we have
\[
   T_s(c)=0,\quad y<-2,\qquad |T_s(c)|=\lambda_c^2|\Pi_s(U_c)|\lesssim y^{-3},\quad y>4
\]
by the gradient bound and \eqref{eq:cet}. Writing $[a]_-=\max\{-a,0\}$,
we define
\begin{equation}\label{eq:negativeaverage}
    \mathcal N_c(\log_2 s)=M\int_\R [T_s(c)]_-\dd y .
\end{equation}
The tail bound yields continuity in the parameters. The means
converge uniformly for $(s,c)\in[1,2]\times[0,c_*]$ by compactness
of this family in the uniform norm. By \eqref{eq:magnify},
\[
   T_{2s}(c)(2x,2y)=\tfrac12 T_s(c)(x,y),\qquad \mathcal N_c(\log_2(2s))=\mathcal N_c(\log_2 s).
\]
Thus $\mathcal N_c$ has period one. Letting $m,n\to\infty$ in
the comparison of the rows yields
$\sup_{x,\, |y|\leq6}|U_c-U_0|\lesssim c$. By \eqref{eq:leadterm},
\[
    \norm{\mathcal N_c-\mathcal N_0}_\infty \leq\sup_{1\leq s\leq2}\int_\R\sup_x|T_s(c)-T_s(0)|\dd y
       \lesssim_\phi\int_{-2}^4 c\dd y+\int_4^\infty c^2 y^{-3}\dd y\lesssim c .
\]

We return to the physical coordinates. Let $\rho_n=2^{-n}/L$
be the row spacing and write $r=s\rho_n$, $1\leq s<2$.
In an inlet collar over a closed subinterval of $(z_0,z_0+\ell)$
the planar velocity is $A G+vV_c(Lx,Ly)$ for all $t$. Scaling the
convolution, with $L\rho_n=2^{-n}$ and $vA^2=\lambda_c A^3$, yields
\begin{align*}
   \frac{\rho_n}{v A^2}\Pi_r(u)(t,x,\rho_n Y,z) &=\lambda_c^{-1}\Pi_s(G+\lambda_c V_c^{(n)})(x/\rho_n,Y)\\
      &=T_s(c)(x/\rho_n,Y)+o(1)
\end{align*}
uniformly for bounded $Y$ by \eqref{eq:magnify}.
Both transfers vanish for $Y<-2$ and are $O(Y^{-3})$ for $Y>4$
within the collar.
For any interval $I$ in $x$ of fixed positive length,
\[
    \int_I\int_\R [T_s(c)(x/\rho_n,Y)]_-\dd Y\dd x =|I|\mathcal N_c(\log_2 s)+o(1).
\]
Thus for a continuous test $\varphi$ supported inside the collar,
\[
    \frac1{v A^2}\int_{\T^3}\varphi\,\Pi^-_r\dd\mathbf{x} =\mathcal N_c(\log_2 s)\int_{\Sigma_\ell}\varphi\dd S_\ell+o(1).
\]
Indeed we discard $|Y|>R$ at cost $O(R^{-2})$, replace
$\varphi(x,\rho_nY,z)$ by $\varphi(x,0,z)$ and approximate in $x$
by step functions. Now $\log_2(Lr)=\log_2 s-n$. By
Proposition~\ref{prop:one}, all subsequential limits are supported
on the rectangle and assign no mass to its edges, also along
varying times. This yields the first limit in \eqref{eq:bothparts}
for every continuous test. Subtracting the negative part from the
positive part and using \eqref{eq:spatialflux} yields the second.

\subsection{A restriction on the horizontal frequencies}
Fix $1\leq s\leq2$ and let $U=U_0$. We show that
$\mathcal N_0(\log_2s)=0$ would force the horizontal frequencies
of the vorticity near the inlet to be zeros of the Fourier transform
of a single horizontal slice of the kernel. We will use the small
width of each core to exclude this possibility.

We use the mass primitive of \eqref{eq:curvature}. For any $c$
let
\begin{equation}\label{eq:horizontal}
    \Theta_c(x,y)=\int_0^{\max\{y,0\}} U_{c,1}(x,t)\dd t,\qquad
    |\Theta_c(x,y)|\lesssim\max\{y,0\}.
\end{equation}
Since $U_c$ is solenoidal across the inlet and $U_{c,2}=c$ below it,
\[
   \partial_y(\partial_x\Theta_c+U_{c,2})=0,\qquad U_{c,2}=c-\partial_x\Theta_c,\qquad M U_{c,2}=c .
\]
The last identity follows from boundedness of $\Theta_c$ at each
height. Thus the two explicit terms in \eqref{eq:leadterm} have
zero horizontal mean. At $c=0$ write $\Theta=\Theta_0$. We obtain
\[
    M T_s(0)=0,\qquad 2\mathcal N_0(\log_2 s)=\int_\R M|T_s(0)|\dd y .
\]
If $\mathcal N_0(\log_2s)=0$, continuity and the repetition
property after \eqref{eq:magnify} imply $T_s(0)=0$ everywhere.

Let $[a_-,a_+]$ be the smallest closed interval containing the
vertical projection of $\supp K_s$, and let $2d=a_+-a_-$.
On $a_-<y<a_+$ we have $0<h<1$. By \eqref{eq:conditional},
\[
    -\frac{\overline U_2}{1-h}=\partial_x\left(\frac{\overline\Theta}{1-h}\right)
\]
is independent of $y$. But only the fraction $1-h$ of the
kernel sees positive heights and these are at most $y-a_-$.
Thus \eqref{eq:horizontal} yields
\[
    |\overline\Theta(x,y)|\lesssim(1-h(y))(y-a_-).
\]
Integrating the preceding derivative on any horizontal interval
and letting $y\to a_-^+$ shows that it vanishes. Hence
$\overline\Theta$ is independent of $x$ for all $y<a_+$.

For $\xi\in\Z[1/2]\setminus\{0\}$ let $\Theta_\xi$ and
$\omega_\xi$ denote the horizontal coefficients of $\Theta$ and
$\omega=\partial_x U_2-\partial_y U_1$, respectively. Then
\[
    \Theta_\xi(y)=M(\Theta(x,y)e^{-2\pi\ii\xi x}),\qquad
    \omega_\xi(y)=4\pi^2\xi^2\Theta_\xi(y)-\Theta_\xi''(y),\quad y>0.
\]
Indeed $\omega=-\Delta\Theta$ above the inlet, and
\eqref{eq:magnify} allows differentiation under the mean on each
smaller band. Taking the mean inside the convolution yields
\[
    k_\xi(t)=\int_\R K_s(x,t)e^{-2\pi\ii\xi x}\dd x,\qquad k_\xi*\Theta_\xi=0,\quad y<a_+ .
\]

If $\omega_\xi$ is nonzero somewhere in $(0,d)$, so is $\Theta_\xi$.
Truncating $\Theta_\xi$ to $[0,2d]$ leaves this convolution
unchanged below $a_+$. For $k_\xi\not\equiv0$ the Titchmarsh
convolution theorem \cite[Theorem~1.1]{Ran19} yields
\[
   a_+\leq\inf\supp k_\xi+\inf\supp(\Theta_\xi\one_{[0,2d]}) <\inf\supp k_\xi+d .
\]
Thus $k_\xi$ vanishes on $(a_-,a_-+d)$ whenever
$\omega_\xi\not\equiv0$ on $(0,d)$.

Choose $t_0$ in this interval with $k_0(t_0)=\int_\R K_s(x,t_0)\dd x>0$. We have obtained
the same restriction for all frequencies,
\begin{equation}\label{eq:count}
   k_\xi(t_0)\,\omega_\xi(y)=0,\qquad \xi\in\Z[1/2]\setminus\{0\},\ 0<y<d.
\end{equation}

\subsection{Why a row cannot be periodic}
Choose a row of spacing $l=2^{-p}$ whose band between consecutive
cuts lies in $0<y<d$. Let $x_k=l(k+b)$, $k\in\Z$, be the horizontal
coordinates of its nominal sites. In a cell of width $l$ the
vorticity occupies at most the middle interval of length $l/32$,
\[
    |t|\leq l/2,\qquad \omega(x_k+t,y)\ne0\quad\implies\quad |t|\leq l/64 .
\]
Indeed we take $a$ large and then $\delta$ small so that each
pair lies within $l/128$ of its nominal site. In \eqref{eq:magnify}
the centers and radii of both cores converge by convergence of
the site data. The limiting disks are disjoint and each has nonzero
circulation, since by \eqref{eq:rotation} and \eqref{eq:localres}
the absolute circulation before the limit is
$2\pi\delta l|\gamma_\pm|\sim\delta l$.

\subsubsection*{How many frequency classes can occur?}
Frequencies differing by $1/l$ have the same phase change from
cell to cell. Choose $m$ distinct nonzero classes $l\xi_j$ modulo
one such that $\omega_{\xi_j}(y_j)\ne0$ at some heights $y_j$
in the band. In each cell remove this phase and average over cells,
\[
    \Omega_j(t)=\lim_{N\to\infty}\frac1N\sum_{k=0}^{N-1}e^{-2\pi\ii\xi_j x_k}
                   \omega(x_k+t,y_j),\qquad |t|\leq l/2.
\]
The convergence is uniform in $t$ by periodic approximation. Indeed
for each approximant the summands are periodic in $k$ since the
period is a power of two and $\xi_j$ is dyadic. Extend $\Omega_j$
by zero, so that $\supp\Omega_j\subset[-l/64,l/64]$.

Write $\wh g(\xi)=\int_\R g(t)e^{-2\pi\ii\xi t}\dd t$.
Integrating over consecutive cells yields
\[
    \wh\Omega_j(\xi_j+n/l)=l e^{2\pi\ii n b}\,\omega_{\xi_j+n/l}(y_j),\qquad n\in\Z.
\]
At $n=0$ this is nonzero. Since $\xi_j+n/l\ne0$ for every $n$,
\eqref{eq:count} implies that the convolution
\[
    \mathcal K=K_s(\cdot,t_0)*\Omega_1*\cdots*\Omega_m
\]
satisfies
\[
    \wh{\mathcal K}(\xi_j+n/l)=0,\quad 1\leq j\leq m,\ n\in\Z,\qquad
    \supp\mathcal K\subset[-s-ml/64,s+ml/64].
\]
Yet $\mathcal K\ne0$ by the same convolution theorem.

All Fourier coefficients of the $l$-periodization of
$e^{-2\pi\ii\xi_j t}\mathcal K(t)$ vanish. Thus
\[
    \sum_{k\in\Z}\mathcal K(t+kl)\big(e^{-2\pi\ii l\xi_j}\big)^k=0,\qquad 1\leq j\leq m.
\]
If $2s+ml/32<ml$, for fixed $t$ the possibly nonzero terms lie
in $m$ consecutive indices. After removing the lowest power we
obtain a polynomial of degree at most $m-1$ with $m$ distinct
roots. Hence all coefficients vanish, a contradiction.
Thus $m\leq64s/(31l)$, and including the zero class still leaves
only finitely many classes.

\subsubsection*{From vorticity to velocity}
Since $l\xi$ is dyadic, we can choose $P=l2^k$, $k\in\Z_{\geq0}$, with
$P\xi\in\Z$ for all these frequencies. Then throughout the band
\[
   \omega(x+P,y)=\omega(x,y).
\]
Indeed the difference has zero coefficient at every dyadic
frequency. Approximating it uniformly by trigonometric polynomials
with dyadic frequencies yields zero mean square, hence equality
by the repetition property.

We pass from vorticity to velocity using the stationary equation.
For $W=U(x+P,y)-U(x,y)$ we have in the band
\[
    \diver W=0,\qquad \partial_x W_2-\partial_y W_1=0,\qquad W\cdot\nabla\omega=0 .
\]
Choose a rectangle $Q$ enclosing one pair, with $\omega=0$ near
$\partial Q$, and write $W=\nabla\varphi$ there. Then
\[
    \int_Q\omega^2|W|^2\dd A=-\int_Q\varphi\,\diver(\omega^2 W)\dd A=0 .
\]
Thus $W=0$ on an open region. Its complex velocity is holomorphic,
so $W=0$ throughout the band.

We show that a period on this band would force the flow around
each vortex to be constant. Consider the two cuts at heights
$3Hl/4$ and $3Hl/2$. If $P'>0$ is a period on the upper cut, then
$P'/2$ is a period on the lower cut by \eqref{eq:magnify}. For
$F=U_2+\ii U_1$ the function
\[
    F(Z+P'/2)-F(Z)
\]
is holomorphic near and between the cuts outside the closed
disks of radius $l/64$ about the nominal sites and their translates
by $-P'/2$. From each point move vertically away from the line
of centers to a cut. A vertical line joins the cuts since the
two families project onto length at most $4l/64<l$ modulo $l$.
Thus the domain is connected. By the identity theorem $P'/2$
is also a period on the upper cut. Iterating from $P$ yields
\[
 F(Z+2^{-j}P)=F(Z),\qquad \Im Z=3Hl/2,\quad j\geq0 .
\]
Hence $F'(Z)=0$ there. The individual core disks are separated
and locally finite, so any compact path can be diverted around
them in disjoint collars. By analytic continuation $F$ is
constant in their exterior. Its circulation around a single
core would vanish, contradicting the nonzero residue.
Thus $\mathcal N_0(\log_2 s)>0$ on $[1,2]$.
By continuity the minimum is positive.

\subsection{Two different limits for a radial kernel}
A radial kernel averages over many heights. To compare one row
with an adjacent gap we change the kernel on a thin spherical
shell. The change of its half-space average will select the desired
heights.

Take a spacing $l=2^{-j}$ with $1/8<Hl<1/2$ and let
\[
    d_\pm=\tfrac34(H\pm1/8)l,\qquad \vartheta\in C_c^\infty((d_-,d_+)),\qquad 0\leq\vartheta\leq1 .
\]
Choose $\vartheta(t)=1$ for $|4t/3-Hl|\leq l/16$.
Thus $\vartheta(y)$ is supported in a gap and $\vartheta(3y/4)$
equals one across the row at height $Hl$. Since $M U_2=0$, let
\[
    m(y)=M[\partial_y U_2]_-=\tfrac12 M|\partial_y U_2|,\qquad y>0.
\]
We claim that uniformly in the small sizes $\delta,\eps$,
\begin{equation}\label{eq:rowtest}
   \int_0^\infty \vartheta(y)m(y)\dd y\lesssim_a\delta^2,\qquad
   \int_0^\infty \vartheta(3y/4)m(y)\dd y\gtrsim_a\delta .
\end{equation}
At $c=0$ we have $C_+=\ii$ and
$|\widetilde C_+^2+1|=2f=O(\delta^4)$. At this inlet $h_n=1$.
The maximum modulus estimate on the two adjacent perforated
bands therefore yields $|F^2+1|\lesssim_a\delta^2$ in a
neighborhood of $\supp\vartheta$ of width comparable to $l$.
Taking the branch near $\ii$ and applying Cauchy's estimate, we
obtain $|U_2|+l|\nabla U_2|\lesssim_a\delta^2$ on $\supp\vartheta$.
On the row we use \eqref{eq:strain} with the
trace-free part of $\e_2\otimes\e_2$ rotated to pair coordinates.
On each copy of $D_+$ the integral of $|\partial_y U_2|$ is at least
a constant times $r_i\sim\delta l$. These disks lie within
$|y-Hl|\leq l/16$ since their distance to the nominal sites is
$O((\tau+\delta)l)$.
Counting whole disks in $0<x<R$ yields
\[
    \int_0^\infty\vartheta(3y/4)m(y)\dd y \gtrsim\lim_{R\to\infty}\frac{(R/l+O(1))\delta l}{2R}\sim\delta .
\]

For the normal velocity itself we need an error of order $o(\delta)$.
Fix $\eps>0$ small. At $c=0$ we have $\widetilde C_+=\ii+O(\delta^4)$.
In a limiting band of spacing $l'$ let $t$ be the distance to
the nearest site in units of $l'$. Since $r_i=\delta l'$ and
$t\lesssim_a1$, passing to the limit in \eqref{eq:bandbound} yields
\[
    |U_2|\lesssim_{a,\eps}\frac{\delta^2}{(\delta+t)^2}.
\]
There are $R/l'+O(1)$ sites in a horizontal interval of length $R$.
Integrating in polar coordinates about the sites and summing over
the dyadic spacings of the bands meeting $0<y<4$, we find
\[
   \int_0^4 M|U_2|\dd y\lesssim_{a,\eps}\delta^2\sum_{l'} l'\int_0^{C_a}\frac{t\dd t}{(\delta+t)^2}
        \lesssim_{a,\eps}\delta^2(1+|\log\delta|).
\]

\subsubsection*{Changing the half-space average}
Extend planar functions constantly in $z$. To change the average
of $g=\one_{\{y<0\}}$ by $\vartheta(y)$ at positive heights, take
\[
    J(\mathbf{x})=\frac{\vartheta''(|\mathbf{x}|)}{2\pi|\mathbf{x}|},\quad \mathbf{x}\ne0,\qquad J(0)=0 .
\]
Indeed integration in the two horizontal variables yields
\[
\begin{aligned}
   \int_{\R^2}J\dd x\dd z &=\int_{|y|}^\infty\vartheta''(t)\dd t=-\vartheta'(|y|),\\
   \int_{\R^3}J\dd\mathbf{x}&=0,\qquad (J*g)(y)=\sgn(y)\vartheta(|y|).
\end{aligned}
\]
Let $\chi$ be a smooth radial probability density supported on
$|\mathbf{x}|\leq3/4$, positive with negative radial derivative for
$0<|\mathbf{x}|<3/4$. Since $\chi$ and $-\chi'$ have positive lower bounds
on $\supp J$, the same properties hold for $\chi+\lambda J$ with
small fixed $\lambda>0$.

We add a small amount of each of these kernels to the same
concentrated average. For $0<\eta<1$ take
\[
    \phi^j=(1-\eta)\chi_\eta+\eta(\chi+j\lambda J),\qquad j=0,1.
\]
Let $T_s^j$ and $N_\eta^j(s)$ denote \eqref{eq:leadterm} and
\eqref{eq:negativeaverage} at $c=0$ for $\phi^j$ at scale $s$.
We claim that for $s=1,4/3$,
\begin{equation}\label{eq:twokernels}
 \frac{N_\eta^1(s)-N_\eta^0(s)}{\eta} =\lambda\int_0^\infty \vartheta(y/s)m(y)\dd y
       +O_{a,\eps}\big(\delta^2(1+|\log\delta|)\big)+o_{\eta\to0}(1).
\end{equation}
We keep the vortex sizes fixed in the last error.

Let $\rho=s\eta$ and $W=\chi_\rho*U_2$. Write $h_j$ and
$\overline U_{2,j}$ for the averages of $g$ and $U_2$ at scale $s$
with $\phi^j$. We have
\[
    h_1-h_0=\eta\lambda\sgn(y)\vartheta(|y|/s),\qquad \overline U_{2,j}=(1-\eta)W+\eta(\chi_s+j\lambda J_s)*U_2 .
\]
For $|y|>\rho$, both $h_j(1-h_j)$ and $h_j'$ are $O(\eta)$.
Above $\rho$ we have $h_j=O(\eta)$, and below $-\rho$ we have
$W=0$. Thus by \eqref{eq:leadterm}
\[
   T_s^j=(1-\eta)h_j(1-h_j)\partial_y W+O(\eta^2) .
\]
Since $h_j(1-h_j)\geq0$ and the negative part is $1$-Lipschitz,
\[
   \frac{[T_s^1]_--[T_s^0]_-}{\eta}= (1-\eta)\lambda(1-h_1-h_0)\vartheta(y/s)[\partial_y W]_-+O(\eta).
\]
Here the term with $[\partial_y W]_-$ vanishes below $-\rho$.
We subtract before taking the limit since $\partial_y W$ need
not stay bounded near zero. On $sd_-\leq y\leq sd_+$ it converges
uniformly to $\partial_y U_2$. Both transfers vanish for $|y|>2$.
This yields the integral in \eqref{eq:twokernels}.

For $|y|\leq\rho$ and small $\eta$ we have $h_0=h_1$, since $J*g$
vanishes near zero. Thus \eqref{eq:leadterm} yields
\[
    \frac{T_s^1-T_s^0}{\eta} =\lambda h_0\big((1-h_0)((\partial_y J_s)*U_2)+h_0'(J_s*U_2)\big).
\]
By translation invariance of $M$ and the bounded horizontal integrals
of $|J_s|$ and $|\partial_y J_s|$,
\[
   M|J_s*U_2|+M|(\partial_y J_s)*U_2| \lesssim_a\int_0^4 M|U_2|\dd y\lesssim_{a,\eps}\delta^2(1+|\log\delta|).
\]
Since $|h_0'|\lesssim\rho^{-1}$, integrating over $|y|\leq\rho$
costs $O_{a,\eps}(\delta^2(1+|\log\delta|))$ in the quotient.
This yields \eqref{eq:twokernels}.

The choice of $\lambda$ depends only on $a$ and the fixed cutoffs.
With $\eps$ fixed, take $\delta$ small enough that the
$O_{a,\eps}(\delta^2(1+|\log\delta|))$ error is smaller than half
the difference of the leading terms in \eqref{eq:twokernels},
using \eqref{eq:rowtest}. Then take $\eta$ sufficiently small. We obtain
\[
    N_\eta^1(4/3)-N_\eta^0(4/3)>N_\eta^1(1)-N_\eta^0(1).
\]
Hence at least one of the two radially decreasing kernels yields
a nonconstant $\mathcal N_0$.

\end{proof}

\section{Stationary Euler flows with positive mean work}\label{app:forced}

We first construct a stationary solution in $B^{1/3}_{18/11,\infty}$
by Fourier series. Appendix~\ref{app:forcedlayers} strengthens
Theorem~\ref{thm:forced} to $1\le p<3$ with prescribed dissipation. On
$(\R/2\pi\Z)^3$ write $\mathbf{x}=(x,y,z)$, $\dd\mu=(2\pi)^{-3}\dd\mathbf{x}$,
$\av g=\int g\dd\mu$ and $\wh g(k)=\av{g\,e^{-\ii k\cdot \mathbf{x}}}$. Let
\[
    f=\e_3\cos x,\qquad p=\tfrac{18}{11},\qquad \mathcal B=B^{1/3}_{p,\infty}.
\]

\begin{proposition}[\cite{ChS14}]\label{prop:forced}
There exists a distributional solution $(u,P)\in(L^2\cap\mathcal B)\times L^1$ of
\begin{equation}\label{eq:forced}
    \diver(u\otimes u)+\nabla P=f,\qquad \diver u=0,\qquad
    \av u=0,\qquad \av{f\cdot u}>0.
\end{equation}
\end{proposition}

Testing the mollification of \eqref{eq:forced} against $u_\ell$ yields
\[
 -\av{\nabla u_\ell:\big((u\otimes u)_\ell-u_\ell^{\otimes2}\big)}
 =\av{f_\ell\cdot u_\ell}\to\av{f\cdot u}>0.
\]
Here the pressure pairs to zero with the solenoidal test,
$\av{\nabla u_\ell:u_\ell^{\otimes2}}=0$ by periodicity, and the
right side converges by strong $L^2$ approximation. This is an
integrated identity, which requires no local cubic integrability.
To return to the unit torus, take
\[
    \widetilde u(\mathbf{x})=(2\pi)^{-1/2}u(2\pi \mathbf{x}),\qquad \widetilde P(\mathbf{x})=(2\pi)^{-1}P(2\pi \mathbf{x}).
\]
Then $\diver(\widetilde u^{\otimes2})+\nabla\widetilde P=f(2\pi \mathbf{x})$ and the mean
work is $(2\pi)^{-1/2}\Re\wh u_3(\e_1)$.

\subsection{Fourier cancellation}
\begin{proof}[Proof of Proposition~\ref{prop:forced}]
The following construction goes back to joint work with Roman \mbox{Shvydkoy}
in 2009--2010. The example was presented at the IMA on February~26,
2010 \cite{IMA10} and later announced in \cite[end of Section~5]{ChS14}.
(At the time of writing, we were unable to download the video of
the IMA lecture.)

We keep the Fourier coefficients at $\pm\e_1$ fixed to preserve
the work. To change the momentum flux at a low frequency $k\ne0$
we use pairs of high frequencies with difference $k$.
Let $\mathbb P$ be the solenoidal projection with symbol
$P_k=\Id-k^{\otimes2}/|k|^2$ for $k\ne0$. For a real trigonometric
polynomial $w$ we have
\begin{equation}\label{eq:forcedpair}
 N_k(w):=\wh{\mathbb P\diver(w^{\otimes2})}(k)
 =\ii P_k\sum_\xi\wh w(\xi)\big(\overline{\wh w(\xi-k)}\cdot k\big).
\end{equation}
Take $a\in\Z^3\cap k^\perp$, $|a|\gg|k|$, $b\perp a,k$, $|b|=1$. Then
\[
 \wh w(a)=\alpha k/|k|,\qquad \wh w(k-a)=\gamma b,\qquad
 \wh w(-\xi)=\overline{\wh w(\xi)}
 \quad\implies\quad N_k(w)=\ii |k|\alpha\gamma b
\]
for $w$ supported on these four modes. For $a_1\not\parallel a_2$, $|a_2|\gg|a_1|$,
$\operatorname{span}\{b_1,b_2\}=k^\perp$. For Figure~\ref{fig:forced} take
$(k,a,b,\alpha,\gamma)=(\e_1,8\e_2,\e_3,1/\sqrt2,-\ii/\sqrt2)$. Thus
\begin{equation}\label{eq:forcedseed}
\begin{aligned}
 v_0&=f+w=\sqrt2\cos(8y)\e_1+\big(\cos x+\sqrt2\sin(x-8y)\big)\e_3,\\
 R(v)&=f-\mathbb P\diver(v^{\otimes2}),\qquad
 R(v_0)=\big(\sqrt2\sin x\cos(8y)-\cos(x-16y)\big)\e_3 .
\end{aligned}
\end{equation}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,line width=.55pt]
 \begin{scope}[shift={(4.05,0)}]
  \draw[black!30,densely dashed] (-2.72,1.04)--(0,1.04) (0,-1.04)--(2.72,-1.04);
  \draw[black!60,->] (-3.88,0)--(3.7,0) node[right] {$\xi_2$};
  \draw[black!60,->] (0,-1.35)--(0,1.35) node[above] {$\xi_1$};
  \fill (0,0) circle (1.25pt) node[below left] {$0$};
  \foreach \s/\clr/\lab in {1/flow/{k},-1/loss/{-k}}{
    \draw[\clr,->,line width=1.05pt] (-2.72*\s,.06*\s)--(-2.72*\s,.95*\s);
    \draw[\clr,->,line width=.9pt] (0,.06*\s)--(0,.95*\s);
    \fill[\clr] (-2.72*\s,0) circle(2.5pt) (-2.72*\s,1.04*\s) circle(2.5pt);
    \node[\clr] at (-2.35*\s,.51*\s) {$\lab$};
    \node[\clr] at (.35*\s,1.04*\s) {$\lab$};
  }
  \node[below] at (-2.72,-.06) {$-a$};
  \node[above] at (-2.72,1.11) {$k-a$};
  \node[above] at (2.72,.06) {$a$};
  \node[below] at (2.72,-1.11) {$a-k$};
 \end{scope}
 \draw[black!25] (8.37,-1.39)--(8.37,1.53);
 \begin{scope}[shift={(11.55,-.13)}]
  \foreach \x in {-1.91,-.955,0,.955,1.91}{
   \foreach \y in {-.94,.09}{
    \fill[black] (\x,\y) circle(2pt);
    \draw[flow,->,line width=.8pt] (\x,\y+.09)--(\x,\y+.51);
    \fill[flow] (\x,\y+.61) circle(2pt);
   }}
  \node[left] at (-2,.09) {$\xi-k$};
  \node[left,flow] at (-2,.70) {$\xi$};
  \draw[black!60,<->] (-.955,1.16)--(0,1.16) node[midway,above,text=black] {$\lambda$};
  \draw[black!35,densely dashed] (-.955,.8)--(-.955,1.24) (0,.8)--(0,1.24);
  \node[flow,right] at (1.95,.38) {$k$};
 \end{scope}
\end{tikzpicture}
\caption{Differences of frequencies in \eqref{eq:forcedpair}.
Left, $(k-a)-(-a)=k$ and $(a-k)-a=-k$. Right, matched sidebands
at displacement $k$ on an array of spacing $\lambda$.}\label{fig:forced}
\end{figure}

For $\xi=k-a$ the summand in \eqref{eq:forcedpair}, including $\ii P_k$, is
$\ii(-\ii\e_3/\sqrt2)(\e_1\cdot k)/\sqrt2=\wh f(k)$. For $\xi=a$ it vanishes.
In particular $\wh{R(v_0)}(\pm k)=0$.

\subsection{Simultaneous correction of the low modes}
At step $n\geq0$ we enforce the projected equation on the ball
of radius $K_n=2^n$. Write $\deg G$ for the largest $|k|$ in the
Fourier support of a trigonometric polynomial $G$, with $\deg 0=0$.
Take a real smooth radial cutoff $\eta$ equal to one on $B_1$
and supported in $B_2$. Let
\[
    \wh{\mathcal L_K G}(k)=\eta(k/K)\wh G(k),\quad
    \Delta_0=\mathcal L_1,\quad
    \Delta_j=\mathcal L_{K_j}-\mathcal L_{K_{j-1}},\quad j\geq1 .
\]
We invert the divergence on mean-zero solenoidal fields by the
symmetric tensor operator $\mathcal R$. For $k\ne0$ let
\[
 \wh{\mathcal R g}(k)=\frac{\wh g(k)\otimes k+k\otimes\wh g(k)}{\ii|k|^2},
 \qquad \wh{\mathcal Rg}(0)=0,\qquad \mathcal Q=\mathcal R\mathbb P\diver .
\]
Write $K=K_n$, $v=v_n$ and $v_{n+1}=v+W_n$. The tensor $S_n$
represents the error at frequencies below $2K$. We choose the
increment $W_n$ so that the remaining error $E_n$ satisfies
\begin{equation}\label{eq:forcedstress}
\begin{aligned}
    S_n&=\mathcal L_K\mathcal R R(v)=\mathcal Q S_n,\\
    E_n&=S_n-\mathcal Q(v_{n+1}^{\otimes2}-v^{\otimes2}),\qquad
    \wh E_n(k)=0,\quad |k|\leq2K .
\end{aligned}
\end{equation}
Then $\mathcal R R(v_{n+1})=(\Id-\mathcal L_K)\mathcal R R(v)+E_n$ and
\begin{equation}\label{eq:forcedsum}
 S_j=\Delta_j\mathcal R R(v_0)+\sum_{n<j}\Delta_j E_n,
 \qquad \wh{R(v_{n+1})}|_{|k|\leq K}=0 .
\end{equation}
Indeed $\diver\mathcal Rg=g$ for mean-zero solenoidal $g$, so
$\mathcal Q^2=\mathcal Q$ and $\mathcal Q(a\Id)=0$ for every scalar
$a$. For $j\geq1$, $\mathcal L_{K_j}\mathcal L_{K_{j-1}}=\mathcal L_{K_{j-1}}$
and $\mathcal L_{K_{j-1}}E_{j-1}=0$. Hence
\[
 S_j=\Delta_j\big(\mathcal R R(v_{j-1})+E_{j-1}\big).
\]
Iterating with $\Delta_j S_i=0$ for $i\leq j-2$ yields the first
identity, immediate for $j=0$. Taking the divergence of the
recurrence on $|k|\leq K$ yields the second.

To sum the errors we measure each stress in $L^{p/2}$ with a
weight $K^\beta$. The choice $\beta<p/2$ will yield a gain on
summing the differentiated terms. Let
\[
    q=p/2=9/11,\qquad \beta=3/4,\qquad m_n=K^\beta\av{|S_n|^q}.
\]
For a polynomial $G$ of degree $O(K)$ we need a majorant that
varies little on balls of radius $K^{-1}$. Let
\[
    w_K(\mathbf{x})=1+K\dist(\mathbf{x},0),\qquad
    B_G(\mathbf{x})=\sup_{\mathbf{y}} |G(\mathbf{y})|w_K(\mathbf{x}-\mathbf{y})^{-6}.
\]
We claim that
\[
 K^{-1}|\nabla G|\lesssim B_G,\qquad B_G^q\lesssim K^3 w_K^{-6q}*|G|^q .
\]
Indeed, reproduce $G=R_K*G$ with a smooth cutoff equal to one
on its spectrum. Since $|R_K|+K^{-1}|\nabla R_K|\lesssim_l K^3w_K^{-l}$
for every $l$, we have
\[
 K^{-1}|\nabla G|\lesssim B_G\int K^3w_K^{-10}w_K^6\dd\mu
 \lesssim B_G.
\]
For the second estimate use
\[
 w_K(\mathbf{x}-\mathbf{z})\leq w_K(\mathbf{x}-\mathbf{y})w_K(\mathbf{y}-\mathbf{z}),\qquad
 |G(\mathbf{z})|^{1-q}\leq B_G(\mathbf{x})^{1-q}w_K(\mathbf{x}-\mathbf{z})^{6(1-q)} .
\]
Thus
\[
 \frac{|G(\mathbf{y})|}{w_K(\mathbf{x}-\mathbf{y})^6}
 \lesssim B_G(\mathbf{x})^{1-q}\int K^3 w_K(\mathbf{x}-\mathbf{z})^{-6q}|G(\mathbf{z})|^q\dd\mu(\mathbf{z}).
\]
Take the supremum in $\mathbf{y}$ and cancel $B_G(\mathbf{x})^{1-q}$ when positive.
For $S=S_n\ne0$, $B=B_S$, we have $6q>3$,
$\norm B_\infty^q\lesssim K^{3-\beta}m_n$ and
$[3(1-q)-\beta]/q=-1/4$. Thus
\begin{equation}\label{eq:forcedenv}
 \av{B^q}\lesssim K^{-\beta}m_n,\qquad
 \av B\leq\norm B_\infty^{1-q}\av{B^q}\lesssim K^{-1/4}m_n^{1/q}.
\end{equation}
If $S=0$ take $W_n=0$.

\subsubsection*{The packet}
Choose integers $1\ll D\ll L\ll T$ in this order. We truncate
the amplitudes at scale $DK$, separate frequencies by
$\lambda=LK$ and use $M=TK$ as the transverse frequency scale.
The velocity then oscillates at frequencies of order $H=\lambda M$.
Complete each $e\in\{\e_1,\e_2,\e_3\}\cup\{(\e_j+\e_l)/\sqrt2:j<l\}$
to an orthonormal triple parallel to lattice vectors. For the
$18$ directions $d_i$ counted with multiplicity choose
\[
 \Omega_i\in\Z^{3\times2},\quad \operatorname{ran}\Omega_i=d_i^\perp,\quad
 \nu_i\in d_i^\perp\cap S^2,\quad J_i=d_i\otimes\nu_i-\nu_i\otimes d_i .
\]
Take the $36$ points $\pm\nu_i$ distinct. For nonzero real even smooth windows
$\varphi_i$ supported where $\Omega_i t$ lies in sufficiently small disjoint
balls about $\pm\nu_i$, let
\[
 \psi_i(t)=\frac{c_{i,M}}M\sum_{m\in\Z^2}\varphi_i(m/M)e^{\ii m\cdot t},
 \qquad \chi_i=M^{-1}(\Omega_i^t\nu_i)\cdot\nabla\psi_i,\qquad
 \av{\chi_i^2}_t=1 .
\]
Here $\av{\cdot}_t$ is the normalized average on the transverse
two-torus. Each choice of $\nu_i$ excludes only finitely many
points on the next circle. By Parseval,
\[
 c_{i,M}^{-2}=M^{-2}\sum_m|\nu_i\cdot\Omega_i(m/M)|^2\varphi_i(m/M)^2
 \to\int_{\R^2}|\nu_i\cdot\Omega_i t|^2\varphi_i(t)^2\dd t>0 .
\]
Take $T$ large enough for these sums to be bounded away from
zero for $M\geq T$. Periodizing the inverse transforms of
$\varphi_i$ and $\ii(\nu_i\cdot\Omega_i t)\varphi_i$ yields
\begin{equation}\label{eq:forcedprofile}
 c_{i,M}\asymp1,\quad
 |\psi_i|+|\chi_i|\lesssim_j M(1+M\dist(t,0))^{-j},\quad
 \av{|\psi_i|^r+|\chi_i|^r}_t\lesssim_r M^{r-2},\quad r>0.
\end{equation}
Let $\theta_i\in(\R/2\pi\Z)^2$ be shifts to be chosen below and
$t_i=\lambda\Omega_i^t \mathbf{x}+\theta_i$. Averages in $t_i$ leave the
amplitudes fixed. For real amplitudes $a_i$ define
\begin{equation}\label{eq:forcedpacket}
\begin{aligned}
 W_n&=\sum_i w_i,\qquad w_i=H^{-1}J_i\nabla(a_i\psi_i(t_i))
       =a_id_i\chi_i(t_i)+H^{-1}J_i\nabla a_i\,\psi_i(t_i),\\
 \wh w_i(\xi)&=\frac{\ii}H J_i\xi\sum_m\wh\psi_i(m)e^{\ii m\cdot\theta_i}
                      \wh a_i(\xi-\lambda\Omega_i m),\qquad \xi\cdot\wh w_i(\xi)=0 .
\end{aligned}
\end{equation}

\subsubsection*{The amplitudes}
The three amplitudes in a triple will recover one coefficient
of the stress modulo a scalar matrix, which $\mathcal Q$ kills.
Let $a=\rho_K*\sqrt B$, where $\rho_K$ is the periodization at
scale $K^{-1}$ of a nonnegative Schwartz kernel of mass one and
bandwidth one. For a real symmetric polynomial
$Y=\sum_e y_e e^{\otimes2}$ with $\deg Y\leq4K$ and
$\norm{Y/B}_\infty\leq2$, take
\[
 g_e=y_e/(4a),\quad b_e=\mathcal L_{DK}g_e,\qquad
 (a_{e,1},a_{e,2},a_{e,3})=(a+b_e,a-b_e,a-b_e).
\]
The six tensors form a basis, as seen by reading off the
off-diagonal entries first. Since $B$ is positive everywhere and
$B(\mathbf{x})\leq B(\mathbf{y})w_K(\mathbf{x}-\mathbf{y})^6$, convolution yields $a\asymp\sqrt B$
and $|\nabla a|\lesssim K\sqrt B$. The lower bound uses a fixed
positive mass of the rescaled kernel on a bounded ball.
Reproduction at bandwidth $4K$ yields $|\nabla Y|\lesssim KB$.
The quotient rule now yields $|\nabla g_e|\lesssim K\sqrt B$.
Integrate this bound along segments against the kernel at $DK$,
using $w_K^3$ to compare square roots. Its weighted first absolute
moment is $O((DK)^{-1})$. Consequently
\[
 |a_i|+K^{-1}|\nabla a_i|+D|g_e-b_e|\lesssim\sqrt B.
\]
Here one may commute $\nabla$ with $\mathcal L_{DK}$ on $g_e$.
The same estimates for differences have the extra factor
$\norm{(Y-\widetilde Y)/B}_\infty$ since $a$ stays fixed.
Since $\av{\psi_i\chi_i}_t=0$, modulo scalar matrices,
\[
 \sum_i\av{w_i^{\otimes2}}_{t_i}
 \equiv\sum_e4ab_e e^{\otimes2}+Z(Y),\qquad
 Z(Y)=H^{-2}\sum_i\av{\psi_i^2}_t(J_i\nabla a_i)^{\otimes2}.
\]
Indeed the scalar removed from each triple has coefficient
$(a-b_e)^2$, leaving $(a+b_e)^2-(a-b_e)^2=4ab_e$ in its first
direction. Solve $Y=S-\mathcal L_{2K}Z(Y)$ on the closed ball
above. The map takes values in real symmetric polynomials of degree
at most $4K$. Both the size and the Lipschitz constant of its
nonconstant term in the weighted norm are $O((K/H)^2)$ by the
difference estimates and the $w_K^6$ kernel moment. Take $D>4$
and then $L,T$ so that $(K/H)^2\leq D^{-1}$ and both bounds
are at most $1/2$ for every $K\geq1$. Since
$\norm{S/B}_\infty\leq1$, the map is a contraction of the ball
into itself. At its fixed point we obtain
\[
 F=S-\sum_e4ab_e e^{\otimes2}-Z(Y)
   =\sum_e4a(g_e-b_e)e^{\otimes2}+(\mathcal L_{2K}-\Id)Z(Y),
\]
\[
 |F|\lesssim D^{-1}B,\qquad \supp\wh F\subset\{2K<|\xi|\leq4DK\}.
\]
For the lower cutoff, $\deg a\leq K$ and the coefficients of
$g_e-b_e$ vanish through $DK$. For the upper cutoff use the
first expression for $F$ and $\deg b_e\leq 2DK$. This avoids
any bandwidth assumption on the quotient $g_e$.
Take the window radii smaller than $1/20$ and than one tenth of
the separation of the $36$ centers. Choose $L$ large compared
with $D$ and $T$ large, so that shifts of size $4DK$ are smaller
than these radii times $H$. With the finite seed fitting at the
initial step, the spectra then obey
\[
\begin{array}{c|c}
  \text{term}&|\xi|\\ \hline
  \rule{0pt}{3ex}W_n & [0.9H,1.1H]\\
  v\otimes W_n,\ W_n\otimes v & [0.6H,1.4H]\\
  w_i\otimes w_l,\ i\ne l & \gtrsim H\\
  w_i^{\otimes2}-\av{w_i^{\otimes2}}_{t_i}&\geq\lambda-4DK>\lambda/2 .
\end{array}
\]
Indeed $H_{n+1}=4H_n$, so $\deg v\leq0.3H$, and
$|\Omega_i(m+m')|\geq1$ for $m'\ne-m$. Only the phase averages
of the individual squares contribute below $2K$. We obtain
\[
    \wh E_n(k)=\wh{\mathcal Q F}(k)=0,\qquad |k|\leq2K ,
\]
as required in \eqref{eq:forcedstress}.

\subsection{Summation}
We estimate the contribution of $E_n$ to all later stresses in
\eqref{eq:forcedsum}. Let
\[
    \mathcal C_n(G)=\sum_{j>n}K_j^\beta\av{|\Delta_jG|^q}.
\]
Take the shifts $\theta_i$ independent and uniform. Write
$N=K_j$, $W=W_n$ and separate the centered squares, the
interactions between packets and the interaction with $v$,
\[
 G_i=a_i^2d_i^{\otimes2}(\chi_i^2-1),\quad
 C_i=w_i^{\otimes2}-\av{w_i^{\otimes2}}_{t_i}-G_i,\quad
 D_1=\sum_{i\ne l}w_i\otimes w_l,\quad D_2=v\otimes W+W\otimes v .
\]
$E_n=\mathcal Q(F-\sum_i(G_i+C_i)-D_1-D_2)$. By
\eqref{eq:forcedprofile}--\eqref{eq:forcedpacket}, $d_i\cdot\nabla\chi_i=0$,
$\mathbb E|w_i|^r\lesssim_r M^{r-2}B^{r/2}$,
\[
\begin{array}{c|cccc}
 U & F & \diver G_i & C_i & D_1\\ \hline
 \rule{0pt}{3.1ex}\mathbb E|U|/B & \lesssim D^{-1}&\lesssim K&\lesssim K/H &\lesssim M^{-2}\\
 N &\leq8DK &\geq\lambda/4 &\leq6H &\leq6H
\end{array}
\]
on contributing blocks. In the divergence of $G_i$ only the
amplitude is differentiated. Each term in $C_i$ or its frozen
average has at least one corrector, and the two phase factors
have bounded second moments. In $D_1$ independence yields the
product of two first moments, of order $M^{-2}$ after division
by $B$.
The kernels of $\Delta_j\mathcal Q$ and
$N\Delta_j\mathcal R\mathbb P$ are $O_l(N^3w_N^{-l})$ by smooth
localization away from zero and periodization. For either
operator $T_N$, $N\geq K$, and $\mathbb E|U|\leq cB$,
\[
 \mathbb E|T_N U|^q
 \leq\big(\mathbb E|T_N U|\big)^q
 \lesssim c^q B^q
 \left(\int N^3w_N^{-l}w_K^6\dd\mu\right)^q
 \lesssim c^qB^q,\qquad l>9 .
\]
For $\diver G_i$ the inverse divergence supplies an additional
factor $N^{-q}$. For instance,
\[
    \mathbb E\mathcal C_n(\mathcal Q G_i)
    \lesssim m_n\sum_{N\geq\lambda/4}(N/K)^{\beta-q}
    \lesssim L^{\beta-q}m_n ,
\]
where $N$ runs over dyadic scales. For $F,C_i,D_1$ the respective
factors multiplying $m_n$ are $D^{\beta-q}$, $(LM)^{\beta-q}$
and $L^\beta M^{\beta-2q}$. Hence
\[
 \mathbb E\mathcal C_n\big(\mathcal Q(F-\sum_i(G_i+C_i)-D_1)\big)
 \lesssim (D^{\beta-q}+L^{\beta-q}+L^\beta T^{\beta-2q})m_n .
\]
For $D_2$, $N\asymp H$. The weighted kernel estimate yields
$|\Delta_j\mathcal Q D_2|\lesssim B_{D_2}$ with this envelope
taken at scale $H$. At this scale the majorant satisfies
$\av{B_{D_2}^q}\lesssim\av{|D_2|^q}$ for each phase. Apply
H\"older to $|v|^q B^{q/2}\cdot1$ with reciprocal exponents
$q/2,1/2,(1-q)/2$. Now $\beta+q-2=-19/44$ and
$3\beta/2+q-2=-5/88$, so by \eqref{eq:forcedenv},
\[
 \mathbb E\mathcal C_n(\mathcal Q D_2)
 \lesssim H^\beta M^{q-2}\av{|v|^qB^{q/2}}
 \lesssim L^\beta T^{-19/44}K^{-5/88}\norm v_2^q m_n^{1/2}.
\]
Averaging over cubes of side $2\pi/\lambda$ for fixed phases,
\begin{equation}\label{eq:forcednorms}
 \norm W_2^2\lesssim\av B\lesssim K^{-1/4}m_n^{1/q},\qquad
 \norm W_{\mathcal B}^p\lesssim H^{p/3}M^{p-2}\av{B^q}
 \lesssim L^{6/11}T^{2/11}K^{-1/44}m_n .
\end{equation}
Indeed on each cube $B\asymp\inf_Q B$, and every nonconstant
transverse character has mean zero there since
$\Omega_i m\in\Z^3\setminus\{0\}$ for $m\ne0$. Thus $t_i$ is
uniform for any fixed shift. Use \eqref{eq:forcedprofile} at
powers two and $p$ and the bandwidth estimate
$\norm{\delta_h W}_p\lesssim\min(1,H|h|)\norm W_p$.

Choose phases minimizing $\mathcal C_n(E_n)$. The sum is finite
and continuous on a compact torus, so this costs at most the
expectation. For $X_J=\sum_{n\leq J}m_n$, subadditivity at power
$q$ and \eqref{eq:forcednorms} yield
\[
    \sup_{n\leq J}\norm{v_n}_2^q
    \leq C(v_0)+C\sum_{i\leq J}K_i^{-q/8}\sqrt{m_i}
    \leq C(v_0)+C\sqrt{X_J}.
\]
Also $\sum_{i\leq J}K_i^{-5/88}\sqrt{m_i}\lesssim\sqrt{X_J}$.
The mixed terms thus contribute at most
$C L^\beta T^{-19/44}(1+X_J)$. Now
\eqref{eq:forcedsum} and $\beta-q=-3/44$ imply
\[
    X_J\leq C(v_0)+\sum_{n<J}\mathcal C_n(E_n)
    \leq C(v_0)+o(1)(1+X_J)
\]
as $D,L,T$ increase successively. Fix them so the last coefficient
is less than $1/2$. Then $\sum_n m_n<\infty$ and
\eqref{eq:forcednorms} yields
\[
    \norm{W_n}_2\lesssim 2^{-n/8},\qquad
    \norm{W_n}_{\mathcal B}\lesssim_{L,T}2^{-n/72}.
\]
Thus $u=v_0+\sum_n W_n$ converges in $L^2\cap\mathcal B$.
We recover the pressure from
\[
    \wh P(k)=-|k|^{-2}k\cdot\wh{u^{\otimes2}}(k)k,\qquad k\ne0 .
\]
Take $\wh P(0)=0$. On the support of the $n$th difference of
$v_n^{\otimes2}$, summing the dyadic $L^1$ kernel bounds through
$3H_n$ costs $O(1+\log H_n)$, including the first block.
Telescoping and using \eqref{eq:forcednorms}, we obtain
\[
 \norm P_1\lesssim C(v_0)+\sum_n(1+\log H_n)
    \big(\norm{v_n}_2+\norm{v_{n+1}}_2\big)\norm{W_n}_2<\infty .
\]
The quadratic terms converge strongly in $L^1$. Every fixed mode eventually
satisfies the projected equation by \eqref{eq:forcedsum}, and
the pressure restores its gradient part. The packets are
solenoidal, mean zero and miss the forced mode. Therefore
$\wh u(\e_1)=\wh v_0(\e_1)=\wh f(\e_1)$ and
$\av{f\cdot u}=1/2$.
\end{proof}

\goodbreak
\begin{samepage}
\subsection{Larger integrability exponents}\label{sec:pipegain}
For $18/11<p<5/3$ the Fourier argument uses $q=p/2$ and
\[
    \tfrac{10}3q-2<\beta<\tfrac23(2-q).
\]
\end{samepage}
The interval is nonempty precisely when $q<5/6$. In this range
$3(1-q)<\beta<q$. Keeping the powers of $K$ in the preceding
calculation, we obtain
\[
\begin{aligned}
    \norm{W_n}_2^2 &\lesssim K^{[3(1-q)-\beta]/q}m_n^{1/q},\\
    \mathbb E\mathcal C_n(\mathcal Q D_2)
        &\lesssim L^\beta T^{\beta+q-2}K^{3\beta/2+q-2}\norm v_2^q m_n^{1/2},\\
    \norm{W_n}_{B^{1/3}_{p,\infty}}^p
        &\lesssim_{L,T} K^{5p/3-2-\beta}m_n .
\end{aligned}
\]
All three exponents of $K$ are negative. The other error terms
are absorbed as before since $\beta<q$.

\subsubsection*{Outline of a construction with thin pipes}
We describe the change of geometry for $p=2001/1000$.
The restrictive estimate in the Fourier argument concerns
$v\otimes W+W\otimes v$. In physical space we can reduce it
by orienting the cross section of a pipe along the transverse
velocity. We indicate the scales and the estimates involved.

Start with the equation and data
\[
    \diver(v^{\otimes2}+P\Id+S)=f,\qquad \diver v=0,\qquad
    (v,P,S)=\big(f,0,(\e_1\otimes\e_3+\e_3\otimes\e_1)\sin x\big).
\]
On cubes of local side length $\ell$ use bounds
\[
    |v|+\ell|\nabla v|\leq U,\qquad
    |S|+\ell|\nabla S|\leq A,\qquad V=U/\sqrt A\geq1 .
\]
For $h\ll1$ let $d=h\ell$ be the pipe spacing. Mollify $S$
at scale $d$ and decompose $S_d+C A\Id$ into positive multiples
of $e^{\otimes2}$ along the axes and the face diagonals.
Absorb the scalar in the pressure and use disjoint pipes in
these directions as in \cite[Section~2.3]{DS17}.

Let $\lambda$ be the short transverse length and $E$ the aspect
ratio. With $\theta=h^4$ take
\[
    \eta=\theta V^{-0.99},\qquad \lambda=d\eta,\qquad
    E=\begin{cases}
        1 & V\leq\theta^{-30},\\
        V^{0.08} & V>\theta^{-30}.
    \end{cases}
\]
The pipes occupy a fraction $O(E\eta^2)$ of the cube. The
amplitude $B=\sqrt A/(\eta\sqrt E)$ ensures $B^2 E\eta^2=A$.

For $E=1$ we cancel $v$ on the core up to an error
$O(U\lambda/\ell)$ by a localized skew potential. For $E>1$
we freeze $v$ at a value $c$ on each axial segment of length
$d V^{-0.12}$. Let $e$ denote the pipe direction and choose a
unit vector $n$ orthogonal to $e,c$. For a constant vector $a$
write $D_a=a\partial_n-n\partial_a$. Take a localized scalar
potential $F$ with $|\partial_n^2F|\lesssim B$. On this segment
we use the velocity $w$ and tensor $T$ defined by
\[
 w=D_e\partial_n F,\qquad T=(D_e\otimes D_c+D_c\otimes D_e)F .
\]
Since $\diver D_a=0$, we have $\diver w=0$ and $\diver T=0$.
Thus we may add $T$ to the stress. In
$T-v\otimes w-w\otimes v$ the leading terms
$(e\otimes c+c\otimes e)\partial_n^2F$ cancel. Align the long
transverse side with the projection of $c$ onto $e^\perp$ when
nonzero. A profile constant along this side except within
$\lambda$ of its ends leaves errors of size
\[
    O(UBV^{-0.12})\ \text{on a fraction }O(E\eta^2),
    \qquad O(UB)\ \text{on a fraction }O(\eta^2).
\]
To correct the principal square one matches the mass and first
moments of the squared transverse profile to those of a round
pipe and solves a double divergence equation in the cross section.

To control both the stress and the Besov norm, let $b=p/3$ and take
\[
 \mathcal M=\av{A+\ell^{-b}A^{p/2}V^{0.99(p+b-2)}} .
\]
Primes denote the next step. The aim is to choose the new bounds
so that $\mathcal M'\leq\mathcal M/2$. For the full increment $W$
the amplitude and occupied volume lead to
\[
\begin{aligned}
    \norm W_2^2+\norm{P'-P}_1&\lesssim\mathcal M,\qquad
    \norm W_1\lesssim\theta\sqrt{\mathcal M},\\
    \norm W_{B^{1/3}_{p,\infty}}^p
       &\lesssim\av{\lambda^{-b}B^p E\eta^2}
       =\av{(h\ell)^{-b}A^{p/2}\eta^{2-p-b}E^{1-p/2}}\\
       &\leq h^{-b}\theta^{2-p-b}\mathcal M .
\end{aligned}
\]
Here $E^{1-p/2}\leq1$ and
$\eta^{2-p-b}=\theta^{2-p-b}V^{0.99(p+b-2)}$. With the indicated
contraction the increments are summable at fixed $h$ and
\[
    \av{f\cdot u}\geq\tfrac12-\sum_n\norm{W_n}_1
    \geq\tfrac12-C\theta>0 .
\]
We omit the local stress estimates needed for the contraction.

\section{Stationary dissipation on a plane}\label{app:forcedlayers}

On $(\R/2\pi\Z)^3$ let $\mathbf{x}=(x,y,z)$, $\dd\mu=(2\pi)^{-3}\dd\mathbf{x}$,
$\av g=\int g\dd\mu$, $\wh g(k)=\av{g e^{-\ii k\cdot \mathbf{x}}}$ and
$f=\e_3\cos x$. Write $\av{\cdot}_{y,z}$ for normalized transverse integration.

\begin{proposition}\label{prop:flplane}
For any smooth $\omega(y,z)\ge0$ with $\av\omega_{y,z}=1$
there is a distributional solution
\[
 \diver(u\otimes u)+\nabla P=f,\qquad \diver u=0,\qquad
 \av u=0,\qquad \wh u(\e_1)=\tfrac2\pi\e_3
\]
with $u,P\in W^{s,p}\cap B^s_{p,1}$ whenever $1\le p<\infty$, $0<s<1$ and $sp<1$.
For every smooth $\varphi$,
\begin{equation}\label{eq:flplane}
 \av{\varphi f\cdot u+(|u|^2/2+P)u\cdot\nabla\varphi}
 =\frac2\pi\av{\omega(y,z)\varphi(\pi/2,y,z)}_{y,z}.
\end{equation}
\end{proposition}

\begingroup
\newcommand{\flsq}{^{\otimes 2}}
\newcommand{\flem}{\mathbin\odot}

\newcommand{\flJ}{\mathcal J}
\newcommand{\flD}{\mathfrak d}
\newcommand{\flB}{\mathcal B}

Write $a\flem b=a\otimes b+b\otimes a$ and $S=(\sin x)(\e_1\flem\e_3)$,
so that $\diver S=f$.
Denote the measure on the right of \eqref{eq:flplane} by $\flD$.
As in \cite{Ise22}, we keep the energy current as an independent unknown.
At each generation we preserve
\begin{equation}\label{eq:fllin}
 \diver v=0,\qquad \diver H=0,\qquad H=H^T,\qquad
 \diver\flJ=f\cdot v-\flD
\end{equation}
starting with $v=\sgn(\cos x)\e_3$, $H=0$ and, for $\Delta_{y,z}\psi=1-\omega$,
\[
 \flJ=(1+\sin x)\sgn(\cos x)\,\omega\e_1+|\cos x|\nabla\psi .
\]
Away from $x=\pi/2$ the divergence is $|\cos x|$.
The jump of $\flJ_1$ is $-4\omega$ there.
We aim for $H+S=v\flsq+P\Id$ and $\flJ=(|v|^2/2+P)v$.

\subsection{Matching three moments}
An active cube $Q$ of side $L$ and center $c$ carries constant values
$v_0,H_0$ and a H\"older current $\flJ_0$ satisfying
\begin{equation}\label{eq:flactive}
 |v_0|\le U,\qquad \norm{H_0}\le U^2,\qquad
 \norm{\flJ_0}_{\infty,Q}+[\flJ_0]_{C^{1/2}(Q)}\le U^3,\qquad U\ge2 .
\end{equation}
Use the lower triangular factor $A=[a_1\ a_2\ a_3]$ with positive diagonal,
\[
 \kappa=10^4 U^2,\quad
 AA^T=H_0+S(c)+\kappa\Id-v_0\flsq,\quad
 t=A^{-1}\big(\flJ_0(c)-\tfrac12(\tr H_0+\kappa)v_0\big).
\]
Thus $\norm{A^T A-\kappa\Id}\le3U^2$ and $|t|\le51 U^2$.

For $j=1,2,3$ suppose the current state is
$(v,H,F+\flJ_0-\flJ_0(c))$, with $v,H,F$ constant and
\begin{equation}\label{eq:flmom}
 H+S(c)+\kappa\Id-v\flsq=\sum_{i\ge j}a_i\flsq,\qquad
 F=\flB v+\sum_{i\ge j} t_i a_i,\qquad \flB=\tfrac12(\tr H+\kappa).
\end{equation}
Initially $F=\flJ_0(c)$. Put $a=a_j$, $\lambda=2(t_j-v\cdot a)/|a|^2$.
On four successive unit intervals choose values of a $4$-periodic
$\rho$ with the following moments, averaged over one period,
\[
 \av\rho=0,\qquad \av{\rho^2}=1,\qquad
 \av{\rho^3}=\lambda,\qquad 2/5\le|\rho|\le2 .
\]
Indeed $v=v_0+\sum_{i<j}\rho_i a_i$ implies
$|v\cdot a|\le113 U^2$ and $|\lambda|\le1/20$.
Use $(d+b,d-b,-d,-d)$ with $d=\sqrt{1-b^2/2}$,
$0\le b\le1/2$, $\tfrac32 db^2=|\lambda|$, reversing signs for
$\lambda<0$. In each phase take
\begin{align}
 v'&=v+\rho a,\qquad H'=H+\rho(v\flem a)+(\rho^2-1)a\flsq,\notag\\
 \flB'&=\flB+\rho v\cdot a+\tfrac12(\rho^2-1)|a|^2,\qquad
 F'=\flB'v'+\sum_{i>j} t_i a_i . \label{eq:flsplit}
\end{align}
The mixed product cancels exactly,
\[
 H'-(v')\flsq=H-v\flsq-a\flsq,\qquad
 \av{\rho\flB'}=v\cdot a+\tfrac12\lambda |a|^2=t_j .
\]
Hence \eqref{eq:flmom} holds at $j+1$ and
$\av{(v',H',F')}=(v,H,F)$. For a unit $\nu\perp v,a$,
all nonzero wave vectors $\xi\parallel\nu$ satisfy
\[
 \xi\cdot(v'-v)=\xi\cdot(F'-F)=0,\qquad (H'-H)\xi=0.
\]
These identities follow from \eqref{eq:flmom} and
\eqref{eq:flsplit} since $\xi\perp v,a$.
Compare the proof of \cite[Lemma~11]{CS14}. After three splits the state in
\eqref{eq:flmom} is
\begin{equation}\label{eq:flend}
 v=w,\qquad H=w\flsq-\kappa\Id-S(c),\qquad F=(|w|^2/2-\kappa)w,
 \qquad |w_1|\asymp |w|\asymp U
\end{equation}
since $w_1=(v_0)_1+\rho_1 A_{11}$.

\subsection{Localization}
For a cube $C$ of side $r$ put $\delta=hr$ and let $C_*$ be the
concentric cube with a collar of width $D\delta$ removed, where $D$
is a sufficiently large absolute constant and $0<h<1/(4D)$.
For $\partial_a=a\cdot\nabla$ set
\[
 D_a=a\partial_\nu-\nu\partial_a .
\]
The operators $D_a\partial_\nu$, $D_a\flsq$, $D_a\flem D_b$ produce
solenoidal vectors and row-wise solenoidal symmetric matrices.
On $\phi(\nu\cdot \mathbf{x})$ with $a,b\perp\nu$ they give
$a\phi''$, $a\flsq\phi''$, $(a\flem b)\phi''$, respectively.

\begin{lemma}\label{lem:flcut}
The following potentials $\Phi\in W^{2,\infty}$ have compact support in
$C$ and piecewise constant Hessian in $C\setminus\overline{C_*}$.
\begin{enumerate}
\item If $g$ is $4$-periodic, mean zero and constant on unit intervals, then
\[
 \nabla^2\Phi=\nu\flsq g(\nu\cdot \mathbf{x}/\delta)\quad\text{in }C_*,
 \qquad \norm\Phi_\infty+\delta^2\norm{\nabla^2\Phi}_\infty
 \lesssim\delta^2\norm g_\infty .
\]
\item For a bounded $g(x)$ on the first coordinate interval of $C$,
\[
 \nabla^2\Phi=\e_1\flsq g(x)\quad\text{in }C_*,
 \qquad \norm\Phi_\infty+\delta^2\norm{\nabla^2\Phi}_\infty
 \lesssim r^2\norm g_\infty .
\]
\end{enumerate}
In (1) the pieces in any ball of radius $\delta$ are cut out by $O(1)$
planes. In (2) this holds in collar balls of radius $\tau/8$ at distance
$\tau>0$ from $C_*$.
\end{lemma}

\begin{proof}
Let $B$ be the convolution of the uniform probability measures on
$[0,a]$ for $a\in\{\e_1,\e_2,\e_3,(1,1,1),(1,2,4)\}$.
Any three directions are independent. Differentiating along two
distinct ones replaces those segments by endpoint differences.
The other three give a constant density on a parallelepiped.
Such mixed derivatives span all second derivatives. Thus
$B\in W^{2,\infty}$ has compact support and piecewise constant Hessian.
With $\chi=\one_{[0,1]}$, $\beta=\chi*\chi*\chi$,
\[
 \sum_{l,m\in\Z} B(x,y-l,z-m)=\beta(x),\qquad
 \beta''=\chi-2\chi(\cdot-1)+\chi(\cdot-2)
\]
by tiling the transverse plane.

For (1) choose $O\e_1=\nu$, $O\in SO(3)$, and periodic coefficients
$c_j-2c_{j-1}+c_{j-2}=g(j+1/2)$ with $\max |c_j|\lesssim\norm g_\infty$
by two centered summations. Take
\[
 \Phi=\delta^2\sum_{k\in\Z^3}' c_{k_1} B(O^T \mathbf{x}/\delta-k)
\]
over translates supported compactly in $C$. In $C_*$ the sum is full,
giving the identity. The remaining bounds follow by finite overlap.

For (2) extend $g$ by zero and take $\phi''=g$ with zero data
at the midpoint. At scales $s=\delta, \delta/2,\ldots$ let
\[
 T_s\phi=\sum_j \phi(s(j+3/2))\beta(x/s-j).
\]
Then $T_s\phi\to\phi$ locally uniformly by partition of unity and
$\norm{(T_s\phi)''}_\infty\le\norm g_\infty$ by second differences.
Expand $\phi=T_\delta\phi+\sum_{s<\delta}(T_s\phi-T_{2s}\phi)$.
In the basis $\beta(x/s-j)$ the detail coefficients are
\[
 c_{s,j}=\phi(s(j+3/2))
  -\tfrac14\sum_{\substack{0\le m\le3\\m\equiv j\ (2)}}\binom3m
        \phi(s(j-m+3))=O(s^2\norm g_\infty)
\]
by $\beta(t)=\tfrac14\sum_{m=0}^3\binom3m\beta(2t-m)$ and affine
cancellation. The initial coefficients near $C$ are $O(r^2\norm g_\infty)$.
Put
\begin{equation}\label{eq:flglue}
 \Phi=\sum_{s\le\delta}\sum_{k\in\Z^3}'c_{s,k_1} B(\mathbf{x}/s-k),\qquad
 \dist(s(k+\supp B),C_*)\le s .
\end{equation}
All retained supports lie compactly in $C$. On $C_*$ the series
telescopes to $\phi$. At distance $\tau>0$ the full scales
$s\gg\tau$ telescope to one interpolant, scales $s\ll\tau$ vanish,
and only $O(1)$ scales $s\asymp\tau$ remain, locally on balls of radius
$\tau/8$. This gives the plane count and a uniform Hessian bound
$O(h^{-2}\norm g_\infty)$ for every partial sum. Uniform convergence
gives the same bound distributionally, including across $\partial C_*$.
\end{proof}

\paragraph{Subdivision.}
Tile the collar by disjoint open cubes $R$ of constant Hessian, up
to null sets. In (1) tile $C_*$ as well. For $0\le b<1$ we can arrange
\begin{equation}\label{eq:flcount}
 \ell(R)\le\delta,\qquad
 \sum_{\rm collar}\ell(R)^{3-b}\lesssim_b r^2\delta^{1-b},\qquad
 \sum_{\rm interior}\ell(R)^{3-b}\lesssim_b r^3\delta^{-b}.
\end{equation}
Indeed, in a grid cube of side $s$ cut by $O(1)$ planes use maximal
dyadic subcubes with closures in its interior avoiding the planes.
Those of side $2^{-j}s$ occupy volume $O(2^{-j}s^3)$ by maximality.
Their total weight summed over $j$ is $O_b(s^{3-b})$.
Use $s=\delta$ in (1). In (2) the bands
$\tau/2<\dist_\infty(\mathbf{x},C_*)<\tau$, $\tau=2^{-j}D\delta$,
meet $O((r/\tau)^2)$ grid cubes of side $s=c_*\tau$ for a sufficiently
small fixed $c_*\le1/D$. Sum $O_b(r^2\tau^{1-b})$.
This also allows finitely many simultaneous profiles and cutting planes.

\subsection{Two corrections to the current}
On a cube of side $r$ write
$\norm Z_*=\norm Z_\infty+r^{1/2}[Z]_{C^{1/2}}$.

\begin{lemma}\label{lem:flcurrent}
\leavevmode
\begin{enumerate}
\item For bounded $g$ of mean zero on $C$ there is $G$ supported in
$\overline C$ with $\diver G=g\one_C$ on $\R^3$ and
$\norm G_*\lesssim r\norm g_\infty$.
\item A solenoidal $Z$ on $C_*$ with finite $\norm Z_*$
has a solenoidal extension $\widetilde Z$ compactly supported in $C$
with $\norm{\widetilde Z}_\infty\lesssim h^{-1}\norm Z_*$.
In the collar the extension is piecewise constant with the plane
count of Lemma~\ref{lem:flcut}(2).
\end{enumerate}
\end{lemma}

\begin{proof}
Use a smooth bump $\eta$ of integral one in the central ball of radius
$r/8$, $|\nabla^j\eta|\lesssim r^{-3-j}$ for $j=0,1$. Let
\begin{align*}
 \int G\cdot\psi\dd\mathbf{x}
 &=\int_C g(\mathbf{y})\int\eta(a)\int_0^1
  (a-\mathbf{y})\cdot\psi(\mathbf{y}+t(a-\mathbf{y}))\dd t\dd a\dd\mathbf{y},\\
 V(\mathbf{x})&=\int\eta(a)\int_0^1 t Z(a+t(\mathbf{x}-a))\times(\mathbf{x}-a)\dd t\dd a
       \qquad(\mathbf{x}\in C_*).
\end{align*}
The first formula gives the required divergence by testing with gradients
and using $\int_C g=0$.
Taking the curl in the second formula gives $Z$, since the curl of
the inner integrand is $\partial_t(t^2Z(a+t(\mathbf{x}-a)))$. Use interior
mollification for H\"older data.

Both kernels are $O(|\mathbf{x}-\mathbf{y}|^{-2})$ with $\mathbf{x}$-gradient
$O(|\mathbf{x}-\mathbf{y}|^{-3})$. Indeed their vector factors are
\[
 (\mathbf{x}-\mathbf{y})\int_0^1 s^{-4}\eta(\mathbf{y}+(\mathbf{x}-\mathbf{y})/s)\dd s,\quad
 (\mathbf{x}-\mathbf{y})\int_0^1(1-s)s^{-4}\eta(\mathbf{x}+(\mathbf{y}-\mathbf{x})/s)\dd s
\]
with $s\gtrsim |\mathbf{x}-\mathbf{y}|/r$ on the support. This yields
$\norm G_\infty\lesssim r\norm g_\infty$. At separation $l\le r$
split at $|\mathbf{x}-\mathbf{y}|=2l$ to bound the difference by
$C\norm g_\infty l(1+\log(r/l))$, proving (1).
For $V$ subtract the constant $Z(\mathbf{x})$ at both points. Its potential
is affine and the remainder has difference bounded by
\[
 C[Z]_{C^{1/2}}\left(l^{3/2}+l\int_{2l}^{4r}s^{-1/2}\dd s\right).
\]
Thus $\norm V_\infty+r\norm{\nabla V}_\infty\lesssim r\norm Z_*$.

Extend $V$ by nearest-point projection onto $\overline{C_*}$.
Use piecewise affine nodal interpolation $I_s$ on $s\Z^3$,
triangulating by the six orderings of the fractional coordinates.
The triangulations are nested, since each coarse fractional coordinate
is half the fine one plus zero or $1/2$.
Expand $V=I_\delta V+\sum_{s<\delta}(I_sV-I_{2s}V)$. In the nodal
basis at scale $s$ the initial coefficients are $O(r\norm Z_*)$
and the details $O(s\norm Z_*)$ by Lipschitz continuity.
Keep supports at distance at most $s$ from $C_*$ as in
\eqref{eq:flglue}. The same telescoping gives a compactly supported
potential equal to $V$ in $C_*$ with gradient $O(h^{-1}\norm Z_*)$
and piecewise affine on the collar with the stated plane count.
Take its curl.
\end{proof}

\subsection{One generation}
Fix $0<h_4\le h_3\le h_2\le h_1<1/(4D)$, $L\le h_4^3$.
Start with $Q$ satisfying \eqref{eq:flactive} and disjoint from
$\supp\flD$. For $j=1,2,3$ apply \eqref{eq:flsplit} on each
continuing cube $C$ of side $r$ with $h=h_j$.
Expand the increments of $v,H,F$ in an orthonormal basis of $\nu^\perp$ and the
induced basis of symmetric matrices on $\nu^\perp$.
For each mean-zero coefficient use Lemma~\ref{lem:flcut}(1) and the
corresponding operator $D_a\partial_\nu$, $D_a\flsq$ or $D_a\flem D_b$.
The increments are solenoidal, bounded by $O(U),O(U^2),O(U^3)$,
respectively, and exact on $C_*$. Use \eqref{eq:flcount}. Only the
interior cubes continue. The collar cubes become active at the next
generation.

\paragraph{The forced shear.}
On each remaining $C$ use \eqref{eq:flend} and put $h=h_4$,
\[
 q=\sin x-\sin c_1,\quad b=w/w_1-\e_1,\quad
 u=w+(q/w_1)\e_3,\quad P=-\kappa .
\]
Then
\[
 u\flsq+P\Id-H-S=q(\e_3\flem b)+(q^2/w_1^2)\e_3\flsq .
\]
For $\nu=\e_1$ put $D_3=\e_3\partial_1-\e_1\partial_3$.
Apply Lemma~\ref{lem:flcut}(2) to $q,q^2$ and add
\[
 \delta v=w_1^{-1}D_3\partial_1\Phi_q,\qquad
 \delta H=(D_3\flem D_b)\Phi_q+w_1^{-2}D_3\flsq\Phi_{q^2}.
\]
These realize $u$ and $u\flsq+P\Id-S$ on $C_*$ and cost
$O(L h_4^{-2}/U)$ and $O(L h_4^{-2})$ since $|q|\le L$.

\paragraph{Fixing the forced mode.}
The total velocity increment $z$ on $Q$ is a sum of second derivatives.
At each of the four steps the sum of absolute values of the associated
potentials, including coefficients, is bounded by $C U d^2$ pointwise,
$d=h_1L$. Indeed $\delta\le d$ and
$|w_1|^{-1}\norm{\Phi_q}_\infty\lesssim L r^2/U\lesssim U d^2$.
Thus $|\wh z(\e_1)|\lesssim U d^2 L^3$.
Take the distances $\eta_\pm$ to the complements of boxes of dimensions
$(d/2,L/2,L/2)$ centered at $c\pm(L-d)\e_1/2$ in the first collar.
They are continuous piecewise affine with
\[
 \wh{\eta_\pm}(\e_1)=a e^{-\ii(c_1\pm(L-d)/2)},\qquad a\asymp d^2 L^2 .
\]
For $\nu=\e_1$, $b_\pm\perp\e_1$, the fields $D_{b_\pm}\eta_\pm$
have coefficients $\ii b_\pm\wh{\eta_\pm}(\e_1)$.
The two phases have determinant of modulus $|\sin(L-d)|\asymp L$.
As $\wh z(\e_1)\perp\e_1$, one can add these fields with
$|b_\pm|\lesssim U$ so the corrected increment, still denoted $z$,
has $\wh z(\e_1)=0$. Its mean is zero.

\paragraph{Restoring the current.}
By $\int_Q f\cdot z\dd\mathbf{x}=0$ apply Lemma~\ref{lem:flcurrent}(1) on
$Q$ and add $G$ with $\diver G=(f\cdot z)\one_Q$,
$\norm G_*\lesssim LU$. This restores \eqref{eq:fllin}.
On each last $C_*$ let
\[
 Z=(|u|^2/2-\kappa)u-(|w|^2/2-\kappa)w
       -(\flJ_0-\flJ_0(c))-G.
\]
Both energy currents have divergence $f\cdot u$ there, so $\diver Z=0$. By \eqref{eq:flactive},
$|u-w|\lesssim L/U$ and $|\nabla u|\lesssim1/U$,
\[
 \norm Z_*\lesssim U L+U^3 L^{1/2},\qquad
 \norm{\widetilde Z}_\infty\lesssim h_4^{-1}\norm Z_*\lesssim U^3 .
\]
Add the extension of Lemma~\ref{lem:flcurrent}(2) to $\flJ$.
The core $C_*$ is now finished and is never changed again.
Tile the last collar by \eqref{eq:flcount}.

All new active cubes have constant $v,H$ of size $O(U),O(U^2)$,
after including the tent planes. The current has size $O(U^3)$ and
differs from $\flJ_0+G$ by a constant on each cube. Hence
$[\flJ]_{C^{1/2}}\le U^3+C L^{1/2} U$ there. This gives
\eqref{eq:flactive} with $M U$ for a fixed sufficiently large $M$.
The disjoint additions at each step converge in $L^1$ by the uniform
bounds and summability of their volumes. Thus \eqref{eq:fllin}
holds across all interfaces.

\subsection{Convergence}
For $n\ge0$ take $U_n=U_0 M^n$, $t=(N+n)^{1/4}$,
$h_j=2^{-t^j}$ with $N$ large. Start on a grid of side $2\pi/m\le2^{-3N}$
with $4\mid m$. Choose $U_0$ large enough for \eqref{eq:flactive} initially.
Since the new sides are at most $h_1L\le L/8$, $L\le h_4^3$ persists.
Let $A_n,B_n$ denote the sums of $\ell^{3-b}$ over the active cubes
at the start of level $n$ and those finished at that level, respectively.
Repeated use of \eqref{eq:flcount} gives
\begin{align*}
 A_{n+1}&\lesssim_b A_n\sum_{j=1}^4 h_j^{1-b}\prod_{i<j}h_i^{-b}
 = A_n\,O_b\left(\sum_{j=1}^4 2^{-(1-b)t^j+b\sum_{i<j}t^i}\right),\\
 B_n&\lesssim_b A_n(h_1h_2h_3)^{-b}\le A_n\,2^{3bt^3}.
\end{align*}
For each $0\le b<1$ the contraction factor is at most $2^{-c_bt}$
eventually. Thus $A_n\lesssim_b 2^{-c_b' n^{5/4}}$ and
\[
 \sum_n U_n^m(A_n+B_n)<\infty\qquad(0\le m<\infty).
\]
At $b=0$ this gives almost everywhere stabilization and convergence
in every finite $L^p$ to $(u,u\flsq+P\Id-S,(|u|^2/2+P)u)$, since the
$p$-th powers on active cubes have integral $O_p(U_n^{3p}A_n)$.
Passing to the limit in \eqref{eq:fllin} gives the equations and
\eqref{eq:flplane}. The mean and forced mode are unchanged.

On a cube $R$ of side $\ell$ finished at level $n$, for $g=u$ or $P$,
\[
 \norm{(g\one_R)(\cdot+Y)-g\one_R}_p^p
 \lesssim_p U_n^{2p}\min\{\ell^3,|Y|\ell^2\}
 \le U_n^{2p}\,O_p(|Y|^b\ell^{3-b})
\]
by the boundary strip estimate and $|\nabla u|\lesssim U_n^{-1}$.
At most two cubes contribute at any pair of points. Summation yields
$\norm{g(\cdot+Y)-g}_p^p\lesssim_{p,b}|Y|^b$ for every $0<b<1$.
For $sp<b<1$ the two seminorms satisfy
\[
 [g]_{W^{s,p}}^p\lesssim 1+\int_0^1 t^{b-sp}\frac{\dd t}{t},\qquad
 [g]_{B^s_{p,1}}=\int_0^1 t^{-s}\sup_{|Y|\le t}\norm{\delta_Yg}_p\frac{\dd t}{t}
 \lesssim\int_0^1 t^{b/p-s}\frac{\dd t}{t}.
\]
This proves Proposition~\ref{prop:flplane}.

With $a=2\pi$, the rescaling $(a^{-1/2}u(a\mathbf{x}),a^{-1}P(a\mathbf{x}))$ of
Appendix~\ref{app:forced} gives the dissipation on the unit torus
\[
 \varphi\longmapsto\frac{2}{\pi\sqrt a}
 \int_{\T^2}\omega(ay,az)\varphi(1/4,y,z)\dd y\dd z .
\]
Taking $\varphi=1$ gives positive mean work. At $s=1/3$ we obtain
$u,P\in\bigcap_{1\le p<3}B^{1/3}_{p,1}$ with the dissipation supported
on an arbitrarily small disk in $x=1/4$ by the choice of $\omega$.\hfill$\square$

\subsection{Fourier coefficients and energy transfer}\label{sec:fltransfer}
The above operators have symbols
$\ii(a(\xi\cdot\nu)-\nu(\xi\cdot a))$ for $D_a$ and
\[
 \wh{B(O^T \mathbf{x}/s-k)}(\xi)=
   \left(\frac{s}{2\pi}\right)^3 e^{-\ii s\xi\cdot Ok}
   \prod_{a}\int_0^1 e^{-\ii s t\xi\cdot Oa}\dd t
\]
for each periodized translate, with the five directions of
Lemma~\ref{lem:flcut}. For a split on a cube of side $r$, two
integrations by parts in the potentials of Lemma~\ref{lem:flcut}(1) give
\[
 \frac{|\wh{\delta v}(\xi)|}{U}
 +\frac{\norm{\wh{\delta H}(\xi)}}{U^2}
 +\frac{|\wh{\delta F}(\xi)|}{U^3}
 \lesssim r^3\min\{1,(\delta|\xi|)^2\}.
\]
For the orthogonal Fourier projection $S_K$
onto $|\xi|\le K$ let $u_K=S_Ku$. Testing the projected equation gives
\[
 -\av{\nabla u_K:\big(S_K(u\flsq)-u_K\flsq\big)}
 =\av{f\cdot u_K}=\frac2\pi \qquad(K\ge1).
\]

\paragraph{The endpoint for this example.}
The cubes $R$ finished at $n=0$ satisfy $\sum_R\ell(R)^2=\infty$.
In fact, in any one third-step interior the cubes used for the
fourth step tile up to a null set with closures strictly inside.
Almost every line across it parallel to $\e_1$ must meet infinitely
many, by considering the intervals near an end of the line.
Use Fubini and the fact that the fourth step retains at least half
of every side. By \eqref{eq:flend}, $|u_1|\asymp U_0$ on these cores
and $|u_1|\gtrsim M U_0$ in the adjacent collars. For $M$ large
and any finite subfamily $\mathcal E$, integration over the strips
of width $l$ next to the right faces gives
\[
 \liminf_{l\downarrow0}l^{-1}\norm{u(\cdot+l\e_1)-u}_3^3
 \gtrsim \sum_{R\in\mathcal E}\ell(R)^2.
\]
Thus $u\notin B^{1/3}_{3,\infty}$. This argument concerns the
particular construction above.

\subsection{Matching both balances by Fourier sums}\label{sec:flpackets}
We give a Fourier representation of the solution in
Proposition~\ref{prop:flplane}. The finished cubes supply the input
coefficients. Pairs of modes correct the momentum as in
Figure~\ref{fig:forced}. Triples correct the energy without changing
the low momentum modes.

For a solenoidal field $V$ write
\[
 P[V]=\mathcal P(V\flsq),\qquad
 \wh{\mathcal P T}(l)=-\frac{l\flsq}{|l|^2}:\wh T(l)\quad(l\ne0),\qquad
 J[V]=\big(|V|^2/2+P[V]\big)V .
\]
The symbol at zero is zero. Since $\diver f=0$, $P[u]-P$ is constant
and $\diver J[u]=f\cdot u-\flD$.

\begin{proposition}\label{prop:flpackets}
There are solenoidal trigonometric polynomials $U_j$ and integers
$K_j\to\infty$, $K_{j+1}>3\deg U_j$, such that for $K=K_j$
\begin{equation}\label{eq:flbalances}
\begin{aligned}
 S_{K+1}U_j&=S_{K+1}u,\\
 S_K\big(\diver U_j\flsq+\nabla P[U_j]\big)&=f,\qquad
 S_K\big(f\cdot U_j-\diver J[U_j]\big)=S_K\flD .
\end{aligned}
\end{equation}
The series $u=U_1+\sum_{j\ge1}(U_{j+1}-U_j)$ converges absolutely
in $L^4$ and in $B^{1/3}_{p,1}$ for every $1\le p<3$.
\end{proposition}

\begin{proof}
Fix $K\ge1$ and let the integer $R$ tend to infinity. Constants may
depend on $K$. Write $R^{o(1)}$ for a bound by $C_\sigma R^\sigma$
for every $\sigma>0$. Use the smooth cutoff of
Appendix~\ref{app:forced} to form $V=\mathcal L_R u$.
Each $\wh u(k)$ is the absolutely convergent sum of the integrals
of $(w+q\e_3/w_1)e^{-\ii k\cdot \mathbf{x}}$ over the finished cubes with
respect to $\mu$.

\paragraph{Size of the errors.}
Put $B=|u|^2/2+P[u]$ and $F_k(V)=k\cdot\wh{J[V]}(k)$.
For $g=u,B$ the same boundary strip estimate as in the proof of
Proposition~\ref{prop:flplane} gives $\norm{\delta_Yg}_2^2\lesssim_b |Y|^b$
for every $0<b<1$. Averaging over $|Y|\le1/H$ and using Parseval gives
\[
 \sum_{|\xi|\ge H}|\wh g(\xi)|^2\lesssim H^{-1+o(1)},\qquad
 \sup_{\text{lines }L}\ \sum_{\xi\in L\cap\Z^3}|\wh V(\xi)|\lesssim R^{o(1)} .
\]
Indeed the averaged multiplier $|e^{\ii\xi\cdot Y}-1|^2$ is bounded
below for $|\xi|\ge H$. Each dyadic shell of radius $H$ contains
$O(H)$ lattice points on a line, so the second bound follows by
Cauchy--Schwarz on each shell up to $2R$.

With $N_k$ as in \eqref{eq:forcedpair}, for $0<|k|\le K$ we have
\begin{equation}\label{eq:flresidual}
 |\wh f(k)-N_k(V)|+|F_k(u)-F_k(V)|\lesssim R^{-1+o(1)} .
\end{equation}
In $u\flsq-V\flsq$ and $Bu-(\mathcal L_R B)V$ both frequencies in
each surviving convolution term exceed $R/2$. Apply the tail bound.
For the remaining term let $\tau=\mathcal L_R(u\flsq)-V\flsq$.
Then
\[
 (\mathcal L_R B)V-J[V]=(\tfrac12\tr\tau+\mathcal P\tau)V,\qquad
 \norm\tau_1\lesssim_b R^{-b}.
\]
Indeed $\tau$ is the integral of $(\delta_Y u)\flsq$ against the
cutoff kernel minus $(V-u)\flsq$. The kernel is a periodized rescaling
of a Schwartz function. On frequencies up to $4R$ the $L^1$ norm
of the operator $\mathcal P$ is $O(\log R)$ by summing smooth dyadic
annuli, each with uniformly integrable kernel by scaling.
Finally $\norm V_\infty\lesssim_q R^{3/q}\norm u_q$ for all finite $q$.
This proves \eqref{eq:flresidual}.

\paragraph{Frequency separation.}
Take one $k$ from each opposite pair with $0<|k|\le K$.
For each $k$ use two momentum packets and two energy packets.
Number all packets by $t=1,2,\ldots$. Each has a fixed direction
$b=b_t\in k^\perp\cap\Z^3\setminus\{0\}$. Put
\[
 \Lambda=10(K+1),\qquad A=A_t=L^t R,\qquad
 \lambda_n=A+\Lambda n,\qquad p_n=\lambda_n b\quad(0\le n<R).
\]
Here $L$ is a sufficiently large integer depending only on $K$ and
the chosen directions. All packet frequencies below have centers
$\pm A b,\pm 2A b$ and offsets $O_K(R)$. In a sum of at most three
frequencies, including those of $V$, an output of modulus at most
$K$ requires the centers to cancel separately for each packet.
Indeed the largest index with nonzero net coefficient dominates
the smaller centers and all offsets. We always include conjugates
at opposite frequencies.

\paragraph{Momentum.}
Let $m=|k|$, $e=k/m$. For the two momentum packets choose nonparallel
directions $b_i$ and set $d_i=e\times b_i/|b_i|$. Write
$\wh f(k)-N_k(V)=\ii m\sum_i c_i d_i$.
In packet $i$ with $c_i\ne0$ take $b=b_i$ and set
\[
 \wh W(p_n)=\sqrt{|c_i|/R}\,e,\qquad
 \wh W(k-p_n)=\frac{c_i}{\sqrt{R|c_i|}}d_i .
\]
Each matched pair contributes $\ii m c_i d_i/R$ at $k$.
Unmatched indices shift the output by a nonzero multiple of
$\Lambda b$. Thus $Z=V+W$ satisfies the momentum equation through $K$.
Every coefficient of $W$ is $O(R^{-1+o(1)})$ by \eqref{eq:flresidual}.

\paragraph{Energy.}
For each energy packet take $b=b_1$ and $0\le l\le2R-2$. Put
\[
 q_l=k-(2A+\Lambda l)b,\qquad E_l=e+\frac{m b}{(2A+\Lambda l)|b|^2},
 \qquad
 \wh Y(p_n)=\frac{\gamma a}R e,\qquad
 \wh Y(q_l)=\frac{\gamma a}R e^{\ii\theta}E_l .
\]
Here $a>0$ is common to all packets, while $\gamma,\theta$ depend
on the packet. Since $q_l\cdot E_l=0$, these fields are solenoidal.
The only low quadratic output involving $Y$ is zero frequency.
The pure cubic resonances, up to sign and order, are precisely
$p_n+p_j+q_{n+j}=k$ (Figure~\ref{fig:fltriads}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.99cm,y=.94cm,line cap=round,line join=round,
                    >=Stealth,font=\small]
 \begin{scope}[shift={(0,.28)}]
  \draw[->,black!55] (-.32,-.32) -- (2.65,-.32) node[right,black] {$n$};
  \draw[->,black!55] (-.32,-.32) -- (-.32,2.65) node[above,black] {$j$};
  \draw[flow!14,line width=8pt] (0,2.24)--(2.24,0);
  \foreach \i in {0,...,4} {
   \foreach \j in {0,...,4}{
    \fill[flow!57] (.56*\i,.56*\j) circle (.047);
   }
   \fill[loss] (.56*\i,{2.24-.56*\i}) circle (.075);
  }
  \node[loss] at (1.24,2.76) {$n+j=4$};
  \node[flow] at (1.12,-.88) {Ordered pairs};
 \end{scope}
 \begin{scope}[shift={(4.23,.28)}]
  \draw[->,black!52] (-.20,0)--(4.95,0) node[right,black] {$b$};
  \draw[->,black!52] (0,-.27)--(0,2.72);
  \draw[->,flow,line width=1.05pt] (0,0)--(1.78,0)
        node[below,midway] {$p_n$};
  \draw[->,flow!80!black,line width=1.05pt] (1.79,0)--(4.40,0)
        node[below,midway] {$p_j$};
  \draw[->,loss,line width=1.08pt] (4.40,.03)--(.04,2.18)
        node[above,sloped,midway] {$q_{n+j}$};
  \draw[->,black,line width=.8pt] (0,0)--(0,2.16);
  \node[left] at (0,1.23) {$k$};
  \fill (0,0) circle (.04);
  \fill (0,2.20) circle (.05);
  \node[flow] at (2.22,-.88) {A resonant sum};
 \end{scope}
 \begin{scope}[shift={(11.38,1.31)}]
  \draw[black!42,->] (-1.45,0)--(1.95,0);
  \draw[black!42,->] (0,-1.37)--(0,1.58);
  \draw[flow!25] (0,0) circle (1.23);
  \draw[flow!68,densely dashed] (0,0)--(1.214,-.20)--(1.652,.949);
  \draw[->,flow,line width=1pt] (0,0)--(.438,1.149)
         node[pos=.63,left,xshift=-7pt] {$e^{\ii\theta_+}$};
  \draw[->,flow!80!black,line width=1pt] (.438,1.149)--(1.652,.949)
         node[above,midway] {$e^{\ii\theta_-}$};
  \draw[->,loss,line width=1pt] (0,0)--(1.652,.949);
  \node[loss,right] at (1.65,.86) {$z_k$};
  \fill (0,0) circle (.04);
  \node[flow] at (.19,-1.91) {Phase choice};
 \end{scope}
\end{tikzpicture}

\caption{Each ordered pair $(n,j)$ determines the third frequency
$q_{n+j}$. For $R=5$ the five highlighted pairs share $q_4$.
The two phases realize any $z_k$ with $|z_k|\le2$.}\label{fig:fltriads}
\end{figure}

One packet contributes $\gamma^3a^3e^{\ii\theta}C/R$ to $F_k(Y)$, where
\[
 C=\frac m{R^2}\sum_{0\le n,j<R}
 \left(\frac32-
 \frac{2m^2\lambda_n}{(\lambda_n+\lambda_j)(m^2+\lambda_j^2|b|^2)}
 \right)\in[m,3m/2].
\]
Indeed the three positions of $q_{n+j}$ give $3m/2$ from the kinetic
term for each ordered pair. The pressure vanishes on $p_n,p_j$.
For $p_n,q_{n+j}$ in either order its multiplier contributes
\[
 -\frac{((k-p_j)\cdot e)((k-p_j)\cdot E_{n+j})}{|k-p_j|^2}
 =-\frac{m^2\lambda_n}{(\lambda_n+\lambda_j)(m^2+\lambda_j^2|b|^2)} .
\]
Choose $\gamma=C^{-1/3}$ in each packet.

\paragraph{Mixed terms.}
The other low cubic interactions use one $V$ and two modes of one
packet with opposite centers. The phases of the two $Y$'s cancel.
Let $L_k$ be the sum of the $VYY$ terms in $F_k$ at $a=1$. Then
\[
 F_k(Z+Y)=F_k(Z)+a^2 L_k+
     \frac{a^3}R\big(e^{\ii\theta_+}+e^{\ii\theta_-}\big),\qquad
 |F_k(Z)-F_k(V)|+|L_k|\lesssim R^{-1+o(1)}.
\]
Each index difference gives $O(R)$ pairs with coefficient products
$O(R^{-2+o(1)})$ at $a=1$. Use the line bound for the remaining
frequency of $V$ and the unit bound on the pressure symbol.

The prescribed value is
\[
 T_k=F_k(u)=-\ii\left(\tfrac12\big(\wh{V_3}(k-\e_1)+
               \wh{V_3}(k+\e_1)\big)-\wh{\flD}(k)\right),\qquad
 \wh{\flD}(k)=\tfrac2\pi e^{-\ii k_1\pi/2}\wh\omega(k_2,k_3).
\]
Put $D_k=T_k-F_k(Z)$ and take
\[
 a=1+\max_k(R|D_k|)^{1/3}+\max_k R|L_k|=O(R^{o(1)}),\qquad
 z_k=\frac{R(D_k-a^2L_k)}{a^3}.
\]
Since $|z_k|\le2$, choose $\theta_\pm=\arg z_k\pm\arccos(|z_k|/2)$,
with $\arg0=0$. Then $F_k(Z+Y)=T_k$ and $F_{-k}(Z+Y)=-\overline{T_k}$.
Since $Z+Y$ agrees with $u$ through $K+1$, their work densities
agree through $K$, including the mean. This proves \eqref{eq:flbalances}.

\paragraph{Summation.}
Each band is a modulated Dirichlet kernel up to the correction
$E_l-e=O_K(R^{-1})$. Since an integer linear form $\Lambda b\cdot \mathbf{x}$
is uniformly distributed modulo $2\pi$, the geometric sum bound
$\min\{2R,2/|1-e^{\ii t}|\}$ gives
\[
 \norm{W+Y}_p\lesssim R^{-1/p+o(1)},\qquad
 \norm{W+Y}_{B^{1/3}_{p,1}}\lesssim R^{1/3-1/p+o(1)}
 \qquad(1\le p<\infty).
\]
The second bound follows by Bernstein's inequality since
$\deg(W+Y)=O_K(R)$. At $p=1$ the logarithm is absorbed in $R^{o(1)}$.

Start with $K_1=1$. At $K=K_j$ take $R$ large enough that $U_j=Z+Y$
approximates $u$ within $2^{-j}$ in $L^4$ and $B^{1/3}_{3-1/j,1}$.
Indeed $\mathcal L_R u\to u$ in both norms by dominated convergence.
Take $K_{j+1}>\max\{K_j,3\deg U_j\}$. Monotonicity of the $L^p$
norms and the triangle inequality give the claim.
\end{proof}
\endgroup

\section*{AI acknowledgment}
The author sought to understand whether Burgers' anomalous dissipation mechanism due to collisions can be transferred to the Euler equations.
The essential difficulty is that incompressibility rules out the classical shock mechanism.
In convex integration, oscillations are used to correct the Reynolds stress and produce pathological
solutions in the limit. Codex was used to brainstorm heuristic mechanisms that employ oscillations around
a surface to simulate a shock for the Euler equations, as well as to help find a viable construction.
The author put significant effort into making the motivation and mechanism clear in the introduction and Section 2. Codex was also extensively used to refine the exposition of the proofs.

\end{document}